\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Symmetries, conversion rates and exact catalysts}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\newtheorem{hyp}[thm]{Hypothesis}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}

\newcommand{\one}{\mathbf 1}
\newcommand{\Sp}{\mathsf S}
\newcommand{\V}{\mathsf{Vect}_K^{\mathrm{fd}}}
\newcommand{\gr}{\mathsf{Gr}^{b}_{\Gamma}}
\newcommand{\ord}{\preccurlyeq}
\newcommand{\bp}{\boxtimes}
\newcommand{\pow}[2]{#1^{\boxtimes #2}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ch}{\operatorname{Hom}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\ph}{\Phi_{f,\ell}}
\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Symmetries, conversion rates and exact catalysts]{Symmetries, conversion rates and exact catalysts}

\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}


\begin{document}
\begin{abstract}
We determine conversion rates and finite return costs for tensor problems with symmetry, integral structure or a grading. Examples include four-spin singlets, rational elliptic motives, lattice filters and graded matrix spaces. We separate information visible to coarser observations from the data needed for an exact return.
For Frobenius multiplication with a returned auxiliary, each inactive party costs at least the dimension of the radical in the corresponding substitution bound.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}

A conversion involving a spin measurement can have a different cost when the maps must be intertwiners. A lattice can exhibit a similar loss when local maps must be integral. We examine the corresponding obstructions and give constructions that achieve the stated bounds. A further distinction concerns the size of an auxiliary state that must be returned intact.

\subsection{Conventions and main results}

Let $K$ be a field, $k\ge2$, and $\cC$ an essentially small additive
$K$-linear symmetric monoidal category with biadditive $K$-bilinear tensor
product and nonzero unit $\one$. A state has the form
$T:\one\to X_1\otimes\cdots\otimes X_k$. We write $T\ord U$ if one
morphism at each site takes $U$ to $T$. The semiring $\Sp_k(\cC)$
uses mutual restriction, direct sum in disjoint blocks at all sites and
sitewise product $\bp$. Write $\Delta_k(\cC)$ for the zero- and
unit-preserving monotone homomorphisms to $\R_{\ge0}$, with pointwise topology.

Let $\Gamma$ be an abelian group and let $b:\Gamma^2\to K^\times$ be a
bicharacter satisfying $b(g,h)b(h,g)=1$. In $\gr\cC$ objects have finite
degree support, morphisms preserve degree and a crossing contributes
$b(g,h)$ times the original symmetry. Put
\[
 L=\ker\bigl(\Gamma^k\xrightarrow{\ \sum\ }\Gamma\bigr),\qquad
 L^*=\ch_{\rm Ab}(L,\R).
\]
Write $T_a$ for the state in $\cC$ obtained by projecting to the tuple
$a\in L$ and removing its degree labels. Let $E_a$ have the unit at each
site in degree $a_i$ and the unit state. Here $L^*$ has the topology of pointwise convergence. The support of
$T$ consists of the tuples with $T_a\ne0$. An empty nonnegative maximum is zero.

For a conversion from $U$ to $T$, an exact return uses a nonzero
auxiliary state $C$ and gives $T\bp C\ord U\bp C$. The same $C$
occurs on both sides of each comparison. It may depend on the pair
of powers being compared unless uniformity is required. An auxiliary
diagonal of size $h$ in neutral degree is the direct sum of $h$
copies of the unit state. Consuming such a diagonal and returning it
exactly impose different constraints.

\subsection{What is lost on forgetting the local structure}
We start with conversion problems that change when a functor
forgets the allowed local maps. A rate in the first two results
means the supremum of the number of output copies divided by the
number of input copies, with exact conversion. The constructions
use explicit flags. They do not require the entire classification
of extensions of an ordinary character.

\begin{introtheorem}[Four labelled spins]\label{AU}
In this spin example $a,b$ denote complex scalars, with
$a^2-a+1=0$ and $b=1-a$. Here $[ij]$ is $e_0\otimes e_1-e_1\otimes e_0$ at sites $i,j$
in the standard orthonormal basis of $\C^2$. Products of brackets
are placed in increasing site order. A successful outcome is a
trace-nonincreasing completely positive map with positive success
probability. Covariance means that rotating the input and then
applying the map gives the same operator as applying the map and
rotating the output. A catalyst in this model is an initially
independent density operator on a finite-dimensional representation,
with the same reduced state after conditioning on success. Put
$\psi_c=([12][34]+(c-1)[13][24])/\sqrt6$ for $c=a,b$.
For postselected operations covariant under independent rotations
$\mathrm{SU}(2)^4$, with any finite catalyst returned exactly,
\[
 \psi_a^{\bp n}\longrightarrow\psi_b^{\bp m}
 \quad\Longrightarrow\quad 2m\le n .
\]
Local intertwining filters attain $4\to2$ with probability
$1/144$. The same holds in reverse.\prooflink{sp11:section}
\end{introtheorem}

The following result couples this obstruction to a second
representation. Its labels cannot be exchanged by local morphisms,
although every grouping of two sites permits the conversion.

\begin{introtheorem}[Rational elliptic states]\label{AV}
Let $E$ be a complex elliptic curve without complex multiplication and $F$ one with
endomorphism algebra $\Q(\sqrt{-3})$. In their geometric numerical
Lefschetz category with rational coefficients and modified symmetry
there are four-site states $S,T$ such that in either direction
\[
 \text{unassisted rate}=
 \begin{cases}
 3/5 & \text{on the four separate sites},\\
 1 & \text{after grouping any two sites or forgetting to vector spaces}.
 \end{cases}
\]
The bound $5m\le3n$ on separate sites survives finite diagonal
assistance. The two maps $5\to3$ require no assistance.
\prooflink{s:mot11}
\end{introtheorem}

For orthogonal integral lattices the measurements to compare are the
singular values at infinity and elementary divisors at finite places.
They leave room for a large obstruction involving the two filtrations
together.

\begin{introtheorem}[Integral conversion cost]\label{AW}
For a list $A=((a_{1j},a_{2j}))_{j=1}^r$ of pairs of nonnegative integers containing
$(0,0)$, take the diagonal on two integral orthogonal bases of
lengths $2^{-a_{ij}}$. Define $P_A(x,y)=\sum_j x^{a_{1j}}y^{a_{2j}}$.
Let $B$ be another such list with identical multisets of first
coordinates, second coordinates and sums. Let $m_n$ be the least
number of direct summands of the $n$th power of the first diagonal
needed to obtain the $n$th power of the second by local integral
contractions. Then
\[
 R(A,B)=\lim_n m_n^{1/n}=\sup_{0<x,y\le1}\frac{P_B(x,y)}{P_A(x,y)},
 \qquad \sup_{A,B} R(A,B)=r/2\quad(r\text{ even}).
\]
The rate formula extends to any number of sites and arbitrary
integer labels along the feasible lengths, as specified in
Theorem~\ref{hn11:rate}.\prooflink{hn11:section}
\end{introtheorem}

We also compute a cost invisible to every ordinary cut rank.
Write $D(i,j,k)$ for the three-site diagonal with these
multiplicities in degrees $0,(1,-1,0),(2,-2,0)$, respectively.

\begin{introtheorem}[Neutral multiplicity]\label{AX}
Assume the ordinary spectral region of Hypothesis~\ref{zo11:input}.
Over the given field, use integer degrees and ordinary symmetry.
Let $U=D(5,2,13)$ and let $T$ be the product of the neutral
binary matrix multiplication tensor and $D(1,2,1)$.
If $r_n$ is the minimum number of direct summands of $\pow Un$
needed to restrict to $\pow Tn$ by degree-preserving maps, then
\[
 \lim_{n\to\infty}n^{-1}\log_2 r_n=1/4 .
\]
Every cut character at every tilt gives a nonpositive logarithmic
deficit.\prooflink{zo11:section}
\end{introtheorem}

\subsection{How much information do the local maps retain?}
The next results give a common way of testing the conversion
problems above. Keep an observation fixed, such as the state on
grouped sites or the isometry class at every place, and vary the
underlying object. We compute how far apart two objects with the same
observation can be. Throughout, a returned catalyst is a nonzero
finite auxiliary state restored exactly. Its size need not be
uniform in the input length unless this is explicitly required.

\begin{introtheorem}[Rational conversion metrics]\label{AZ}
Every finite rational metric $\delta$ of diameter at most $2/3$
is realized by rational four-site states in the category of
Theorem~\ref{AV}, allowing several nonisogenous non-CM curves.
They have the same local objects and the exact rates are
$\rho(b,c)=1/(1+\delta(b,c))$. Each rate is attained at finite
powers. Grouping any two sites makes all the states locally
isomorphic. The construction also admits Chow representatives on
summands of twisted motives of products of Kummer surfaces as in
Corollary~\ref{m12:kummer}.\prooflink{m12:section}
\end{introtheorem}

The restriction on diameter is sharp for this choice of equal
multiplicities. Relaxing the condition on local objects permits
arbitrary rational directed costs satisfying the multiplicative
triangle inequalities. A different use of the same sign parameter
encodes the problem of how few identifications of sites suffice
for isomorphism.

\begin{introtheorem}[Exact preparation of singlets]\label{BA}
Let $X,Y$ be distinct rays of four-spin singlets with $X$ not a
product of two singlets. For a successful joint outcome covariant
under $\mathrm{SU}(2)^4$, the least number of inputs $X$ producing
$m$ copies of $Y$ is $2m+(m\bmod 2)$ without assistance and $2m$
with an exactly returned catalyst. The same numbers suffice to
prepare any prescribed vector of norm one in the singlet subspace
of $4m$ spins, with the outcome chosen for that vector.
\prooflink{sp12:section}
\end{introtheorem}

A product of local filters suffices for the optimal single-output
protocol without a catalyst. The proof for arbitrary targets uses
joint operations. The difference between the two requirements
remains important even if no approximation error is allowed.

\begin{introtheorem}[An arbitrary global cost]\label{BB}
Over any number field with at least two infinite places, for each
$N\ge2$ there are two three-site integral diagonals on identical
Hermitian site bundles, isometric at every place, with exact global
multiplicity $N^n$ in both directions at every length $n$.
There are also such examples on every smooth complex projective
curve of positive genus, with degree-zero line summands.
The bounds survive arbitrary finite returned catalysts in the
models of Theorem~\ref{la12:cat}. For diagonals with trivialized
product lines on a normal proper geometrically integral variety
of any dimension, the finite catalytic cost reduces to the face
criterion of Theorem~\ref{la12:round}.\prooflink{la12:section}
\end{introtheorem}

The example uses line classes. Even among orthogonal free lattices
over the integers, insisting on all the one-site data severely
underestimates the possible cost.

\begin{introtheorem}[Sharp loss with prescribed projections]\label{BC}
Use $k\ge2$ sites with $h+n$ nonnegative integral degree vectors,
including $h\ge1$ zero letters, $n\ge1$. Fix the same one-coordinate
multisets and the same total-degree multiset on both sides, as
in Theorem~\ref{AW}. Over all such pairs the supremum of the
exponential multiplicity is
\[
  1+(n-1-\lfloor n/k\rfloor)/h .
\]
If all proper joint marginals are required to agree as well, the
least $n$ permitting a strict loss is $3\cdot2^{k-2}$.
\prooflink{tom12:section}
\end{introtheorem}

Exponential rates can conceal an unbounded finite requirement.
The following result treats the number of distinct degrees needed
to restore exact conversion, keeping the number of direct summands
fixed.

\begin{introtheorem}[Size of a returned catalyst]\label{BD}
Let a finite list in $\Z^d$, $d\ge1$, have mean zero and
differences generating $\Z^d$. In the graded diagonal model of
Section~\ref{prob12:section} replace every letter by a neutral
letter at the output. For $m\ge2$ fixed input summands the minimum
number of occupied joint degrees of a returned catalyst at length
$n$ is
\[
 \sqrt{\det\Sigma}\,v_{d,m}\,n^{d/2}+O(n^{(d-1)/2}).
\]
Here $\Sigma$ is the covariance of a uniform letter and $v_{d,m}$
is the volume at which standard Gaussian convolution restricted
to a ball has largest eigenvalue $1/m$.
\prooflink{prob12:section}
\end{introtheorem}

For the multiplicity itself there is a general uniform theorem for
mixtures, Theorem~\ref{co12:portfolio}. Its consequences include an
unconditional separation complementary to the calculation under
Hypothesis~\ref{zo11:input}.

\begin{introtheorem}[Loss after every grouping test]\label{BE}
Over any field, for each $k\ge3$ there are graded conversions
passing all tilted cut tests and achievable without assistance
at every sufficiently large length after any proper grouping into
at least two sites. On the separate sites the needed multiplicity
is $b^{n+o(n)}$, even with finite returned catalysts, for values
of $b$ arbitrarily large at fixed $k$. A three-site example has
$b=28/27$.\prooflink{co12:sec}
\end{introtheorem}

Finally a permutation of fermionic wires gives a setting where
the signs alone determine a nontrivial conversion problem.
The resulting ordinary rank problem also admits an application
to stochastic entanglement conversion.

\begin{introtheorem}[Exchange signs and minimal diagonal size]\label{BF}
With parity-preserving maps in characteristic different from two,
the cost of suppressing the exchange signs on the even wires in
Section~\ref{ex12:section} equals the tensor rank of the sign array
at every power. These costs realize all hypergraph tensor ranks.
Over $\C$, for the ordinary binary single-excitation tensor $W_h$
on $h\ge3$ sites, the least input diagonal size producing
$\pow{W_h}n$ with a finite returned catalyst is $2^n+1$ for every
$n\ge1$. For the large Coppersmith--Winograd tensor the analogous
minimum is $(q+2)^n+1$ for all $q,n\ge1$.\prooflink{ex12:section}
\end{introtheorem}

\subsection{Published questions and the information retained by a conversion}
A returned auxiliary tensor must be reproduced exactly and without
correlation with the output. It is therefore meaningful to ask
both whether it helps and what its least possible dimension is.
The two questions can require different data. Our first example
answers an existence question in ordinary linear algebra and
leads to a sharp dimension problem with symmetry.

\begin{introtheorem}[Returned pairs]\label{BG}
Both existence questions in Steffan's Appendix~4.D, p.~103
\cite{ma13:VS}, have affirmative answers. An alternating tensor on
three copies of $\C^3$ cannot even degenerate to a rank-three
pair on sites one and two. With a rank-two pair on sites two and
three, it restricts to the desired pair with the auxiliary
returned. For the earlier exact-return announcement see
\cite{r18:astra}. There are also examples with all output local ranks
greater than one. For one fixed ordinary conversion of format
$(3,3,5)$ to $(3,3,1)$ the minimum auxiliary rank is one, but
integer gradings realize every minimum $N\ge2$, equally for
restriction and degeneration.\prooflink{ma13:section}
\end{introtheorem}

The ordinary calculation uses a classical matrix evaluation.
The graded result concerns which entries of the evaluation can
be used together. We classify the torsion-free cases with the
first two dimensions equal and at most three, and give an
equivariant test for prescribed auxiliary representations.

\begin{introtheorem}[Cancellation at one site]\label{BI}
Over any field $K$, suppose that one local rank of a tensor $X$
on $k\ge2$ sites equals $r>0$. Then a diagonal of size $r$
produces $X$ with an exactly returned nonzero finite catalyst
if and only if $\operatorname R_{\overline K}(X)=r$.
The criterion is unchanged at every power, with source size
$r^n$ at length $n$.\prooflink{sat13:sec}
\end{introtheorem}

This supplies the equality case for a class of the conversion
questions in Chen, Chitambar, Duan, Ji and Winter
\cite{ex12:cat}. We use stochastic pure-state conversion with
positive probability. The common-power test uses the same
positive number of copies on both sides.

\begin{introtheorem}[Exact GHZ thresholds]\label{BJ}
Let $d$ be the largest local rank of a nonzero complex $X$.
If its asymptotic rank equals $d$, then for $\pow Xn$ the
least GHZ source sizes for the common-power and catalytic tests
both equal
\[
                  d^n+\mathbf{1}_{\{\operatorname R(X)>d\}}.
\]
This includes all nonzero complex tensors of format $2\times m\times l$.
For equivariant conversion from trivial local actions, catalytic
feasibility requires in addition precisely that the identity
component act trivially on each target support. For the
common-power test the extra condition is that each support carry
a scalar character of finite order.\prooflink{qs13:sec}
\end{introtheorem}

For a single excitation the number of parties sharing an
auxiliary can itself be prescribed. For example a three-term
source suffices for $W_{10}$ with unrestricted return, whereas
every returned pair still requires ten terms.
\begin{introtheorem}[Participation in a catalyst]\label{BK}
If at most $m$ sites of a returned pure catalyst have local
rank greater than one, the least GHZ size producing $W_h$
is $h$ for $m\le2$ and $h-m+3$ for $3\le m\le h$. For $h\ge4$
every party must participate to attain the unrestricted minimum
$2^n+1$ for $\pow{W_h}n$.\prooflink{pa13:sec}
\end{introtheorem}

The dimension of a catalyst is a separate resource.
Section~\ref{ca13:section} bounds it at the smallest source size.

The same need to specify admissible operations arises for spin.
Here the goal is an exact conversion by a product of local
intertwiners. A coherent sum of such products has to be supplied
from the input itself.

\begin{introtheorem}[Local spin conversion]\label{BM}
For distinct four-spin singlet rays, the supremum of exact output
copies per input copy by successful local equivariant filters
is $1/2$ from any non-pairing source and zero from a pairing.
The same rates hold with finite exact return or with joint
postselected covariant operations.\prooflink{si13:section}
\end{introtheorem}

Theorem~\ref{r18:steffan:integral} supplies integral examples with only three source slices in every odd size and for every admissible returned pair rank.

An exact catalyst may use only a subset of the parties. The
following extension measures the price of inactive parties.
\begin{introtheorem}[Participation in multiplication]\label{radintro30}
Let $A$ be a smoothable complex commutative Frobenius algebra
of dimension $d$ with $q<d$ local factors. For $h\ge4$ let
$T$ be the $h$-linear product followed by its Frobenius
functional. A diagonal source for $n$ copies of $T$ with exact
return on at most $m$ active sites requires size
\[
              r\ge d^n+1+(h-m)(d^n-q^n)\qquad(3\le m\le h).
\]
The bound is attained for $m=h$.\prooflink{active30}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

The three rows trace the spin and elliptic comparisons, the cost of integral conversion and the cost of neutral multiplicity. The dashed box identifies a hypothesis on the ordinary spectral region.

\tikzset{boxstep/.style={draw,rounded corners=1.8pt,thin,align=center,font=\small,
text width=3.85cm,minimum height=10mm,inner sep=3pt},
main/.style={boxstep,very thick,fill=black!6},ext/.style={boxstep,dashed,draw=citeblue},
cond/.style={boxstep,draw=linkred,densely dotted,thick,fill=linkred!3},
dep/.style={-{Stealth[length=1.9mm]},line width=.55pt}}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 n/.style={draw,align=center,font=\footnotesize,rounded corners=1pt,
 text width=3.85cm,minimum height=1.04cm,inner sep=3pt},
 finalnode/.style={n,thick,fill=black!4},ext/.style={n,dashed,draw=citeblue}]
\node[n] (f) at (0,0) {Flags and frames\\\S\mbox{3~\cite{companion3}}, \S\mbox{7~\cite{companion2}}};
\node[finalnode] (s) at (4.8,0) {Spin filter\\Theorem~\ref{AU}};
\node[finalnode] (m) at (9.6,0) {CM weights and filter\\Theorem~\ref{AV}, \S\mbox{5~\cite{companion4}}};
\node[n] (h) at (0,-1.6) {Integral contractions\\Theorem~\ref{hn11:hall}};
\node[finalnode] (r) at (4.8,-1.6) {Exponential cost\\Theorem~\ref{AW}};
\node[n] (sup) at (9.6,-1.6) {Even ranks\\Theorem~\ref{gr11:sharp}};
\node[ext] (z) at (0,-3.2) {Ordinary spectral region\\Hypothesis~\ref{zo11:input}};
\node[n] (n) at (4.8,-3.2) {Graded prices and types\\Theorems~\mbox{A~\cite{companion1}}, \mbox{B~\cite{companion1}}};
\node[finalnode] (q) at (9.6,-3.2) {Neutral cost\\Theorem~\ref{AX}};

\foreach \i/\j in {f/s,s/m,h/r,r/sup,z/n,n/q}
 \draw[->] (\i)--(\j);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}\phantomsection\label{diag12:map}
\setbox0=\hbox{\begin{tikzpicture}[x=1cm,y=.915cm,>=Stealth,
 nbox/.style={draw,align=center,font=\footnotesize,rounded corners=1pt,
 text width=3.78cm,minimum height=1.02cm,inner sep=3pt},
 mainbox/.style={nbox,thick,fill=black!4},otherbox/.style={nbox,dashed,draw=citeblue}]
\node[nbox] (a) at (0,0) {Frame orders and CM\\weights, \S\ref{s:mot11}};
\node[otherbox] (b) at (0,-1.6) {Distance coordinates\\and descent};
\node[mainbox] (c) at (4.85,-.8) {Conversion metrics\\Theorem~\ref{AZ}};
\node[mainbox] (d) at (9.7,-.8) {Grouping complexity\\Corollary~\ref{m12:complexity}};
\node[nbox] (e) at (0,-3.2) {Frame orders\\\S\ref{sp11:section}};
\node[otherbox] (f) at (4.85,-3.2) {Pairing diagrams\\and parity};
\node[mainbox] (g) at (9.7,-3.2) {Finite preparation\\Theorem~\ref{BA}};
\node[nbox] (h) at (0,-4.8) {Integral contractions\\\S\ref{hn11:section}};
\node[mainbox] (i) at (4.85,-4.8) {Line classes and slopes\\Theorem~\ref{BB}};
\node[mainbox] (j) at (9.7,-4.8) {Incomplete projections\\Theorem~\ref{BC}};
\node[nbox] (k) at (0,-6.4) {Graded blocks\\Theorem~\mbox{A~\cite{companion1}}};
\node[otherbox] (l) at (4.85,-6.4) {Random walks and\\rearrangement};
\node[mainbox] (m) at (9.7,-6.4) {Catalyst size\\Theorem~\ref{BD}};
\node[nbox] (n) at (0,-8) {Mixed costs\\Theorem~\ref{co12:portfolio}};
\node[mainbox] (o) at (4.85,-8) {Separation by arity\\Theorem~\ref{BE}};
\node[mainbox] (p) at (9.7,-8) {Exact rounding\\Theorem~\ref{co12:round}};
\node[nbox] (q) at (0,-9.6) {Koszul crossings\\\S\ref{ex12:section}};
\node[mainbox] (r) at (4.85,-9.6) {Rank identity\\Theorem~\ref{ex12:cost}};
\node[mainbox] (s) at (9.7,-9.6) {Centroid cancellation\\Theorem~\ref{ex12:sat}};
\foreach \i/\j in {a/c,b/c,c/d,f/g,h/i,l/m,k/n,n/o,q/r,r/s}
 \draw[->] (\i)--(\j);
\foreach \i/\j in {e/g,h/j,k/m,n/p}
 \draw[->] (\i.north)--++(0,.19)-|(\j.north);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\par\smallskip
The following routes indicate the additional dependencies.
The arrows indicate inputs to an argument, with the final
step in a shaded box.
\begin{center}
\begin{tikzpicture}[stepbox/.style={draw,rounded corners=2pt,align=center,text width=38mm,minimum height=10mm,font=\small}]
\node[stepbox] (N00) at (0,-0.0){Saturated site\\\ref{qs13:main}};
\node[stepbox] (N01) at (5,-0.0){Inactive sites\\\ref{pa13:main}};
\node[stepbox,very thick,fill=black!6] (N02) at (10,-0.0){Radical bound\\\ref{radical30}};
\draw[-Stealth] (N00)--(N01); \draw[-Stealth] (N01)--(N02);
\end{tikzpicture}
\end{center}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Conversion with symmetry and integral constraints}}
{\centering\small\scshape Conversion with symmetry and integral constraints\par}\nopagebreak
\section{Exact conversion of two conjugate four-spin singlets}\label{sp11:section}
The four-site cancellation in Proposition~\mbox{7.2~\cite{companion2}} can constrain
a physical conversion even when all bipartite Schmidt spectra agree.
We use a particular choice of its independent frames, including the
case of exact cancellation of the leading coefficient. We give a
direct proof so the application does not require the classification
of integral characters or any global adelic comparison.

Let $V=\C^2$ with orthonormal basis $e_0,e_1$. Write
$\Omega=e_0\otimes e_1-e_1\otimes e_0$ and use $[ij]$ for this
vector at sites $i,j$. For $c\in\C$ put
\[
 C_c=[12][34]+(c-1)[13][24],\qquad
 a^2-a+1=0,\qquad b=1-a=\bar a .
\]
In the complementary pairs of words beginning with $0011,0101,0110$,
respectively, $C_a$ has coefficients
\[
 (u,v,w)=(a-1,1,-a).
\]
All other coefficients vanish. The three numbers are the three
cube roots of unity in some order. Thus $\psi_c=C_c/\sqrt6$,
$c=a,b$, are the conjugate singlets of Higuchi and Sudbery
\cite[\S3]{sp11:HS}, up to phases and the choice of root.
They have the same Schmidt spectra across every cut by complex
conjugation. The four parties remain labelled throughout. Exchanging
parties $2$ and $4$ would already interchange the states.

The symmetry for operations is $G=\mathrm{SU}(2)^4$. Each factor
acts on all copies at its own site. The states themselves are fixed
by the diagonal subgroup $D=\mathrm{SU}(2)$. A successful outcome is
a trace-nonincreasing completely positive map $\mathcal E$ satisfying
\[
 \mathcal E(U_g XU_g^*)=U'_g\mathcal E(X)U_g^{\prime *}
 \quad(g\in G).
\]
Here $U,U'$ are the input and output representations. We permit
joint operations satisfying this covariance, as well as the smaller
class of products of local intertwining filters. This distinction
uses the theory of covariant operations of Marvian and Spekkens
\cite{sp11:MS}. Success requires the exact output with positive
probability. A catalyst is a finite-dimensional state returned
exactly on success. Its initial state is independent of the input.
For a pure target the joint output must be a product with the
catalyst, since positivity confines its support to the target line
tensored with the catalyst space.

\begin{thm}[Exact postselected rate]\label{sp11:rate}
For either root $a$, conversion of $n$ copies of $\psi_a$ to $m$
copies of $\psi_b$ by a $G$-covariant outcome requires
\[
 2m\le n.
\]
This holds with arbitrary finite-dimensional catalysts, including
mixed ones, and auxiliary inputs on trivial representations.
Four input copies suffice for two output copies by local intertwining
filters alone, with joint success probability $1/144$. The supremum of
achievable ratios $m/n$ is $1/2$ in both models and in both directions.
\end{thm}

\subsection{An upper bound with discarded systems}
Passing from a local tensor restriction to a quantum operation
introduces an environment. We first show why it cannot absorb a
negative leading weight. Every finite-dimensional continuous unitary
representation of $G$ extends to $G_{\C}=\mathrm{SL}_2(\C)^4$ by the
symmetric-power description of each factor. Intertwiners extend by
differentiation and complexification.

For $0<t<1$ set $g_i(t)=\operatorname{diag}(t^{-1},t)h_i$, where
the first rows of $h_1,h_2,h_3,h_4$ are
\[
 (1,0),\quad(0,1),\quad(1,1),\quad(1,a).
\]
The second rows are $(0,1)$ except for $h_2$, whose second row is
$(-1,0)$. Write $g(t)=(g_i(t))_i$. For any nonzero vector $x$ in
such a representation let
\[
 d(x)=\lim_{t\downarrow0}
 \frac{\log\|g(t)x\|}{\log(1/t)}.
\]
This is the largest pole exponent of the Laurent polynomial vector,
equivalently the logarithm of its maximum entry norm over
$\C((t))$ with $|t|=e^{-1}$. It adds under tensor products,
ignores nonzero constant scalars and cannot increase under a fixed
intertwiner with nonzero output. Indeed the intertwiner acts by a
constant matrix after applying the frames. The coefficient of
$e_0^{\otimes4}$ in $g(t)C_c$ is
$t^{-4}((a-1)-(c-1))$. All other coefficients have pole exponent
at most two. In particular
\begin{equation}\label{sp11:weights}
 d(\psi_a)\le 2,\qquad d(\psi_b)=4 .
\end{equation}

\begin{lem}\label{sp11:invariant}
If $0\ne x$ is fixed by $D$, then $d(x)\ge0$.
\end{lem}
\begin{proof}
We give the minimum-norm argument of Kempf--Ness theory \cite{KN}
in this case. For $s\in G_{\C}$ use polar decomposition
$s=k\exp H$ with $k\in G$ and each $H_i$ traceless Hermitian.
Its infinitesimal action $A$ is Hermitian because the action of
$iH$ is skew-Hermitian. The scalar $\langle x,Ax\rangle$ depends
linearly over $\R$ on $H$ and is unchanged by simultaneous conjugation
by $D$. The average of each conjugated $H_i$ commutes with
$\mathrm{SU}(2)$ and has trace zero, hence is zero. Thus this scalar
vanishes. Applying $e^{2y}\ge1+2y$ to each eigenvalue of $A$ gives
$\|sx\|^2=\langle x,e^{2A}x\rangle\ge\|x\|^2$.
Use $s=g(t)$ and pass to the limit.
\end{proof}

We recall the finite-dimensional covariant dilation argument
\cite{sp11:MS,sp11:Choi}. Form the Choi matrix
$J=\sum_{ij}\mathcal E(|i\rangle\langle j|)\otimes
|\bar i\rangle\langle\bar j|$ in an orthonormal input basis.
It is positive by complete positivity applied to the projector
of $\sum_i|i\rangle\otimes|\bar i\rangle$. Covariance makes it
commute with $R=U'\otimes\overline U$ by invariance of this vector
under $U\otimes\overline U$. Vectorize maps to the output by
$A\mapsto\sum_i A|i\rangle\otimes|\bar i\rangle$. Let the columns
of $J^{1/2}$ correspond to maps $A_j$. Expanding $J^{1/2}J^{1/2}$
by columns gives $\mathcal E(X)=\sum_j A_jXA_j^*$ by comparison
on matrix units. As $J^{1/2}$ commutes with $R$,
$U'_gA_jU_g^*=\sum_l R_{lj}(g)A_l$. It follows by unitarity that
$Lx=\sum_j A_jx\otimes\bar e_j$ intertwines $U$ with
$U'\otimes\bar R$, where $e_j$ now denotes the column basis.
Tracing out the last factor gives $\mathcal E$. For a trace-preserving
map $L^*L=1$.

\begin{proof}[Upper bound in Theorem~\ref{sp11:rate}]
Any auxiliary state on a trivial representation can be prepared
inside the map. Let the catalyst be $\sigma$ and the success
probability $p>0$. Replacing $\sigma$ by its average over $D$
preserves the conversion and $p$, since both pure states are
$D$-invariant and the map is covariant. The averaged catalyst has
a $D$-fixed purification $z$. In an orthonormal basis $(f_i)$
of the catalyst space, write $\sigma_0$ for its averaged state and set
\[
 z=\sum_i \sqrt{\sigma_0}\, f_i\otimes\overline{f_i}.
\]
The reference carries the conjugate $G$-action. Its partial trace
gives $\sigma_0$. Functional calculus shows that $\sqrt{\sigma_0}$
commutes with the restricted action of $D$, so vectorization
indeed gives a fixed vector.

For any $r\ge1$ compose $r$ successful outcomes, keeping the previous
outputs and reusing the returned catalyst on fresh inputs. On
the reduced system the success probability is $p^r$ and the pure
target consists of $mr$ copies. To justify the iteration, trace out
the reference and all previous environments before the next step.
These partial traces commute with the next outcome because it acts
only on the returned catalyst and the fresh inputs. Inductively the
unnormalized state after $j$ successes is $p^j$ times the product of
the first $mj$ target projectors and $\sigma_0$, with unused inputs
unchanged. This argument needs no claim that the purification is
returned. Apply the intertwining dilation of
this composite, tensored with the identity of the reference, to
$\psi_a^{\otimes nr}\otimes z$. The result factors as
$\psi_b^{\otimes mr}\otimes y_r$ because the reduced target has
rank one. Here $y_r\ne0$ comprises the catalyst, reference and
environment. The full vector and the target are fixed by $D$,
so $y_r$ is fixed as well. Indeed, apply any element of $D$ to
the factorization and contract with the unit target in the first
factor. This leaves the same residual vector. Lemma~\ref{sp11:invariant} and
\eqref{sp11:weights} give
\[
 4mr\le 4mr+d(y_r)\le 2nr+d(z).
\]
The purification is fixed while $r$ varies. Divide by $r$ and take
the limit. This proves the upper bound for every fixed proposed
conversion, even if the catalyst depends on $n,m$.
\end{proof}

\subsection{An attaining filter}
The upper bound uses one frame per party. To attain it we instead
couple the four copies locally in pairs. Here $\epsilon(x,y)=\det(x,y)$
and $S(x,y)=x\otimes y+y\otimes x$.

\begin{lem}[Four inputs and two outputs]\label{sp11:map}
Define $M:V^{\otimes4}\to V^{\otimes2}$ by
\[
 M(x,y,z,h)=\epsilon(x,y)S(z,h)+\epsilon(z,h)S(x,y)
                 +\epsilon(x,z)\epsilon(y,h)\Omega.
\]
Then $M$ intertwines $\mathrm{SL}_2$ and, with copies grouped by site,
\begin{equation}\label{sp11:identity}
 M^{\otimes4}\big(\pow{C_a}{4}\big)=-128\,\pow{C_b}{2}.
\end{equation}
\end{lem}
\begin{proof}
The determinant and $\Omega$ are invariant, and $S$ is equivariant.
Split each output pair into its symmetric and alternating parts.
Swapping copies by $(12)(34)$ negates the symmetric part of $M$ and
fixes its alternating part. On the right, swapping the two copies
negates every alternating factor. Thus both sides vanish on components
with an odd number of symmetric factors.

Write $X=\langle00|$, $Y=\langle11|$, $D_0=\langle01|-\langle10|$
on an output pair. For zero symmetric factors it suffices to test
$D_0$ at all sites. For two, test $X,Y$ there and $D_0$ at the others,
since the invariant bilinear form on $\operatorname{Sym}^2 V$ is unique
up to scalar and pairs the extremal weights. For four, it suffices to
test all arrangements of $X,X,Y,Y$. Indeed
$\operatorname{Sym}^2 V\otimes\operatorname{Sym}^2 V$ has three
distinct self-dual summands of highest weights $0,2,4$. The invariant
space on four factors has dimension three. The three pairings by the
invariant tensor normalized to have $X,Y$ component one give a test
matrix with zero diagonal and ones elsewhere, by indexing a test by
its partition into the two $X$ and two $Y$ sites. Its determinant is two.

For each chosen order of sites denote the coefficients at
$0011,0101,0110$ by $u,v,w$ in that order. This only permutes the
three cube roots. In particular $vw=u^2$, $v^2+w^2=-u^2$ and
$\bar u^2=u^4$. Divide each local $M$ by $2$ for the following
calculations. With $x_i,y_i$ the two coordinate forms on copy $i$,
its pullbacks are
\[
 X\mapsto\epsilon_{12}x_3x_4+x_1x_2\epsilon_{34},\quad
 Y\mapsto\epsilon_{12}y_3y_4+y_1y_2\epsilon_{34},\quad
 D_0\mapsto\epsilon_{13}\epsilon_{24}.
\]
The contraction of two copies of $C_a$ by four alternating forms is
$2(u^2+v^2+w^2)=0$, since every supported word has two ones.
Thus the all-alternating component vanishes on both sides.

For $X,Y,D_0,D_0$, separate the first two sites. Their successive
values $00,01,10,11$ leave, on the last two sites,
\[
 P=u|11\rangle,\quad R=v|01\rangle+w|10\rangle,\quad
 T=w|01\rangle+v|10\rangle,\quad Q=u|00\rangle .
\]
For $B=\epsilon\otimes\epsilon$ one has
$B(P,Q)=B(R,T)=u^2$, $B(R,R)=-2u^2$, and $P,Q$ are orthogonal to
$R,T$. The two $D_0$ tests pair the first block of copies $(1,2)$
with the second $(3,4)$ by $B^{\otimes2}$. If the $X,Y$ pullbacks
choose the same block for their alternating forms, the resulting
pairing is
\[
 B^{\otimes2}(P\otimes Q+Q\otimes P-R\otimes T-T\otimes R,
                    R\otimes R)=4u^4 .
\]
For opposite blocks the pairing is
\[
 B^{\otimes2}(R\otimes Q-Q\otimes R,
                  P\otimes R-R\otimes P)=4u^4 .
\]
Each case occurs twice. Restoring the factor $2^4$ gives $256u^4$,
which equals $-128 B(\bar R,\bar R)$ as required.

For $X,X,Y,Y$ every site chooses one block to contract alternately,
fixing the other block to two equal bits. In each block the two
input words have four ones in total, so the contracted sites contain
equally many $X$ and $Y$ sites. If a block is contracted everywhere
the contribution vanishes by the four-form calculation above.
Otherwise one $X$ and one $Y$ site are contracted in each block.
For contracted sites $1,3$ the other two bits are fixed to $0,1$,
giving the pairing of $u|01\rangle+w|10\rangle$ with itself,
namely $-2uw$. The complementary sites $2,4$ give the same value.
The choices $1,4$ and $2,3$ give $-2uv$ instead. Summing the four
choices and restoring the factor $2^4$ yields
\[
 16\big(2(-2uw)^2+2(-2uv)^2\big)=-128u^4=-128\bar u^2.
\]
This completes all tests.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{sp11:rate}]
In order $00,01,10,11$ direct contraction gives
\[
 MM^*=\begin{pmatrix}16&0&0&0\\0&12&4&0\\0&4&12&0\\0&0&0&16\end{pmatrix}.
\]
Its largest eigenvalue is $16$. Thus $M/4$ is a local contraction
and can be completed by the failure operator
$(1-M^*M/16)^{1/2}$ into the input space. Both outcomes intertwine.
With normalized states the joint coefficient in
\eqref{sp11:identity} becomes $-128\cdot6/(4^4\cdot 6^2)=-1/12$,
giving probability $1/144$. Repetition on disjoint blocks attains
$m/n=1/2$ at positive probability. Conjugating the real filter
identity interchanges the roots. For all input lengths in the
covariant model one may discard at most three surplus copies.
\end{proof}

\subsection{The effect of requiring certainty or permitting error}
Two adjacent conversion problems clarify what the preceding rate
measures. We continue to impose the full product symmetry. The
deterministic obstruction uses the characteristic-function method
of Marvian and Spekkens \cite[Theorem~24]{sp11:MS}. The
vanishing-error statement is an application of the rate theorem
of Yamaguchi, Mitsuhashi, Shitara and Tajima
\cite[Theorem~1]{sp11:YMST}.

\begin{prop}\label{sp11:other}
No trace-preserving $G$-covariant channel converts $n$ copies of
$\psi_a$ exactly to even one copy of $\psi_b$, including with a
finite-dimensional catalyst returned exactly. For trace-preserving
$G$-covariant channels without catalysts, the asymptotic rate with
vanishing trace-distance error is one. Both assertions are symmetric
in the two states.
\end{prop}
\begin{proof}
For a unit vector $x$ write $\chi_x(s)=\langle x,sx\rangle$,
linear in the second argument, on $G_{\C}$. It is holomorphic
and equals one at the identity. In the notation of the upper bound,
a trace-preserving dilation is an isometry. Taking its matrix
coefficient on the input of $r$ consecutive conversions gives
\begin{equation}\label{sp11:char}
 \chi_{\psi_a}^{nr}\chi_z=\chi_{\psi_b}^{mr}\chi_{y_r}.
\end{equation}
Indeed the same isometry intertwines the complexified actions,
so the equality holds on $G_{\C}$.

There is a point of $G_{\C}$ where $\chi_{\psi_b}$ vanishes
and $\chi_{\psi_a}$ does not. In $g(t)$ replace the entry $a$
of $h_4$ by $s\in\C$, obtaining $g(t,s)$. Multiply on the left at
sites three and four by $\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
and call the tuple $k(t,s)$. The leading basis word $0000$ becomes
$0011$. For either $c=a,b$ we obtain
\[
 6t^4\chi_{\psi_c}(k(t,s))=\overline{(c-1)}(s-c)+t^2 P_c(t,s).
\]
Here $P_c$ is polynomial and affine in $s$, since only one row at
one site depends on $s$ and the remaining pole exponents are at
most two. For sufficiently small positive $t$, the affine polynomial
for $c=b$ has a unique root $s(t)$ tending to $b$. The expression
for $c=a$ tends there to $\overline{(a-1)}(b-a)\ne0$.

At this fixed point of evaluation take the least total degree of
a nonzero Taylor term in local coordinates. This order is finite
for each of our functions by connectedness and the value at the
identity. Orders add under multiplication since the leading
homogeneous terms multiply in a polynomial ring. Equation
\eqref{sp11:char} would force the fixed order of $\chi_z$ to be
at least $mr$ for every $r$, a contradiction for $m>0$.

For approximate conversion, the two-party reduced matrices at every
pair, for either input, are
\[
 \tfrac16 I_4+\tfrac13\,|\Omega/\sqrt2\rangle
                              \langle\Omega/\sqrt2| .
\]
Indeed the four slices $P,R,T,Q$ used above have squared norms
$1,2,2,1$, the sole off-diagonal inner product up to conjugation
is $\bar v w+\bar w v=-1$, and normalization divides by six.
This agrees with \cite[(3.1)]{sp11:HS}. Tracing once gives $I_2/2$.
Any projective stabilizer preserves the distinguished singlet
line for each pair. In $\mathrm{SU}(2)$ this requires
$g_i g_j^{-1}$ to be scalar by the determinant pairing, hence
$g_i=\pm g_j$. Conversely every such tuple preserves the state
line. The two projective stabilizers in $G$ therefore agree.
The quantum geometric tensors are equal as well. Their entries
are $\langle A_i A_j\rangle-\langle A_i\rangle\langle A_j\rangle$
for a basis of Hermitian local generators, hence use only the
one- and two-site reductions. They are nonzero because the
variance of $\operatorname{diag}(1,-1)$ at a single site is one.
For this compact Lie group and these finite-dimensional pure states,
\cite[Theorem~1, (8)]{sp11:YMST} now gives the supremum of $r$
with $Q\ge rQ$ for the same nonzero positive semidefinite matrix
$Q$, namely one.
\end{proof}

The three rates concern different demands on a successful output.
The approximate rate uses joint covariant channels. We make no
claim of approximate attainability by local filters, or of a
uniform positive probability for the repeated exact filter.
The restriction to independent rotations matters throughout.
With only simultaneous rotations, both singlets are invariant
and a joint channel can prepare either one directly.

\section{An exact conversion rate for rational elliptic motives}\label{s:mot11}

In Section~\mbox{5~\cite{companion4}} a four-site test separated points of a
spectral fiber. Here we use the same type of test to obstruct an
actual conversion. We place an elliptic curve with complex
multiplication beside one without it. The two CM weights record
which of two four-site tensors occurs. An ordinary change of basis
interchanges the records. A morphism of motives must respect them.
The cost of this constraint can be computed exactly.

\subsection{The rational states}
Work with the modified symmetry and rational coefficients of
Section~\mbox{5~\cite{companion4}}. Let $E,F$ be complex elliptic curves, with
$E$ non-CM and $\operatorname{End}^0(F)=D=\Q(\sqrt{-3})$.
Use the geometric numerical Lefschetz category generated by
$V=h^1(E)$ and $H=h^1(F)$. We may equally use the Hodge
category they generate, by the geometric comparison of
Proposition~\mbox{5.1~\cite{companion4}} (the same geometric proof for complex
curves uses Imai~\cite{ImaiCat}). Write
\[
  L=\det V,\qquad R=V^{\otimes2}\otimes L^{-1},
  \qquad a=(1+\sqrt{-3})/2,\qquad b=1-a.
\]
As in Section~\mbox{16.7~\cite{companion2}}, a cover of the connected group has
factors $\mathrm{SL}_2$, the norm-one torus for $D$, and the common
scalar torus. All the local objects below have scalar weight zero.

Use $C_c=[12][34]+(c-1)[13][24]$ in the convention of
Lemma~\ref{sp11:map}. Intrinsically each bracket inserts the
alternating tensor $L\to V\otimes V$, sending
$e_1\wedge e_2$ to $e_1\otimes e_2-e_2\otimes e_1$. Thus $C_c$
takes two copies of $L$ as input. Two copies of $C_c$, with
one inverse determinant at each site, define a state
$Z_c$ on $(R,R,R,R)$. It is defined with coefficients in $D$
for $c=a,b$. The two states are conjugate.

In the internal endomorphism object of $H$, let $I$ be the CM
endomorphism corresponding to $\sqrt{-3}$, and put
\[
 N=\ker(J\mapsto IJ+JI),\qquad
 p_\pm=\tfrac12(1\pm L_I/\sqrt{-3})\ \in\
       \operatorname{End}(N_D),\qquad L_I(J)=IJ.
\]
Here $N_D$ denotes extension of coefficients. In a CM eigenbasis
the off-diagonal matrices give $N_D$. They are the two lines of
weights $2,-2$ of the norm-one torus, oriented so that $p_+$
projects to weight $2$. Indeed left multiplication by $I$
distinguishes the two target eigenlines, and conjugation by
$\operatorname{diag}(t,t^{-1})$ acts on off-diagonal entries by
$t^2,t^{-2}$. Regard $p_\pm$ by duality as vectors of
$N_D\otimes N_D^\vee$. Put $Q_\pm=p_\pm\otimes p_\pm$ on the
four successive sites $N,N^\vee,N,N^\vee$, and form
\begin{equation}\label{mot11:states}
  S=Z_a\bp Q_+ + Z_b\bp Q_-,
  \qquad
  T=Z_b\bp Q_+ + Z_a\bp Q_-.
\end{equation}
These are sums of vectors on the same local objects, with $R$
at every site in addition to the displayed CM factors. Coefficient
conjugation exchanges the terms of each sum. Both states therefore
have rational coefficients, since the fixed space of
$W\otimes_\Q D$ is $W$ for every rational morphism space $W$.
This argument descends the coefficients and leaves the field
of definition of the CM endomorphism unchanged.

\begin{thm}[Conversion in both directions]\label{mot11:rate}
Let $\langle d\rangle$ be the $d$-term diagonal of tensor units.
For positive integers $n,m,d$, each of the restrictions
\[
 T^{\boxtimes m}\ord S^{\boxtimes n}\bp\langle d\rangle ,
 \qquad
 S^{\boxtimes m}\ord T^{\boxtimes n}\bp\langle d\rangle
\]
requires $5m\le3n$. This remains true after multiplying both sides
by the same nonzero state. Both restrictions hold for $(n,m,d)=(5,3,1)$.
Hence the supremum of the output-to-input ratio in either direction
is $3/5$, even if arbitrary finite diagonal assistance is allowed.
After forgetting to rational vector spaces the unassisted rate
in each direction is $1$. The same holds in the motivic category
after \emph{any} grouping into two or three nonempty sites.
In fact the grouped states are locally isomorphic.
\end{thm}

\subsection{A joint spectral obstruction}
The CM weights alone give the same support for the two states.
To distinguish the weight spaces we use different flags on the
non-CM planes at the four sites.

\begin{proof}[Proof of the upper bound in Theorem~\ref{mot11:rate}]
Extend coefficients to $D$ and pull back to the covering group.
Both operations carry restrictions to restrictions. Choose
determinant-one frames with first rows
\[
 (1,0),\quad(0,1),\quad(1,1),\quad(1,1-b).
\]
Take second row $(0,1)$ when the first entry is one and $(-1,0)$
otherwise. After changing frames, use the diagonal weights $1,-1$
on $V$ and at site one add the signed CM weight. The local maps
intertwine the frames and preserve the resulting degrees.
Proposition~\mbox{3.1~\cite{companion3}} with the first cut rank and four equal
parameters $u>0$ gives a character $F_u$. This is the filtered
form of the block construction in Theorem~\mbox{A~\cite{companion1}}. In particular
we may evaluate tensors on the cover before pairing their twists.

The two bracket products on the indicated first rows equal
$-b,-1$, respectively. The coefficient of weight $(1,1,1,1)$
in $C_c$ is therefore $1-c-b$, zero for $a$ and nonzero for $b$.
Each of the other fifteen blocks has total weight at most two
and rank at most one. By the projection and assembly bounds
of Lemma~\mbox{4.1~\cite{companion1}},
\[
 F_u(C_a)\le15e^{2u},\qquad
 e^{4u}\le F_u(C_b)\le e^{4u}+15e^{2u}\le16e^{4u}.
\]
Here the notation for $C_c$ uses just the $\mathrm{SL}_2$ factor,
so the inverse determinant twists contribute one.
Multiplicativity gives $F_u(Z_c)=F_u(C_c)^2$, while
$F_u(Q_\pm)=e^{\pm2u}$. Projection to the positive CM line gives
the lower bound for $T$. Folding a direct sum of the two terms
gives the upper bound for $S$. Thus
\[
 F_u(S)\le 225e^{6u}+256e^{6u}=481e^{6u},
 \qquad F_u(T)\ge e^{10u}.
\]
A restriction in the first direction implies
$10mu\le 6nu+n\log481+\log d$. Indeed a common nonzero state on
both sides has strictly positive value by projection onto any
nonzero weight block and positivity of its cut rank, so its value
cancels. For fixed $n,m,d$ let $u$ tend
to infinity. Reversing the sign of the CM weight in the filtration
proves the second bound by the same two estimates with $S,T$
interchanged.
\end{proof}

In this example one can also take the largest occupied total
weight directly. It adds on products because the product of the
two highest components is nonzero, and it cannot increase under
weight-preserving maps. The character proof retains finite values
before passing to this limit. Neither proof requires an adelic
comparison.

\subsection{Local maps attaining the bound}
Each site sees the same choice of sign, with the dual convention
at sites two and four. This allows the maps on the four $R$
factors to be selected by the sign word, without sending any
additional labels. We first give the two local operations needed
to handle the sign words.

\begin{lem}[Changing or removing two copies]\label{mot11:pair}
Using local morphisms over $D$, two copies of $Z_a$ can be changed
to one $Z_b$ or contracted to the unit. The conjugate statements
hold for two copies of $Z_b$.
\end{lem}
\begin{proof}
The map in Lemma~\ref{sp11:map} is a morphism
$V^{\otimes4}\to V^{\otimes2}\otimes L$. Indeed each alternating
contraction creates a determinant and insertion of the alternating
tensor consumes one. Twisting by $L^{-2}$ gives $R^{\otimes2}\to R$.
Identity~\eqref{sp11:identity} changes $Z_a^{\boxtimes2}$ to
$-128Z_b$. Divide one map by $-128$.

For the second operation number the four underlying copies of
$C_a$ in order. Contract them by alternating pairings $(12)(34)$
at the first two sites and $(13)(24)$ at the last two sites.
The two determinant outputs at each site cancel its twists.
To evaluate the scalar, let $\epsilon$ have rows $(0,1),(-1,0)$,
let $J=\epsilon\otimes\epsilon$, and let $v=(0,1,-1,0)^t$.
The flattening of $C_a$ across $12\mid34$ is
$X=vv^t-bJ$. At each pairing of two row indices or two column
indices the contraction matrix is $J$. Contracting the rows
of copies one and two, then three and four, gives two matrices
$Y=X^t J X$. Pairing their columns gives
$\operatorname{tr}(YJYJ)$ since $Y,J$ are symmetric. As $X^t=X$,
$J^2=1$ and $Jv=v$, this is
\[
 \operatorname{tr}((XJ)^4)
   =(2-b)^4+3b^4=-12b\ne0.
\]
Indeed $XJ=vv^t-b\,1$, $v^tv=2$, $(2-b)^2=3(1-b)$ and
$b^2=b-1$. Divide at one site by $-12b$. Conjugation gives
both remaining operations.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{mot11:rate}]
Identify signs with $\pm1$ and set $Z_+=Z_a$, $Z_-=Z_b$.
A term of $S^{\boxtimes5}$ with sign word $\alpha$ has
non-CM factors $Z_{\alpha_j}$. A term of $T^{\boxtimes3}$
with sign word $\sigma$ requires factors $Z_{-\sigma_j}$.
For each output word select one input word as follows.
\begin{enumerate}
\item If $\sigma=(s,s,s)$ take $\alpha=(s,s,s,s,-s)$.
Apply the first operation of Lemma~\ref{mot11:pair} to the first
pair and to the second pair, retaining the fifth factor.
The three outputs are $Z_{-s}$.
\item Otherwise $s=\sum_{j=1}^3\sigma_j$ equals $1$ or $-1$.
Take $\alpha=(-\sigma_1,-\sigma_2,-\sigma_3,s,s)$. Keep the first
three factors and contract the last pair by the second operation
of Lemma~\ref{mot11:pair}.
\end{enumerate}
The eight selected words are distinct. In the first case their
sign sums are $\pm3$, and in the second case they are $\pm1$
and the first three entries recover the output. In both cases
$\sum_i\alpha_i=\sum_j\sigma_j$. Consequently the selected source
and target CM lines have equal weight at each site, including
the dual sites. Choose a basis of the positive line, the conjugate
basis on the negative line and the dual bases on the dual sites.
Send the corresponding basis tensor for $\alpha$ to that for
$\sigma$. Tensor this line map with the prescribed local operation
on $R$, and take zero on the unused source words. Each site has
a direct sum of these line spaces tensored with the $R$ factors,
so the construction gives a single morphism at each site.
On each term all four sites read the same word. Each desired
output occurs once with coefficient one.

The line maps are equivariant by the equality of weights. The
other maps are equivariant by construction. Equivariance for the
cover implies equivariance for the group by surjectivity. By the
tensor description in Section~\mbox{5~\cite{companion4}} these are morphisms
over $D$. Changing all signs commutes with the selection rule and
conjugates the local maps, including their normalizing scalars.
Thus each of the four morphisms descends to $\Q$. Exchanging
$a$ and $b$ in the non-CM factors and the constants of
Lemma~\ref{mot11:pair}, keeping the CM labels, gives the reverse
restriction. Tensoring the maps proves attainability at every
multiple of $(5,3)$.

Finally the two CM basis lines admit a rational linear interchange.
Swap the conjugate basis vectors and descend this linear map,
using the contragredient on the dual sites. This swaps $Q_+$
and $Q_-$, taking $S$ to $T$ without changing the $R$ factors.
The first flattening has rank greater than one since the two
nonzero terms lie in distinct line blocks on both sides of the cut.
Its rank is the same on $S,T$ and multiplies under tensor product.
It rules out an unassisted ordinary rate greater than one.

To see the stronger assertion concerning grouping, select any
two sites $P$ in one group and work over $D$. Flatten $C_c$
with these sites as rows and the remaining sites as columns.
The four rows and columns, in binary order, give the matrix
\[
 \begin{pmatrix}
 0&0&0&r\\ 0&s&t&0\\0&t&s&0\\r&0&0&0
 \end{pmatrix},
 \qquad
 (r,s,t)\ \text{a permutation of }(c-1,1,-c).
\]
Indeed the only nonzero entries are the three complementary
pairs of words of weight two. Permuting the four slots permutes
these three pairs. For $c=a,b$ the entries $r,s,t$ are distinct
cube roots of unity, so the determinant $-r^2(s^2-t^2)$ is
nonzero. Hence the corresponding flattening $X_c$ of $Z_c$ is
invertible as well, since it is a reordered tensor square with
line twists. It is an intertwiner from the dual of the complementary
pair of $R$ factors to the pair on $P$ by invariance of the state.
Thus $X_b X_a^{-1}$ on $P$ carries $Z_a$ to $Z_b$, leaving the
other sites fixed. Apply this map on the positive CM label of one
site in $P$ and its inverse on the negative label, using dual
projectors if appropriate. The two operations are conjugate and
give one rational invertible morphism on the grouped site.
This carries $S$ to $T$. Any further factors in that group can
be left unchanged. Across every nontrivial grouping cut the CM
lines still separate the two summands on both sides, so the
same rank argument bounds the unassisted rate by one.
\end{proof}

The restriction is an assertion about morphisms in a semisimple
category. When $E,F$ are defined over a number field containing
$D$, their geometric endomorphisms are defined there. The component
group of Section~\mbox{5~\cite{companion4}} is trivial, so the same calculation
applies to the transferred numerical Lefschetz category over that
field and to the equivalent realizations in
Proposition~\mbox{5.1~\cite{companion4}}, using Kahn's comparison
\cite{KahnFull,KahnCL}. For the $\ell$-adic comparison one extends
coefficients, and for the upper bound one may then split the two
lines over an algebraic closure. This gives a quantitative
constraint on maps respecting realization data. The algebraicity
results for products of elliptic curves are inputs.

\section{Integral contractions of diagonals in Euclidean lattices}\label{hn11:section}

A rational tensor may admit one family of isometries at infinity and
another family at every finite place. A single family of rational maps
contractive at all places is a stronger requirement. We compute its
cost for diagonal tensors in orthogonal lattices. The filtered characters
of Proposition~\mbox{3.1~\cite{companion3}} give the exponential obstruction. An exact
matching argument and a uniform rounding estimate show when these
characters suffice. Feasibility at a given length remains a separate
integer condition.

\subsection{One system of maps at all places}

Use ordinary symmetry and $k\ge2$. For a nonempty list $A$ of $r$
columns $a_j=(a_{ij})_{1\le i\le k}\in\Z^k$, form at site $i$ the free
lattice with orthogonal basis $(e_{ij})_{j=1}^r$ of lengths $2^{-a_{ij}}$.
Use the associated Euclidean tensor norm and orthogonal direct sums.
Our state, polynomial and increasing filtration are
\[
 T_A=\sum_{j=1}^r\bigotimes_{i=1}^k e_{ij},\qquad
 P_A(x)=\sum_{j=1}^r\prod_{i=1}^k x_i^{a_{ij}},\qquad
 F_d=\langle e_{ij}:-a_{ij}\le d\rangle_{\Q}
\]
at the indicated site for $F_d$. Repetitions label separate basis
vectors. Negative exponents are allowed, so $P_A$ is a Laurent
polynomial. Use $B$ for a target list of $s>0$ columns.

We require a $\Z$-linear map of real operator norm at most one at
each site. Equivalently, a rational map must contract every finite
supremum norm in the specified lattice bases and the Euclidean norm
at infinity. Indeed, the finite conditions say that every rational
matrix entry is integral at all primes and hence lies in $\Z$.
A nonzero entry from label $a$ to label $b$ at site $i$ forces
$2^{-b_i}\le 2^{-a_i}$ by orthogonality and integrality. Such maps
therefore preserve $F_d$. The converse for individual maps fails, but
a partial permutation using only positions with $a_i\le b_i$ is an
integral contraction, by summing squares on its disjoint images.

Let $m_n=m_n(A,B)$ be the least positive integer $m$ allowing the
conversion
\begin{equation}\label{hn11:task}
 \bigoplus_{\nu=1}^m\pow{T_A}{n}\ \longrightarrow\ \pow{T_B}{n}
\end{equation}
by these local maps. Set $m_n=\infty$ if no such integer exists.
Each power has one column for each word, given by adding the columns
of its letters. Write $A^{[n]}$ for this list of sums and $A(D)$ for
the number of columns of $A$ in a set $D$, with multiplicity.

\begin{thm}[Finite conversion]\label{hn11:hall}
Integral contractions and arbitrary filtered rational maps yield
the same $m_n$. For a given $m$ the necessary and sufficient tests are
\begin{equation}\label{hn11:ideal}
 B^{[n]}(D)\le m A^{[n]}(D)
 \quad\text{for every lower set }D\subseteq\Z^k .
\end{equation}
Here $b\in D$ and $a\le b$ coordinatewise imply $a\in D$.
It suffices to take lower closures of subsets of the target list.
\end{thm}
\begin{proof}
Replace the source by its expanded list, with the $m$ copies included,
and similarly expand the target. Suppose filtered maps give the
conversion. Keep only the source summands labelled in $D$ and apply
the given maps to those summands. The resulting tensor has rank at
most $m A^{[n]}(D)$ across the cut $1\mid 2,\ldots,k$.

List the target columns lying in $D$ as $c_1,\ldots,c_h$, with
$c_{1i}\le c_{1j}$ for $i\le j$, using the first row of the list
matrix for the ordering. Take the flattening submatrix with rows
indexed by these letters and columns by their repeated indices
$(j,\ldots,j)$ on the other sites. For $i\le j$ the coordinates of
the entry have joint label
\[
 (c_{1i},c_{2j},\ldots,c_{kj})\le c_j .
\]
Any source contributing there has label at most this vector, hence
lies in $D$. The entry is therefore unchanged by discarding the other
summands. It equals the target entry $\delta_{ij}$. The submatrix
is lower triangular with unit diagonal, so its rank is $h$. This
proves necessity, also for integral contractions.

For sufficiency connect a target letter to every source letter of
coordinatewise smaller or equal label. For any collection of target
letters take the lower closure of their labels. The source letters
in this lower set comprise exactly the neighborhood of the collection.
Inequality~\eqref{hn11:ideal} bounds the size of that neighborhood
from below by the size of the collection. Hall's theorem
\cite[Theorem~1]{HallMatching} gives distinct source representatives.
Map each representative at every site to its assigned target and
send all unused vectors to zero. These partial permutations are
integral contractions. Their product sends exactly one summand to
each target summand, as required.
\end{proof}

In particular this problem allows cancellation in the candidate
maps, yet a matching suffices whenever any solution exists.
On equal-size lists the inequalities have the usual interpretation
as stochastic dominance for uniform letters. For iterated convolution
see Aubrun and Nechita \cite{hn11:AN} and Fritz \cite{hn11:Fritz}.
The relative large-deviation formula of
\cite[Theorem~7.1, arXiv version]{hn11:Fritz} permits a small displacement
in the denominator event. We keep the labels fixed, including on the
boundary, and account separately for lengths at which no matching can
exist.

\subsection{The character bound and the integer condition}

The filtration is compatible with our direct sums and tensor products
because lengths multiply on the orthogonal tensor bases. The filtered
characters therefore restrict to the present states. On a one-letter
state with label $a$ the value in Proposition~\mbox{3.1~\cite{companion3}} is
$\exp(-\sum_i t_i a_i)$ with $t_i\ge0$. Additivity gives $P_A(x)$
for $x_i=e^{-t_i}$. Conversely, on the semiring of these diagonals,
including the empty list, each monotone unital character has this
form. Indeed the single-letter classes are invertible, so their values
are positive. The labels given by the standard basis of $\Z^k$ are
obtainable from the zero label, so their values lie in $(0,1]$.
They determine every letter by multiplicativity, and every list by
additivity. This also shows directly why arbitrary unfiltered ranks
give only the value at $x=(1,\ldots,1)$.

Define
\begin{equation}\label{hn11:R}
 R=\max\left\{1,\sup_{x\in(0,1]^k}\frac{P_B(x)}{P_A(x)}\right\},
 \qquad S=\{n\ge1:m_n<\infty\}.
\end{equation}
We use $A$ and $B$ also for the matrices of the two lists. For a
nonnegative vector $z$ put $|z|=\sum_j z_j$.

\begin{prop}[Feasible lengths]\label{hn11:feasible}
Membership in $S$ is equivalent to
\begin{equation}\label{hn11:integer}
 \forall v\in\Z_{\ge0}^{s},\ |v|=n
 \quad\Longrightarrow\quad
 \exists z\in\Z_{\ge0}^{r},\quad |z|=n,\quad Az\le Bv .
\end{equation}
If nonempty, $S$ consists, beyond an effectively computable threshold,
of the multiples of $\gcd S$. In that case $R$ is a finite, effectively
computable real algebraic number.
\end{prop}
\begin{proof}
Every word of target multiplicities $v$ needs some eligible source
word. Conversely, given one eligible word for each target word, use
a separate copy for each, which proves \eqref{hn11:integer}.
Conversions tensor together, so $S$ is closed under addition.
The condition is a formula of Presburger arithmetic with only fixed
integer coefficients \cite{hn11:Pres}. Decide first whether $S$ is
empty. If it is nonempty, find its least member $d$ by enumeration.
The occupied residue classes modulo $d$ form a subgroup, since every
element of a finite group has an additive inverse given by a positive
multiple of itself. For each class decide whether it occurs by adding
a congruence to the formula and, if so, enumerate to its first member.
All subsequent integers in that class occur by addition of $d$.
The subgroup is generated by the residues of $S$, hence consists
exactly of the multiples of $\gcd S$ modulo $d$. The maximum of the
first occupied representatives gives the stated threshold.

For a feasible $n$, evaluation at each filtered character gives
$P_B(x)^n\le m_nP_A(x)^n$, so $R^n\le m_n<\infty$.
The real numbers $c\ge1$ satisfying $P_B(x)\le cP_A(x)$ for every
$x\in(0,1]^k$ form the closed ray $[R,\infty)$. Clearing negative
powers with a common positive monomial and applying real quantifier
elimination \cite{TarskiWSeven} computes its algebraic endpoint.
\end{proof}

\subsection{Uniform control of the cost on every feasible power}

The remaining issue is whether different target words can compete
for too few source words of the right size. We allow a separate
group of copies for each target type. There are polynomially many
types. A uniform estimate for each type thus suffices, provided that
integer rounding respects every active inequality.

For a probability vector $p$ let $s(p)=-\sum_jp_j\log p_j$, taking
$0\log0=0$. Set
\[
 M_A=\begin{pmatrix}-I_r\\ \one_r^{\,t}\\ -\one_r^{\,t}\\ A\end{pmatrix},
 \qquad L=r\Delta(M_A),
\]
where $\one_r$ is the all-ones column and $\Delta$ is the largest
absolute square minor. In particular $L\ge1$.

\begin{thm}[Copy cost at feasible lengths]\label{hn11:rate}
For every $n\in S$ one has
\begin{equation}\label{hn11:cost}
 R^n\le m_n\le
 2 e^{2rL}(n+1)^{s+r+rL} R^n .
\end{equation}
If $S$ is nonempty, then $\lim_{n\to\infty,\ n\in S}m_n^{1/n}=R$.
No zero column or strict inequality on the labels is required.
\end{thm}
\begin{proof}
The lower bound was proved in Proposition~\ref{hn11:feasible}.
Fix a target count vector $v$ of size $n$, and put $q=v/n$ and
$u=Bq$. The source entropy at this threshold is
\[
 h_A(u)=\max_{p\ge0,\ |p|=1,\ Ap\le u}s(p)
       =\inf_{\lambda\ge0}\{\log P_A(e^{-\lambda})+\lambda\cdot u\}.
\]
The maximum is attained by compactness and \eqref{hn11:integer}.
To justify the second equality even at a boundary, the set
\[
 \{(w,t):\exists p\ge0,\ |p|=1,\ Ap\le w,\ t\le s(p)\}
\]
is closed by compactness and convex by concavity. Strictly separate
$(u,h_A(u)+\eps)$ from it for $\eps>0$. A separating form bounded
above on the set has nonpositive coefficients on $w$ and a nonnegative
one on $t$. The latter is positive since $(u,h_A(u))$ lies in the
set. Normalize the form to $t-\lambda\cdot w$. Its supremum is
$\log P_A(e^{-\lambda})$, since subtracting $s(p)-\lambda\cdot Ap$
from this logarithm gives the relative entropy of $p$ with respect
to the probabilities proportional to $e^{-\lambda\cdot a_j}$
\cite{KL,CT}. Separation gives one inequality after $\eps\downarrow0$.
The reverse follows by evaluating at a maximizing feasible $p$.
The same relative entropy formula for $B$ gives, for every $\lambda\ge0$,
\[
 s(q)\le\log P_B(e^{-\lambda})+\lambda\cdot u
       \le\log R+\log P_A(e^{-\lambda})+\lambda\cdot u .
\]
Hence $s(q)\le\log R+h_A(u)$.

Let $p$ attain $h_A(u)$. The polytope
$\{z\ge0:|z|=n,\ Az\le Bv\}$ has matrix $M_A$ and an integer point.
The proximity theorem of Cook, Gerards, Schrijver and Tardos
\cite[Theorem~1(i)]{hn11:CGST}, applied with zero linear objective,
gives a feasible integer $z$ with $\|z-np\|_\infty\le L$.
Every feasible point is optimal for that objective. If the theorem
is taken with rational points only, approximate $np$ by rational
convex combinations of the vertices. There are finitely many feasible
integer points, so a subsequence uses the same $z$ and the bound
passes to the limit.

We detail the entropy loss. For $f(t)=-t\log t$ on $[0,1]$ the
absolute variation between arguments at distance $\delta>0$ is at most
\[
 \int_0^\delta(1-\log t)\,dt=\delta(2-\log\delta).
\]
Indeed $|f'(t)|\le 1-\log t$ and this majorant decreases. The bound
increases for $0<\delta\le1$. With $p'=z/n$ and
$\delta\le\min(1,L/n)$ in each coordinate, this yields
\[
 n s(p')\ge n h_A(u)-rL(2+\log(n+1)).
\]
For $n\ge L$ use $n\delta\le L$ at the upper endpoint $L/n$,
and for $n<L$ use the endpoint $1$.

There are at most $e^{ns(q)}$ words of type $q$ and at least
$(n+1)^{-r}e^{ns(p')}$ of type $p'$ by the type bounds
\cite[Chapter~11]{CT}. Indeed the probability of each word of its
own type under independent sampling from that type is the exponential
of minus $n$ times its entropy. The probability of the entire type
is at most one. For the lower bound, the count vector $z$ is a mode
under $p'$. Moving an excess count from position $i$ to a deficit
at $j$ in a vector $w$ of positive probability multiplies its
probability by $w_i z_j/((w_j+1)z_i)\ge1$. At most $(n+1)^r$ count
vectors are possible, proving the bound.

All the indicated source words are eligible for all words of type
$q$. The ceiling of the ratio of the two word counts, target over
source, suffices in copies, by assigning distinct representatives.
This ceiling is at most
$1+ e^{2rL}(n+1)^{r+rL}R^n$. Use disjoint groups of copies for
the at most $(n+1)^s$ target types, and apply the partial permutations
in Theorem~\ref{hn11:hall}. This proves \eqref{hn11:cost}.
A nonempty $S$ contains arbitrarily large multiples of each member.
Taking $n$th roots along $S$ proves the limit.
\end{proof}

Clearing one common denominator proves the same statements for
rational labels, since the order tests are unchanged and taking a
fixed positive power in each variable maps $(0,1]^k$ onto itself.
The constants in \eqref{hn11:cost} are then computed with the cleared
integer matrix. They are uniform in $n$, without a claim of sharp
polynomial order.

\subsection{Global cost despite equivalence at every place}

A two-site example isolates the contribution of the separate
filtrations. Each site has the same list of lengths in the source
and the target. Only the pairing changes.

\begin{ex}[Four labels]\label{hn11:example}
Take
\[
 A=((0,0),(0,1),(1,2),(2,0)),\qquad
 B=((0,0),(0,2),(1,0),(2,1)).
\]
At every finite prime the matrices are identities in the integral
bases. At infinity their singular values are the products of paired
lengths, with common list $1,1/2,1/4,1/8$. Simultaneous permutation
of the orthonormal bases therefore identifies the two tensors at
infinity. At each site separately the lattice lengths also coincide
as multisets. Nonetheless
\[
 \lim_{n\to\infty}m_n(A,B)^{1/n}
 =\lim_{n\to\infty}m_n(B,A)^{1/n}
 =\frac{1+\sqrt2}{2}.
\]
Indeed both lists contain a zero column and all labels are nonnegative,
so every length is feasible. We have
\[
 P_A=1+y+xy^2+x^2,\qquad P_B=1+y^2+x+x^2y,\qquad
 P_B-P_A=(x-y)(1-x)(1-y).
\]
For $x\le y$ the ratio $P_B/P_A$ is at most one. For fixed $x$ and
$0<y\le x$ its excess over one decreases as $y$ increases, since the
numerator of the excess decreases and the denominator increases.
Letting $y$ tend to zero gives $(1+x)/(1+x^2)$. The derivative has
the sign of $1-2x-x^2$, so the maximum occurs at $x=\sqrt2-1$ and
has the stated value. Interchanging $x,y$ reverses the comparison.
Apply Theorem~\ref{hn11:rate}. Thus separate local isometries need
not yield even a subexponential number of copies for one integral
conversion. The conclusion concerns these simultaneous maps, with
their specified norms.
\end{ex}

For the four labels, the general bound can be sharpened by keeping
track of the positions at which the second coordinate vanishes.
This yields an explicit construction at every length with a bounded
multiplicative loss.

\begin{cor}[Bounded factor for the four labels]\label{hn11:uniform}
In either direction of Example~\ref{hn11:example}, with
$R=(1+\sqrt2)/2$, one has
\[
 R^n\le m_n\le\lceil16 R^n\rceil
 \qquad(n\ge1).
\]
\end{cor}
\begin{proof}
Consider $A$ as source. Fix the positions of the $d$ letters of a
target word with second coordinate zero, and require the same
positions in the source. At those positions the first coordinates
are chosen from $\{0,1\}$ in the target and $\{0,2\}$ in the source.
Assign words with $2u$ or $2u+1$ ones to source words with $u$ twos.
All those source words are eligible. With a binomial coefficient
outside its range interpreted as zero, the ratio of counts is
\[
 C_u=\frac{\binom d{2u}+\binom d{2u+1}}{\binom d u}
     =\frac{\binom{d+1}{2u+1}}{\binom d u},
 \qquad 0\le u\le\lfloor d/2\rfloor .
\]
We claim $\max_u C_u\le 8R^d$. The case $d=0$ is immediate. For
$d>0$ take a maximizing $u$. Consecutive quotients are
\[
 \frac{C_{u+1}}{C_u}
 =\frac{(d-2u)(d-2u-1)}{(4u+6)(d-u)},
\]
where at the final index the numerator vanishes and we put
$C_{u+1}=0$. Thus $d^2-(8u+7)d+8u(u+1)\le0$ and $d\le8u+7$.
Also $u<d/4$. Indeed, if $u\ge d/4$ then $u\ge1$ and
$C_u\ge C_{u-1}$ would imply
\[
 0\le d^2+(1-8u)d+8u^2-8u .
\]
The right side decreases for $d/4\le u\le d/2$ and equals
$-d^2/2-d$ at $d/4$, a contradiction.

Write $h(t)=-t\log t-(1-t)\log(1-t)$ with the endpoint convention
above. For $0\le j\le\lfloor d/2\rfloor$ the values
$\binom d j \exp(-dh(j/d))$ are nonincreasing. The first is one,
and the quotient of successive values from $j$ to $j+1$ for $j>0$
is
\[
 \frac{(1+1/j)^j}{(1+1/(d-j-1))^{d-j-1}}\le1 ,
\]
since $t\log(1+1/t)$ increases on $t>0$ by differentiation.
Consequently, with $z=u/d$,
\[
 C_u=\frac{d+1}{2u+1}\frac{\binom d{2u}}{\binom d u}
 \le 8\exp\{d(h(2z)-h(z))\}\le 8R^d .
\]
For the last step, if $z>0$ take $x=\sqrt{z/(1-z)}\in(0,1)$.
Then $h(z)=\log(1+x^2)-2z\log x$, whereas
$h(2z)\le\log(1+x)-2z\log x$ by the binary relative entropy
inequality. Apply the maximum of $(1+x)/(1+x^2)$ computed in
Example~\ref{hn11:example}. At $z=0$ both entropies vanish.

On the remaining $b=n-d$ positions the target options are $(2,1)$
and $(0,2)$. A target subword with $j$ letters $(2,1)$ has sum
$(2j,2b-j)$. In the source choose $t=\min(2j,b-j)$ letters $(1,2)$
and $b-t$ letters $(0,1)$, giving the eligible sum $(t,b+t)$.
At most two $j$ give the same $t$. When $t=b-j$ the binomial counts
are equal. When $t=2j\le b-j$ one has $j\le t\le b-j$, hence
$\binom b j\le\binom b t$ by symmetry and unimodality. The total
ratio for each such group is therefore at most two.

Combine the two assignments for each fixed set of positions.
The source groups for distinct choices of positions and counts
$(u,t)$ are disjoint. Every target in a group can use any source
in that group, and the ratio of counts is at most $16R^d\le16R^n$.
The asserted number of copies suffices by the partial permutations
of Theorem~\ref{hn11:hall}. Interchanging the sites interchanges the
two lists. The lower bound is \eqref{hn11:cost}.
\end{proof}

An integral parity condition can remove a conversion allowed by the continuous rate.

\begin{ex}[A missing parity]\label{hn11:parity}
For $A=((0,2),(2,0))$ and $B=((1,1),(1,1))$ one has $R=1$ by
$2xy\le x^2+y^2$. Each target word has label $(n,n)$, and a source
word can lie below it only at equality, since both coordinate sums
are $2n$. Equality requires exactly $n/2$ letters of each kind.
Consequently
\[
 m_n=\begin{cases}
 \infty& n\text{ odd},\\
 \left\lceil 2^n/\binom{n}{n/2}\right\rceil & n\text{ even}.
 \end{cases}
\]
This follows by matching the $2^n$ targets to the eligible source
words. A character inequality alone cannot determine feasibility.
\end{ex}

\subsection{A sharp separation in even rank}\label{gr11:section}
The four-label example has a higher-rank analogue. Suppose that
$A,B$ are lists of $r$ points of $\Z_{\ge0}^2$, each containing
$(0,0)$. Call the lists locally equivalent here if their multisets
of first coordinates, second coordinates and sums of coordinates
agree separately. These three tests match the lengths at each site
and the singular values at the real place. The finite matrices in
their prescribed lattice bases are both identities. The anchor
$(0,0)$ makes every length feasible since arbitrarily many copies
of the zero word are available. Put
$R(A,B)=\lim_n m_n(A,B)^{1/n}$.

\begin{thm}[Largest exponential cost in even rank]\label{gr11:sharp}
For even $r\ge2$ the supremum of $R(A,B)$ over these pairs is
$r/2$. The supremum is unchanged if each list must have distinct
points. For every rank the upper bound $\lceil r/2\rceil$ holds.
\end{thm}
\begin{proof}
In a rectangle $[0,i]\times[0,j]$, let $a,b$ count the two lists.
Write $u,v$ for their common counts in the two coordinate strips.
Inclusion and exclusion give
\[
 a\ge1,\qquad u+v\le r+a,\qquad
 b\le\min(u,v)\le\lfloor(r+a)/2\rfloor.
\]
For $a=1$ this gives $b\le\lceil r/2\rceil$. For $a\ge2$ use
$b\le r$. In both cases $b\le\lceil r/2\rceil a$.
Choose two independent nonnegative integer thresholds with tail
probabilities $x^i$ and $y^j$ at $i,j$, where $0<x,y<1$.
Expected rectangle counts are $P_A(x,y)$ and $P_B(x,y)$.
Take expectations, extend by continuity to $x=1$ or $y=1$ and
apply Theorem~\ref{hn11:rate}. This bound uses only the first two
tests.

For $r=2$ use identical lists. Otherwise write $r=2m+2$ and take
an integer $D>m$. Define
\begin{align*}
 A_D={}&\{(0,0),(m,D)\}
       \cup\{(j,1),(D+j,0):0\le j<m\},\\
 B_D={}&\{(0,0),(0,D)\}
       \cup\{(j+1,0),(D+j,1):0\le j<m\}.
\end{align*}
Both lists have distinct entries. The first coordinates are
$0,0,1,\ldots,m,D,\ldots,D+m-1$ in each. The second coordinates
are $m+1$ zeros, $m$ ones and one $D$. In both lists the sums
are $0,1,\ldots,m$ and $D,\ldots,D+m$, each occurring once.
At $y\downarrow0$ the quotient in \eqref{hn11:R} becomes
\[
 \frac{1+\sum_{j=1}^{m}x^j}{1+\sum_{j=0}^{m-1}x^{D+j}}.
\]
For fixed $m$ choose $x=\exp(-1/\sqrt D)$. Then $x^j\to1$
for each fixed $j$ and $x^{D+j}\to0$. Thus the limit is
$m+1=r/2$. All the inequalities hold for the supremum, with
no interchange of a length limit and a growing rank.
\end{proof}

The upper bound is a statement about filtered diagonals. It does
not bound arbitrary adelic tensors. Its proof also describes exactly
what the separate local tests miss. They give the two strip counts
and the distribution of the sum, whereas a single global restriction
must match simultaneous lower sets across the two sites.

\subsection{Relation to slopes and limits of two local tests}\label{hn11:limits}

With the convention $\mu=-\log(\mathrm{covolume})/\rk$ the slope of
each orthogonal line above is $a_{ij}\log 2$. Sorting the lines by
decreasing slope and grouping ties yields the Harder--Narasimhan
filtration. Indeed, in a block of equal lengths $h$, the covolume
of a rank-$d$ sublattice is at least $h^d$, by expanding the squared
volume in integer minors, one of which is nonzero. This proves
semistability of each block. The quotient metrics are the orthogonal
metrics. The filtered tensor calculation in this section follows
directly from the bases. For general Hermitian adelic bundles, the
preprint of Chen and Yuan \cite[Theorem~1.2 and Corollary~7.3]{hn11:CY}
asserts tensor compatibility over a proper adelic curve with countable
underlying field of characteristic zero. Given that compatibility,
multiplicativity of $\sum_j r_j e^{t\mu_j}$ for slopes of multiplicity
$r_j$ follows by multiplying the two sums. In Example~\ref{hn11:example}
each of these one-site sums agrees in the two states for every $t$.
The discrepancy occurs in the joint character. Neither the general
semistability statement nor Hypothesis~\mbox{5.1~\cite{companion3}} is an input to
Theorem~\ref{hn11:rate}.

The loss of information in passing to a cut has two other concrete
consequences. In each case one must specify the operation whose
output is to be measured.

\begin{ex}[Iteration of Frobenius]\label{hn11:mazur}
Over $W(\mathbf F_p)=\Z_p$ the coefficient Frobenius is the identity.
Consider the two matrices
\[
 F=\begin{pmatrix}1&0\\0&p\end{pmatrix},
 \qquad G=\begin{pmatrix}0&1\\p&0\end{pmatrix}.
\]
They differ by a column permutation. Their elementary divisors agree
even after every tensor power, and hence so do their neutral local
cut prices in Theorem~\mbox{A~\cite{companion3}}(i). Their Newton slopes, the valuations
of the eigenvalues counted with multiplicity in this linear case,
are $(0,1)$ and $(1/2,1/2)$ respectively, since $G^2=pI$.
This limits the use of one-step cut prices for recovering Newton
data. For the distinct questions of weak admissibility and Mazur's
inequality for unramified groups see Cornut
\cite[Theorems~7 and 10]{hn11:Cornut}.
\end{ex}

The same issue can appear in a coefficient of a Hasse--Witt calculation.

\begin{ex}[A Hasse--Witt coefficient]\label{hn11:dwork}
Use $f_\pm=1+x\pm x^2$ and $p=3$. As diagonal arrays
$\sum_{i=0}^2 [x^i]f_\pm\, e_i\otimes e'_i$ of degrees $(i,-i)$,
they differ by an integral sign change in one homogeneous line,
isometric at every place. The graded cut profiles and the budgets
in Theorem~\mbox{A~\cite{companion3}} coincide. Yet the only interior lattice point
of $[0,2]$ is $1$. In the notation of Beukers and Vlasenko
\cite[\S1 and Theorem~4.3]{hn11:BV} the Hasse--Witt matrix has sole
entry
\[
 \beta_3(f_\pm)=[x^{3-1}]f_\pm^{\,3-1}=1\pm2.
\]
It is singular modulo $3$ for the plus sign and invertible for the
minus sign. Taking a polynomial coefficient sums the contributions
of words before measuring the result. A block of the tensor power
retains the individual word positions. Precision estimates such as
Corollary~\mbox{9.2~\cite{companion3}} on the resulting matrix require that summation
or an independent way to control its cancellations.
\end{ex}

\section{Conversion of three-site networks with prescribed degrees}\label{zo11:section}

A restriction of a tensor network can be cheap after forgetting degrees
and expensive when every local map must preserve them. We give a
three-site calculation of this difference. It concerns conversion
of a specified resource into a specified target. The ordinary matrix
multiplication exponent enters as an input. No improvement to that
exponent, and no planar adelic law, is needed.

\subsection{The ordinary input and its support function}
The input is the attainable region of simultaneous ordinary wire
prices. Convexity of the region itself will matter because an optimal
choice of source frequencies could otherwise depend on the spectral
point. We state the external input explicitly so that the scope of
the calculation is clear.

Write $D_e(m)$ for an ordinary diagonal shared on $e$ with trivial
lines elsewhere, and $D(m)=D_{123}(m)$ for the full diagonal.
For $f\in\Delta_3(\V)$ write $d_{ij}=\log_2 f(D_{ij}(2))$.
Every $f$ takes $D(m)$ to $m$ by additivity. On a pair its value
at size $m$ is $m^{d_{ij}}$. Indeed, projection to a single label
and folding the third site give $1\le f(D_{ij}(m))\le m$. Comparing
$m^r$ with the two consecutive powers of two enclosing it, using
multiplicativity and dividing logarithms by $r$, gives the formula
as $r\to\infty$.

\begin{hyp}[Ordinary three-site input]\label{zo11:input}
We use Zhou's description \cite[Lemma~4.17 and Theorem~4.19]{ZhouCut}
over the given field $K$. With $J$ the all-ones matrix, the set of
attained symmetric matrices of wire prices is
\[
 \mathcal D=\{d=d^{\mathsf t}\in\R^{3\times3}:
 d_{ii}=0,\ J-2d\succeq0,\ d_{12}+d_{13}+d_{23}\ge2\}.
\]
On nonnegative triples $v$ the maximum of
$d\cdot v=\sum_{i<j}d_{ij}v_{ij}$ over this set is the rectangular
exponent in \eqref{zo11:psi} below.
\end{hyp}

We keep the dependence on these recent preprints explicit.
The rectangular upper bounds are due to Uzna\'nski \cite{zo11:uz}
and Amanov, van den Berg and Zuiddam \cite[Theorem~1.2]{zo11:abz}.
Vassilevska Williams \cite[Theorem~1]{zo11:vw} gives the matching
lower bound using the square-exponent argument of OpenAI
\cite{zo11:open}. Zhou's theorem supplies simultaneous attainment,
a stronger input than the value of each nonnegative objective.
The three-site calculation below is conditional on
Hypothesis~\ref{zo11:input}. In particular we take no priority for
the ungraded region or the rectangular exponent.

For a real triple $v$, write $x\ge y\ge z$ for its ordered entries,
and $u_+=\max(u,0)$. Set
\begin{equation}\label{zo11:psi}
 \Psi(v)=
 \begin{cases}
 x+y,&z\le0,\\[2pt]
 x+y+\dfrac{((x+y)z-xy)_+^2}{4xyz},&z>0 .
 \end{cases}
\end{equation}
This is the support function of $\mathcal D$ on \emph{all} real
triples. Only $z\le0$ needs verification. Write $d_1,d_2,d_3$ in the
same order as $x,y,z$. The principal minors of $J-2d$ give
$0\le d_i\le1$. Consequently
\[
 d\cdot v=(x-z)d_1+(y-z)d_2+z\sum_i d_i\le x+y .
\]
The cut crossing the first two pairs attains equality at $(1,1,0)$.
This verification allows a surplus on any subset of wires.

\subsection{Frequency data}
The states under consideration allow full block sums as well as
products. This includes a choice of network controlled by a label
available at every site. Partial sums in which only some sites see
the branch label are outside the statement.

Use Theorem~\mbox{B~\cite{companion1}} with three sites, a finitely generated abelian
group $\Gamma$, and any of the permitted bicharacters. Let $X$ be a
nonempty full direct sum of branches $j$. In branch $j$ take a graded
line $E_{b_j}$ with $b_j\in L$ and a grouped product of graded
diagonals indexed by $e$. Each $e$ has a support
$I_{je}\in\{12,13,23,123\}$, a nonempty finite alphabet $Z_{je}$,
and a balanced tuple $a_{jez}$ supported on $I_{je}$ for every label
$z$. Repetitions of supports are allowed. Graded local injections
after construction are harmless because they have graded left
inverses over a field.

A frequency vector $t$ consists of nonnegative masses satisfying
\[
 \sum_j p_j=1,\qquad \sum_{z\in Z_{je}}m_{jez}=p_j
 \quad\text{for every }j,e.
\]
Write $\mathcal P_X$ for this compact polytope. With
$S(u)=-\sum_z u_z\log u_z$ and $0\log0=0$, let
$C_{je}=p_jS((m_{jez}/p_j)_z)$ if $p_j>0$ and zero otherwise.
With bars denoting passage to $L\otimes_\Z\R$, put
\begin{align*}
 q_X(t)&=\sum_j p_j\bar b_j+\sum_{j,e,z}m_{jez}\bar a_{jez},\\
 h_{X,ij'}(t)&=\sum_{j,e:\,I_{je}=ij'} C_{je}\quad(1\le i<j'\le3),\\
 h_{X,*}(t)&=S(p)+\sum_{j,e:\,I_{je}=123} C_{je}.
\end{align*}
Below $h_X$ without a star denotes the triple of pair coordinates.
These four functions are continuous and concave. Indeed
$0\le C_{je}\le p_j\log |Z_{je}|$, and in a mixture the conditional
law is the mixture of the two conditional laws with weights
proportional to their contributed masses. Entropy concavity then
gives the assertion, including zero masses by continuity.

\begin{lem}[Price of a graded sum of networks]\label{zo11:price}
For a graded character of Theorem~\mbox{A~\cite{companion1}},
\begin{equation}\label{zo11:eval}
 \log\ph(X)=\max_{t\in\mathcal P_X}
 \{\ell(q_X(t))+h_{X,*}(t)+d\cdot h_X(t)\}.
\end{equation}
Here $\ell$ is extended real-linearly. The identity holds for each
attained $d$ independently of Hypothesis~\ref{zo11:input}.
\end{lem}
\begin{proof}
First take one edge, with $d_e=1$ on three sites and $d_e=d_{ij}$
on a pair. In $n$ copies, words with counts $k_z$ form a diagonal of
size $M=n!/\prod_z k_z!$ in degree $\sum_z k_z a_z$. Diagonal
rescaling at one endpoint removes all nonzero shuffle factors
because that endpoint reads the entire word. Projection to these words
gives a lower bound $M^{d_e}$ on the ordinary block value. Folding
the direct sum of the count pieces with the given degree gives an
upper bound by the sum of those values, including when the unused
site is a common line. There are at most $(n+1)^{|Z_e|}$ pieces.
The type bounds in Lemma~\mbox{6.1~\cite{companion3}} give
$\log M=nS(k/n)+O(\log(n+1))$ uniformly. By Theorem~\mbox{A~\cite{companion1}}
and approximation of any probability vector by counts divided by
$n$, the log value of this edge is the maximum of
$\ell(\sum_z u_z\bar a_z)+d_e S(u)$ over probability vectors $u$.
This argument includes $d_e=0$.

Add the log values within each branch, including $\ell(b_j)$ for
its line. Across branches use
$\log\sum_j e^{c_j}=\max_p(S(p)+\sum_j p_j c_j)$, proved in
Proposition~\mbox{7.1~\cite{companion3}}. Multiplying each conditional distribution
by $p_j$ gives exactly the asserted polytope and objective.
\end{proof}

\subsection{One source distribution for every ordinary price}
A source $U$ is to produce a target $T$. The following comparison
involves only compact sets of finite-dimensional frequencies for these
two fixed expressions. The same choice on the source side must work
for all prices once a target frequency has been specified.

\begin{thm}[Graded conversion criterion]\label{zo11:main}
Assume Hypothesis~\ref{zo11:input}. For $t\in\mathcal P_T$ write
$F_t=\{s\in\mathcal P_U:q_U(s)=q_T(t)\}$. Put
\begin{align*}
 \delta_*(t,s)&=h_{T,*}(t)-h_{U,*}(s),&
 \delta(t,s)&=h_T(t)-h_U(s),\\
 c(T,U)&=\sup_{t\in\mathcal P_T}\min_{s\in F_t}
   \bigl(\delta_*(t,s)+\Psi(\delta(t,s))\bigr),
\end{align*}
where the empty minimum is $+\infty$. Then
\begin{equation}\label{zo11:cost}
 c(T,U)=\sup_{f,\ell}\log\frac{\ph(T)}{\ph(U)}.
\end{equation}
In particular the conversion from $U$ to $T$ with the auxiliary
resource of Theorem~\mbox{B~\cite{companion1}} holds if and only if every $t$ admits
an $s\in F_t$ with $\delta_*+\Psi(\delta)\le0$.
\end{thm}
\begin{proof}
If $q_T(t)$ is outside $q_U(\mathcal P_U)$, a strictly separating
linear functional scaled to infinity in \eqref{zo11:eval} gives an
infinite supremum, since the entropy terms are bounded. Assume now
that every fiber is nonempty. For $d$ fixed write
$H_X(t;d)=h_{X,*}(t)+d\cdot h_X(t)$. The set
\[
 \{(q_U(s),r):s\in\mathcal P_U,\ r\le H_U(s;d)\}
\]
is convex by concavity, closed by compactness and downward closed
in its last coordinate. At $q=q_T(t)$ its upper boundary equals
\[
 \max_{s\in F_t}H_U(s;d)
 =\inf_\ell\left(\max_{s\in\mathcal P_U}
 [H_U(s;d)+\ell(q_U(s))]-\ell(q)\right).
\]
Indeed the right side dominates the left by substitution. Strict
separation of a point just above the boundary yields the reverse
bound in the limit. The coefficient of the last coordinate in the
separating functional is nonnegative by downward closure and cannot
be zero because $q$ is attained. Normalizing it to one gives an
allowed $\ell$, also at a boundary mean.

By \eqref{zo11:eval} we may take the supremum over $t$ before the
supremum over $\ell,d$. The preceding equality reduces the latter,
for this $t$, to
\[
 \max_{d\in\mathcal D}\min_{s\in F_t}
 \{\delta_*(t,s)+d\cdot\delta(t,s)\}.
\]
The expression in braces is continuous, affine in $d$ and convex
in $s$ since all $d_{ij}$ are nonnegative. Both sets are compact
convex and nonempty. Sion's minimax theorem
\cite[Theorem~3.4]{zo11:sion} interchanges the extrema. Applying
\eqref{zo11:psi} now proves \eqref{zo11:cost}. The minimum is
attained for every $t$. Theorem~\mbox{B~\cite{companion1}} gives the last assertion.
\end{proof}

At an interior point the local cost can differ from the value suggested by the boundary.

\begin{ex}[An interior obstruction of one quarter bit]\label{zo11:example}
Take $\Gamma=\Z$, ordinary crossings, and $a=(1,-1,0)$. Let
$D(r,s,t)=rE_0\oplus sE_a\oplus tE_{2a}$, with coefficients
denoting multiplicities. Set
\[
 M=D_{12}(2)\bp D_{13}(2)\bp D_{23}(2),\qquad
 T=M\bp D(1,2,1),\qquad U=D(5,2,13).
\]
For $y=e^{\ell(a)}>0$ we obtain
\[
 \ph(T)=2^{d_{12}+d_{13}+d_{23}}(1+y)^2,\qquad
 \ph(U)=5+2y+13y^2.
\]
Every $y>0$ occurs since $a$ is nonzero in the real degree space.
All cuts give exponent two. Hence every cut passes at every potential,
since
\[
 5+2y+13y^2-4(1+y)^2=(1-3y)^2.
\]
Under Hypothesis~\ref{zo11:input} the largest exponent is
$\Psi(1,1,1)=9/4$. It is attained at all three entries equal to
$3/4$, since $J-2d$ then has eigenvalues $0,3/2,3/2$.
Forgetting degrees sets $y=1$, where $4\cdot 2^{9/4}<20$.
Thus ordinary asymptotic conversion holds by Theorem~\mbox{B~\cite{companion1}} with
trivial grading. Even the two endpoint tests, at $y\to0$ and
$y\to\infty$, pass because $2^{9/4}<5<13$. Nevertheless the
displayed square vanishes at $y=1/3$, so
\[
 \sup_{f,\ell}\frac{\ph(T)}{\ph(U)}=2^{1/4},\qquad
 c(T,U)=\tfrac14\log 2.
\]
This obstruction needs both an interior potential and a price beyond
the cuts. Replacing $U$ by $D(5,10,5)$ preserves its total size and
support and makes the ratio at most $2^{9/4}/5<1$ everywhere.
The following result interprets the deficit without allowing any
extra degree shifts.
\end{ex}

\subsection{Paying only with neutral labels}
The auxiliary state in Theorem~\mbox{B~\cite{companion1}} can move degrees. A neutral
diagonal cannot do this. We now remove every extra degree shift
provided that the source supplies the required exact tuples, including
their torsion. The argument works for arbitrary graded tensors.
In particular it does not require convexity of any region of wire
prices. We use the convex region only to evaluate the cost explicitly
for the networks considered above.

\begin{thm}[Neutral diagonal cost in every arity]\label{zo11:neutral}
Let $T,U$ be nonzero graded tensors of the same arity $k\ge2$
over any field, with the same abelian grading group and crossing
law as in Theorem~\mbox{A~\cite{companion1}}. Write $D_k(r)$ for the full diagonal
of size $r$ in degree zero. Let
\[
 R_n=\min\{r\in\Z_{\ge1}:\pow Tn\ord D_k(r)\bp\pow Un\},
 \qquad c=\sup_{f,\ell}\log\frac{\ph(T)}{\ph(U)},
\]
with empty minimum $+\infty$. Suppose that for some $n_0\ge1$ the
sumsets in $L$ satisfy
\begin{equation}\label{zo11:sumsets}
 n\supp T\subseteq n\supp U\qquad(n\ge n_0).
\end{equation}
Then $c$ is finite and
\begin{equation}\label{zo11:rate}
 \lim_{n\to\infty}\frac{\log R_n}{n}=\max\{0,c\}.
\end{equation}
If \eqref{zo11:sumsets} fails, infinitely many $R_n$ are infinite.
This theorem is independent of Hypothesis~\ref{zo11:input}.
\end{thm}
\begin{proof}
The support of a power is its exact sumset by
Lemma~\mbox{4.1~\cite{companion1}}. Multiplication by a neutral diagonal preserves
support, so degree inclusion is necessary at each $n$. Conversely,
for each target degree select a nonzero source coordinate of that
degree. Isolating it and rescaling gives the corresponding pure
line. Finitely many copies of the line give the target block by
an ordinary rank decomposition. Adding the blocks using disjoint
copies gives $R_n<\infty$ whenever inclusion holds. All nonzero
ordinary tensors have character value at least one by coordinate
extraction. Theorem~\mbox{A~\cite{companion1}} therefore gives positive values on
both graded states. Evaluating any restriction proves
$\log R_n\ge n\max\{0,c\}$ and shows that $c$ is finite under
\eqref{zo11:sumsets}. Put $C=\max\{0,c\}$.

\smallskip\noindent\emph{A common block for all price tests.}
Fix an integer $b\ge n_0$. Write $A=\supp(\pow Tb)$,
$B=\supp(\pow Ub)$ and
$X_a=(\pow Tb)_a$, $Y_j=(\pow Ub)_j$ for the ordinary blocks.
For $a\in A$ we have $a\in B$. Lemma~\mbox{4.1~\cite{companion1}} on the two
powers gives, for every $f,\ell$,
\begin{align*}
 \log f(X_a)+\ell(a)
 &\le b\log\ph(T)\le bC+b\log\ph(U)\\
 &\le bC+\log|B|+\max_{j\in B}(\log f(Y_j)+\ell(j)).
\end{align*}
Use the subgroup $G\subseteq L$ generated by $A\cup B$. It is
finitely generated even if $\Gamma$ is not. Every linear functional
on $G\otimes_\Z\R$ extends to $L\otimes_\Z\R$ by extending a
basis, since tensoring an inclusion with $\R$ preserves injectivity.
Thus all linear functionals on the real degree space occur. Write
bars for classes in that space. In the nonempty rational polytope
\[
 P_a=\{s\ge0:\ \textstyle\sum_{j\in B}s_j=1,\quad
                     \sum_{j\in B}s_j\bar j=\bar a\}
\]
we obtain
\begin{equation}\label{zo11:mixture}
 \log f(X_a)\le bC+\log|B|+
        \max_{s\in P_a}\sum_{j\in B}s_j\log f(Y_j).
\end{equation}
Indeed, subtract $\ell(a)$ and minimize the last maximum over
potentials by taking its infimum. The result is the upper boundary
at $\bar a$ of the convex hull of $(\bar j,\log f(Y_j))$ enlarged
downwards. Every mixture with that mean gives a lower bound on
the infimum. Conversely, strict separation of a point immediately
above the boundary has positive last coefficient, by downward
closure and feasibility of the mean. Normalization of that
coefficient to one gives the reverse inequality in the limit.

Choose $M\ge1$ clearing all vertex denominators of the finitely many
$P_a$, and additionally multiply it by the exponent of the torsion
subgroup of $G$ (one for trivial torsion). For every such vertex
$\sum_j Ms_j j=Ma$ now holds in the group itself. Consequently
the ordinary block
\[
 Z_a=(\pow{U}{bM})_{Ma}
\]
restricts to the product of $Ms_j$ copies of each $Y_j$, by
successively projecting onto the specified tuple of $b$-block
degrees. The shuffle scalar is invertible by \mbox{(3.1)~\cite{companion1}}.
While the maximizing vertex in \eqref{zo11:mixture} may depend
on $f$, the block $Z_a$ does not. We conclude simultaneously that
\[
 f(X_a)^M\le \exp(M(bC+\log|B|))f(Z_a)\qquad\text{for every }f .
\]

\smallskip\noindent\emph{From ordinary restrictions to graded maps.}
Put $r=\lceil\exp(M(bC+\log|B|))\rceil$. Apply Theorem~\mbox{B~\cite{companion1}}
in the trivial grading with empty generating set and $\eps=1$ to
$\pow{X_a}M$ and $D_k(r)\bp Z_a$. There is a common threshold
$h_0$ for the finitely many $a$, above which
\begin{equation}\label{zo11:ordinary}
 \pow{X_a}{Mh}\ord D_k((2r)^h)\bp\pow{Z_a}h
       \qquad (h\ge h_0).
\end{equation}
The factor $2^h$ is exactly the allowance from the auxiliary
tensor in this instance. Restoring the degree line $E_{Mha}$ on
both sides makes these maps graded. The source block on the right
is available by projecting $bMh$ source copies. For a single
$b$-block of degree $a$, projection onto $Y_a$ and a rank
decomposition of $X_a$ give the target with some finite neutral
multiplicity, uniformly bounded over $a\in A$.

For $n\ge n_0$ write $n=bm+l$ with $n_0\le l<n_0+b$. The last
$l$ copies require only bounded multiplicity by
\eqref{zo11:sumsets} with $b$ fixed. Split the other target copies
into $m$ groups of length $b$. A direct sum indexed by $A^m$
supplies the whole target by folding the degree components in
each group. For any one word permute the groups so that occurrences
of each $a$ are consecutive. These are graded local symmetries,
with the permitted crossings. If the count is $Mh_a+u_a$ with
$0\le u_a<M$, use \eqref{zo11:ordinary} for $Mh_a$ occurrences
when $h_a\ge h_0$. Otherwise treat those occurrences individually.
At most $|A|M(h_0+1)$ groups need individual treatment, including
all the remainders. Their total multiplicity is bounded independently
of $n$. Since $\sum_a h_a\le m/M$, each word can be supplied with
at most $K_b(2r)^{m/M}$ labels for some constant $K_b$ including
the last $l$ copies. Giving the $|A|^m$ words separate copies of
the source and folding shows
\[
 \limsup_n\frac{\log R_n}{n}
 \le \frac{\log |A|}{b}+\frac{\log(2r)}{bM}
 \le C+\frac{\log|A|+\log|B|}{b}+\frac{2\log 2}{bM}.
\]
Both support sizes grow at most polynomially in $b$ by the counting
argument of Lemma~\mbox{4.2~\cite{companion1}}. Letting $b\to\infty$ proves
\eqref{zo11:rate}, regardless of the size of the common denominator
or of the thresholds at fixed $b$.
\end{proof}

In Example~\ref{zo11:example} the supports agree. Applying
Theorems~\ref{zo11:main} and~\ref{zo11:neutral}, with
Hypothesis~\ref{zo11:input} for the numerical evaluation, the least
neutral multiplicity grows as $2^{n/4+o(n)}$. The exponent describes
an asymptotic resource requirement. It makes no assertion that a
specific restriction at four copies can be achieved with two labels.

\section{Conversion metrics in elliptic and Kummer motives}\label{m12:section}
The rate in Theorem~\ref{AV} depends on two independently testable
pieces of a representation. A torus records a sign. A change of
frame in a rank-one semisimple factor assigns unequal weights to the
two states carrying that sign. We use several independent factors
with a \emph{single} sign. This gives a conversion formula, allows
prescribed finite metrics and makes the choice of which sites to
group into a combinatorial optimization problem.

\subsection{States with a common sign}
Retain $F,D,N,Q_\pm$ of Section~\ref{s:mot11} and replace $E$ by
pairwise nonisogenous non-CM complex elliptic curves $E_j$,
$1\le j\le h$. Write $R_j$ for the local object $R$ of that
section for $E_j$, and $Z_{j,+},Z_{j,-}$ for $Z_a,Z_b$ there.
Use the numerical Lefschetz category with rational coefficients
and modified symmetry. The Hodge group of the product has independent
$\mathrm{SL}_2$ factors and one norm-one torus by
Imai \cite[p.~368, Proposition]{ImaiCat}. The common scalar acts
trivially on our objects. We use the realization comparison in
Section~\mbox{5~\cite{companion4}}, based on \cite[Theorem~1]{KahnFull} and
\cite[Theorem~3]{KahnCL}. No conjectural fullness is needed here.

For $P=(x_j,y_j)_{j=1}^h$ with nonnegative integral entries put
$N_j=x_j+y_j>0$ and $d_j=x_j-y_j$. Define
\[
 X(P)=\sum_{\sigma=\pm1} Q_\sigma\bp
   \mathop{\boxtimes}_{j=1}^h
     \left(Z_{j,\sigma}^{\boxtimes x_j}
        \bp Z_{j,-\sigma}^{\boxtimes y_j}\right).
\]
The zero exponent gives the tensor unit. Each summand uses $N_j$
copies of $R_j$ at every site. Conjugation of the coefficient
field exchanges the two summands, so $X(P)$ is rational. Use
primes for the data of $P'$. Let $\rho(P,P')$ denote the supremum
of the exact ratios $m/n$ for $n$ input copies of $X(P)$ and
$m$ output copies of $X(P')$, using local morphisms. The formula
will not require neutral labels or catalysts to attain this supremum
as a limit.

\begin{thm}[Directed conversion rates]\label{m12:rate}
The rate satisfies
\begin{equation}\label{m12:directed}
 \rho(P,P')^{-1}=
 \max\left\{1,\ \max_{1\le j\le h}
   \frac{3N'_j+|d_j-d'_j|}{3N_j}\right\}.
\end{equation}
Even with arbitrary finite diagonal assistance and a nonzero
catalyst returned exactly, $m/n$ cannot exceed this rate.
If $N_j\equiv N'_j\pmod 2$ for all $j$, the rate is achieved
without assistance at finite powers. If $N_j=N'_j$ for all $j$,
the states become isomorphic under every grouping into two or
three nonempty sites.
\end{thm}

\begin{proof}
For an upper bound work over $D$. We may take the largest total
occupied weight in any choice of local frames as in
Section~\ref{s:mot11}. Each local morphism preserves the weight
spaces in these frames. Thus the maximum cannot increase under
restriction. It adds on products, since the tensor of the top
components is nonzero, so common nonzero factors cancel. A
diagonal of units has maximum zero. The first site's CM weight
alone gives $2m\le2n$.

Fix $j$. Use trivial frames and zero weights for all other
non-CM factors. In factor $j$ the four frames in the proof of
Theorem~\ref{mot11:rate} give maxima $4,8$ on $Z_{j,+},Z_{j,-}$.
For the first maximum, the top coefficient on $C_a$ vanishes
but replacing the first row of the fourth frame by its second
row gives a nonzero coefficient, since the top expression with
fourth row $(1,s)$ is $s-a$. Thus the maximum on $C_a$ is
exactly two. At the first site add $d_j$ times the CM weight.
On the branch of sign $\sigma$ the resulting maximum is
\[
 6N_j-2\sigma d_j+2\sigma d_j=6N_j
\]
in the source, and $6N'_j+2\sigma(d_j-d'_j)$ in the target.
Distinct CM lines prevent cancellation even when the chosen
CM multiplier is zero. Taking the larger target value proves
the upper bound on $m/n$.

For the construction we first give a sufficient test in one
factor. Suppress $j$. In addition to the two operations of
Lemma~\ref{mot11:pair}, a mixed pair $Z_+,Z_-$ can be contracted
to the unit. Pair the corresponding copies of $C_a,C_b$ by the
four alternating forms. Each of the six words has two ones,
so the sign is positive and its coefficient times the conjugate
coefficient of the complementary word equals one. The scalar
is therefore $6^2$ on the two $Z$ factors. Divide by $36$ at
one site. Any pair of surplus factors can now be removed. Any
triple can also be removed, by changing two equal signs into
one opposite sign and removing the remaining pair. This removes
every total surplus of at least two.

Suppose the input counts of $Z_+,Z_-$ are $A,B$ and the desired
counts are $C,D_0$. Set
\[
 u=2(A-C)+(B-D_0),\qquad v=(A-C)+2(B-D_0).
\]
If both output counts can be supplied directly, keep the
required copies and remove the others provided the total
surplus is zero or at least two. If $A<C$ and $u,v\ge0$, change
$2(C-A)$ minus copies to $C-A$ plus copies. Exactly $u$
minus copies are left over after supplying the target. If $B<D_0$
the exchange uses $2(D_0-B)$ plus copies and leaves $v$.
Both shortages cannot occur at once when $u,v\ge0$.
Consequently either of the following conditions suffices.
\[
 u,v\ge 4,\qquad\text{or}\qquad u,v\in 2\Z_{\ge0}.
\]
Indeed in the direct case the surplus is $(u+v)/3$, an integer
which in the second case is even.

Take $n\ge m\ge1$ both divisible by four. For each output sign
word of length $m$ and sum $q$, choose it as the first $m$ signs
of an input word of length $n$ and append $(n-m)/2$ pairs of
opposite signs, each starting with the first output sign. This
is injective and commutes with simultaneous reversal of all
signs. At each site the two sign lines are distinguished even
on the dual factors. The input and output line words have the
same total CM weight, since both sign sums are $q$. In factor
$j$ the input and output counts are
\[
 \begin{aligned}
 (A,B)&=\tfrac12(nN_j+qd_j,nN_j-qd_j),\\
 (C,D_0)&=\tfrac12(mN'_j+qd'_j,mN'_j-qd'_j).
 \end{aligned}
\]
Thus the two tests have values
\[
 \tfrac12\big(3(nN_j-mN'_j)\pm q(d_j-d'_j)\big).
\]
For any positive rational ratio strictly below the proposed
rate, take sufficiently large multiples of its denominator
and numerator. The two values then exceed four in every factor,
uniformly in $|q|\le m$. At the proposed rate itself they are
nonnegative. If the stated parity condition holds they are
even, since $d_j-d'_j$ and $q$ are both even and $4\mid n,m$.

Implement these choices by one local map at each site, using
the direct sum decomposition into sign words. On each selected
word use the line identification and the indicated tensor
product of maps, permuting the copies into target order. Set
the maps to zero on unselected words. For each pair of opposite
words choose the operations on one and the conjugate operations
on the other. As in the proof of Theorem~\ref{mot11:rate},
the maps descend to rational coefficients and each output term
occurs exactly once. This gives the lower bound and the finite
attainment assertion.

For matching $N_j$, a pair of grouped sites has access to the
two-site isomorphism of Section~\ref{s:mot11} in each individual
copy whose sign must change. The maps on the two choices of the
CM label are conjugate. Their direct sum gives a rational local
isomorphism. All other sites are left fixed.
\end{proof}

This proof applies also in any neutral Tannakian category over
$\Q$ admitting the same full tensor subcategory. Fullness ensures
that the local maps between its objects have not changed. For
cancellation of an arbitrary ambient catalyst one additionally
needs the weight tests on the ambient category, for instance
through a lift of the displayed group action. We make no such
assumption on an arbitrary enlargement.

\subsection{Finite metrics and directed costs}
The next application uses the classical distance-coordinate
embedding of Fr\'echet \cite[p.~17]{m12:Mat}. For directed costs
the corresponding argument is the metric form of Yoneda's
lemma in Lawvere \cite{m12:Law}. The additional conclusion is
the realization of the coordinates by rational restrictions.

\begin{cor}[Prescribing all pairwise rates]\label{m12:metric}
Let $(B,\delta)$ be a finite nonempty rational metric space
of diameter at most $2/3$. There are rational states $X_b$ on
the same four local objects, mutually isomorphic under every
proper grouping into at least two sites, with
\[
 \rho(X_b,X_c)^{-1}-1=\delta(b,c).
\]
Every displayed rate is attained at finite powers. The diameter
bound is sharp for the common-$N_j$ family.
If the common objects and the grouping condition are dropped,
any rational array $L(b,c)\ge1$ with $L(b,b)=1$ and
$L(b,c)\le L(b,j)L(j,c)$ occurs as $\rho(X_b,X_c)^{-1}$.
\end{cor}
\begin{proof}
Index the non-CM curves by $j\in B$. Choose a common even
$N$ so that all $3N\delta(j,b)$ are even integers. Set
$N_j(b)=N$ and $d_j(b)=3N\delta(j,b)-N$. Then
$|d_j(b)|\le N$ and $(N\pm d_j(b))/2$ give the two counts.
The largest absolute difference of the distance coordinates
of $b,c$ is exactly $\delta(b,c)$ by the triangle inequality
and the choice $j=b$. Apply \eqref{m12:directed}. Conversely
$|d_j-d'_j|\le2N_j$ for common counts, with equality possible
as in Theorem~\ref{AV}.

For directed costs use $d_j(b)=0$ and $N_j(b)=M L(j,b)$ with
$M$ clearing denominators and making all counts $N_j(b)$ even.
Then $\max_j L(j,c)/L(j,b)=L(b,c)$ by the given inequalities
and $j=b$. The same formula gives the assertion.
\end{proof}

For example one may rescale any rational metric of positive
diameter $D_0$ by $2/(3D_0)$. Even with one non-CM curve and
one CM curve, varying the tensor powers realizes every rational
symmetric rate between $3/5$ and $1$ on pairs of states with
matching local objects. Indeed one coordinate can be set to
$-N$ and the other to $3N\delta-N$.

\subsection{Choosing which sites may act jointly}
We can assign weights to four-element subsets of the sites.
A grouping loses the obstruction on a subset precisely when
two of its vertices are allowed to act jointly. The single sign
used above is essential to the following construction, since it
can be tested independently against every non-CM factor.

\begin{thm}[Rates under every grouping]\label{m12:grouping}
For a finite four-uniform hypergraph on $k\ge4$ vertices with
rational weights $0<\eta_e\le2/3$, there is a pair of rational
states on $k$ sites with the following property. For every
partition $\pi$ into at least two blocks, regarding each block
as one site gives the exact rate in either direction
\[
 \rho_\pi^{-1}=1+\max\big(\{0\}\cup
 \{\eta_e:\text{the vertices of }e\text{ lie in four different blocks}\}\big).
\]
The rate is attained at finite powers. Rate one is equivalent
to a local isomorphism of the grouped states.
\end{thm}
\begin{proof}
Use one independent non-CM curve for each edge, placing its
four factors in a fixed order at the vertices of the edge and
padding by units elsewhere. Choose matching $N_e$ and two
values of $d_e$ differing by $3N_e\eta_e$ as above.
Use the sign lines in $N$ at the first $k-1$ sites. At the last
site use the dual of the sum of the two pure powers of these
lines in $N_D^{\otimes(k-1)}$. This sum descends since conjugation
interchanges the powers. In the sign term use the chosen basis
vector of that sign at each of the first sites and the dual of
their product at the last site. Choose conjugate bases as before.
These vectors together give an invariant tensor, since the
weights are $\sigma$ times $2,\ldots,2,-2(k-1)$ and sum to zero.
Tensor with the chosen edge factors and sum over signs.

Each nonempty proper block has nonzero sum of the displayed
unsigned-choice weights $2,\ldots,2,-2(k-1)$. Hence both signs
can be distinguished at every block. For any edge meeting
four blocks the four frames can act independently at those
blocks, trivially on the other factors. Use one block's CM
weight, rescaled by its nonzero sum to have values $\pm2$.
The upper bound of Theorem~\ref{m12:rate} on this factor gives
$\rho_\pi^{-1}\ge1+\eta_e$. The CM weight alone gives the
bound one also when there is no such edge.

For the reverse inequality first use the conditional two-site
isomorphisms on every edge with a repeated block to make its
target factors agree with its source factors. These operations
are compatible because they act on distinct tensor factors,
controlled by the same sign. On the edges meeting four blocks
use the sign-word construction of Theorem~\ref{m12:rate}. On
the remaining edges retain the first $m$ copies and contract
the appended opposite pairs using the mixed pairing above,
once for each copy within a sign term. The sign-line maps
respect every block weight. All operations descend by conjugation.
This attains the asserted rate even when no edge meets four
blocks, in which case the initial isomorphisms already suffice.
\end{proof}

When grouping is variable, finding a feasible grouping becomes a separate decision problem.

\begin{cor}[Complexity of grouping]\label{m12:complexity}
For the preceding family with all $\eta_e=2/3$, deciding whether
at most $b$ binary merges of sites give rate one while keeping at
least two blocks is NP-complete in the symbolic presentation by
the list of sites and edges.
\end{cor}
\begin{proof}
A certificate is a partition with at least $\max(2,k-b)$ blocks.
Testing that every edge has a repeated block takes polynomial
time. This is the upper chromatic number problem for
$C$-colorings. We spell out the hyperstar argument of Bujt\'as
and Tuza \cite[Proposition~12]{m12:BT} in the needed uniformity.

Given a simple graph with at least one edge, keep its vertices,
add a center $c$ and one new vertex $t_e$ for each graph edge
$e=uv$. Use the four-element edges $\{c,t_e,u,v\}$. A vertex
cover of size at most $b$ can be merged with $c$ in at most
$b$ steps, leaving every private vertex separate. Conversely,
keep one representative per block, including $c$ as its block's
representative. There are at most $b$ nonrepresentatives.
Every hyperedge contains one of them by the repeated-block
condition. Take the original vertices among them and replace
each nonrepresentative $t_e$ by one endpoint of $e$. The result
covers every graph edge with at most $b$ vertices. Vertex cover
is NP-complete \cite{m12:Karp}. The description uses one factor
index per edge and fixed unit counts. This argument concerns
the compact family, not dense arrays or arbitrary motives.
\end{proof}

\subsection{Lifting the constructions to cycles}
The preceding obstructions are visible in cohomology. To make
them statements about rational equivalence one must also lift
the maps giving the lower bounds, including their exact identities.
An arbitrary choice of cycle representatives need not preserve
composition.

\begin{cor}[Chow representatives on Kummer surfaces]\label{m12:kummer}
The states and rates of Theorems~\ref{m12:rate} and
\ref{m12:grouping} and Corollary~\ref{m12:metric} can be realized
in rational Chow motives by summands of Tate twists of products
of the Kummer K3 surfaces of $F^2$ and $E_j^2$. They have the
same unassisted rates even when all Chow correspondences are
allowed. The constructions can be defined over $\Q(\sqrt{-3})$.
\end{cor}
\begin{proof}
Over $\C$ use the symmetric monoidal section of the numerical
projection given by Kahn \cite[Theorem~4 and \S4.4]{KahnCL},
using O'Sullivan \cite{OSulVII}. It lifts the entire system of
objects and maps, preserving compositions, sums and tensor
identities. All the local objects in the final states and
restrictions are even, so the modified symmetry agrees with
the usual one on these objects. The lifted local maps thus
give the asserted lower bounds in Chow. Conversely any Chow
conversion on these lifts gives a Hodge conversion on their
realizations. Indeed the lifts have the prescribed realizations
by the agreement of numerical and homological equivalence here
\cite[Theorem~3]{KahnCL}. The Hodge upper bounds apply to all
realized correspondences, including those outside the section.
This does not identify all Chow morphisms with the chosen lifts.

We explain the geometric support of the lifts. For any one
elliptic curve $G$ in the construction let $A=G^2$, let
$b:\widetilde A\to A$ blow up $A[2]$, and let
$f:\widetilde A\to Y$ be the quotient by lifted inversion
$\iota$. This is the classical Kummer K3 construction
\cite[Ch.~1]{HuyB8}. In rational Chow correspondences
\[
 b_*b^*=1,\qquad f^*f_*=1+\iota^*.
\]
The first identity is the projection formula for a birational
morphism. For the second, the finite degree-two quotient between
smooth surfaces is flat, and its fiber product has top cycle the
two graphs with generic multiplicity one. Over the branch locus
there is no additional component of dimension two because the
map is finite. Composing the two graph correspondences gives
exactly that cycle.

The summand $h^1(G)\otimes h^1(G)$ of $h(A)$ is fixed by
inversion. Indeed the degree-one projector on $G$ is the
diagonal minus the two projectors defined by the origin, and
inversion acts by $-1$ on this summand, as also follows from the
abelian Chow decomposition \cite{BeauvilleCH}. These projectors
are the lifts in the section since they use the diagonal, the
origin and the unit, which are distinguished cycles. Therefore
on this summand $\tfrac12 b_*f^*$ is a left inverse to $f_*b^*$,
with the final projection onto the summand understood. Twisting
by the inverse determinant of $h^1(G)$ gives $R_j$ or the internal
endomorphism object of $h^1(F)$, using the alternating pairing
to identify the dual. Taking further summands gives the CM
objects as well. Tensoring the splittings gives the required
products. Conjugating local maps by these splittings preserves
the conversion problem on the indicated summands.

For arithmetic examples take $F:y^2=x^3+1$ and choose elliptic
curves over $\Q$ with $j$-invariants $1/p_j$ for distinct primes
$p_j$. One model for $j_0=1/p_j$ has equation
$y^2=x^3-3t x-2t$ with $t=j_0/(j_0-1728)$, by the formula for
$j$. Integrality of singular moduli excludes CM. Integrality
at a fixed finite place is preserved in both directions under
isogeny by the monic modular polynomial and the dual isogeny,
as detailed in Section~\mbox{14~\cite{companion4}} using \cite{SutherlandK}.
The curves are thus pairwise geometrically nonisogenous.
All geometric endomorphisms are defined over $\Q(\sqrt{-3})$,
since those of $F$ are generated rationally by the order-three
automorphism. The geometric divisor classes on every power
therefore descend with rational coefficients by the identification
with symmetric endomorphisms via the product polarization.
Section~\mbox{5~\cite{companion4}} now gives the same numerical category over
this field. Apply Kahn's section there and perform the blowups and
quotients over the same field. Base change to $\C$ supplies the
upper bounds.
\end{proof}

The input on elliptic products, the monoidal lifting theorem, the
Kummer construction, the metric embedding and the coloring reduction
are established results. The quantitative claim concerns the explicit
systems of states, their rates and how those rates change under
grouping. It gives no extension of the general cycle conjectures.

\section{Universal preparation from four-spin singlets}\label{sp12:section}

We now vary both singlets in Section~\ref{sp11:section}. The
appropriate distinction is whether the source is a product of
two singlets on disjoint pairs. We will also allow arbitrary
entanglement among the output copies. The maps are joint operations
covariant under the four independent rotations. In particular
a sum of products of intertwining operators is allowed as a single
filter. The product filter of Lemma~\ref{sp11:map} is a stronger
local implementation for its particular pair of rays.

Write $W_m=(V^{\otimes m})^{\otimes4}$, with $V=\C^2$, and let
$G=\mathrm{SU}(2)^4$, $D=\operatorname{diag}\mathrm{SU}(2)$.
We regard pure states as rays, using unit representatives for
probabilities. In $W_1^D$ use the basis
\[
 U=[12][34],\qquad B=[13][24].
\]
Indeed the symplectic first fundamental theorem
\cite[Theorem~4.1]{LZB8} spans this space by pairings,
$[14][23]=B-U$, and $U,B$ have independent components on
$0101,0011$. Call the rays of $U,B,B-U$ the pairing rays.
Every other ray has a unique representative
\[
 X=U+xB,\qquad x\in\C\setminus\{0,-1\}.
\]
Its coefficients on the three complementary word pairs in the order
of Section~\ref{sp11:section} are $(u,v,w)=(x,1,-1-x)$.
In particular all three are nonzero. A permutation of sites only
permutes these three coefficients. An interchange of sites in a
proof below reindexes both the input and the construction. It is
not an allowed physical operation on four labelled systems.

\begin{thm}[Universal preparation]\label{sp12:universality}
Let $X$ be a non-pairing singlet and $m\ge1$. Set
$N(m)=2m+(m\bmod 2)$. Then
\[
 \{A X^{\otimes N(m)}: A\in
     \operatorname{Hom}_G(W_{N(m)},W_m)\}=W_m^D,
\]
where copies are grouped by site. Every unit vector of $W_m^D$
can thus be prepared exactly with positive probability. With a
finite pure catalyst returned exactly on success, $2m$ inputs
suffice. Both counts are optimal for a protocol required to work
for each target, allowing the filter and catalyst to depend on it.
\end{thm}

For a nonzero intertwiner $A$ the map
$\rho\mapsto A\rho A^*/\|A\|_{\rm op}^2$ is an admissible outcome.
No lower bound independent of the target or of $m$ on its success
probability is intended. In particular the assertion concerns the
positive-probability regime of Marvian and Spekkens
\cite[Theorem~26 and Corollary~27]{sp11:MS}. We give explicit
thresholds rather than requiring a search over positive-definite
functions.

\begin{thm}[Finite-copy classification]\label{sp12:rates}
For $X,Y\in W_1^D$ nonzero and $n,m\ge1$, exact conversion of
$n$ copies of $X$ to $m$ copies of $Y$ by a successful covariant
outcome is characterized by the following table. Equality means
equality of rays.
\[
\begin{array}{l|cc}
 &\text{without catalyst}&\text{with a finite catalyst}\\\hline
 X=Y & n\ge m&n\ge m\\
 X\ne Y,\ X\text{ a pairing}&\text{impossible}&\text{impossible}\\
 X\ne Y,\ X\text{ not a pairing}&n\ge N(m)&n\ge2m
\end{array}
\]
The impossibilities include mixed catalysts returned exactly.
A trace-preserving covariant channel, even with such a catalyst,
gives an exact conversion only in the first row.
\end{thm}

\subsection{Two small spaces of intertwiners}
The proof begins with contractions on three and four inputs.
Write $\epsilon$ for the alternating form with $\epsilon_{01}=1$.
A free choice of a linear combination of the resulting maps will
be essential.

\begin{lem}\label{sp12:three}
From $X^{\otimes3}$ intertwiners give all of $W_1^D$. They also
give every invariant with three spins at a designated site and one
at each other site.
\end{lem}
\begin{proof}
On three inputs let $A$ contract copies one and two by $\epsilon$
and retain copy three. Let $A'$ contract one and three and retain
two. Apply $A$ on a pair of sites and $A'$ on the complementary
pair. For the pair $12$ the flattening $Z$ of $X$ and the contraction
matrix $J$ are
\[
 Z=\begin{pmatrix}0&0&0&u\\0&v&w&0\\0&w&v&0\\u&0&0&0\end{pmatrix},
 \qquad J=\epsilon\otimes\epsilon .
\]
The output is $ZJZJZ$, by summing over the two contracted pairs
of indices. The outer two positions give $u^3$, and the middle
two give $v^3+3vw^2$ and $w^3+3wv^2$, since there $J$ is minus
the interchange matrix. For the three choices $12,13,14$ the
first two output coordinates are consequently
\[
 (u^3,v^3+3vw^2),\quad
 (u^3+3uw^2,v^3),\quad
 (u^3+3uv^2,v^3+3vu^2).
\]
The determinants of the first row against the second and third
are $-6x(x+1)^2(2x^2+3x+2)$ and
$-6x(x+1)(x^2+x+2)$, respectively. A common root of the two
quadratics must equal $2$ by subtraction after doubling the
second, and $2$ is not a root. The three outputs therefore span
the required plane.

Place the three output spins at the first site. The subspace there
is the direct sum of $\operatorname{Sym}^3 V$ and two copies of
$V$. This follows from $V\otimes V=\operatorname{Sym}^2 V\oplus
\wedge^2 V$ and the Clebsch--Gordan rule. Both copies of $V$ are
covered by the first assertion followed by equivariant inclusions.
The invariant space with first factor $\operatorname{Sym}^3 V$
has dimension one, by the same decomposition on the other three
spins and self-duality. Use symmetrization at site one and
$A,A,A'$ at sites two through four. To evaluate the component
$000$ at the first site and $111$ on the other sites, each input
copy on the last three sites must be one of $011,101,110$.
In copy three the first two leaves are retained by $A$, so that
copy is $110$. In copies one and two their first two bits are
opposite in both positions by the two alternating forms. As
neither word can have two zeros, the two words are $011,101$ in
either order. On the last leaf the alternating form is evaluated
on $1,0$. The product of the three signs is positive in both
orders, giving $2uvw\ne0$. Reindexing the sites proves the claim
for each center.
\end{proof}

For four copies the span of the allowed intertwiners determines which output subspaces can be prepared.

\begin{lem}\label{sp12:four}
The image of $X^{\otimes4}$ under all intertwiners into $W_2$
is the entire fourteen-dimensional space $W_2^D$.
\end{lem}
\begin{proof}
Split each output pair into the symmetric-square representation
$S=\operatorname{Sym}^2 V$ of dimension three and the trivial
line $\wedge^2 V$. The invariant dimensions for a fixed choice
of $0,1,2,3,4$ symmetric sites are respectively $1,0,1,1,3$.
Indeed $S$ is self-dual and $S\otimes S$ is the sum of the
distinct irreducibles of highest weights $0,2,4$. Thus the total
is $1+6+4+3=14$. We may project independently to each summand.

Lemma~\ref{sp12:three} supplies $Y\otimes X$ for every $Y\in W_1^D$.
For the all-alternating part one obtains the bilinear form
$2(u_Yu+v_Yv+w_Yw)$, nondegenerate on the plane of triples
summing to zero. To get the part symmetric at just two sites,
take these as the first two and read $00,11$ there on the output
pairs. The other two pairs are contracted alternately. This gives
$-v_Y w-w_Y v$, since the last two positions in each input are
$01$ or $10$. This linear form is nonzero. For the parts with three
symmetric sites take $Y$ independent of $X$. The nonzero vector
$Y\otimes X-X\otimes Y$ is odd under interchanging copies. Thus
only one or three alternating sites occur, and three give no
invariants. Every double transposition of the four sites fixes both
input tensors by their complementary coordinates. These permutations
act transitively on the choice of the alternating site. All four
projections are consequently nonzero.

For the all-symmetric component evaluate each output pair on two
copies of the same covector at its site. This identifies the
projected tensors with polynomials by polarization. The two products
$YX$ for basis vectors $Y$ are independent since the polynomial
ring is a domain. To produce a third vector set
\[
 h_1=(1,0),\quad h_2=(0,1),\quad h_3=(1,1),\quad h_4=(1,1+x).
\]
Then $X(h)=0$. At sites one through four contract respectively
the copy pairs $12,12,13,14$ by $\epsilon$ and symmetrize the
remaining pair at each site. Evaluate the latter on $h_i,h_i$.
The contractions with copies three and four substitute in the
first copy, up to the indicated scalar factors, $h_3,h_4$.
Indeed
\[
 X(h_1,h_2,z,h_4)=-(1+x)\epsilon(h_3,z),\qquad
 X(h_1,h_2,h_3,z)=\epsilon(h_4,z),
\]
and $\epsilon\epsilon^{\mathsf t}=1$. The remaining two-index
matrix in copies one and two is
\[
 X(\cdot,\cdot,h_3,h_4)
 =x\begin{pmatrix}1+x&0\\-2-x&1\end{pmatrix}.
\]
The two remaining alternating pairings give twice its determinant.
The total is $-2x^2(1+x)^2\ne0$, whereas every $YX$ vanishes
there. This completes the spanning assertion.
\end{proof}

\subsection{Assembly of all singlet outputs}
For even $m$ the two-spin calculation at each site suffices.
For odd $m$ there is a second possibility for a pairing diagram,
which explains the three-spin calculation at a designated site.

\begin{proof}[Construction in Theorem~\ref{sp12:universality}]
By the symplectic first fundamental theorem \cite{LZB8}, pairings
of all $4m$ spins by alternating tensors span $W_m^D$. Contract
the positions at each site to one vertex in the incidence diagram.
This gives an $m$-regular multigraph on four vertices, counting
loops twice. We keep the original positions to undo this grouping
within each site.

For $m=2j$ the graph splits into $j$ spanning two-regular layers
by Petersen's factorization \cite{sp12:Pet}. Here is the argument
including loops. Orient each nontrivial connected component along
an Euler tour, obtained by following unused edges until returning
to the starting vertex and splicing in further closed trails there
or at another visited vertex until the component is exhausted.
Even degrees preclude stopping elsewhere. Each vertex now has
$j$ incoming and $j$ outgoing edges. Replace it by a left copy for
outgoing edges and a right copy for incoming edges, turning each
loop into an edge between those copies. The resulting bipartite
multigraph has degree $j$. If $j>0$, any set of left vertices
has at least that many neighbors by counting incident edges,
so Hall's theorem \cite{HallMatching} gives a perfect matching.
Remove it and iterate. Each matching provides one layer.
Use Lemma~\ref{sp12:four} on four inputs per layer.

For odd $m$ each vertex has at least one incident non-loop edge.
If two non-loop edges are disjoint, remove them as a perfect matching
and use three inputs by Lemma~\ref{sp12:three}. The remainder is
even regular. Otherwise the non-loop edges form a star with all
three leaves present. Indeed, two distinct edges sharing a vertex
must exist since there are no isolated vertices after dropping
loops. An edge avoiding their common vertex would have to complete
a triangle, and any edge from the fourth vertex would then miss a
triangle edge. In the star remove one edge to each leaf. Each leaf
has at least one loop before removal, since $m$ non-loop edges to
one leaf would leave no degree at the center for the other leaves.
Remove one loop per leaf as well. This removes degree three at every
vertex, and $m\ge3$. The three star edges are attainable from three
inputs by Lemma~\ref{sp12:three}, and the three local singlet loops
can be appended freely. The remainder is again even regular.
The respective costs are $3+2(m-1)$ and $3+2(m-3)$. In the latter
case we need four more inputs to reach the specified length.
Lemma~\ref{sp12:four} permits conversion of those inputs to four local
loops, followed by invariant evaluation to one.

For each pairing the outputs are put in their original positions
by site permutations of the copies, correcting signs if an
alternating tensor was reversed. Taking a linear combination of
the resulting intertwiners gives any prescribed invariant vector.
Conversely every intertwiner sends a $D$-fixed vector to a
$D$-fixed vector.

For the catalytic construction let $P=X^{\otimes 2m}$ with $X$
normalized, and let $Q$ be the desired unit vector on $W_m$.
The even case supplies an intertwiner sending $P\otimes P$
to $Q\otimes Q$ exactly as vectors. Use the direct-sum catalyst
$(P\oplus Q)/\sqrt2$ on $W_{2m}\oplus W_m$. On the first input
summand use this intertwiner into the second output summand.
On the second input summand interchange the two factors into
the first output summand. The result on the specified vector is
$Q\otimes(P\oplus Q)/\sqrt2$. A common rescaling makes this a
contractive filter. This is the two-copy direct-sum construction
of Duan, Feng, Li and Ying \cite[Theorem~1, (7)]{sp12:DFLY}
adapted from bipartite majorization to intertwiners of distinct
representations. The catalyst is returned on the successful branch
only. The deterministic result of van Luijk, Werner and Wilming
\cite[Theorem~1]{sp12:van} on the necessity of correlations with
the system or its environment concerns a different requirement.
\end{proof}

\subsection{The sharp lower bound and the odd-copy obstruction}
Write $d_h$ for the pole order in Section~\ref{sp11:section} with
the four preparatory matrices now chosen in $\mathrm{SU}(2)$.
Only the projective classes of their first rows matter for
testing the highest coefficient. At equality of the leading
orders the discarded system has to satisfy an additional condition.

\begin{lem}\label{sp12:rigid}
Suppose the four first rows represent distinct lines.
If $z\ne0$ is $D$-fixed in a finite-dimensional unitary
representation of $G$ and $d_h(z)=0$, then $z$ is $G$-fixed.
\end{lem}
\begin{proof}
Set $H_i=h_i^*\operatorname{diag}(1,-1)h_i$ and $H=(H_i)_i$.
Unitarity gives the same norm for the frame as for
$\exp(\log(1/t)H)$. Write $A$ for the represented Hermitian
generator. The largest eigenvalue occurring in $z$ is zero.
The expectation of $A$ vanishes by averaging over $D$ as in
Lemma~\ref{sp11:invariant}. Thus $Az=0$.

In the Lie algebra of the stabilizer of $z$ we have both the
diagonal algebra and the tuple $(iH_i)_i$. Identify
$\mathfrak{su}_2$ with $\R^3$ so its bracket is a nonzero scalar
multiple of the cross product. The four vectors $v_i$ corresponding
to $iH_i$ are distinct, as their positive eigenlines before
multiplication by $i$ are distinct. By simultaneous rotations
and linear combinations the algebra contains $(Lv_i)_i$ for
every real linear map $L$. Indeed rotations span the matrix
algebra, since half the sum of the identity and a half-turn is
a rank-one orthogonal projection and multiplying this sum on the
left by rotations produces every unit-vector outer product.
Choose a linear functional taking distinct values $t_i$ on the
four vectors, avoiding finitely many proper hyperplanes. Using
rank-one $L$ gives all tuples $(t_i w)_i$ for $w\in\R^3$.
Bracketing with these tuples successively gives $(t_i^k w)_i$
for $k=2,3$, since cross products span $\R^3$. The diagonal
supplies $k=0$. Vandermonde inversion isolates each coordinate,
so the stabilizer has full Lie algebra. Connectedness of $G$
proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sp12:rates} and optimality in
Theorem~\ref{sp12:universality}]
For all choices of unitary frames a conversion, even with an
exact finite catalyst, implies
\[
 m\,d_h(Y)\le n\,d_h(X).
\]
Indeed repeat the successful outcome $r$ times as in
Theorem~\ref{sp11:rate}. The fixed purification contributes
$d_h(z)$ once and the discarded $D$-invariant vector has
nonnegative order by Lemma~\ref{sp11:invariant}. Divide by $r$
and pass to the limit. For identical rays choose first rows with
nonzero top coefficient, giving $n\ge m$. Discarding extra copies
suffices. For a pairing source use identical frames within each
pair and two distinct first lines between pairs. Its order is zero
by the determinant law. Any other ray has order four since the
other matching evaluates to a product of nonzero brackets.

For a non-pairing source choose first rows proportional to the
four $h_i$ covectors used in Lemma~\ref{sp12:four}, normalizing
and completing them to unitary matrices of determinant one.
They are distinct because $x\ne0,-1$. Their evaluation on $X$
vanishes, and on any different ray is nonzero since $B$ evaluates
nontrivially. This gives $2m\le n$. If equality holds without a
catalyst, the dilation in Section~\ref{sp11:section} gives a
nonzero $D$-fixed discarded vector of order zero. It is $G$-fixed
by Lemma~\ref{sp12:rigid}. The central element $-1$ at just the
first site then acts on the input and output by $(-1)^n$ and
$(-1)^m$. These signs must agree. As $n=2m$, odd $m$ is excluded.
The preceding constructions supply all remaining cases, discarding
surplus inputs before the conversion. Choosing any distinct output
ray and its $m$th power proves optimality for universal preparation.

Finally suppose $X,Y$ are different rays. Reindex so that $Y$
is proportional to $U+yB$ with $y$ finite. This is possible
because some complementary coefficient is nonzero. Use first
rows $(1,0),(0,1),(1,1),(1,s)$ in determinant-one frames as
in Section~\ref{sp11:section}, now over $\C$. The evaluation of
$Y$ is a nonzero constant times $s-1-y$ and that of $X$ is nonzero
at $s=1+y$. Choose a binary word with nonzero coefficient in both
vectors. Such a word exists since each vector occupies at least
two of the three complementary pairs. Multiply the frames on
the left by fixed special unitary matrices taking $0000$ to this
word. The characteristic functions of the resulting complexified
tuple, multiplied by $t^4$, are affine in $s$. Their constant
terms in $t$ are the evaluations just computed times the conjugate
word coefficients. The remaining terms are divisible by $t^2$.
For small positive $t$ the target function thus vanishes at a point
where the source function is nonzero. A deterministic conversion
would give the identity of holomorphic functions
$\chi_X^{nr}\chi_z=\chi_Y^{mr}\chi_{y_r}$ for all $r$ as in
\eqref{sp11:char}. The order of the left side at this point is
fixed and finite while that of the right is at least $mr$.
This proves the deterministic assertion.
\end{proof}

This span calculation gives a preparation result when the output must remain in the protected space.

\begin{cor}[Preparation in a protected subspace]\label{sp12:code}
For each $m$, the entire common-rotation singlet subspace of
$4m$ spins, of dimension $\binom{4m}{2m}/(2m+1)$, is reachable
from $N(m)$ copies of any one non-pairing singlet by target-dependent
joint covariant filters. All density operators supported there
are also reachable in this sense.
\end{cor}
\begin{proof}
Every spin irreducible in this even tensor power has even highest
weight. Subtracting the multiplicity of weight two from that of
weight zero leaves exactly the trivial multiplicity
$\binom{4m}{2m}-\binom{4m}{2m-1}$. For a spectral decomposition of a
target density operator take the corresponding vector intertwiners
and multiply them by square roots of the probabilities. Rescale
all by a common positive constant so their squared operators sum
to at most the identity. Use these maps as Kraus operators and
condition on success.
\end{proof}

Collective-noise protection by singlet subspaces is classical
\cite{sp12:ZR}. The assertion concerns state preparation with respect
to independent site rotations. It does not give one encoder acting
on an arbitrary unknown quantum input. The matching argument and
the single-copy criterion are prior tools. The finite thresholds,
their parity distinction and the explicit spanning filters are
the conclusions of this calculation. We have not identified a
prior statement of these thresholds in the cited works.

\subsection{The optimal single-output protocol is local}
Joint filters were used to add different pairing diagrams coherently.
For one output copy the space of singlets has dimension two, which
allows that linear combination to be taken at a single site.

\begin{cor}\label{sp12:local}
For a non-pairing $X$ and any $Y\in W_1^D$ nonzero, three copies of
$X$ suffice to produce $Y$ with positive probability by a product
of local intertwining filters. Three are necessary for distinct rays
in the absence of a catalyst. Consequently the exact postselected
rate for unassisted product filters between such distinct rays is
between $1/3$ and $1/2$.
\end{cor}
\begin{proof}
Write $F(T_1,T_2,T_3,T_4)=(\bigotimes_i T_i)X^{\otimes3}$,
each $T_i$ varying in the span of $A,A'$ in
Lemma~\ref{sp12:three}. This multilinear map takes values in
$W_1^D$ and attains two independent vectors by the determinant
calculation in that lemma. Choose tuples $T,T'$ with independent
images such that replacing the first $j$ entries of $T$ by those
of $T'$ gives a nonzero image for every $j$. Such choices exist.
Independence cuts out a nonempty Zariski open set, and each
intermediate nonvanishing condition does too, as seen by taking
equal tuples with nonzero image. Their intersection in the affine
parameter space is nonempty by irreducibility. Some two consecutive
images must now be independent. Fix all entries common to them.
The map in the remaining entry is linear and onto the plane, so
we can realize $Y$ exactly as a vector. Rescale each local map by
a positive scalar to make it a contraction. The lower bound on
inputs and upper bound on rate follow from Theorem~\ref{sp12:rates}.
Tensoring the three-input protocol proves the lower bound on rate.
\end{proof}

\subsection{A closed expression when output error may vanish}
The sharp postselected threshold does not predict conversion with
a small error. Here is the full four-spin specialization of the
approximate rate formula of Yamaguchi, Mitsuhashi, Shitara and Tajima
\cite[Theorem~1]{sp11:YMST}. It needs neither the spanning calculation
nor the assumption of a non-pairing source.

For a singlet ray $X$ let
\[
 p(X)=\frac{(|u|^2,|v|^2,|w|^2)}{|u|^2+|v|^2+|w|^2},
\]
using its three complementary coefficients in the fixed order
$0011,0101,0110$. These sum to zero before taking absolute squares.
Thus at most one probability vanishes. This happens precisely at a
pairing ray, and the index of the zero specifies which one.

\begin{cor}[Approximation by joint channels]\label{sp12:approx}
For trace-preserving $G$-covariant channels without assistance, the
asymptotic conversion rate with vanishing trace-distance error is
\[
 R_{\rm app}(X,Y)=\min_{j:\,p_j(Y)>0}\frac{p_j(X)}{p_j(Y)}.
\]
In particular every non-real singlet ray and its conjugate have
rates $0,1/2,1$ for deterministic exact, postselected exact and
deterministic approximate conversions, respectively.
\end{cor}
\begin{proof}
Choose the same three Pauli generators at each site. The local
means vanish by $D$-invariance, and the two-generator expectation
between any pair of sites, including identical sites, is a scalar
multiple of the identity in the rotational indices by the same
invariance. Thus the quantum geometric tensor consists of three
copies of the matrix calculated with
$\operatorname{diag}(1,-1)$ on the four sites. Write
\[
 v_1=(1,1,-1,-1)^t,\quad v_2=(1,-1,1,-1)^t,\quad
 v_3=(1,-1,-1,1)^t.
\]
The six binary words give eigenvalue vectors $\pm v_j$ with
probabilities $p_j(X)/2$. The matrix is therefore
$\sum_j p_j(X)v_jv_j^t$. Its three displayed eigenvalues in the
orthogonal directions $v_j$ are $4p_j(X)$. The remaining direction
is the common rotation.

For a non-pairing source this calculation shows that the Lie
algebra of its projective stabilizer is exactly the diagonal
one. Indeed a Hermitian generator acts by a scalar on the vector
if and only if its variance vanishes. The full stabilizer therefore
normalizes this diagonal algebra. A tuple normalizing it must have
the same adjoint action at all four sites, so its factors coincide
up to central signs. Every such tuple preserves every singlet ray.
The required source-to-target stabilizer inclusion thus holds.
The positive semidefinite comparison of the two geometric tensors
in \cite[Theorem~1]{sp11:YMST} gives precisely the displayed minimum.

If the source is a pairing and the target differs, the missing
source direction is present in the target. The rate is zero whether
the stabilizer test already fails or the geometric tensors are
compared. On an identical pairing ray the stabilizers coincide
and the nonzero geometric tensor gives one. Finally a non-real ray
is not a pairing and differs from its conjugate, which leaves
$p$ unchanged. Apply Theorem~\ref{sp12:rates} for the exact rates.
\end{proof}

\section{Integral conversion with ideal classes and archimedean metrics}
\label{la12:section}
The orthogonal bases in Section~\ref{hn11:section} allow any
eligible pair of words to be matched by a partial permutation.
Over a number field a single matrix entry must lie in a fractional
ideal. In particular a map between lines of equal degree is rigid.
A test that keeps only numerical degrees may lose an exponential
factor even when every single local isometry problem has a solution.
We give two settings in which one can compute the exponential cost.
The first uses an equality of norms across embeddings on each
whole column. The second allows the norms to vary independently
but requires equal degrees at one site.

\subsection{Primitive columns}
Fix a number field $K$, let $d=[K:\Q]$, and index the infinite
places by $v$, with weights $d_v=1,2$ in the real and complex cases.
Use ordinary absolute values at infinity. A Hermitian line $L$ is
given in a generic coordinate by a fractional ideal $I$ of
$\mathcal O_K$ and lengths $h_v>0$ of the coordinate vector.
Write
\[
 a(L)=-d^{-1}\left(\log N(I)+\sum_{v\mid\infty}d_v\log h_v\right).
\]
Here $N$ is the multiplicative ideal norm. Tensor products multiply
the ideals and lengths, and the product formula makes $a$
independent of the coordinate. We use the group of isometry classes
$\widehat{\operatorname{Pic}}(\mathcal O_K)$ with this normalized
degree. Its usual description by ideals and logarithms, including
Dirichlet's unit lattice and the finite ideal class group, is
recalled in Schoof \cite[\S2, Proposition~2.2]{la12:Schoof}.

A nonzero integral contraction $L\to L'$ is multiplication by $c$
with $cI\subseteq I'$ and $|c|_v h'_v\le h_v$ at infinity. Hence
\begin{equation}\label{la12:line}
 d(a(L')-a(L))=\log[I':cI]+
     \sum_{v\mid\infty}d_v\log\frac{h_v}{|c|_v h'_v}\ge0.
\end{equation}
Equality makes $c$ an isometry onto $L'$. This calculation will
be used entry by entry in orthogonal sums.

Take $k\ge2$ sites. The source has letters $j\in X$, each
specifying $k$ Hermitian lines $L_{ij}$ and a generator of
$\bigotimes_i L_{ij}$ as an integral module. The underlying
site module is $\bigoplus_j L_{ij}$, orthogonal at infinity, and
the state is the sum of the generators included in the indicated
summands. Use $M_{il}$, $l\in Y$, for the target. Both alphabets
are finite and nonempty. Choose generic coordinates separately
so that each generator has coefficient one. Thus the product of
the ideals in each column is $\mathcal O_K$. The state is called
primitive here precisely because each indicated generator spans
its integral product line. Set
\[
 A_{ij}=a(L_{ij}),\qquad B_{il}=a(M_{il}).
\]
Use integral site maps with operator norm at most one at every
infinite place, and the cost $m_n$ and feasible lengths $S$ of
\eqref{hn11:task}. The letters in powers are words with product
lines and product generators. Two words with the same count vector
are isometrically identified by permuting factors.

We treat either of the following assumptions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{la12:balanced}
For each letter, the norm of its chosen generator, the product
of its $k$ lengths, is independent of $v$. Different letters may
have different products.
\item\label{la12:pinned}
At some site all source and target lines have a common degree.
There is no restriction on the norms of the generators.
\end{enumerate}
The first assumption is automatic for $\Q$ and imaginary quadratic
fields. A neutral site carrying a copy of the word label gives
the second assumption.

\subsection{Two families of feasible sets}
For each nonempty $J\subseteq Y$ we construct a compact convex set
$E_J\subseteq\Delta(X)\times\Delta(J)$, possibly empty. Here
$\Delta$ denotes probability vectors. A pair $(p,q)$ at length $n$
with integral counts $np,nq$ is called realizable on lines if
one source word of those counts can be sent to one target word by
$k$ integral contractions taking the generator to the generator.
This then works for any choices of the two words.

Under \ref{la12:balanced}, begin with $Ap\le Bq$, restricting
$B$ to $J$. If the set is empty, stop. Whenever the inequality at
a site $i$ is an equality throughout the current set, also impose
\begin{equation}\label{la12:Pic}
 \sum_j p_j[L_{ij}]=\sum_{l\in J}q_l[M_{il}]
       \quad\text{in }G_i\otimes_\Z\R ,
\end{equation}
where $G_i$ is the subgroup generated by the finitely many displayed
isometry classes. Use the abstract finitely generated group, even
when its image in the degree-zero torus is dense. Mark that site as
treated. Continue until each untreated site is strict somewhere,
or no pair remains. Use the final set as $E_J$. There are at most
$k$ rounds adding conditions. These new equations are rational in
coordinates of the free parts of the groups. Exact relations in
those groups are part of the data required to use the formula.

\begin{lem}[Column norms independent of the embedding]\label{la12:balancedlemma}
Under \ref{la12:balanced}, $E_J$ is the closure of the pairs
realizable on lines. Moreover, any nonzero contribution from a
source word to one target diagonal entry of a conversion forces
the pair of their empirical distributions to lie in $E_J$.
\end{lem}
\begin{proof}
In any such contribution each site entry is a nonzero integral
contraction, by restriction to an orthogonal summand and projection
to another one. Formula~\eqref{la12:line} gives the initial
inequalities, and whenever a site has equality the two product
lines are isometric. Their classes agree even before tensoring
the group with $\R$. Induction proves necessity, including for
one-word maps.

Conversely, if $E_J$ is nonempty there is a point strict at every
untreated site, by averaging one witness per site. Take any point
if every site has been treated. Mix with this point in arbitrarily
small positive proportion. Within the simplices subject to
\eqref{la12:Pic} the rational pairs are dense, by rationality of
the vertices. The treated numerical equalities follow from
\eqref{la12:Pic} by applying degree. Thus rational pairs strict
on the remaining sites are dense in $E_J$.

Fix such a pair. Clear denominators and then multiply the length
by a common multiple of the torsion exponents of the $G_i$ and
of the exponent of the ideal class group. For the resulting
words write $I_i,I'_i$ for their two ideals at site $i$. Select
a scalar $c_i$ taking $I_i$ onto $I'_i$, possible by the class
group condition. At treated sites choose isometries, possible
by the torsion condition. The product of the scalars is a unit
since $\prod_i I_i=\prod_i I'_i=\mathcal O_K$. If every site is
treated, the total degrees agree. The generator norms are thus
equal at every embedding by \ref{la12:balanced}. The unit has
modulus one everywhere, so dividing a single isometry by it
proves realizability.

Otherwise divide an untreated scalar by the product to make
$\prod_i c_i=1$. For each untreated $i$ put
\[
 z_{iv}=\log(|c_i|_v h'_{iv}/h_{iv}),\qquad
 \gamma_i=n((Bq)_i-(Ap)_i)>0
\]
using word lengths $h_{iv},h'_{iv}$ and the cleared word length $n$.
The weighted mean of $z_{iv}$ over $v$ is $-\gamma_i$ by the
identity in \eqref{la12:line}, valid without the upper norm
condition. At each $v$ the sum of $z_{iv}$ over untreated sites
is $-\sum_i\gamma_i$ by the generator norm hypothesis and the
product of the scalars. Hence $z_i+\gamma_i\one$ belong to the
weighted mean-zero hyperplane and sum to zero.

Repeat these words and scalars $t$ times. At every untreated site
except the last, multiply $c_i^t$ by a unit whose vector of
logarithms differs from $-t(z_i+\gamma_i\one)$ by at most a
constant $C_K$ in supremum norm. Such a constant exists by a
bounded fundamental parallelepiped for Dirichlet's lattice.
Use the inverse product of those units at the last site. The
error there is at most $(k-1)C_K$, since the desired vectors
sum to zero. All new logarithmic ratios are at most
$-t\gamma_i+(k-1)C_K$, hence nonpositive for large $t$.
The scalars still have product one. This proves the density
claim without requiring that the numerical degrees be rational.
\end{proof}

Under \ref{la12:pinned} the following construction works even
when generator norms vary across embeddings. Write $I_i(u)$
and $I'_i(v)$ for the product ideals at site $i$ with count
vectors $u\in\Z^X$, $v\in\Z^J$, allowing negative powers. Use
$h_{i\sigma}(u)$ and $h'_{i\sigma}(v)$ for the corresponding
products of lengths at an infinite place $\sigma$. Let $G$ be
the abelian group of tuples
\[
 (u,v,c_1,\ldots,c_k),\quad
 \sum_j u_j=\sum_l v_l,\quad
 c_i I_i(u)=I'_i(v),\quad
 c_i\in K^\times,\quad\prod_i c_i=1 .
\]
The count image is a subgroup of a finite-rank free abelian
group and the kernel is a product of $k-1$ unit groups. Thus
$G$ is finitely generated. On $G\otimes_\Z\R$ impose the
linear inequalities
\begin{equation}\label{la12:cone}
 u,v\ge0,\qquad
 \log|c_i|_\sigma+\log h'_{i\sigma}(v)-\log h_{i\sigma}(u)\le0
      \quad(i,\sigma),
\end{equation}
where the logarithms denote linear extensions of homomorphisms.
For the resulting cone $C$ let
\[
 W=\operatorname{span}_\R(C\cap(G\otimes_\Z\Q)).
\]
Intersect $C\cap W$ with $\sum u_j=1$ and project to $(u,v)$
to define $E_J$. This is a compact polytope since linear images
of polyhedra are polyhedra and both coordinates lie in simplices.
The rational span step matters for irrational data. Equivalently,
start in the whole rational vector space and restrict to the
real span of rational vectors satisfying every inequality which
is identically tight on the current cone as an equality. Repeat
when the space decreases. This retains all rational feasible
vectors. At stabilization all universally tight forms vanish on
the retained space. The remaining inequalities admit a common
strict witness by averaging, so the cone spans that space and
rational points are dense in it by perturbation toward the witness.
This description uses exact rational relations among real numbers
and does not assert their algorithmic availability from approximations.

\begin{lem}[A site of constant degree]\label{la12:pinnedlemma}
Under \ref{la12:pinned}, $E_J$ is the closure of the pairs
realizable on lines. At any length a conversion exists with $m$
copies precisely when the target words can be matched injectively
to source words in those copies by realizable line maps.
\end{lem}
\begin{proof}
Realizability requires $\prod_i c_i=1$ in the chosen coordinates.
The inclusions $c_iI_i(u)\subseteq I'_i(v)$ must all be equalities
since their ideal indices multiply to one. Consequently realizable
pairs are exactly the projections of normalized integral solutions
of \eqref{la12:cone}. The rational feasible points are dense in
$C\cap W$, by the preceding argument or by summing a rational
feasible basis to obtain a relative interior point. Normalize
points of positive length and clear denominators, using a lift
to $G$ for lattice coordinates modulo torsion. This proves the
closure assertion.

At the constant-degree site each nonzero matrix entry is a line
isometry by \eqref{la12:line}. A contraction in orthonormal bases
has all row and column Euclidean norms at most one. Thus at most
one such entry occurs in each row and column. Every diagonal output
therefore comes from exactly one source and different outputs use
different sources. The scalar products must be one. Conversely
a matching gives contractions at all sites by orthogonality, using
zero on unmatched words. Existence of a matching can also be tested
by Hall's theorem \cite{HallMatching}.
\end{proof}

\subsection{Exact exponential cost at feasible lengths}
A comparison of empirical distributions on the full alphabet
could use a rare letter to make a degree inequality strict. If
that letter is absent altogether, an isometry constraint can
survive at all lengths. This is the reason for using every
target subalphabet.

\begin{thm}[Cost of primitive Hermitian diagonals]\label{la12:main}
Assume either \ref{la12:balanced} or \ref{la12:pinned}, using
the corresponding $E_J$. If $S$ is nonempty it eventually
consists of the multiples of $\gcd S$. Every $q\in\Delta(J)$
then occurs in $E_J$. With $s$ the natural entropy, put
\[
 h_J(q)=\max_{(p,q)\in E_J}s(p).
\]
The exact exponential cost along the feasible lengths is
\begin{equation}\label{la12:rate}
 \lim_{\substack{n\to\infty\\ n\in S}}\frac{\log m_n}{n}
 =\max\left\{0,\ \max_{\varnothing\ne J\subseteq Y}
          \sup_{q\in\Delta(J)}(s(q)-h_J(q))\right\}.
\end{equation}
\end{thm}
\begin{proof}
Conversions tensor together, so $S$ is additive and $m_{n+l}\le
m_nm_l$ on $S$. Fix $a\in S$. The occupied residues modulo $a$
form a subgroup by addition, consisting of the multiples of
$\gcd S$ modulo $a$. Choose one feasible length in each such
residue. Adding copies of $a$ gives eventual coverage and shows
$m_l\le C^l$ on $S$ for some finite $C\ge1$, by taking the
maximum per-copy factor on those representatives and $a$.

Fix $J$ and $q\in\Delta(J)$. Approximate $q$ along $n\in S$
by target types $q_n$ supported in $J$, using integer rounding
with the sum fixed. Project the target at each site to all words
of type $q_n$. Its rank across the first cut is the number of
such words. In case \ref{la12:balanced}, a source word contributing
to any entry of this projection must have type $p$ with
$(p,q_n)\in E_J$. Indeed every projected target word has the
same product line at each given site, even if different words are
used at different sites. The entry argument of
Lemma~\ref{la12:balancedlemma} therefore applies unchanged.
In case \ref{la12:pinned} use the matching of
Lemma~\ref{la12:pinnedlemma} on the diagonal outputs.
In both cases the fiber over $q_n$ is nonempty, and compactness
gives a nonempty fiber over $q$. The number of source words per
copy with eligible type is bounded above by
$(n+1)^{|X|}\exp(nh_J(q_n))$. Each contributes at most one to
the rank, or to the matching count. The target has at least
$(n+1)^{-|Y|}\exp(ns(q_n))$ such words by the multinomial
bounds in Theorem~\ref{hn11:rate}. Since $h_J$ is upper
semicontinuous by compactness and continuity of entropy, taking
lower limits proves the lower bound in \eqref{la12:rate}.

For the converse let $m_{n,q}$ be the minimum to obtain just
the type-$q$ target projection at the $k$ sites. Projecting and
folding direct sums give
\[
 \max_q m_{n,q}\le m_n\le (n+1)^{|Y|}\max_q m_{n,q}.
\]
Work on a subsequence realizing the upper limit, and choose a
maximizing type $q_n$ there. Pass to a further subsequence with
$q_n\to q$ and let $J=\supp q$. Choose $p$ attaining $h_J(q)$.
For fixed $0<\epsilon<1/4$ take a realizable pair $(p',q')$
over $J$ with $s(p')\ge h_J(q)-\epsilon$ and
$(1-\epsilon)q'_l\le q_l$ for every $l\in J$. This is possible
by the closure lemmas and strict positivity on $J$. Let $b$ be
a realizing length. Take $N$ to be the largest multiple of
$b\,\gcd S$ at most $(1-2\epsilon)n$. For large $n$,
$Nq'\le nq_n$ coordinatewise, putting zero outside $J$, and
$l=n-N$ belongs to $S$ by eventual coverage. In particular
$N/n\to1-2\epsilon$.

Every source word of type $p'$ at length $N$ can supply the same
chosen word of type $q'$ there by repetition and permutation.
There are at least $M=(N+1)^{-|X|}\exp(Ns(p'))$ such sources.
A target word of type $q_n$ can be written, up to permutation,
as that chosen word and a length-$l$ word of counts $nq_n-Nq'$.
Use the length-$l$ protocol followed by the projections onto this
one remaining word. One copy of the first $N$ factors together
with $m_l$ copies of the last $l$ can thus serve at least $M$
distinct target words if that many are required. Indeed use a
different first source word for each, with all maps defined
on the corresponding orthogonal summands at every site. Permute
the target indices as prescribed separately for each output.
The target words are also distinct at every site, hence images
are orthogonal, and the resulting direct sums remain contractions.
Tensoring distributes isometrically over the orthogonal summands.
Unused inputs are sent to zero. Consequently
\[
 m_{n,q_n}\le C^l\left\lceil\exp(ns(q_n))/M\right\rceil.
\]
Taking logarithms per copy gives an upper limit at most
$2\epsilon\log C+\max\{0,s(q)-(1-2\epsilon)(h_J(q)-\epsilon)\}$.
Let $\epsilon\downarrow0$ to finish.
\end{proof}

The condition on $S$ cannot be suppressed. For instance, on
the line data of Example~\ref{hn11:parity} replace its target by
one letter $(0,2)$ and one $(1,1)$. Each pure target is accessible
in length two, but a word with exactly one copy of the second
letter requires a source of odd first degree, impossible at every
length. The order test in Section~\ref{hn11:section} proves the
claim. Here and in that example integer coordinates are in units
of $\log 2$.

The entropy comparison belongs to the theory of convolution
orders of Aubrun and Nechita \cite{hn11:AN} and Fritz
\cite[Theorem~7.1]{hn11:Fritz}. Its arithmetic ingredient is the
choice of the exact relation on a face before taking limits.
We use the arithmetic of individual Hermitian lines, without
assuming the general tensor semistability theorem in
\cite{hn11:CY}. For the numerical part of the argument the
characters of Section~\mbox{3~\cite{companion3}} already suffice in the
integral split case. An argument that first replaces the entire
degree-zero class group by its continuous real characters would
discard the next examples.

\subsection{Geometric diagonals and their local restrictions}
Let $Z$ be a proper geometrically integral variety over a field
$F$. At each site take a direct sum of line bundles and for
each letter fix a trivialization of the product of its lines.
Our state is the sum of these copies of $1$. Maps are now
morphisms of vector bundles on $Z$. Write $g_j$ for the tuple
of classes of the lines of letter $j$ in $\operatorname{Pic}(Z)^k$.
A word has class equal to the sum of its tuples. Use $A_n(g)$
and $B_n(g)$ for the counts of source and target words of class $g$.

\begin{prop}[A global test on a proper variety]\label{la12:curve}
At every length, with a positive numerator over zero interpreted
as infinity,
\[
 m_n=\max_{g:B_n(g)>0}\left\lceil B_n(g)/A_n(g)\right\rceil .
\]
The same formula holds with Arakelov isometry classes under
\ref{la12:balanced} when every input and output product generator
has norm one at every embedding.
\end{prop}
\begin{proof}
Project the target to the words of any fixed class $g$ at
each site. Any source word with a nonzero contribution has a
nonzero line map at every site. Their tensor product is a
nonzero function by integrality of $Z$ and the two
trivializations. It is an invertible constant by properness and
geometric integrality. Every factor is therefore an isomorphism,
as seen by multiplying their local defining functions in a local
ring. Thus only source words of class $g$ occur, and rank over
the generic point gives $B_n(g)\le m_n A_n(g)$. In the
arithmetic setting, the sum of the degree inequalities is
an equality, so \eqref{la12:line} gives the same necessity.
Conversely, match words within each class and choose isomorphisms.
Their product sends one generator to a nonzero multiple of the
other. Divide one factor by the multiple, which in the arithmetic
case is a unit of modulus one everywhere. The maps extended by
zero on unused words have the required properties.
\end{proof}

Here the labels occur in an abelian group, so one can also apply
Theorem~\ref{zo11:neutral} to the corresponding abstract graded
diagonals. The finite formula agrees exactly, by the same rank
and matching tests for degree-preserving maps. The resulting
asymptotic comparison on eventually feasible lengths is distinct
from subrepresentation containment for $\mathrm{SU}(n)$ as in
Fritz \cite{FritzSU}. We keep the multiplicity cost and use
the classes as discrete degrees.

\begin{ex}[An ideal class obstructing odd powers]\label{la12:ideal}
Take $K=\Q(\sqrt{-5})$, $I=(2,1+\sqrt{-5})$ in
$\mathcal O_K=\Z[\sqrt{-5}]$. Its quotient has size two by
reduction modulo two with $\sqrt{-5}\mapsto1$. The ideal
$I^2$ lies in $(2)$ by its generators and has the same norm
four, hence equals $(2)$. A generator for $I$ would give
$x^2+5y^2=2$ in integers, which has no solution. Give $I$ the
coordinate length $2^{-1/2}$ at the complex place. The resulting
line $L$ has degree zero and multiplication by $1/2$ identifies
$L^2$ isometrically with the unit. From the unit pair to the
single column $(L,L^{-1})$ the cost is one at even lengths and
infinite at odd lengths. At every place separately there is
an isometry at length one, by local principality at finite
places and inverse rescaling at infinity.
\end{ex}

The loss can grow even when all sites carry identical local data.

\begin{thm}[An arbitrary loss with identical sites]\label{la12:hex}
Suppose there is a line $L$ of infinite order, on $Z$ or in
the degree-zero Arakelov group. For every integer $N\ge2$
there are two three-site states on identical site objects,
isomorphic locally, whose minimum global multiplicity is exactly
$N^n$ in both directions for every $n\ge1$.
\end{thm}
\begin{proof}
Use the triples of lines $(L^i,L^j,L^{-i-j})$ with canonical
trivialization, indexed by the disjoint sets
\[
 P=\{(0,1),(1,2),(2,0)\},\qquad
 Q=\{(1,0),(2,1),(0,2)\}.
\]
Use multiplicities $1,N$ on $P,Q$ respectively for the source,
and $N,1$ for the target. On each set the first and second
coordinates separately take the values $0,1,2$, and the sums
take $1,2,3$. Thus the site objects are isomorphic and can be
identified. Local trivializations of $L$, isometric ones in the
arithmetic case, identify the states with ordinary diagonals of
the same size. Globally the cost is at most $N$ per copy by
matching. The linear functional $-2i-j$ has unique maximum at $(0,1)$.
Its values on $P$ are $-1,-4,-4$ and on $Q$ are $-2,-5,-2$.
Consequently only repetitions of $(0,1)$ can give its $n$-fold
class, using the infinite order of $L$. Their multiplicities
are one and $N^n$. Apply Proposition~\ref{la12:curve}.
Swapping coordinates gives the reverse direction.
\end{proof}

The obstruction persists on tensoring both states with any
fixed nonempty diagonal of the same class of objects. Indeed
evaluate the finite multiplicity inequalities using the positive
weights $\exp(t\ell(g))$. Here $\ell$ extends the displayed
linear functional from the subgroup generated by the three-site
labels to the finitely generated group including the auxiliary
labels, by extending a basis after tensoring with $\R$.
The identical positive factor cancels. Letting $t\to+\infty$
gives the same lower bound by the unique largest exponent.
The argument works even if a different finite diagonal is chosen
at each length.

For an arithmetic instance take a number field with at least
two infinite places. The torus in \cite[Proposition~2.2]{la12:Schoof}
has positive dimension and countably many torsion points, so
degree-zero lines of infinite order exist. Geometrically one
can already take $\mathcal O(1)$ on projective space of positive
dimension. For a complex smooth projective curve of positive
genus one can keep all degrees zero by using a nontorsion
point of its Jacobian. Its complex torus is uncountable while
its torsion subgroup is countable, as also follows from the
description of finite torsion in \cite{la12:Stacks}.

\subsection{Cancellation against an arbitrary auxiliary tensor}
The matching argument sees a diagonal auxiliary object one
word at a time. A general auxiliary tensor can mix these words.
We show that its contribution to a logarithmic weight remains
bounded under repeated use. The argument requires the
Harder--Narasimhan filtration only on the individual site bundles.
The geometric input is the slope filtration of Harder and Narasimhan \cite{hi12:HN}. The arithmetic filtration goes back to Stuhler for Euclidean
lattices and Grayson over number fields, as recounted in
\cite[pp.~2--3]{hn11:CY}. We do not require semistability of
tensor products.

Work in either setting of Proposition~\ref{la12:curve}, taking
$Z$ in the geometric setting to be a smooth projective geometrically
integral curve. Let $G$ be the finitely generated subgroup of the
respective Picard group generated by all individual site labels.
The tuples $g_j\in G^k$ have coordinate sum zero. For an additive
$\ell:G^k\to\R$ set
\[
  W_X(\ell)=\sum_{j\in X}\exp(\ell(g_j)),\qquad
  W_Y(\ell)=\sum_{j\in Y}\exp(\ell(g_j)).
\]
A catalyst is any nonzero tensor $R$ over the generic point in
site bundles $H_1,\ldots,H_k$ of finite rank, equipped in the
arithmetic case with Hermitian metrics. Both sides are tensored
with the same $R$, which must be returned exactly. Maps must
still be defined on the whole bundles and in the arithmetic
case be contractions. Let $m_n^{\rm cat}$ be the minimum
multiplicity permitting some catalyst, with value $+\infty$
if none exists.

\begin{thm}[Cancellation of arbitrary finite catalysts]\label{la12:cat}
At every length $n$,
\[
 m_n^{\rm cat}\ \ge\
 \max\left\{1,\sup_{\ell}\left(\frac{W_Y(\ell)}{W_X(\ell)}\right)^n\right\}.
\]
If $\supp B_n\subseteq\supp A_n$ for all sufficiently large $n$,
the limit of $n^{-1}\log m_n^{\rm cat}$ equals the logarithm of the
right hand side at $n=1$. In Theorem~\ref{la12:hex} the exact cost
$N^n$ persists in both directions, even allowing a new catalyst
at each length.
\end{thm}

We first give the slope facts needed for the proof. Use degree
of the determinant, with the normalization of
\eqref{la12:line} in arithmetic. Quotient metrics are induced
by orthogonal projection. Degree is additive in saturated
exact sequences by the determinant isomorphism, which is isometric
by orthogonal splitting at infinity. Slope is degree divided
by positive rank. A bundle is semistable if every nonzero proper
saturated subbundle has slope at most its slope, and stable if
all these inequalities are strict.

\begin{lem}\label{la12:slopes}
Each $H$ has a filtration by saturated subbundles with semistable
quotients of strictly decreasing slopes. Fix any two of its
semistable quotients $U,V$, possibly equal. For line bundles
$L,M$ in $G$, a nonzero allowed map $L\otimes U\to M\otimes V$
requires
\[
 \deg L+\mu(U)\le\deg M+\mu(V).
\]
In case of equality the possible classes $[M]-[L]$ form a finite
set depending only on $U,V$ and $G$.
\end{lem}
\begin{proof}
Here are details of the usual filtration construction.
On a curve a rational trivialization embeds $H$ into
$\mathcal O(D)^{\oplus r}$ for an effective divisor $D$ clearing
poles, where $r=\operatorname{rk}H$. Taking exterior powers and
one nonzero coordinate shows that a subbundle of rank $a$ has
degree at most $a\deg D$. Integrality of degrees gives a maximal
slope. In arithmetic there are only finitely many saturated
subbundles of any given rank $a$ with degree bounded below.
Indeed their determinant lines are saturated in $\bigwedge^a H$
by local splitting over each discrete valuation ring. The generic
line recovers the generic space as the kernel of exterior
multiplication by a spanning multivector, hence recovers the
saturation. Write the line lattice as $I w$ for a generic
multivector $w$, with $I$ chosen from a fixed finite list of
ideal-class representatives. The lower degree bound gives an
upper bound on $\sum_v d_v\log\|w\|_v$ over infinite places.
Subtract the weighted mean from the individual logarithms and
use the cocompact unit lattice in this hyperplane
\cite[\S2]{la12:Schoof}. Multiplying $w$ by a unit thus bounds all
its norms from above by a fixed constant. There are only finitely
many such vectors in the Minkowski lattice of
$I^{-1}\bigwedge^a H$. Taking the slope of $H$ as an initial
lower threshold proves existence of a maximum in this case too.

Choose a maximal-slope subbundle of largest rank. It is
semistable, and every nonzero subbundle of the quotient has
strictly smaller slope by taking its preimage and using degree
additivity. Repetition gives the filtration. Each semistable
piece in turn admits a refinement with stable quotients of the
same slope. Choose a smallest-rank nonzero saturated subbundle
of equal slope, which is stable, and repeat on the quotient,
semistable of the same slope by the preimage argument.
Twisting by a line carries saturated subbundles bijectively
to saturated subbundles and adds its degree to every slope.

For a nonzero map between semistable bundles, the quotient of
the source by its kernel has slope at least the original one.
Its determinant maps nontrivially to that of the saturated
image, by a contraction at infinity in arithmetic. The degree
cannot decrease, by the divisor of the section on a curve
or by \eqref{la12:line}. The saturated image has slope at most
that of the target. This proves the inequality. If the slopes
are equal and both bundles stable, the kernel vanishes and
the image saturates to the entire target. The determinant is
invertible, and isometric in arithmetic, where every singular
value is at most one and their product is one. Thus the bundles
are isomorphic, isometrically in arithmetic.

For equal-slope semistable bundles, restrict the map to the
first nonvanishing step of the stable refinement of the
source, and project to the graded piece of the first step of
the target refinement containing the image. The induced nonzero
map between stable factors is still a contraction in arithmetic
by the subspace and quotient metrics. Hence some fixed factors
$U',V'$ have isomorphic twists. Taking determinants gives
$a([M]-[L])=[\det U']-[\det V']$ for their common positive
rank $a$. There are finitely many factor pairs, and the kernel
of multiplication by $a$ on $G$ is finite. This proves finiteness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{la12:cat}]
Fix a successful conversion using $m$ copies and $R$. Reuse it
$t$ times, leaving the unused inputs and previous outputs
untouched, to give a conversion at length $b=nt$ with $m^t$
copies and the same $R$. Tensoring with identities, permuting
factors and composing preserve the allowed maps.

Split each site's decreasing-slope filtration at the generic
point and use the same splitting on both sides. The resulting
components of $R$ are indexed by tuples of slopes. Choose a
nonzero component $R_0$ of smallest total slope $s$.
In a site map from a source word to a target word a matrix
block can only increase the slope after adding the corresponding
word-line degree. Indeed all steps with shifted source slope
strictly greater than a threshold map into the corresponding
steps of the target. The composite to the complementary quotient
vanishes by the semistable slope inequality applied successively
to both filtrations. At equal shifted slope the block is the
induced map on the quotients, hence is allowed independently of
the generic splitting.

Project the output onto the slope tuple of $R_0$ in each word.
The shifts from the word lines sum to zero on each side. Thus
each contributing input component has total slope at most $s$,
hence exactly $s$, and equality must hold at every site.
Lemma~\ref{la12:slopes} implies that the target word class minus
the contributing source word class belongs to a fixed finite
subset of $G^k$, independent of $t$. The statement applies
termwise even when the site maps send an input word to different
output words at different sites, provided the output is projected
to one prescribed word at each site.

Fix a single tuple $g\in G^k$. At each output site keep just
the words of full class $g$, using the same projection to
$R_0$ as before. Output words at different sites may differ,
but their respective coordinates still give precisely $g$.
Thus for some fixed finite set $D\subset G^k$ every surviving
input word has class $g-\delta$ with $\delta\in D$.
Let $r,r_0$ be the positive first-site flattening ranks of
$R,R_0$ over the generic field. Flattening rank on the projected
output is $r_0 B_b(g)$ by the direct sum of word blocks. On
the input side discard all words outside the allowed classes
before applying the maps. This leaves the projected result
unchanged, and the first-site rank cannot increase. Consequently
\[
 r_0 B_b(g)\le r m^t\sum_{\delta\in D} A_b(g-\delta).
\]
Multiply by $\exp(\ell(g))$ and sum over $g$. The word weights
multiply, giving
\[
 r_0 W_Y(\ell)^{nt}\le r m^t W_X(\ell)^{nt}
               \sum_{\delta\in D}\exp(\ell(\delta)).
\]
Taking $t$-th roots and letting $t$ tend to infinity proves the
lower bound. The constants may depend on the original catalyst
and $n$, which were fixed before repetition.

Under eventual support inclusion take the trivial catalyst
for the upper rate. Apply Proposition~\ref{la12:curve} and
Theorem~\ref{zo11:neutral} to the abstract $G$-graded diagonals
with ordinary crossing. On a class block every ordinary
spectral point evaluates the diagonal to its size, so the
weighted evaluations are precisely $W_X,W_Y$. A real additive
functional on the subgroup of neutral tuples extends to
$G^k$ by extending a linear functional after tensoring with
$\R$. This proves equality of rates. Finally, in the example
of Theorem~\ref{la12:hex}, take $\ell$ to be a positive multiple
of $-2i-j$ on the indicated labels. As the multiple tends to
infinity the ratio tends to $N$. Interchanging the coordinates
proves the reverse assertion.
\end{proof}

The support hypothesis in the unassisted upper bound can fail. The next result removes it with a catalyst. In
Example~\ref{la12:ideal}, take the diagonal catalyst with the
two columns $(\one,\one)$ and $(L,L^{-1})$, where $\one$ is
the unit line. Multiplying its labels by the nontrivial pair
permutes the two classes. Proposition~\ref{la12:curve} now gives
cost one even at odd lengths. The cancellation bound detects
the infinite-order loss while allowing this exact removal of
a torsion obstruction.

\subsection{Exact cost by refining the semistable pieces}
There is an exact version of Theorem~\ref{la12:cat} which also
handles the boundary of the weight inequalities. We use the
classical socle filtration, namely successive sums of stable
subobjects of the same slope, cf.~\cite{hi12:HL}. Its useful feature here is
functoriality for contractions. We verify this feature directly.

\begin{thm}[Reduction to diagonal catalysts]\label{la12:round}
In the setting of Theorem~\ref{la12:cat} let $Q,P$ be the
group polynomials of the source and target letters on the
subgroup $\Gamma\subset G^k$ generated by all word labels.
Write $q,p$ for their images modulo torsion. Then for every
positive integer $m$,
\[
 m_n^{\rm cat}\le m\quad\Longleftrightarrow\quad
 m q^n-p^n\text{ passes the face test of Theorem~\ref{co12:round}}.
\]
In particular a diagonal catalyst suffices whenever any catalyst
works. The exact rounding formula of that theorem applies.
Writing $\rho=\sup_\ell W_Y(\ell)/W_X(\ell)$, the exponential
rate is $\max(0,\log\rho)$ without a support assumption,
including the value $+\infty$.
\end{thm}
\begin{proof}
In a semistable bundle $E$ of slope $\lambda$ take a stable
saturated subbundle of slope $\lambda$, whose existence was
proved in Lemma~\ref{la12:slopes}. Suppose that we have already
formed a saturated direct sum $S$ of such subbundles, orthogonal
in arithmetic. The quotient $E/S$ is semistable of the same
slope when nonzero. For any further such subbundle $U$ not
contained in $S$, the map $U\to E/S$ is nonzero. The slope
argument of the lemma, with stability on the source, shows it
is injective with saturated image. Indeed any nonzero kernel
gives a strict slope increase, and equality in the determinant
comparison identifies the quotient by the kernel with the
saturated image, isometrically in arithmetic. Since quotient
projection preserves the lengths on $U$ in this case, $U$
is orthogonal to $S$ at every infinite place. Thus $S\oplus U$
is again a saturated sum with the asserted metrics. Rank
bounds this process and the final sum contains all such $U$,
so is canonical.

Iterating on quotients gives an ascending filtration numbered
$j=1,2,\ldots$ with graded pieces direct sums of stable factors.
It commutes with twisting by lines. Any allowed map of semistable
bundles of equal slope preserves this filtration. On each stable
summand of the first step it is zero or has stable saturated
image of the same slope by the preceding argument. It thus
maps the first step to the first step. The induced quotient
map remains allowed, proving the assertion by induction.
On the corresponding graded pieces, projection to an individual
stable summand is allowed by orthogonality in arithmetic.
Every nonzero block between such summands is therefore an
isomorphism, isometric in arithmetic.

Use generic splittings of both filtrations, now recording for
each stable summand $U$ its original slope, its step $j$ within
that slope, and the label
\[
 c(U)=\frac{[\det U]}{\operatorname{rk} U}
 \quad\text{in}\quad V=\operatorname{Pic}\otimes_\Z\Q ,
\]
using the Arakelov Picard group in arithmetic. Choose in $R$
all components of minimal total slope and, among those, all of
maximal total step index. Denote their sum by $R_*\ne0$.
For the conversion at length $n$, project on the output
tensor product to summands of the chosen total slope, now
computed \emph{after} twisting by the individual word lines,
and of the chosen total step. In defining this projection we
allow the output words at the different sites to differ.
On the actual states this selects
exactly the tensor products with $R_*$ because each diagonal
word has total degree zero and twists preserve step indices.
On the map, any contributing term has equal shifted slopes
at each site, by the nondecrease proved in
Theorem~\ref{la12:cat}. Within that equality the step index
cannot increase at any site, so maximality forces equality
at each site again. Consequently deleting all other matrix
blocks at each site gives a product of generic linear maps
which carries the input with $R_*$ exactly to the output
with $R_*$. This argument also accounts for mixed output
indices whose coefficients must sum to zero.

Every remaining nonzero site block identifies the two twisted
stable factors. Since $c(L\otimes U)=[L]+c(U)$, the maps
preserve the $V$-labels. Fix a nontrivial cut and for each
$b\in V^k$ let $J_b$ be the flattening rank of the tuple-$b$
component of $R_*$ across this cut. These integers have finite
support and are not all zero. For a fixed total tuple $u$
the rank on the output is exactly
$\sum_g B_n(g)J_{u-\bar g}$, where $\bar g$ is the image in
$V^k$. Indeed distinct diagonal words separate the direct
summands on both sides of the cut. The corresponding input
rank has $m A_n(g)$ in place of $B_n(g)$. Rank monotonicity
therefore gives coefficientwise nonnegativity of
$(m q^n-p^n)J$ in the group algebra on $V^k$, since the
kernel on $\Gamma$ is precisely its torsion. Keep one nonempty
coset of the image of $\Gamma$ in $J$ and translate it into
this image. This gives the nonzero nonnegative integral
multiplier required by the positive multiple theorem
\cite{co12:hand,co12:da}.

Conversely, the multiplier construction in
Theorem~\ref{co12:round} lifts to a diagonal with labels in
$\Gamma$, spreading each coefficient over the finite torsion
subgroup. Every such tuple has sum zero in the actual Picard
group. Choose representative lines and a trivialization of
their product, isometric in arithmetic. Matching the words by
Proposition~\ref{la12:curve} now realizes the conversion with
this catalyst. This proves the test. All additive real weights
on $\Gamma$ extend to $G^k$ by rational linear extension, so
the supremum in the rounding formula is the stated $\rho$.
The rate follows by taking logarithms in that formula.
\end{proof}

\subsection{Normal proper varieties of arbitrary dimension}
On a higher-dimensional variety taking a saturated quotient of
bundles can take us out of the bundle category. For the lower
bound it suffices to retain the generic point and the lattices
in codimension one. This gives an exact extension, since the
upper construction already uses honest line bundles.

\begin{thm}[Global conversion on a normal variety]\label{hi12:normal}
Let $Z$ be a normal proper geometrically integral variety over
an arbitrary field. Take the diagonals in
Proposition~\ref{la12:curve}. Allow an arbitrary nonzero generic
tensor in finite-rank vector bundles on $Z$ as a returned catalyst,
with local maps defined over $Z$. The face criterion, exact
rounding formula and diagonal sufficiency of
Theorem~\ref{la12:round} all hold with labels in
$\operatorname{Pic}(Z)$. In particular the examples of
Theorem~\ref{la12:hex} on projective spaces of positive dimension
have cost $N^n$ even with these catalysts.
\end{thm}
\begin{proof}
First assume $Z$ projective of positive dimension $a$, with
a fixed very ample hyperplane class $H$ and function field $K$.
At each prime divisor $D$, the local ring $O_D$ is a discrete
valuation ring by normality. Give $D$ the positive integer
weight $H^{a-1}\cdot D$, its projective degree. Weighted sum
kills principal divisors by rational equivalence and proper
degree, see \cite[Chs.~1 and 2]{FultonFive}. We use the resulting
homomorphism $\deg:\operatorname{Cl}(Z)\to\Z$. The natural
map $\operatorname{Pic}(Z)\to\operatorname{Cl}(Z)$ is injective
\cite[Tag 0BE8]{hi12:Stacks}.

For the proof a space means a finite-dimensional $K$-vector
space together with a full $O_D$-lattice at each $D$, equal
to the standard lattice in some fixed basis outside a finite
set of divisors. The generic fiber and the stalks of every
bundle have this property by a rational trivialization. Allow
all linear maps preserving these lattices. A subspace is given
the intersection lattices, and a quotient the image lattices.
Both again have the stated finiteness property by choosing a
basis adapted to the subspace. Locally the intersections are
saturated and the quotients free. In particular saturated
subobjects with a given generic subspace are unique.

For a line with basis $e$ write its lattice as
$\pi_D^{-b_D} O_D e$ at $D$ and use the class of $\sum b_D D$.
A change of basis changes this divisor by a principal divisor.
For a space use the determinant line. The class is additive
in exact sequences by local splitting. A nonzero allowed map of
lines gives an effective divisor representing the target class
minus the source class. If the degrees agree, every local
index is zero by positivity, and the map is an isomorphism in
this category. Twisting by a line shifts slopes by its degree.

For clarity we check boundedness, the other input to the
filtrations. In a fixed basis every lattice of a space of rank
$r$ is contained in $\pi_D^{-c_D}O_D^r$ for nonnegative $c_D$,
all but finitely many zero. For a subspace of rank $s$ take a
nonzero coordinate of its determinant in the exterior power of
that basis. This gives a nonzero allowed map to the line with
divisor $s\sum c_D D$. Its degree bounds that of the subspace
from above. Since degrees are integral and ranks bounded, maximal
slopes exist.

These facts give the two filtrations used in
Lemma~\ref{la12:slopes} and Theorem~\ref{la12:round}. Indeed the
maximal-slope, largest-rank construction and the minimal-rank
refinement use only degree additivity, existence of a maximum
and uniqueness of saturation. In the comparison of two stable
pieces at equal slope, the determinant of the map to the
saturated image is an isomorphism of lines by the preceding
paragraph. A square matrix between free modules over $O_D$ with
unit determinant is invertible, so it identifies the lattices
at every $D$. The same reasoning identifies a stable subspace
with its image in the quotient by the preceding stable sum.
Thus the sum is saturated at every $D$, giving the functorial
socle filtration exactly as before.

Use now $V=\operatorname{Cl}(Z)\otimes_\Z\Q$ for the normalized
determinant labels. In the projection to minimal total slope
and then maximal total socle index, each surviving site block
preserves its twisted label. On the subgroup generated by the
original tuples, the kernel of passage to $V^k$ is precisely
torsion by the Picard injection. Hence the very same cut-rank
inequality in Theorem~\ref{la12:round} gives a nonnegative
multiplier for $m q^n-p^n$. This proves necessity even for the
enlarged set of maps. Sufficiency is the word matching on $Z$
of Proposition~\ref{la12:curve}. The multiplier is lifted using
only the original subgroup of line classes. No divisorial
auxiliary object has to be extended to a vector bundle. In
dimension zero the assertion is ordinary diagonal rank since
the Picard group is trivial.

Finally take $Z$ proper. By Chow's lemma take a projective
birational modification, keeping the component dominating $Z$
with its reduced structure and normalizing it. Normalization is
finite for varieties over a field. This gives a projective
normal variety $Z'$ with a proper birational map $f:Z'\to Z$,
see \cite[Tags 01ZZ and 035E]{hi12:Stacks}. Geometric
integrality follows from the common dense open and the common
function field. We recall why $f^*$ is injective on line classes.
Over an affine open of $Z$ any regular function upstairs is a
rational function downstairs, regular at every codimension-one
point by the valuative criterion of properness applied to its
local ring. It is regular on the open by the intersection
description of a Noetherian normal domain
\cite[Tag 031T]{hi12:Stacks}. Thus $f_*\mathcal O_{Z'}=\mathcal O_Z$.
Trivializing any line locally gives $f_*f^*L=L$, proving the
injection. Pulling a conversion to $Z'$ leaves the generic
catalyst nonzero and identifies the generated label groups.
Necessity follows on $Z'$, and the same upper construction
works directly on $Z$. The cost on projective space follows
using $\mathcal O(1)$, whose powers are distinguished by their
degrees on a line.
\end{proof}

The argument extends the calculation in the dimension of the
base. The input and output states still consist of columns of
lines with a specified product trivialization. Arbitrary bundles
occur on the catalyst side. Removing the column condition would
also remove the common total degree used in the projection.

\section{Sharp costs from incomplete projections of a lattice}\label{tom12:section}

A finite list of lattice points specifies both a diagonal in
Section~\ref{hn11:section} and an integer table of multiplicities.
Suppose that an observer knows each site's lengths, and also the
products of lengths on the individual summands but without their
labels. How expensive can it be to use the wrong table? We answer
this question in every rank and arity. We then give the observer
the joint labels of every proper subset of sites. Even that
information can miss an unbounded conversion cost.

The method of reconstructing a table by its line sums and studying
differences with zero line sums belongs to discrete tomography.
See Hajdu and Tijdeman \cite[Theorem~1]{tom12:HT}. For the related
minimum-volume problem for trades see Krotov \cite{tom12:K}.
We give direct proofs. In addition to coordinate data we impose
the distribution of the total degree. We measure ambiguity by the
integral conversion rate of Theorem~\ref{hn11:rate}.

\subsection{One-site data and total degrees}

Fix $k\ge2$ and lists $A,B$ in $\Z_{\ge0}^k$, each of size
$r=h+n$, with at least $h\ge1$ copies of zero. Require the same
multiset in each coordinate and the same multiset under the map
$x\mapsto\sum_i x_i$. These are precisely the numerical data
specified above. The matrices at the finite places agree in
the respective integral bases. At infinity reorder the summands
by total degree. Permuting the orthonormal basis at each site in
the same order gives a real isometry between the two states.
Every length is feasible because of the zero letter. Write
$R(A,B)=\lim_N m_N(A,B)^{1/N}$.

\begin{thm}[All ranks and arities]\label{tom12:sharp}
For $n=0$ the rate is one. For $n\ge1$ the exact supremum is
\begin{equation}\label{tom12:formula}
 \sup R(A,B)=1+\frac{n-1-\lfloor n/k\rfloor}{h}.
\end{equation}
Only the prescribed zeros need to be repeated in the examples.
For $h=1$ and $k=2$ this gives $\lfloor r/2\rfloor$ for every
$r\ge2$. The supremum is unchanged if the sum test is replaced
by a fixed positive rational linear combination of the coordinates.
\end{thm}
\begin{proof}
Delete $h$ zeros from each list. In a lower box with upper corner
$t$ let the remaining counts be $a,b$. Write $u_i$ for the common
number above the $i$th threshold in coordinate $i$. The union bound
and containment give
\[
 n-a\le\sum_i u_i\le k(n-b).
\]
Consequently $b-a\le n-a-\lceil(n-a)/k\rceil$. This expression
is nondecreasing in $n-a$. It is at most
$L=n-1-\lfloor n/k\rfloor$ unless $k\mid n$ and $a=0$.
In the latter case put $m=n/k$. Equality $b=n-m$ would force
all $u_i=m$, the violating sets in the first list disjoint and
those in the second identical. In the second list the largest
$m$ total degrees would then sum to the sum of the largest $m$
values in each coordinate. Indeed all these maxima are realized
on the common violating set. In the first list no set of $m$
indices can simultaneously attain those coordinate maxima. In
each coordinate the unique maximizing set consists of the $m$
values strictly above its threshold, and these sets are disjoint.
The two total-degree distributions could not agree. Integrality
saves the last unit. The proof works also with positive weights.

Restore the zeros. For $x_i\in(0,1)$ choose independent thresholds
with $\Pr(t_i\ge j)=x_i^j$ for $j\in\Z_{\ge0}$. Taking expectations
gives $P_B(x)-P_A(x)\le L$. Since $P_A(x)\ge h$, continuity and
Theorem~\ref{hn11:rate} give the upper bound including the boundary
$x_i=1$.

For the reverse bound write $n=km+s$ with $0\le s<k$, and put
$b=n-m-1$. Form a list of subsets $G_0,\ldots,G_m$ of
$\{2,\ldots,k\}$. Choose $G_0$ to be any $s-1$ members of
$\{3,\ldots,k\}$ when $s\ge1$ and empty otherwise. Set
$G_j=\{2,\ldots,k\}$ for $1\le j\le m$. If $s=0$, delete one
member from $G_m$ (then $m\ge1$). Their sizes sum to $b$.
Concatenate their elements to a word $i_1,\ldots,i_b$. Write
$e_i$ for the $i$th unit vector, $E_G=\sum_{i\in G}e_i$,
$S_j=\sum_{l=0}^j|G_l|$, and choose $D>n$. In addition to the
$h$ common zeros, use the following rows.
\[
\begin{array}{c|l|l}
 & A & B\\\hline
 1\le j\le b &(j-1)e_1+e_{i_j} & j e_1\\
 \text{one letter}&b e_1+D e_2 & D e_2+E_{G_0}\\
 1\le j\le m &(D+S_{j-1})e_1 &(D+S_{j-1})e_1+E_{G_j}.
\end{array}
\]
The first coordinates in the first two rows give $0,\ldots,b$ in
both lists. Coordinate two never belongs to $G_0$, so the entry
$D$ is the same in both lists and the ones match at every other
position by construction. Total degrees are $1,\ldots,b$ followed
in some order by $D+S_0,\ldots,D+S_m$, since $S_m=b$. The only
possibly empty group with positive index is the last, so the
first coordinates of the last row strictly increase. The displayed
nonzero letters within each list are distinct. This also covers
$m=0$ or $b=0$ with empty ranges omitted.

Take $x_1=e^{-1/\sqrt D}$ and $x_i=e^{-D}$ for $i\ge2$.
The two polynomials tend to $h$ and $h+b$ respectively. This
proves sharpness. For positive rational weights $w_i$, multiply
the $i$th coordinate in both examples by a positive integer $c_i$
with all $w_i c_i$ equal. This replaces $x_i$ by $x_i^{c_i}$,
which ranges over the same interval.
\end{proof}

The gain from observing the total degree is real. If $n=km>0$
and that test is omitted, take $m$ copies of $e_i$ for each $i$
in the first reduced list. In the second take $m$ copies of the
all-ones vector and $n-m$ zeros. The coordinate lists coincide.
Sending all $x_i$ to zero gives the upper bound
$1+(n-m)/h$ from the union argument. This observation permits
additional zeros beyond the prescribed ones.

\subsection{Reconstruction from all proper marginals}
Now assume that deleting any one coordinate gives the same joint
multiplicity table. The difference $D=B-A$ of the counting measures
then has zero sum on every coordinate line. Its pushforward by
the coordinate sum is zero as well. Denote by $v(D)$ its positive
mass, equal to half its $\ell^1$ norm. Common letters are canceled
in this quantity. We classify the smallest nonzero differences,
without an assumption that the original lists contain an anchor.

\begin{thm}[Smallest ambiguities]\label{tom12:min}
If $D\ne0$, then $v(D)\ge3\cdot2^{k-2}$. At equality select
two coordinates and in them increasing triples
$a_1<a_2<a_3$ and $b_1<b_2<b_3$ differing by a translation.
Use the difference of the two cyclic matchings
\[
 \sum_{i=1}^3
   \big(\delta_{(a_i,b_{i+1})}-\delta_{(a_i,b_{i-1})}\big),
\]
with indices modulo three. Tensor this array with one difference
$\delta_p-\delta_q$, $p<q$, on each remaining coordinate.
These, up to an overall sign, are exactly all equality cases.
\end{thm}
\begin{proof}
In $j$ dimensions a nonzero integral array with zero coordinate
line sums has norm at least $2^j$. For $j=1$ the minimal arrays
are signed differences of two points. For larger $j$ there are
at least two nonzero slices in any coordinate and each slice has
zero line sums in the remaining directions. Induction gives
the bound. Equality forces exactly two such slices, opposite to
one another, and induction gives a product of signed differences.

If every coordinate in $D$ took just two values on the support,
the line sums would force this product form up to an integer
multiple. Its sum distribution would have generating polynomial
a nonzero multiple of $\prod_i(z^{p_i}-z^{q_i})$, impossible.
Thus some coordinate has at least three slices and
$\|D\|_1\ge3\cdot 2^{k-1}$. At equality these three slices are
products of point differences and sum to zero.

The first two slices cannot be proportional since they have equal
norm and their negative sum is a third slice of that norm.
Their factors can be nonproportional in only one position. Indeed,
if the first difference of factors occurs in position $i$ and
there is another, flatten at $i$. The two row factors are
independent and the two remaining product factors are independent
as well. Their sum has rank two, contradicting the product form
of the third slice. Factor out all common signed differences.
The resulting two-dimensional array has three rows, each with
one $+1$ and one $-1$. Interpreting each row as a directed edge
on the set of columns, the column sums say that every vertex
has equal in- and out-degree. The only loop-free balanced directed
graph of three edges is a three-cycle.

The generating polynomial of its sum distribution vanishes, since
the removed factors have nonzero generating polynomials and
$\Z[z]$ is a domain. In increasing row and column order the
smallest and largest corners cannot be occupied, since their sums
would be unique. The omitted entries form a permutation, which
must therefore be the diagonal. The two remaining matchings are
the cyclic ones. Equality of the smallest occupied sums forces
$a_1+b_2=a_2+b_1$, and equality of the largest forces
$a_2+b_3=a_3+b_2$. This is precisely the translation condition.
Conversely transposition after translation exchanges the two
matchings and preserves sums. The product construction has all
required vanishing sums and the asserted volume.
\end{proof}

For a box of side cardinalities $d_1,\ldots,d_k$ starting at zero,
the number of signed minimum arrays is consequently
\begin{equation}\label{tom12:count}
 2\sum_{i<j}\left(\prod_{l\ne i,j}\binom{d_l}{2}\right)
 \sum_{s=2}^{\min(d_i,d_j)-1}(s-1)(d_i-s)(d_j-s).
\end{equation}
The two coordinates with three levels identify the pair uniquely.
The common span $s$ permits $s-1$ middle offsets, and the initial
points can be chosen independently. The outer factor counts signs.
For example on a binary box no ambiguity survives the sum test.

\begin{cor}[Cost despite all proper marginals]\label{tom12:all}
Restore $h$ common zeros and $n$ remaining letters. If $n>0$, put
$M=2^{k-1}$. Under the stronger observations the supremum satisfies
\[
 1+\frac{\max(0,\lfloor n/M-1/2\rfloor)}{h}
 \ \le\ \sup R(A,B)\ \le\
 1+\frac{\lfloor (n-1)/M\rfloor}{h}.
\]
In particular the first possible strict obstruction is at
$n=3\cdot2^{k-2}$, and for fixed $k,h$ the asymptotic leading
coefficient in $n$ is $1/(Mh)$.
\end{cor}
\begin{proof}
Partition the box by one threshold in each coordinate.
All $2^k$ cell masses of $D$ alternate in sign with equal
magnitude $l$ by the line sums. Thus $Ml\le v(D)\le n$.
If $l>0$ and $Ml=n$, there is no cancellation within any cell.
Choose half-integral thresholds giving these cells. Then
$\prod_i(x_i-t_i)$ has a fixed strict sign relative to $D$
on the support, so its integral against $D$ is nonzero. Yet all
proper coordinate monomials integrate to zero. The remaining
monomial $\prod_i x_i$ integrates to zero by expanding
$(\sum_i x_i)^k$, using the proper marginals on all other
monomials and the sum distribution on the left. This contradiction
gives $l\le\lfloor(n-1)/M\rfloor$. Average over thresholds as before.

For the lower bound let $u=\lfloor n/M-1/2\rfloor>0$.
Take the two-dimensional difference from the proof of
Theorem~\ref{tom12:sharp} on $2u+1$ non-anchor letters and tensor
with $\delta_0-\delta_1$ in every further coordinate. Its positive
mass is at most $(2u+1)2^{k-2}\le n$. All required projections
vanish. Use the positive part in the target and negative part
in the source, padding both to the required size with common
letters having a positive last coordinate. In the same limit of
the variables as before, the reduced source contributes zero
and the reduced target contributes $u$, because all terms with
any of the extra bits nonzero disappear. Thus the lower bound
holds. For nonpositive $u$ use identical lists. The minimum-volume
theorem gives the exact threshold.
\end{proof}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Exact return and cancellation}}
{\centering\small\scshape Exact return and cancellation\par}\nopagebreak
\section{The size of an exact catalyst in a lattice of degrees}\label{prob12:section}
The neutral cost of Theorem~\ref{zo11:neutral} can have exponential
rate one while its finite values grow without bound. We determine
the first polynomial factor for a class of diagonal comparisons.
We then allow a catalyst, which is tensored into both sides and
returned exactly. Even with no exponential cost, the number of
degrees that this catalyst must occupy has a sharp asymptotic
constant. The constant comes from a Gaussian integral operator.

\subsection{Two realizations of a coefficient comparison}
Let $A,B$ be nonempty finite lists in $\Z^d$, with repetitions,
and let $A_n(z)$ count words of length $n$ on the first list whose
sum is $z$. Use $B_n$ similarly. Write $F_A(t)=\sum_{a\in A}e^{t\cdot a}$
for $t\in\R^d$, and similarly for $B$. In either of the following
models let $M_n$ be the least positive number of direct summands
of the source power needed for the target power.
\begin{enumerate}
\item In Theorem~\mbox{A~\cite{companion1}} with vector spaces over any field take
an injection of groups $\iota:\Z^d\hookrightarrow L$. Use the full
diagonals $X_A=\bigoplus_{a\in A}E_{\iota(a)}$ and $X_B$.
Every permitted crossing law works.
\item Use the integral lattices of Theorem~\ref{hn11:hall} at
$d+1$ sites with each label $a$ replaced by
$\widehat a=(a_1,\ldots,a_d,-\sum_i a_i)$.
\end{enumerate}
In both models
\begin{equation}\label{prob12:ratio}
 M_n=\left\lceil\max_{z:B_n(z)>0}\frac{B_n(z)}{A_n(z)}\right\rceil ,
\end{equation}
where a zero denominator gives infinity. In the first model
projection to one degree tuple gives ordinary diagonals of the
indicated multiplicities, up to nonzero factors removable at one
site. Flattening rank gives necessity. Matching distinct labels
of equal tuple gives sufficiency. In the second model any two
distinct labels after summation are incomparable, since their
coordinate sums are zero. Hence the lower-set test reduces to the
same multiplicity comparison. In this section a charge means a
point of the label lattice before applying $\iota$ or the hat map.

The use of multivariate polynomial coefficients and their
exponential growth is classical. See Wigderson and Zuiddam
\cite[\S6]{prob12:WZ} for the method of types in this context
and \cite{hn11:AN,hn11:Fritz} for related convolution orders.
We need the leading prefactor of the maximum in
\eqref{prob12:ratio}, including lattice effects. We record the
local estimate with its proof to specify the uniformity used
below. For background on local limits and exponential tilting
see \cite[Chapter~2]{prob12:LL} and \cite{prob12:CS}.

\subsection{Uniform local limits and the maximum coefficient ratio}
For a list $A$ write $L_A$ for the integer span of all differences,
$V_A$ for its real span and $d_A=\dim V_A$. Under the probabilities
$e^{t\cdot a}/F_A(t)$ on the letters, denote the mean by
$\mu_A(t)$ and the covariance on $V_A$ by $\Sigma_A(t)$. This
covariance is positive definite on $V_A$, since a linear functional
of zero variance annihilates all differences. Use the induced
Euclidean metric, also for lattice covolumes, and write
\[
 g_A(t)=\frac{\operatorname{covol}(L_A)}
                    {\sqrt{\det\Sigma_A(t)}} .
\]
In dimension zero the quotient is one.

\begin{lem}[Local estimate]\label{prob12:local}
Fix $a_0\in A$. Uniformly in $t$ on compact sets and in
$z\in n a_0+L_A$, the probability $p_{A,t,n}(z)$ of sum $z$
under independent tilted letters satisfies
\[
 (2\pi n)^{d_A/2}p_{A,t,n}(z)
 =g_A(t)\exp\!\left(-\frac{\langle v,\Sigma_A(t)^{-1}v\rangle}{2n}
            \right)+O(n^{-1/2}),\qquad v=z-n\mu_A(t).
\]
\end{lem}
\begin{proof}
The zero-dimensional assertion is immediate from the deterministic
sum. Translate the letters by $-a_0$ and choose a lattice basis of
$L_A$. In these coordinates their differences generate $\Z^h$,
$h=d_A$. Let $\phi_t(u)$ be the characteristic function and $S_t$
the covariance in these coordinates. On $[-\pi,\pi]^h$ the modulus
of $\phi_t$ equals one only at zero. Indeed all phases would have
to coincide and hence all coordinate phases be one. Outside any
fixed neighborhood of zero the modulus is uniformly bounded below
one by compactness. The centered characteristic function has
expansion $1-u^{\mathsf t}S_t u/2+O(|u|^3)$ uniformly by finite
support. The smallest eigenvalue of $S_t$ is bounded below by a
positive constant on the given compact set, so the modulus near
zero is at most $e^{-c|u|^2}$ for some $c>0$.

In Fourier inversion, obtained by integrating the characters of
$\Z^h$ over this cube with factor $(2\pi)^{-h}$, put $u=w/\sqrt n$.
The centered $n$th power differs from $e^{-w^{\mathsf t}S_tw/2}$
by $O(n^{-1/2})$ in $L^1(dw)$, uniformly in $t$. Indeed the
one-step difference from the Gaussian characteristic function
is $O(|u|^3)$ near zero. Factor the difference of the $n$th
powers as the difference of their bases times a sum of $n$
products. For $n\ge2$ the rescaled bound there is
$C n^{-1/2}|w|^3 e^{-c'|w|^2}$ for a fixed $c'>0$, by the two
Gaussian majorants. Outside this neighborhood the characteristic
function contributes an exponentially small bound times $O(n^{h/2})$,
and the Gaussian tail is also exponentially small. The phase for the
centered target has modulus one, giving uniformity in $z$.
Diagonalizing the Gaussian yields the stated exponential and
factor $(\det S_t)^{-1/2}$ after multiplication by
$(2\pi n)^{h/2}$. The basis matrix in orthonormal coordinates
has absolute determinant $\operatorname{covol}(L_A)$, so this
factor is $g_A(t)$.
\end{proof}

To distinguish costs with the same exponential rate we must retain the polynomial factor.

\begin{thm}[The polynomial factor and its constant]\label{prob12:prefactor}
Suppose $d_A=d\ge1$ and every $b\in B$ is interior to $\conv A$.
Fix $a_0\in A,b_0\in B$. Set $e=d_B$ and
\[
 R_0=\max_{t\in\R^d} F_B(t)/F_A(t),\qquad
 \mathcal T=\{t:F_B(t)=R_0F_A(t)\}.
\]
The maximum exists and $\mathcal T$ is compact. At every sufficiently
large $n$ the comparison is feasible precisely when
\[
 L_B\subseteq L_A,\qquad n(b_0-a_0)\in L_A .
\]
Along these lengths, before the ceiling in \eqref{prob12:ratio},
\begin{equation}\label{prob12:asymp}
 \max_{z:B_n(z)>0}\frac{B_n(z)}{A_n(z)}
 =R_0^n(2\pi n)^{(d-e)/2}
       \left(\max_{t\in\mathcal T}\frac{g_B(t)}{g_A(t)}+o(1)\right).
\end{equation}
\end{thm}
\begin{proof}
Necessity follows by taking the constant word on $b_0$ and then
changing one of its letters. For some $\eta>0$ every point
$y\in\conv B$ has its closed $\eta$-ball in $\conv A$. Thus
$\log F_A(t)-t\cdot y\ge\eta|t|$ and the ratio is at most
$|B|e^{-\eta|t|}$. This proves compact attainment. For each
such $y$ the strictly convex function $\log F_A(t)-t\cdot y$
has a unique minimizer $t_y$ with $\mu_A(t_y)=y$. Its Hessian
is the positive covariance, and $|t_y|\le\log|A|/\eta$ by the
value at zero.

Given a target sum $z$, use $t=t_{z/n}$. Under the two lattice
conditions $z\in na_0+L_A$. Lemma~\ref{prob12:local} gives a
positive source probability uniformly for large $n$, since its
Gaussian factor is one and $g_A$ is bounded away from zero.
Cancelling the tilts yields
\[
 \frac{B_n(z)}{A_n(z)}=
 \left(\frac{F_B(t)}{F_A(t)}\right)^n
 \frac{p_{B,t,n}(z)}{p_{A,t,n}(z)}
 \le
 \left(\frac{F_B(t)}{F_A(t)}\right)^n
 (2\pi n)^{(d-e)/2}\left(\frac{g_B(t)}{g_A(t)}+o(1)\right).
\]
The error is uniform. On the compact range of tilts, every closed
set disjoint from $\mathcal T$ gives an exponentially smaller term.
Taking shrinking neighborhoods gives the upper bound.

Choose a maximizing $t$ for the last constant on $\mathcal T$.
By stationarity of $\log F_B-\log F_A$ the means agree.
Round the tilted expected letter counts in $B$ down and distribute
the bounded remainder to make total $n$. The resulting target sum
is within bounded distance of both expected sums. The local lemma
at this fixed tilt gives both Gaussian factors tending to one,
which proves the lower bound. No isolated maximum assumption is used.
\end{proof}

For example take the $2d+1$ charges $0,\pm e_i$ in $A$, and
$2d+1$ copies of zero in $B$. The difference lattice is full
and $R_0=1$, with covariance $2I_d/(2d+1)$ at the unique optimum.
Thus $M_n\sim(4\pi n/(2d+1))^{d/2}$. These examples give every
positive half-integer polynomial exponent while all exponential
costs are one.

\subsection{A finite exact catalyst test}
Assume henceforth that $A$ has $r$ letters, uniform mean zero,
and $L_A=\Z^d$, $d\ge1$. Take $B$ to be $r$ copies of zero.
Write $p_n(z)=A_n(z)/r^n$ and $\Sigma=\Sigma_A(0)$.
The mean is interior since all letters have positive weight and
the differences span $\R^d$.

For fixed $m\ge1$ allow the source $m$ direct summands. In the
graded model allow an arbitrary nonzero finite tensor catalyst
$C$ and require
\begin{equation}\label{prob12:convert}
 \pow{X_B}n\bp C\ord
    \left(\bigoplus_{j=1}^m\pow{X_A}n\right)\bp C.
\end{equation}
Measure the size of $C$ by the number of occupied joint degree
tuples. In the lattice model allow a diagonal catalyst from
Theorem~\ref{hn11:hall}, with arbitrary labels in $\Z^{d+1}$,
and count distinct labels. Multiplicities are free in this size
measure. We discuss a rank measure separately below.

For a nonempty finite $S\subset\Z^d$ let
\[
 K_{n,S}=(p_n(x-y))_{x,y\in S}.
\]
This matrix restricts the endpoints of an $n$-step walk. The
intermediate positions are unrestricted.

\begin{prop}[Minimum number of occupied charges]\label{prob12:finite}
In both models the minimum size $N_n(m)$ of an exact catalyst equals
\begin{equation}\label{prob12:pf}
 \min\{|S|:\varnothing\ne S\subset\Z^d\text{ finite},
                 \ \rho(K_{n,S})\ge 1/m\},
\end{equation}
where $\rho$ denotes spectral radius and an empty minimum is
infinite. In particular $N_n(1)=\infty$ for every $n\ge1$.
\end{prop}
\begin{proof}
In the graded model choose one occupied coset of $\iota(\Z^d)$
in $L$ and identify it with $\Z^d$ by translation. For each
occupied tuple $y$ in this coset let $c_y$ be the positive rank
of its ordinary catalyst block across one fixed nontrivial cut.
Project \eqref{prob12:convert} to tuple $x$. The source block
is the simultaneous direct sum over words of the corresponding
catalyst blocks, since the word is present as a disjoint basis
label at every site. The crossing factors are nonzero scalars
on each component. Additivity of ordinary cut rank on this sum
and rank monotonicity therefore give
\begin{equation}\label{prob12:sub}
 r^n c_x\le m\sum_y A_n(x-y)c_y .
\end{equation}
In the lattice model take just the catalyst labels of minimum
coordinate sum. A source serving one of the resulting targets
must have at most that total by Theorem~\ref{hn11:hall} and
therefore the same label. The minimum layer is a translate of
the hat lattice, so its multiplicities obey \eqref{prob12:sub}.

Conversely any nonzero nonnegative integer solution supported in
$S$ gives a diagonal catalyst with those multiplicities. Each
target letter is matched to a separate source letter of the
same charge. In the graded case the nonzero shuffle scalars are
removed at one site. In the integral case the resulting partial
permutations contract. Only occupied targets impose constraints.

For a nonnegative matrix $K=K_{n,S}$, a nonzero $c\ge0$ with
$Kc\ge c/m$ implies $\rho(K)\ge1/m$ by iteration and the
spectral radius formula. Conversely Perron--Frobenius gives a
nonnegative nonzero eigenvector for $\rho(K)$, hence a solution
of this inequality when the radius is large enough. Since $K$
is rational, intersecting with $\sum c_x=1$ gives a nonempty
bounded rational polytope. Any vertex is rational by solving a
full set of active equations. Clear denominators and discard
zero components. This handles equality at the threshold as well.

For $m=1$ the total masses on the two sides of the convolution
inequality, now over the whole lattice, are equal. Hence $p_n*c=c$.
For a nonzero step $a$ of $A$, translation by $na$ would carry
the finite nonempty support into itself because $p_n(na)>0$.
Iteration contradicts finiteness.
\end{proof}

\subsection{A Gaussian threshold}
Let $D_v$ be a
centered ball of volume $v>0$ and $\Lambda_d(v)$ the largest
eigenvalue on $L^2(D_v)$ of
\[
 f\longmapsto \int_{D_v}G(x-y)f(y)\,dy,\qquad G(x)=(2\pi)^{-d/2}e^{-|x|^2/2}.
\]
We use the classical ball comparison for radial convolution,
as in Ruzhansky and Suragan \cite[Theorem~2.1]{prob12:RS}.
Its rearrangement input is the Riesz--Sobolev inequality
\cite[Theorem~4.1]{prob12:Burchard}, also covered by the
general theorem of Brascamp, Lieb and Luttinger \cite{prob12:BLL}.
The optimization below is over finite sets of integer charges
with no regularity assumption on their shapes.

\begin{thm}[Diffusive size of an exact catalyst]\label{prob12:threshold}
For every fixed integer $m\ge2$ there is a unique $v_{d,m}>0$
with $\Lambda_d(v_{d,m})=1/m$. In the two models above one has
\[
 N_n(m)=\sqrt{\det\Sigma}\,v_{d,m}\,n^{d/2}
                 +O_{A,m}(n^{(d-1)/2}).
\]
For two graded sites the least possible ordinary matrix rank of
the catalyst has order $n^{d/2}$. In the integral model the least
number of catalyst letters with multiplicity has this same order.
\end{thm}
\begin{proof}
The Gaussian kernel restricted to a bounded measurable set $D$
of positive volume is compact and self-adjoint by square
integrability and symmetry. Its largest Rayleigh quotient is
positive by testing a constant. Replacing a function by its modulus
can only increase the quotient and bounds its absolute value.
Thus the largest eigenvalue is the operator norm, attained on
a nonnegative eigenfunction. On a ball this function has a continuous
representative strictly positive on the closed ball by the integral
equation and positivity of the kernel. Extending a maximizer by
zero to a strictly larger ball gives a weak increase. Equality
would make the extension a maximizing eigenfunction, contradicting
positivity there. Continuity in $v$ follows by extending the
kernels by zero and using convergence in squared integral on a
common bounded set. At zero the norm is bounded by $vG(0)$.
It is at most one by the full Gaussian integral and
$2|f(x)f(y)|\le |f(x)|^2+|f(y)|^2$. At infinity the normalized
constant gives quotient
\[
 \int_{\R^d}G(z)\frac{|D_v\cap(D_v+z)|}{v}\,dz\longrightarrow1
\]
by dominated convergence, since thickness $|z|$ at the boundary
has vanishing relative volume for fixed $z$. This proves the
assertions about $v_{d,m}$.

We require a lower bound on how fast the eigenvalue increases.
Let $v_*=v_{d,m}$ and take $v_*/2\le u<v\le2v_*$. For a positive
$L^2$-normalized eigenfunction $f$ on $D_u$,
$\Lambda_d(u)\le G(0)(\int f)^2$ gives a uniform positive lower
bound on its integral. Consequently the convolution of its zero
extension with $G$ is at least a constant $c>0$ on $D_{2v_*}$,
by the minimum of the kernel on this bounded difference set.
Extend $f$ by the constant $c$ on $D_v\setminus D_u$. Its squared
norm is $1+c^2(v-u)$ and its quadratic form is at least
$\Lambda_d(u)+2c^2(v-u)$, by the cross term. Since $\Lambda_d(u)\le1$,
\[
 \Lambda_d(v)-\Lambda_d(u)\ge
     \frac{c^2(v-u)}{1+2c^2v_*}.
\]

For any bounded measurable $D$ of volume
$v$ the Rayleigh quotient of a nonnegative function extended by
zero increases weakly under symmetric decreasing rearrangement,
by the cited inequality with the other two functions the same
and the kernel already rearranged. The squared norm is preserved
and the rearranged support lies in $D_v$ up to null sets. Thus
the norm on $D$ is at most $\Lambda_d(v)$.

Use the lattice coordinates $x_z=n^{-1/2}\Sigma^{-1/2}z$.
Its centered fundamental cells, obtained by transforming unit cubes,
have volume $h_n=n^{-d/2}/\sqrt{\det\Sigma}$ and diameter
$O(n^{-1/2})$. By Lemma~\ref{prob12:local},
\begin{equation}\label{prob12:gauss}
 p_n(z-z')=h_n\big(G(x_z-x_{z'})+O(n^{-1/2})\big)
\end{equation}
uniformly over all lattice pairs. For a finite charge set $S$
let $D$ be the union of its cells. On $D\times D$ use the step
kernel $p_n(z-z')/h_n$ on the corresponding pair of cells.
Its operator on normalized cell indicators has matrix $K_{n,S}$
and it kills their orthogonal complement. The step kernel differs
uniformly from $G(x-y)$ by $O(n^{-1/2})$ by \eqref{prob12:gauss}
and the bounded gradient of $G$. The operator norm difference is
$O(|D|n^{-1/2})$ by the squared-integral bound, uniformly even over
disconnected sets of unbounded diameter. In particular
\[
 \rho(K_{n,S})\le\Lambda_d(h_n|S|)+O(n^{-1/2})
 \qquad\text{uniformly for bounded }h_n|S|.
\]
No symmetry of $p_n$ is needed. Together with the lower bound on
the increase of $\Lambda_d$ this implies $h_n|S|\ge v_*-O(n^{-1/2})$
whenever \eqref{prob12:pf} holds, since volumes below $v_*/2$
are excluded for large $n$.

For the upper bound choose $v=v_*+C_0/\sqrt n$ with $C_0>0$ fixed,
and take all charges whose centers belong to $D_v$. Their union
of cells contains a concentric ball of volume at least
$v-C_1/\sqrt n$ and has volume at most $v+C_1/\sqrt n$, by the
cell diameter bound. The constant $C_1$ is uniform for
$v_*/2\le v\le2v_*$. Let $Q$ denote the symmetric matrix with
entries $h_nG(x_z-x_{z'})$. Its step kernel on the cells also has
uniform error $O(n^{-1/2})$. Testing its Rayleigh quotient on a
maximizing function of the inner ball extended by zero gives
\[
 \rho(Q)\ge\Lambda_d(v-C_1/\sqrt n)-O(n^{-1/2}).
\]
The step kernel acts by $Q$ on cell indicators and vanishes on their
orthogonal complement, justifying this test without any discretization
of the test function. The Gaussian is bounded below on the fixed
bounded difference set. Thus \eqref{prob12:gauss} gives the entrywise
bound $K_{n,S}\ge (1-C_2/\sqrt n)Q$ with uniform $C_2$.
Applying it to the nonnegative top eigenvector of $Q$ and iterating
gives the corresponding spectral radius bound. For $C_0$ sufficiently
large the linear lower bound on eigenvalue increase therefore gives
$\rho(K_{n,S})\ge1/m$. The volume estimate and
\eqref{prob12:pf} prove the two-sided error term.

For the rank assertion, take instead a fixed $v>v_*$ and the
charges with centers in $D_v$. Let $f$ be the continuous positive
eigenfunction on the closed
ball and take $u_z=f(x_z)$ there. Equation~\eqref{prob12:gauss}
and Riemann summation give, uniformly over these charges,
\[
 (K_{n,S}u)_z=\Lambda_d(v)u_z+o(1).
\]
Indeed the summation error away from the boundary is bounded
by volume times the common modulus of continuity of
$G(x-y)f(y)$ on the product of the closed balls. The boundary
contribution is bounded by the vanishing layer volume times a
uniform bound. Thus $K_{n,S}u\ge (1/m+\epsilon)u$ for some fixed
$\epsilon>0$ and all large $n$, since $f$ has positive minimum.
Choose an integer $H$ independent of $n$ with
$H\epsilon\min f\ge1/m$. The vector $c_z=\lceil H u_z\rceil$
satisfies $K_{n,S}c\ge H K_{n,S}u\ge c/m$. This gives an actual
diagonal catalyst with uniformly bounded multiplicities and
$O(n^{d/2})$ letters. In two graded sites the
matrix of an arbitrary catalyst is a direct sum of the degree
blocks, up to reordering, since the second degree is determined
by the first. Its rank dominates the number of nonzero blocks.
The analogous lower bound on integral letter count is immediate
from its definition. This proves both order statements.
\end{proof}

In particular, for a fixed number of neutral summands above one,
returning the catalyst exactly is compatible with polynomial size,
but a catalyst fixed once for all powers cannot suffice. The proof
uses local rank and charge conservation. It does not assume a
probabilistic conversion rule for quantum channels. The continuous
ball comparison, the local limit principle and Perron--Frobenius
theory are antecedents. The size calculation uses them after the
finite conversion criterion \eqref{prob12:pf}.

\begin{ex}[An exact one-dimensional test]\label{prob12:interval}
Let the charges be $-1,0,0,1$. Then
$p_n(j)=4^{-n}\binom{2n}{n+j}$ by the identity
$z^{-1}+2+z=z^{-1}(1+z)^2$. The sequence is symmetric and
nonincreasing in $|j|$, using zero outside the binomial range.
Order the charges in any candidate set as $s_1<\cdots<s_l$.
Since $|s_i-s_j|\ge|i-j|$, replacing them by $1,\ldots,l$
increases the kernel entrywise and hence cannot reduce its spectral
radius. The exact test is thus the first $l$ for which
$(p_n(i-j))_{1\le i,j\le l}$ has spectral radius at least $1/m$.
For $m=2$ the first four minimum sizes are $1,2,2,3$.
For $n=1$ the diagonal is $1/2$. For $n=2,3,4$ the diagonal
is less than $1/2$ and the two-point eigenvalues are
$10/16,35/64,126/256$, respectively. At $n=4$ the smallest
row sum for three consecutive points is $154/256>1/2$.
As $\Sigma=1/2$, the same minimum satisfies
$N_n(2)=v_{1,2}\sqrt{n/2}+O(1)$.
\end{ex}

\section{Mixed tensor conversions with a fixed returned catalyst}\label{co12:sec}

An exact degree constraint can fail at infinitely many lengths,
even when its real relaxation is feasible. There is a second issue
when several tensors are supplied at once. A single spectral
character must price the whole product. Adding the costs of treating
the factors separately can overestimate the answer. We resolve both
issues for neutral diagonal assistance. In particular one finite
graded catalyst, returned exactly, suffices for every mixture in
the real feasibility cone. A separate construction will show how
large an obstruction can escape every proper grouping of sites.

\subsection{The feasibility sets and the cost function}
Work over any field, in the graded vector-space setting of
Theorem~\mbox{A~\cite{companion1}}, with $k\ge2$ and any permitted crossing law.
Fix $d$ pairs $(T_i,U_i)$ of nonzero tensors. For
$x\in\Z_{\ge0}^d$ form $T(x)=\bp_i\pow{T_i}{x_i}$ and similarly
$U(x)$, using the unit for a zero power. Write $|x|=\sum_i x_i$.
The target is $T(x)$ and the input is $U(x)$. For any fixed nonzero
graded tensor $C$ define
\[
 R_C(x)=\min\{r\ge1:T(x)\bp C\ord D_k(r)\bp U(x)\bp C\}.
\]
Here $r$ is integral, $D_k(r)$ is the neutral full diagonal,
$\min\varnothing=\infty$, and $C=\one$ means no catalyst.
All tensor powers and catalysts are finite. For finite degree sets
use Minkowski addition and denote by $P(A)$ the convex hull of
the real images of $A$ in $L\otimes_\Z\R$. Set
\[
 A_i=\supp T_i,\quad B_i=\supp U_i,\quad
 \mathcal K=\left\{x\in\R_{\ge0}^d:
      \sum_i x_i P(A_i)\subseteq\sum_i x_i P(B_i)\right\}.
\]
All these polytopes lie in the space of a finitely generated subgroup.
The conventions of Theorem~\mbox{A~\cite{companion1}} give positive character values
on nonzero states by projection to a single nonzero coordinate.
Define
\begin{equation}\label{co12:cost}
 c(x)=\sup_{f,\ell}\sum_i x_i
       \log\frac{\ph(T_i)}{\ph(U_i)},\qquad
 g(x)=\max(0,c(x)).
\end{equation}

\begin{thm}[Uniform cost for mixed powers]\label{co12:portfolio}
The cone $\mathcal K$ is rational polyhedral. Both $c$ and $g$
are finite and continuous on $\mathcal K$, and infinite outside it
in the nonnegative orthant. For each fixed $C$ the feasible
set $\mathcal S_C=\{x:R_C(x)<\infty\}$ is semilinear, effectively
so given the supports in finitely generated group coordinates.
There is a single $C_*$, a direct sum of graded lines, with
\[
 \mathcal S_{C_*}=\mathcal K\cap\Z_{\ge0}^d
                 =\bigcup_{C\ne0}\mathcal S_C .
\]
For every fixed $C$, uniformly for $x\in\mathcal S_C$ as
$|x|\to\infty$,
\begin{equation}\label{co12:rate}
      \log R_C(x)= g(x)+o(|x|).
\end{equation}
The same estimate holds for the minimum over arbitrary nonzero
returned catalysts on the integral points of $\mathcal K$.
\end{thm}

When $d=1$, this removes the eventual support inclusion condition
from Theorem~\ref{zo11:neutral} by allowing one fixed catalyst.
With no catalyst the formula holds along all feasible lengths.
The earlier comparison of Fritz \cite[Theorem~7.15]{Fritz} supplies
the general power-universal framework used in Theorem~\mbox{B~\cite{companion1}}.
Here the only consumable assistance in the cost is neutral.
The proof uses Strassen duality in its ordinary form. In particular
it requires no hypothesis on the set of three-site wire prices.

\subsection{Proof of the feasibility statements}
Write $A(x)=\sum_i x_i A_i$, $B(x)=\sum_i x_i B_i$ for integer
$x$, using repeated sums and the zero set $\{0\}$ for a zero
multiple. For $D=\supp C$ we have
\begin{equation}\label{co12:feas}
 R_C(x)<\infty\quad\Longleftrightarrow\quad
 A(x)+D\subseteq B(x)+D .
\end{equation}
Indeed the product supports are these sums by projection to
the ordered degree choices as in Lemma~\mbox{4.1~\cite{companion1}}. Neutral
labels preserve support. Conversely a target coordinate can be
supplied by isolating one source coordinate with the required
degree tuple and rescaling. Allocate one neutral label for each
nonzero target coordinate and fold the resulting direct sum.
In particular, for fixed $C$ there is a constant $K_C$ with
$\log R_C(x)\le K_C(1+|x|)$ whenever finite, by multiplying the
numbers of coordinates of the individual factors. The same
argument works whenever the inclusion in \eqref{co12:feas} holds
for two other products of fixed tensors.

In free and torsion coordinates, membership of a degree in $A(x)+D$
is expressed by counts of the letters in each $A_i$ summing to
$x_i$, a choice from $D$, and fixed linear equations and congruences
on the counts. The analogous formula for $B$ and universal
quantification give a Presburger description of the inclusion.
By Ginsburg and Spanier \cite[Theorem~1.3]{co12:GS} its solution
set is an effective finite union of sets of the form
\begin{equation}\label{co12:linear}
       x_0+\sum_{j=1}^s\Z_{\ge0}h_j
\end{equation}
with nonnegative integral vectors and nonzero periods.

Pass to convex hulls in \eqref{co12:feas}. Testing by each linear
functional cancels the common support function of $P(D)$, so
$x\in\mathcal K$. To see polyhedrality, subdivide the dual degree
space by all comparisons between values of two letters within
each $A_i$ or $B_i$. On each resulting rational polyhedral cone
the support functions are linear. It suffices to check the
inclusion inequality on finitely many rational cone generators,
using both signs of a basis of the lineality space. These checks
are rational homogeneous inequalities in $x$.

For the converse with a catalyst we use the elementary mechanism
behind the cancellative quotient of finite lattice sets under
Minkowski sum, discussed by Kaveh and Khovanskii
\cite[Example~1]{co12:KK}. We include a construction to handle
torsion and all multiplicities simultaneously.
The integral monoid of $\mathcal K$ is finitely generated. Indeed
take integral ray generators. Subtracting the integer parts of
their coefficients in any nonnegative real expression leaves
an integral point in a bounded sum of segments, giving only
finitely many additional generators.

For any such generator $h$ put $A=A(h)$ and $B=B(h)$. For each
$u\in A$ choose $m_u>0$ with $m_u u\in m_u B$. A convex
expression for $\bar u$ in $P(B)$ can be chosen rational by
taking a vertex of the rational polytope of coefficients.
Clearing denominators and multiplying by the exponent of the
finite torsion subgroup gives the assertion in the group itself.
Set
\[
 N=1+\sum_{u\in A}(m_u-1),\qquad
 D_h=\bigcup_{j=0}^{N-1}\big(jA+(N-1-j)B\big).
\]
Then $A+D_h\subseteq B+D_h$. Only $NA$ needs checking, and every
word of length $N$ contains some $u$ at least $m_u$ times. Those
copies can be replaced by letters of $B$, giving the inclusion.
Taking $D_*$ to be the Minkowski sum of all $D_h$ gives
$A(h)+D_*\subseteq B(h)+D_*$ for every generator. Apply these
inclusions successively, leaving the common summand in place.
Thus $C_*=\bigoplus_{a\in D_*}E_a$ works throughout the cone,
where an empty sum of sets is $\{0\}$.

It remains to check the assertions on the functions.
Lemma~\mbox{4.1~\cite{companion1}} bounds $\log\ph(T_i)$ between
$\max_{a\in A_i}\ell(a)$ and this same maximum plus the logarithm
of the sum of ordinary ranks of all its blocks. The analogous
bounds hold for $U_i$. Thus $c(x)$ is finite on $\mathcal K$.
Outside it, scaling a separating potential gives $+\infty$.
Potentials defined on the finite data extend to the whole real
degree space by linear extension. Both functions in
\eqref{co12:cost} are positively homogeneous, convex and lower
semicontinuous as suprema of linear functions. On the compact
polytope $\mathcal K\cap\{|x|=1\}$ they are bounded above by the
maximum on the vertices. For a fixed point $x$ there and nearby
$y$ in that polytope one can write $y=(1-t)x+tz$ with $z$ in
the polytope and $t\to0$ as $y\to x$. Indeed one may extend
the segment from $x$ by a fixed positive distance in its direction
since the active inequalities remain valid and the finitely many
inactive ones have positive slack at $x$. Convexity now gives
upper semicontinuity. Homogeneity gives continuity on the cone
including the origin. The zero cone needs no slice argument.

\subsection{Uniform conversion, including boundary directions}
Evaluating a restriction by every $\ph$ and cancelling its positive
value on $C$ gives $\log R_C(x)\ge g(x)$. We prove the upper
bound by first treating a direction with real inclusion only.
It will be important that the construction can leave a bounded
number of unprocessed copies without using the catalyst.

\begin{lem}[Repeated direction with a bounded remainder]\label{co12:remainder}
Let $v\in\mathcal K\cap\Z_{\ge0}^d$ be nonzero. For every
$\epsilon>0$ there is $L_v$ such that for each sufficiently large
$m$, $T(mv)$ is the fold of a direct sum of pieces constructed as
follows. For each piece choose $0\le l\le L_v$. The piece is a
local image of a product of a tensor obtained from $U((m-l)v)$
with neutral labels and the unprocessed tensor $T(lv)$. The sum
of the required neutral multiplicities over all pieces is at most
$\exp(m(g(v)+\epsilon))$.
\end{lem}
\begin{proof}
Fix a positive block length $b$. Use the ordinary blocks $X_a,Y_j$
of $T(bv),U(bv)$ at the degrees in $A=A(bv),B=B(bv)$,
respectively. Here $a$ need not lie in $B$, but $\bar a\in P(B)$.
Exactly the inequalities leading to \eqref{zo11:mixture} give
\[
 \log f(X_a)\le b g(v)+\log|B|+
 \max\left\{\sum_{j\in B}s_j\log f(Y_j):
 s\ge0,\ \sum_j s_j=1,\ \sum_j s_j\bar j=\bar a\right\}.
\]
Indeed the projection bound on the left and the assembly bound on
the right hold at every tilt, and the displayed feasible set is
nonempty, which is all that hypograph separation requires.
Choose $M$ clearing all vertex denominators and torsion as in
\eqref{zo11:mixture}. Then $Z_a=U(bMv)_{Ma}$ restricts to the
product with $Ms_j$ copies of each $Y_j$ for every vertex, by
ordered degree projections. Thus for $r=\lceil\exp(M(bg(v)+
\log|B|))\rceil$ one has $f(X_a)^M\le r f(Z_a)$ for all $f$.
The ordinary case of Theorem~\mbox{B~\cite{companion1}}, with the empty generating
set and allowance one, gives \eqref{zo11:ordinary} for all $a$
at a common threshold $h_0$. Restoring the common degree $Mha$
gives graded local maps.

Write $m=bq+t$ with $0\le t<b$. Expand the target by its $q$
successive block degrees, with at most $|A|^q$ words. For each
word group equal degrees by the categorical permutations. For a
degree occurring $Mh+u$ times, $0\le u<M$, apply the preceding
restriction to $Mh$ occurrences when $h\ge h_0$. Leave all other
occurrences unprocessed. Their projections can be applied once the
untouched target copies are supplied. The unprocessed length
including $t$ is at most $b+b|A|M(h_0+1)$. Each word costs at most
$(2r)^{q/M}$. Permute back and fold the pieces, which restores every
target component exactly once. The logarithm of the total divided
by $m$ is at most
\[
 g(v)+\frac{\log |A|+\log |B|}{b}+\frac{2\log2}{bM}.
\]
For fixed $v$ the support counts grow at most polynomially in $b$
by counting letter multiplicities. Choosing $b$ large enough proves
the lemma.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{co12:portfolio}]
Take a sequence in $\mathcal S_C$ with $N=|x|\to\infty$.
After passing to a subsequence use one component
\eqref{co12:linear} and choose expressions
$x=x_0+\sum_j t_j h_j$. Each $h_j\in\mathcal K$ by closure,
using $x_0+n h_j\in\mathcal K$ for every $n$. Passing to another
subsequence, assume $t_j/N\to\alpha_j$, possible because
$t_j\le N$. Put $z=\sum_j\alpha_j h_j$, so $|z|=1$.

For large fixed $M_0$ choose $a_j=\max(0,\lceil M_0\alpha_j\rceil-1)$
and $v=\sum_j a_jh_j\ne0$. Set $m=\lfloor N/M_0\rfloor$.
For all sufficiently large $N$ one has $t_j\ge ma_j$ for every
$j$, by strict approximation from below on the positive coordinates.
Apply Lemma~\ref{co12:remainder} with tolerance one. For a piece
with remainder $l$ its missing input and target tasks together
have index
\[
 x-(m-l)v=x_0+\sum_j(t_j-ma_j+la_j)h_j\in\mathcal S_C.
\]
Use the direct coordinate construction in \eqref{co12:feas} on
this entire residual task, returning $C$. This costs at most
$\exp(K_C(1+N-m|v|+L_v|v|))$ labels per original label.
The direct sum of the pieces uses separate copies of the same
input with its catalyst, as furnished by a single neutral diagonal.
The final fold acts also on the copies of the returned catalyst.
It gives exactly $T(x)\bp C$ by bilinearity. Hence
\[
 \limsup \frac{\log R_C(x)}{N}
 \le g(v/M_0)+1/M_0+K_C(1-|v|/M_0).
\]
First $N$ tends to infinity at fixed $M_0$, then $M_0$ tends to
infinity. Since $v/M_0\to z$, the bound tends to $g(z)$, while
$g(x)/N\to g(z)$. A sequence violating uniformity would retain
a positive normalized gap on the chosen subsequence. Finally
every catalyst obeys the same lower bound and the fixed $C_*$
supplies the upper bound throughout $\mathcal K$.
\end{proof}

\subsection{One-copy catalysis under a uniform gap}
Real support inclusion can therefore replace a growing supply of
degree shifts. There is also a case where no consumable labels are
needed. We use the multiple-copy catalyst construction of Chen,
Chitambar, Duan, Ji and Winter \cite[Theorem~10]{ex12:cat}.
The geometric sum argument is recorded to specify what resources
are being returned.

\begin{cor}\label{co12:strict}
For a single pair $(T,U)$, if
$\sup_{f,\ell}\ph(T)/\ph(U)<1$, then some nonzero finite graded
tensor $C'$ satisfies $T\bp C'\ord U\bp C'$. Conversely this
restriction implies that the supremum is at most one.
\end{cor}
\begin{proof}
Take $b$ large enough that twice the $b$th power of the supremum
is at most one. Apply Theorem~\ref{co12:portfolio} to
$(D_k(2)\bp\pow Tb,\pow Ub)$. The finite cost function implies
real inclusion. Some fixed $C_*$ therefore allows the $n$th
power comparison with $r_n=\exp(o(n))$ neutral labels. For a
large fixed $n$ we have $r_n\le 2^n$. Projecting the target
diagonal onto $r_n$ terms gives
$\pow T{bn}\bp C_0\ord\pow U{bn}\bp C_0$ with
$C_0=C_*\bp D_k(r_n)$. Take
\[
 C'=C_0\bp\bigoplus_{j=0}^{bn-1}
                   \pow U{bn-1-j}\bp\pow Tj .
\]
In $U\bp C'$ and $T\bp C'$ the mixed terms coincide after
permutation, and the remaining two terms are compared by the
preceding restriction. The converse follows by positivity and
cancellation of character values. The strict gap is uniform over
the potentials, and the argument makes no assertion of sufficiency
at equality.
\end{proof}

\subsection{An obstruction invisible after every proper grouping}
We next isolate a failure of lower-arity tests. In this subsection
use ordinary symmetry, integer degrees and
$a=(1,-1,0,\ldots,0)$. For a polynomial $P$ with nonnegative
integral coefficients denote by $D[P]$ the full diagonal with
$[y^j]P$ labels of degree $ja$. Its character value is $P(y)$
for $y=\exp(\ell(a))$. Write $D_k(m)$ for an ordinary neutral
diagonal as before.

\begin{lem}[Embedding an ordinary comparison]\label{co12:embed}
Let $X,Y$ be nonzero ordinary $k$-tensors, placed in degree zero.
Take integers $B\ge\rk_{\rm tens}(X)$, $B\ge1$ and
$K\ge4(B+1)^2$. Put
\begin{align*}
 P(y)&=1+(2B+1)Ky+K^2y^2,\\
 Q(y)&=P(y)+B(1-Ky)^2,\\
 T&=X\bp D[P],\qquad U=Y\bp D[Q].
\end{align*}
Then $U$ restricts to $T$ after forgetting the grading. The two
extreme degree tests also pass by ordinary restriction on each
extreme block. Nevertheless, for every ordinary $f$ one has
\[
 \sup_{\ell}\frac{\ph(T)}{\ph(U)}
      =\frac{f(X)}{f(Y)}
 \quad\text{with equality at } y=1/K .
\]
The neutral cost per copy is consequently
$\max(0,\sup_f\log(f(X)/f(Y)))$ even with arbitrary returned
catalysts.
\end{lem}
\begin{proof}
The coefficients of $Q$ are $(1+B,K,(1+B)K^2)$.
At either endpoint their ratio to those of $P$ is $1+B$.
Further,
\[
 Q(1)-BP(1)=1+(1-B(2B+1))K+K^2\ge0 .
\]
One can isolate a pure tensor from $Y$, and a sum of $B$ such
copies gives $X$ by a rank decomposition. This proves the three
ordinary restrictions. The character ratio factors as
$f(X)P(y)/(f(Y)Q(y))$, with $P/Q\le1$ and equality at $1/K$.
Both degree supports are $\{0,a,2a\}$, so apply
Theorem~\ref{co12:portfolio} with and without catalysts.
\end{proof}

This construction contains arbitrary asymptotic tensor rank as a
special case, by taking $Y=\one$ and applying ordinary rank duality
\cite[Theorem~3.8]{Strassen}. Even the simpler
Example~\ref{zo11:example} has an expression independent of the
recent region theorem. Its least neutral multiplicity has base-two
logarithmic growth per copy
\[
 \log_2\widetilde R(M)-2,\qquad
 \widetilde R(M)=\lim_n \rk_{\rm tens}(\pow Mn)^{1/n}.
\]
Indeed the supremum of $(1+y)^2/(5+2y+13y^2)$ is $1/4$,
the maximal ordinary character on $M$ is $\widetilde R(M)$,
and the first cut already has rank four. Evaluating this expression
as $1/4$ bit uses the ordinary exponent input. The following example
instead uses classical subrank values.

Write $W_j$ for the sum of the $j$ binary basis words of weight
one. Let $h_2(t)=-t\log_2t-(1-t)\log_2(1-t)$ and
$\gamma_j=2^{h_2(1/j)}$ for $j\ge2$. We use the known
asymptotic subrank $\widetilde Q(W_j)=\gamma_j$ over arbitrary
fields, as recorded by Christandl, Gesmundo and Zuiddam
\cite[\S1, after Theorem~1.1]{co12:CGZ}, citing Strassen
\cite{Str91}. For the complex conversion problem see also
Vrana and Christandl \cite[Theorem~11]{VCTree}. At $j=2$ this
is just matrix rank. We use no new bound for the ordinary
$W$ tensor.

\begin{thm}[A separation in every arity]\label{co12:w}
Fix $k\ge3$ and choose integers $q,m>0$ with
$\gamma_k^q<m<\gamma_{k-1}^q$. Apply Lemma~\ref{co12:embed}
with $X=D_k(m)$, $Y=\pow{W_k}q$ and $B=m$.
All tilted cut characters pass the comparison from $U$ to $T$.
After any grouping into $j$ parties, $2\le j<k$, with degrees
added in each group, there is an exact graded restriction from
$\pow Un$ to $\pow Tn$ for every sufficiently large $n$ with
no assistance. Yet with all sites separate the minimum neutral
multiplicity is
\[
             (m/\gamma_k^q)^{n+o(n)}
\]
both without catalysts and with arbitrary finite returned catalysts.
Its logarithmic growth per copy is unbounded as $q,m$ vary at
fixed $k$. For $k=3$, $q=3$, $m=7$ the base is $28/27$.
\end{thm}
\begin{proof}
The flattening of $W_k$ across any nontrivial partition into two
parts has rank two. The excitation lies on exactly one side, and
on either side the all-zero vector and the sum of the weight-one
words are independent. Hence every cut gives ratio at most
$m/2^q<1$ by Lemma~\ref{co12:embed}. On the full spectrum
$\min_f f(W_k)=\gamma_k$ by subrank duality
\cite[Proposition~1.6]{CVZ}. This proves the stated cost.

After grouping, the all-zero vector and the sum of the weight-one
words within each group identify the grouped $W_k$ with $W_j$
up to split injections. The labels in $D[P],D[Q]$ remain shared
diagonals, even if the new degree tuple of $a$ vanishes. Their
supports coincide and their character ratio is at most one, so
Theorem~\ref{zo11:neutral} gives a graded restriction of the
$n$th label powers with $s_n=\exp(o(n))$ neutral labels.
The grouped $W$ factors supply a neutral diagonal of size at least
$m^n s_n$ for all large $n$, since
$\widetilde Q(W_j)^q\ge\gamma_{k-1}^q>m$. Split this diagonal
into a product of sizes $m^n$ and $s_n$, after projecting away
any surplus. The former supplies the target's neutral factors and
the latter pays for the label conversion. There are only finitely
many groupings, so a common threshold suffices.

Finally $h_2$ increases strictly on $(0,1/2)$, so for a real
$u$ strictly between $\gamma_k$ and $\gamma_{k-1}$ we may use
$m=\lfloor u^q\rfloor$ for all large $q$. The ratio to
$\gamma_k^q$ tends to infinity. For the displayed ternary case
$\gamma_3^3=27/4$ and $\gamma_2^3=8$.
\end{proof}

\subsection{Exact finite costs and the faces of a Laurent polynomial}

One can decide the equality case in Corollary~\ref{co12:strict}
on a subsemiring which includes every graded two-site state. We
allow all arities and crossing laws of Theorem~\mbox{A~\cite{companion1}}. A graded
diagonal is a direct sum $D[P]=\bigoplus_{a\in L} P_a E_a$ with
finite nonnegative integral multiplicities, written as a group
polynomial $P=\sum_a P_a[a]$. For two such nonzero states take
the group $G$ generated by both supports, write
$G\simeq\Z^s\oplus F$ with $F$ finite, and write $p,q$ for
the Laurent polynomials obtained from $P,Q$ by summing over $F$.

For a real Laurent polynomial $H$ say the face test passes if
$H=0$ or if, for every face of its Newton polytope including the
whole polytope, the terms on that face sum to a strictly positive
value at every point of $\R_{>0}^s$. The polytope is formed
\emph{after} cancellation. Handelman's positive multiple theorem
\cite{co12:hand}, in the integral form stated by De Angelis
\cite[Theorem~3.1]{co12:da}, says that for integral $H$ this is
equivalent to the existence of a nonzero Laurent polynomial $J$
with nonnegative integral coefficients such that $HJ$ also has
nonnegative coefficients. The zero case is immediate. This is
the entire positivity input to the following calculation.

\begin{thm}[The exact rounding rule]\label{co12:round}
Let $R(n)$ be the least neutral multiplicity for converting
$D[Q]^{\boxtimes n}$ to $D[P]^{\boxtimes n}$ with any finite
nonzero returned catalyst. For $n\ge1$ and an integer $r\ge1$,
\[
 R(n)\le r\quad\Longleftrightarrow\quad
              rq^n-p^n\text{ passes the face test}.
\]
Whenever feasible a graded diagonal catalyst suffices. Write
$\rho=\sup_{y\in\R_{>0}^s}p(y)/q(y)$. If $\rho=\infty$ then
$R(n)=\infty$ for every $n$. Otherwise
\[
 R(n)=\lceil\rho^n\rceil+
 \begin{cases}
 1 &\text{if }\rho^n\in\Z\text{ and }\rho q-p
                   \text{ fails the face test},\\
 0 &\text{otherwise}.
 \end{cases}
\]
The catalyst may depend on $n$. These formulas also apply to
arbitrary two-site states by putting the rank of each degree
block in the corresponding coefficient.
\end{thm}
\begin{proof}
Fix any nontrivial cut. For a proposed catalyst $C$ let $J_b'$
be the ordinary flattening rank of its degree-$b$ block across
that cut. At least one is positive. The degree-$u$ block of
$D[P]\bp C$ is a direct sum of $P_a$ copies of $C_{u-a}$ over
$a$, up to nonzero crossing scalars. Each diagonal label
separates summands at every site, so the cut rank is the
coefficient of $[u]$ in $PJ'$. A graded restriction acts on
each block separately. It therefore implies coefficientwise
nonnegativity of $(rQ^n-P^n)J'$. Keep any one coset of $G$
on which $J'$ is nonzero, since multiplication by $P,Q$ preserves
that coset. Translate it to $G$ and sum over $F$. This gives
the required nonzero $J$ for Handelman's theorem.

Conversely lift a multiplier $J$ for $rq^n-p^n$ to the free
summand and multiply it by $\sum_{b\in F}[b]$. Denote the
result by $J''$. The coefficients of $(rQ^n-P^n)J''$ are
those of $(rq^n-p^n)J$ repeated uniformly over each torsion
fiber. This is a count of labels over the integers, valid even
when the field characteristic divides $|F|$. The resulting
inequality allows matching target labels to distinct input
labels degree by degree with catalyst $D[J'']$. Permuting,
projecting and rescaling one site on each matched label gives
the desired restriction. In two sites, the degree blocks pair
$V_a$ with $W_{-a}$ and use disjoint spaces. Independent matrix
rank normal forms therefore give the stated reduction.

The face test implies $r\ge\rho^n$ by testing the entire
polynomial. For strict inequality, Corollary~\ref{co12:strict}
supplies a catalyst, since all characters on diagonals evaluate
by positive substitution and all substitutions extend to $L$.
At equality factor
\[
 rq^n-p^n=(\rho q-p)
             \sum_{i=0}^{n-1}(\rho q)^{n-1-i}p^i .
\]
For every linear weight, the terms of maximal weight in a
product are the product of the maximal-weight parts, since the
Laurent ring over $\R$ is a domain. The second factor always
has a strictly positive maximal-weight part on the positive
orthant. As each face is exposed by some weight, the face test
is therefore exactly that of $\rho q-p$. This proves the rule.
\end{proof}

For example, let $p=2x$ and $q=1+x^2+y$ in two independent
degree directions. The obstruction $q-p=(1-x)^2+y$ is the
standard example in \cite[\S3]{co12:da}. Every finite tilt
gives a strict inequality, while $x=1$ and $y\downarrow0$
give $\rho=1$. The bottom face vanishes at $x=1$, hence
$R(n)=2$ at every positive length. With $p=x$ and $q=x+y$
the same supremum gives $R(n)=1$, as the residual polynomial
is $y$. These examples separate exact catalysis from zero
asymptotic cost, even in the matrix case.

\section{The cost of changing the signs of crossed fermionic wires}
\label{ex12:section}
Example~\mbox{6.2~\cite{companion1}} distinguishes a signed cut from an ordinary
matrix flattening. We ask an operational question about the same
distinction. Start with a product of independent even sources written
in a fixed order of physical sites. How large a shared neutral label
is needed to produce the array obtained by suppressing the exchange
signs? The answer can encode even matrix multiplication. This is a
conversion between two specified states under local maps. A simulator
that can act jointly at each crossing faces a different problem.

The sign convention is the usual fermionic swap rule, as in Corboz,
Or\'us, Bauer and Vidal \cite[Fig.~5 and \S II.F]{ex12:swap}.
Controlled signs and their tensor ranks have an extensive history in
the theory of graph states
\cite{ex12:hein,ex12:schatzki}. Chitambar, Duan and Shi
\cite[Lemma~1]{ex12:CDS} relate shared diagonal labels to tensor
rank, including the triangle of entangled pairs. We will keep the
physical sites separate. The point requiring proof here is why the
cost from grouping the sites is still attainable without that
grouping.

\subsection{An exact rank identity}
Use the Koszul symmetry on $\Z/2$-graded spaces over a field $K$
of characteristic different from two. There are $h\ge2$ disjoint
nonempty blocks of physical sites, called wires, indexed by $v$.
Each site $s$ on wire $v$ has a basis $(e_{s,x})_{x\in X_v}$
for the same finite nonempty alphabet $X_v$. Its parity function
$p_s:X_v\to\Z/2$ may vary with $s$. Require
$\sum_{s\in v}p_s(x)=0$ for every $x$ on every wire.
Order the sites on each wire according to the physical output order.
In wire order put
\[
 E_v(x)=\bigotimes_{s\in v}e_{s,x},\qquad
 W_v=\sum_{x\in X_v} E_v(x).
\]
Let $F$ be the signed permutation of $\bigotimes_v W_v$ into
physical order and $B$ the same sum with all coefficients $+1$.
Both are even. Define the ordinary $h$-tensor $P$ by
\[
 P(x_1,\ldots,x_h)=
 (-1)^{\sum_{(s,t)\in\mathcal I}
             p_s(x_{v(s)})p_t(x_{v(t)})},
\]
where $\mathcal I$ records the inversions of the permutation and
$v(s)$ is the wire of $s$. Write $D(r)$ for the $r$-term diagonal on
all physical sites with every basis vector even. Use $\operatorname{R}$
for ordinary tensor rank. Let $r_n$ be the least $r$ giving
\[
 \pow Bn\ord D(r)\bp\pow Fn
\]
by parity-preserving maps at the physical sites. The direction of
this restriction matters.

\begin{thm}[Exact cost of suppressing the signs]\label{ex12:cost}
For every positive integer $n$ one has
\[
 r_n=\operatorname{R}(\pow Pn).
\]
Over $\C$ the same identity holds with Euclidean closure of the
attainable outputs and border rank on the right. In fact, for
unnormalized vectors in orthonormal bases, the infimum of the
Euclidean error for fixed $r$ is precisely the distance of $\pow Pn$
to the tensors of rank at most $r$.
\end{thm}
\begin{proof}
Return from physical order to wire order by the signed inverse
permutation. The resulting states are respectively
$\bigotimes_v W_v$ for $F$ and
$\sum_x P(x)\bigotimes_v E_v(x_v)$ for $B$. This permutation is
natural for parity-preserving maps. On powers, grouping first by
wire and then by copy, or interleaving first and then grouping by
wire, gives the same result after the corresponding internal
permutations of the wire legs. Indeed both composites exchange the
same pairs of individual legs modulo two, producing the same
Koszul multiplier. Moving a complete wire label past another has
sign one since every $E_v(x)$ is even. Thus in each grouped space
the word basis is the image of the ordinary word basis under a
coordinate inclusion, possibly with signs from interleaving the
copies within that wire. These signs are the same on source and
target. The even shared diagonal introduces no additional sign.

After grouping, the source has ordinary rank at most $r$. The
target is the image of $\pow Pn$ under the above inclusions. Each
inclusion has a coordinate left inverse. Applying these inverses to
an attainable output gives a tensor of rank at most $r$. Over $\C$
this projection is contractive and the signed permutations are
unitary. This proves also the lower bound on the error.

Conversely, take any sum of $r$ product tensors
\[
 Q(x_1,\ldots,x_h)=\sum_{a=1}^r\prod_v q_{v,a}(x_v),
 \qquad x_v\in X_v^n.
\]
Every physical site on a wire sees its entire word. On diagonal
label $a$, multiply the basis word at one designated site on each
wire by $q_{v,a}(x_v)$ and leave the other sites unchanged. At
each site forget the diagonal label by folding the corresponding
direct sum. These are linear parity-preserving maps. After the
same mathematical regrouping of the output, the result is exactly
the image of $Q$ with the same inclusion signs. In particular no
joint map on a wire has been used. The inclusions are isometries
over $\C$, so the resulting error is $\|Q-\pow Pn\|_{\rm F}$.
Taking $Q=\pow Pn$ proves the rank formula. Taking infima over $Q$
proves the error and closure statements.
\end{proof}

The sign is the only difference in the input arrays. The proof
identifies their relative cost with an ordinary invariant of the
multiplier. It applies verbatim to arbitrary changes of coefficients
from the product in wire order, with the desired coefficient tensor
in that order replacing $P$. We next restrict to signs generated
solely by physical reordering.

\subsection{Arbitrary hypergraph tensors from parity}
For a finite hypergraph on the wires give each edge $e$ of size
at least two an alphabet of size $d_e\ge2$. Write $G$ for the
ordinary product of the shared diagonals on these edges, grouped
by wire as in \cite{Graph}. In particular a graph with one
two-dimensional pair per edge gives an ordinary graph tensor.
Use the alphabet $X_v=\prod_{e\ni v}\{1,\ldots,d_e\}$ on wire $v$.

\begin{thm}[Realization by exchanges]\label{ex12:graph}
There is an output order with even wires for which $P$ is equivalent
to $G$ by invertible ordinary maps at the wires. Consequently the
exact cost at every length is $\operatorname{R}(\pow Gn)$.
For each edge of size $s$ one may use
$4(s-1)\lceil\log_2 d_e\rceil$ physical sites, plus one even site
per isolated vertex.
\end{thm}
\begin{proof}
For $d=d_e$, let $l=\lceil\log_2 d\rceil$. The sign matrix
$((-1)^{u\cdot v})_{u,v\in\mathbf F_2^l}$ times its transpose is
$2^l I$ by pairing opposite summands for each nonzero character.
It is invertible over $K$. Select $d$ rows and $d$ columns forming
an invertible submatrix $H$. This is possible because any $d$ rows
are independent. Denote their binary indices by $u(x)$ and the
selected column indices by $v(y)$.

Choose a center of $e$. For every other vertex use $l$ consecutive
quartets, each in physical order center, vertex, center, vertex.
At the center sites of the $j$th quartet take parity $u_j(x)$,
where $x$ is the center's label for this edge. At the vertex sites
take parity $v_j(y)$. Use the entire label tuple as basis index at
each site. Every wire contributes an even total parity to each
quartet. When the center precedes the vertex in wire order there
is one exchange of their types in the quartet, and in the other
case three. Both give the factor $(-1)^{u_j(x)v_j(y)}$.
Between different quartets a pair of wire types contributes either
no inversions or all pairs of its two sets of positions. Their
exponent vanishes by the evenness within each quartet. Concatenate
all the quartets, with trivial sites added for isolated vertices.

The coefficient on this edge is now $\prod_{v\ne\mathrm{center}}
H_{x,y_v}$, where the product is over the other vertices of $e$.
This is the diagonal of size $d$ with $H^{\mathsf t}$ applied at
every noncentral leg. Inverting those matrices on the separate
incident factors at each logical vertex proves the assertion.
These invertible maps identify ordinary ranks. They need not be
physical parity-preserving maps, and none is used in the physical
protocol of Theorem~\ref{ex12:cost}.
\end{proof}

For ordinary graphs this construction also makes it possible to
calculate the best obstruction from all cuts of the physical sites.
Here and below a cut matrix is formed with its categorical permutation
as in Theorem~\mbox{C~\cite{companion1}}.

\begin{cor}[Largest cut test]\label{ex12:cut}
For a graph in Theorem~\ref{ex12:graph}, the maximum over nontrivial
physical cuts $A|A^c$ is
\[
 \max_A\frac{\rk_A B}{\rk_A F}
  =\max_{S\subseteq\{1,\ldots,h\}}
      \prod_{e\in\partial S} d_e ,
\]
where $\partial S$ denotes the crossing edges. In particular, on
bipartite graphs the exact cost is $(\prod_e d_e)^n$ at length $n$.
Computing the largest logarithmic cut test is NP-hard already for
the succinct description by binary-edge quartets with physical
dimension at most eight and at most six sites per wire.
\end{cor}
\begin{proof}
For a fixed physical cut let $L,R$ be the wires entirely on the
first and second sides, respectively, and $S_0$ the split wires.
The cut rank of $F$ is $\prod_{v\in S_0}|X_v|$ by multiplicativity
of signed cut ranks. For $B$ first return to wire order. Form
the cut by moving each wire's left legs before its right legs and
then gathering all left legs. The split labels occur on both sides
and give separate diagonal blocks. Inside each block the gathering
signs are constant since the unsplit wires have even parity and all
split labels are fixed. The remaining dependence on $L,R$ is the
matrix of $P$ with those split labels fixed. Edges incident to
split wires now contribute only row or column scalings by signs.
Edges internal to one side do the same. Each $L$--$R$ edge gives
a separate invertible $H$ or its transpose. Up to repetitions
of identical rows and columns the matrix is their Kronecker
product. Hence the ratio equals $\prod_{e:L\text{--}R}d_e$,
including the empty product. Assigning all split wires to one side
cannot reduce this product. Conversely, a cut of whole wires
realizes the corresponding graph cut. If there are no edges both
maxima are one.

A bipartition crosses every edge, whereas expanding by all edge
assignments supplies the matching upper bound on ordinary rank.
Use multiplicativity of cut ranks on powers. Finally, for $d_e=2$
the binary logarithm of the maximum equals the maximum cut size.
Apply the hardness result of Alimonti and Kann
\cite[Theorem~4.2]{ex12:AK} for graphs of maximum degree three.
A vertex of degree $d$ uses $2d$ sites of dimension $2^d$ when
$d>0$. Thus the lists of sites and parity tables have linear size
in this reduction. This is hardness of optimizing the cut test.
It gives no such conclusion for the full tensor rank by itself.
\end{proof}

\subsection{A twelve-site separation with a returned catalyst}
A triangle exhibits three different costs. A catalyst here is a
nonzero graded tensor on the same physical sites, returned as an
independent factor by the restriction. There is no dimension bound
other than finiteness. We first give a general lower bound which
also applies at an integer endpoint of the asymptotic spectrum.

For a nonzero ordinary tensor $X$ on $h\ge3$ spaces define
\[
 Z(X)=\bigcap_{i=1}^h\{A^{(i)}X:A\in\operatorname{End}(V_i)\},
 \qquad z(X)=\dim Z(X).
\]
Here $A^{(i)}$ acts on factor $i$ only. We can restrict to minimal
local supports, the images of the contractions against all other
factors. Indeed every vector of the intersection lies in the
support at site $i$ by using an action at another site. Projecting
an acting matrix to the support then gives exactly the same vector.
On minimal supports the map $A\mapsto A^{(i)}X$ is injective by
contraction. Thus $Z(X)$ is the common image form of the tensor
centroid, cf. Brooksbank, Maglione and Wilson \cite{ex12:BMW}.
It contains $X$, and $z$ is invariant under local isomorphisms.

\begin{lem}[A test when the local ranks are saturated]\label{ex12:cent}
For ordinary tensors one has $z(X\bp Y)=z(X)z(Y)$.
If all the one-site ranks of $P$ equal $r$ but $z(P)\ne r$,
no graded catalyst permits the one-copy suppression of the signs
with $D(r)$.
\end{lem}
\begin{proof}
After regrouping, the space of actions on leg $i$ of $X\bp Y$
is the tensor product of the two action spaces, say $U_i$ and $V_i'$,
because endomorphisms of a product are spanned by products.
For subspaces of $U,V$ one has
$U_i\otimes V_i'=(U_i\otimes V)\cap(U\otimes V_i')$ by choosing
complements. Intersecting over $i$ gives
$(\bigcap_i U_i)\otimes(\bigcap_i V_i')$, as one sees by expanding
in a basis of the opposite factor. This proves multiplicativity.
For an ordinary $h$-site diagonal of size $r$ the intersection is
the span of its $r$ diagonal words. Indeed each action requires
all indices except the acting one to be equal. Requiring this for
all sites forces all indices to agree, and the diagonal projections
supply the individual words.

Regroup the physical sites by wire as in Theorem~\ref{ex12:cost}
and let $Y$ be the regrouped catalyst. Both main states have even
parity at each whole wire, so after grouping there is no further
sign between the main state and $Y$. Forgetting parity now gives
an ordinary restriction from the full $h$-site diagonal of size $r$
times $Y$ to $P\bp Y$, after removing nonzero local vector factors
and the coordinate inclusions. The source and target have equal
one-site ranks at every site, namely $r$ times the corresponding
ranks of $Y$. A restriction with this equality is an isomorphism
on the minimal supports. In fact the local map on each source
support must have image containing the entire target support, and
their dimensions agree. Multiplicativity forces
$r z(Y)=z(P)z(Y)$, impossible since $z(Y)>0$.
\end{proof}

The binary triangle allows a direct comparison of the cut bound and the costs with and without return.

\begin{thm}[Cut, catalytic and exact costs]\label{ex12:triangle}
Over $\C$ take the three binary edges of the triangle in
Theorem~\ref{ex12:graph}. Use the twelve sites in order
\[
 1212\quad 2323\quad 1313,
\]
where each symbol is a wire with a two-bit label and the parity
in each quartet is its incident edge bit. Then
\[
 \max_A\rk_A B/\rk_A F=4,\qquad r_1=7,\qquad
 \lim_{n\to\infty}\frac{\log_2 r_n}{n}=\omega_{\C}.
\]
The minimal one-copy diagonal size with a returned catalyst is at
least five. Assuming only $\omega_{\C}<\log_2 5$, it is exactly
five. This assumption follows from the upper bound of OpenAI
and the treatment by Amanov, van den Berg and Zuiddam
\cite[Theorem~1.1]{zo11:abz}. The lower bound of five uses no
asymptotic matrix multiplication estimate.
\end{thm}
\begin{proof}
A largest cut of the logical triangle meets two edges, so the
first assertion follows from Corollary~\ref{ex12:cut}. The
ordinary tensor equivalent to $P$ is
\[
 X=\sum_{i,j,k=0}^1 e_{ij}\otimes e_{jk}\otimes e_{ki}.
\]
Its rank is seven by Strassen's upper bound \cite{ex12:str} and
Winograd's lower bound \cite{ex12:win}, also
\cite[Lemma~1(c$'$)]{ex12:CDS}. This proves the unassisted claim.
Grouping labels of $n$ copies gives the matrix multiplication
tensor at size $2^n$. Its log rank divided by $n$ in base two
has a limit by subadditivity. With the definition of $\omega_\C$
by rank growth this limit is $\omega_\C$. Indeed any global
exponent bounds the limit above. Conversely, an exponent strictly
above the limit gives an eventual upper bound at all dyadic sizes,
and projection from the next dyadic size costs a bounded factor.

Every one-site rank of $X$ is four by disjoint supports. An action
on site one keeps the $k$ indices on sites two and three equal.
Actions on sites two and three impose the corresponding equalities
for $i$ and $j$. A common output therefore has support on the
displayed words. Its coefficient there can depend only on $i,j$
by the first action, only on $j,k$ by the second and only on $k,i$
by the third. Thus it is constant. This gives $z(X)=1$ and
Lemma~\ref{ex12:cent} excludes four even with a returned catalyst.
All smaller sizes are excluded as well by restricting a diagonal.

For the remaining assertion we use the many-copy catalysis
construction of Chen, Chitambar, Duan, Ji and Winter
\cite[Theorems~10--11]{ex12:cat}. Since $\omega_\C<\log_2 5$,
some $N$ satisfies $r_N\le 5^N$. Put $S=D(5)\bp F$ and $T=B$.
Then $\pow TN\ord\pow SN$. Take as catalyst
\[
 Y=\bigoplus_{j=0}^{N-1}\pow S{N-1-j}\bp\pow Tj .
\]
The terms in $S\bp Y$ and $T\bp Y$ match up to reordering except
that $\pow SN$ must supply $\pow TN$. Apply that restriction
on this block and the matching isomorphisms on the others.
The symmetry and block maps preserve parity. This proves the
required exact return. The proof gives no small upper bound on
the catalyst dimension.
\end{proof}

For the ordinary triangle, \cite[Theorem~11]{ex12:cat} already
gave a successful conversion with six shared labels and a catalyst.
The role of the upper bound on $\omega_\C$ above is confined to
reducing that sufficient size to five. The centroid argument
separates the endpoint four directly. The same proof applies to
the ordinary three-party task itself by omitting the wire embedding.
In the graded application all twelve physical sites stay separate.
With the ordinary symmetry in the original preparation one has
$F=B$ and cost one. Hence it is the crossing rule, even in the
absence of real degree potentials, that makes this comparison
sensitive to tensor rank.

\subsection{The integer endpoint for a general coefficient tensor}
The triangle has a small centroid. Keeping the algebra structure
allows one to handle the case when the dimension test is inconclusive.
We work over $\C$ with $h\ge3$. We allow the more general coefficient
tensor $P\ne0$ in wire order following Theorem~\ref{ex12:cost}.
Write $c(P)$ for the least neutral size with exact return of a
finite nonzero catalyst. This includes the ordinary preparation of
$P$ from a diagonal by taking one even physical site per wire.
Let $a(P)=\lim_n\operatorname{R}(\pow Pn)^{1/n}$, which exists by
submultiplicativity.

\begin{thm}[Saturation with a finite catalyst]\label{ex12:sat}
One has $a(P)\le c(P)\le\lfloor a(P)\rfloor+1$.
If all one-site ranks equal the same integer $r$, then
$c(P)=r$ if and only if $P$ is locally equivalent on its supports
to the $r$-term diagonal. In particular if $a(P)=r$ under this
rank hypothesis, the two possible answers are completely determined.
\end{thm}
\begin{proof}
An ordinary grouped restriction with catalyst $Y$ may be iterated
using the returned $Y$. Contracting it against a product covector
nonzero on $Y$ then gives
$\operatorname{R}(\pow Pn)\le c(P)^n\operatorname{R}(Y)$.
Taking roots gives the lower bound. Every integer strictly larger
than $a(P)$ works by the direct sum construction in the proof of
Theorem~\ref{ex12:triangle}, using Theorem~\ref{ex12:cost}
at sufficiently large length.

On minimal supports write $C(X)$ for the space of tuples of
endomorphisms $A=(A_i)$ with all $A_i^{(i)}X$ equal. This is
the centroid in tuple form. For the relation between centers and
direct decompositions see \cite{ex12:BMW,ex12:HLYZ}.
We give the algebra argument to handle independent local spaces.
For $A,B$ in $C(X)$ and distinct $i,j,k$, commuting actions at
different sites and substituting on $X$ gives
\[
 (A_iB_i)^{(i)}X
 = A_i^{(i)} B_j^{(j)} X
 = B_j^{(j)} A_k^{(k)} X
 = A_k^{(k)} B_k^{(k)} X .
\]
This proves closure under componentwise composition for all $i,k$.
Alternatively, starting at the penultimate expression, move the
$B_j$ action to $i$ after commuting it past $A_k$. Commuting
back then gives $B_i^{(i)} A_k^{(k)} X=(B_iA_i)^{(i)} X$.
Injectivity proves commutativity.
The identity tuple is the unit.

The map $C(X)\otimes C(Y)\to C(X\bp Y)$ obtained by tensoring
corresponding endomorphisms is an algebra isomorphism. Indeed local
supports tensor by the contraction description, and on the common
outputs the map is exactly the vector space isomorphism in
Lemma~\ref{ex12:cent}. Let $b(X)$ count unital complex algebra
maps from $C(X)$ to $\C$. This number is positive and finite.
A maximal ideal has residue field $\C$ by finite dimensionality,
and the Chinese remainder theorem bounds the number of distinct
maximal ideals by the dimension. Characters of a tensor product
are precisely pairs of characters, by restriction to the two
factors and multiplication. Hence $b$ is multiplicative. It is
invariant under local isomorphisms by conjugation.

If $c(P)=r$, saturation gives a local isomorphism after tensoring
with $Y$, as in Lemma~\ref{ex12:cent}. The ordinary diagonal has
centroid $\C^r$ by the common-output description. Cancelling both
$z(Y)$ and $b(Y)$ gives $\dim C(P)=b(P)=r$. Evaluation at all
characters is therefore an isomorphism $C(P)\simeq\C^r$ by the
Chinese remainder theorem. The $r$ coordinate idempotents act
faithfully at every site, by injectivity on minimal supports.
They split every local $r$-space into $r$ lines. Since applying
an idempotent at any one site gives the same tensor, components
with different line indices at two sites vanish. All $r$ diagonal
components must be nonzero by the local ranks. Rescaling gives the
diagonal. Conversely, local equivalence implies rank $r$, so the
physical construction works with no catalyst, and the one-site
rank lower bound survives any returned catalyst.
\end{proof}

This theorem has an application to a family in which the gap between
the cost with and without a catalyst grows exponentially. Chen,
Chitambar, Duan, Ji and Winter \cite[Theorems~8 and~12]{ex12:cat}
gave a rank lower bound and catalytic conversions for $W$ states.
See also Yu, Guo and Duan \cite{alg12:YGD} for the three-party
rate and Canino, Casarotti and Santarsiero \cite{alg12:CCS}
for a partially symmetric rank bound with different grouping.
The following identifies the least size at each power, allowing
the catalyst dimension to depend on that power.

\begin{cor}\label{ex12:w}
Let $W_h$ be the binary tensor equal to one on words with a single
one and zero elsewhere. For all $h\ge3$ and $n\ge1$,
\[
 c(\pow{W_h}n)=2^n+1,\qquad
 \operatorname{R}(\pow{W_h}n)\ge (h-1)2^n-h+2.
\]
\end{cor}
\begin{proof}
The local ranks are $2^n$. The polynomial
$((e_0+t e_1)^{\otimes h}-e_0^{\otimes h})/t$
has constant term $W_h$ and rank at most two for $t\ne0$.
Its $m$th grouped power has degree at most $(h-1)m$.
Interpolation at $(h-1)m+1$ distinct nonzero complex numbers
bounds the rank of its constant term by $((h-1)m+1)2^m$.
Taking $m$ through multiples of $n$ gives
$a(\pow{W_h}n)=2^n$ by the local lower bound.

For completeness we spell out the substitution bound of
\cite[Theorem~8]{ex12:cat}. Put $d=2^n$. For $h=2$ the rank is
$d$ by invertibility. For $h\ge3$, the slices along the last
site are indexed by subsets of $\{1,\ldots,n\}$, indicating
positions with last bit one. The empty slice is
$\pow{W_{h-1}}n$, and other slices replace $W_{h-1}$ by
$e_0^{\otimes(h-1)}$ in the indicated positions. They are
independent by disjoint support. Every combination with empty
coefficient one is locally equivalent to the empty slice.
Indeed on the first remaining leg let $N_i$ send $e_1$ to $e_0$
and $e_0$ to zero in position $i$. The corresponding operator is
the identity plus a combination of nonempty square-free products
of the $N_i$. These products span a nilpotent ideal in the
commuting algebra they generate, so the operator is invertible.

In a minimal rank expression choose $d$ last-leg vectors forming
a basis. Some dual basis functional is nonzero on the empty index
vector. Normalize it there to one. Contracting kills at least
$d-1$ summands and gives the preceding invertible transform of
the empty slice. The rank therefore increases by at least $d-1$
when adding a party. Induction proves the bound, strictly larger
than $d$ for $h\ge3$. Theorem~\ref{ex12:sat} now rules out a
catalyst of neutral size $d$ and supplies size $d+1$.
\end{proof}

The last example concerns general coefficient changes. Its obstruction
is already present in the ordinary category. The triangle is the
example in which the original physical exchange signs themselves
create the task.

\subsection{Smoothable algebras, truncated products and the large Coppersmith--Winograd tensor}
There is a further consequence for ordinary bilinear complexity.
For clarity, the cost here counts the size of the diagonal consumed
in an exact restriction. It assigns no cost to preparing or storing
the returned state. A small answer in this model is not a bilinear
algorithm of that rank.

For a nonzero finite-dimensional associative unital complex algebra
$A$ let $\mu_A\in A^*\otimes A^*\otimes A$ denote multiplication.
Write $d=\dim A$. Say that $A$ is smoothable if its multiplication
is in the orbit closure of coordinatewise multiplication on $\C^d$
under change of algebra basis. For the degeneration theory and the
minimal border rank characterization see Bl\"aser and Lysikov
\cite[\S3, in particular Corollary~3.6]{alg12:BL}. We need only the
easy direction of that comparison.

\begin{thm}[Multiplication with a returned state]\label{alg12:alg}
Let $A$ be smoothable. For every $n\ge1$ the least size of an
ordinary diagonal whose restriction produces $\pow{\mu_A}n$
with a finite returned catalyst is
\[
 c(\pow{\mu_A}n)=
 \begin{cases}
 d^n&\text{if } A\simeq\C^d,\\
 d^n+1&\text{otherwise}.
 \end{cases}
\]
More generally, if a complex tensor $P$ of order at least three
has all one-site ranks and border rank equal to $d$, then its
powers have this same dichotomy according as $P$ is or is not
locally equivalent to the diagonal.
\end{thm}
\begin{proof}
First treat general $P$ in an ambient tensor space $U$.
The border rank argument goes back to the interpolation method
of Bini and collaborators \cite{BCRL,BLRTree}. Here is a direct
dimension proof. The span of $X^{\otimes l}$ for tensors $X$ of
rank at most $d$ contains $P^{\otimes l}$. Indeed every linear
functional annihilating that span yields a polynomial vanishing
on the rank locus and hence on its closure. The span lies in
$\operatorname{Sym}^l U$, so at most
$\binom{l+\dim U-1}{\dim U-1}$ such powers suffice to express
$P^{\otimes l}$. Regrouping sites gives an ordinary rank bound
of this polynomial times $d^l$. The local ranks give the reverse
exponential bound. In particular $a(\pow Pn)=d^n$ for every $n$.

Suppose $\pow Pn$ is locally equivalent to the $d^n$-term
diagonal. The two multiplicative invariants in the proof of
Theorem~\ref{ex12:sat} give
\[
 (\dim C(P))^n=b(P)^n=d^n.
\]
Their values on $P$ are both $d$. The idempotent argument of
that proof splits $P$ into $d$ lines at each site with matching
indices, proving local equivalence to the diagonal. The converse
follows by tensoring the equivalence. Theorem~\ref{ex12:sat}
therefore gives the two asserted integer costs at every length.

For $\mu_A$ the unit gives injectivity of each regular
representation and surjectivity of multiplication, hence three
local ranks $d$. Its border rank is $d$ by smoothability and
these ranks. To identify the diagonal case, assume a rank-$d$
expression
\[
 ab=\sum_{i=1}^d f_i(a)g_i(b)z_i .
\]
Each family is a basis by the local ranks. Substitution of the
unit on either side shows that $f_i(1)$ and $g_i(1)$ are nonzero
and that the $i$th coordinate $a_i$ in the $z$ basis is
$f_i(a)g_i(1)=f_i(1)g_i(a)$. Therefore
$(ab)_i=a_i b_i/(f_i(1)g_i(1))$. Dividing each coordinate by
$f_i(1)g_i(1)$ gives an algebra isomorphism to $\C^d$.
Conversely such an isomorphism gives the diagonal. This proves
the claim.
\end{proof}

For positive integers $s_i$ take the rectangular truncated product
\[
 A=\C[x_1,\ldots,x_t]/(x_1^{s_1},\ldots,x_t^{s_t}),\qquad
 d=\prod_i s_i>1 .
\]
Replace each relation by $\prod_{j=0}^{s_i-1}(x_i-j\tau)$.
Reduction in the fixed rectangular monomial basis uses monic
relations and gives entries polynomial in $\tau$. For $\tau\ne0$
evaluation on the Cartesian product of the root sets is an
isomorphism to $\C^d$ by univariate interpolation in succession.
At zero there is a nonzero nilpotent. Thus the exact catalytic
size is $d^n+1$. This covers products of truncated power series
and, for $s_i=2$, simultaneous square-zero variables.

For a second application take $q\ge1$. The large
Coppersmith--Winograd tensor \cite{alg12:CW} is the symmetric
three-tensor with coefficient one on permutations of
$(0,0,q+1)$ and $(0,i,i)$ for $1\le i\le q$ and zero elsewhere.
The smoothable algebra description is already in
\cite[Example~3.7]{alg12:BL}. We give an explicit degeneration to
make the parameters and the cost unambiguous.

At $\tau\ne0$ take functions on the $q+2$ distinct points
$0,\tau e_i,\tau v$ in $\C^q$, where $v=(2,\ldots,2)^t$.
Use the basis given by $1$, the coordinates $x_i$ and the function
$z$ equal to $\tau^2$ at $\tau v$ and zero elsewhere. Evaluation
at the origin, at the $q$ axial points and at the final point in
that order proves independence. Pointwise multiplication gives
\[
 x_i x_j=\tau\delta_{ij}x_i+
 (v_i v_j-\delta_{ij}v_i)z,\qquad
 x_i z=\tau v_i z,\qquad z^2=\tau^2 z.
\]
At zero the matrix $vv^t-2I$ is nonsingular, with eigenvalues
$4q-2$ along $v$ and $-2$ on its complement. A complex change of
basis puts the symmetric form into identity form. Thus in the
new basis $x_i x_j=\delta_{ij}z$ and $z$ kills all $x_i$ and
itself. The linear functional $\lambda$ reading the $z$ coefficient
gives a nondegenerate pairing $(a,b)\mapsto\lambda(ab)$, pairing
$1$ with $z$ and the $x_i$ by the identity matrix. Applying this
isomorphism at the output makes multiplication the trilinear form
$\lambda(abc)$, precisely the tensor above in the order
$1,x_1,\ldots,x_q,z$. Since $z$ is nonzero nilpotent, we conclude
\[
 \boxed{\ c(\pow{\mathrm{CW}_q}n)=(q+2)^n+1 \quad(n\ge1).\ }
\]
The degeneration, the rank exponent supplied by border rank and
the underlying tensor are prior inputs. The additional conclusion
is the exact integer cost in the presence of an arbitrary returned
tensor. This does not bound the dimension of an optimal catalyst.

\section{Returned EPR pairs and graded matrix spaces}\label{ma13:section}

In Appendix~4.D, pp.~102--103, of his 2023 thesis, Steffan
\cite{ma13:VS} asks whether tensoring with an EPR pair shared
by parties two and three can enable an otherwise impossible
tripartite restriction when the same pair has to be returned.
He asks the analogous question for degeneration. We answer both
questions as formulated there. The question is unnumbered.
Propositions~4.D.4 and~4.D.5 of the thesis concern obstructions
for a diagonal source. Our source will be different.

The first calculation works already for ordinary tensors.
The second gives a criterion for arbitrary abelian gradings,
and a separation at fixed local dimensions. The rank of the
smallest returned EPR pair can take every positive integer value
on a single ungraded conversion. In particular this effect does
not require a torsion grading or a change in the ordinary tensor.

\subsection{A matrix space criterion in ordinary vector spaces}

Work over $\C$. Write $T\in A\otimes B\otimes C$ with
$\dim A=\dim B=d>0$, and put $V=A^*$. Write $J_A$ for the
coevaluation in $A\otimes V\otimes\C$, and $E_H$ for the
coevaluation in $\C\otimes H\otimes H^*$ with $\dim H=p>0$.
The target is $J_A\bp E_H$ and the source is $T\bp E_H$.
Thus the initial two-party resource on sites two and three is
restored, while the desired new pair is on sites one and two.
These coevaluations are unnormalized EPR pairs. Normalizing and
rescaling the local maps to contractions gives the same
positive-probability existence problem.

Let $\mathcal M\subseteq\operatorname{Hom}(V,B)$ be the span of
the third-site slices $M_a$ of $T=\sum_a M_a\otimes c_a$ in a
basis of $C$. Its $p$th matrix blow-up is
$\mathcal M\otimes\operatorname{End}(H)$. This is the usual
blow-up of matrix semi-invariant theory, as in Derksen and Makam
\cite{ma13:DM,ma13:DMrank}. Li, Qiao, Wang and Duan
\cite[especially Theorems~9 and~15]{ma13:LQWD} use matrix spaces
and noncommutative rank for tripartite-to-bipartite conversion
and asymptotic maximal Schmidt rank. We keep a fixed finite
auxiliary pair on the other edge of the tripartite system.

\begin{thm}[A returned matrix at a prescribed size]\label{ma13:fixed}
The following are equivalent for each $p$.
\begin{enumerate}
\item $J_A\bp E_H\ord T\bp E_H$.
\item $J_A\bp E_H$ belongs to the closure of the local linear
images of $T\bp E_H$.
\item $\mathcal M\otimes\operatorname{End}(H)$ contains an
invertible matrix from $V\otimes H$ to $B\otimes H$.
\end{enumerate}
For $d\ge2$, either no size works, or all $p\ge d-1$ work.
The second case is equivalent to
$\dim\mathcal M U\ge\dim U$ for all subspaces $U\subseteq V$,
where $\mathcal M U$ is the span of the images.
\end{thm}

\begin{proof}
A third-site map $C\otimes H^*\to H^*$ consists of maps
$N_a^*$ on $H^*$, one for each basis element $c_a$, with
$N_a\in\operatorname{End}(H)$. The resulting tensor, viewed
as a matrix with output at the second site, is
\[
 L=\sum_a M_a\otimes N_a:V\otimes H\to B\otimes H .
\]
This follows from $(1\otimes N_a^*)\operatorname{coev}_H
=(N_a\otimes1)\operatorname{coev}_H$. The matrix of the target
is the identity on $V\otimes H$. Thus if $L$ is invertible
we keep the first site unchanged and apply $L^{-1}$ on the
second site. Conversely the remaining maps cannot increase
the rank of $L$. If every $L$ is singular, every output
satisfies the closed determinantal obstruction, excluding also
degeneration. The argument works for either Zariski or Euclidean
closure.

For the last assertion use the matrix null-cone criterion
\cite[Theorems~7--8]{ma13:LQWD} and
\cite[Corollary~1.6 and Theorem~1.8]{ma13:DM}.
A shrunk subspace $U$ with $\dim\mathcal M U<\dim U$ also
directly excludes invertibility on $U\otimes H$. Conversely
absence of such a subspace places the matrix tuple outside the
null cone. The cited degree bound gives an invertible evaluation
at every size $p\ge d-1$. For $d=1$ any nonzero space works
at every size.
\end{proof}

The alternating tensor gives a common test for the two questions about auxiliary pairs.

\begin{cor}[Both questions in Steffan's Appendix~4.D]\label{ma13:steffan}
Let $d=3$ and take as $T$ the alternating three-tensor with
the three basic alternating matrices as slices. Without an
auxiliary pair, $T$ does not even degenerate to $J_A$.
With a returned EPR pair of rank two, it restricts exactly to
$J_A$ with that pair restored. The minimal rank is two for
both versions. The same assertion holds for any odd $d\ge3$
using the full alternating matrix space on $d$ letters.
\end{cor}
\begin{proof}
An odd alternating matrix is singular, since its determinant
equals the determinant of its negative. For $d=3$ use the
classical full-rank blow-up of the alternating space
\cite{ma13:DMrank}. Explicitly, with
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
\quad
 L=\begin{pmatrix}0&I&X\\-I&0&Z\\-X&-Z&0\end{pmatrix},
\]
the first two equations of $L(u,v,w)^t=0$ give
$v=-Xw$, $u=Zw$. The last gives $(ZX-XZ)w=0$, forcing
$w=0$ since $ZX=-XZ$ and both matrices are invertible.
In larger odd dimensions append invertible alternating two
by two blocks tensored with $I_2$. Theorem~\ref{ma13:fixed}
now proves all claims.
\end{proof}

Thus the obstruction without the pair is a commutative
determinant, and the exact catalytic witness is its matrix
evaluation. The skew example and the matrix evaluation are
classical. The answer to the question uses their interpretation
with exact return at the specified parties. It makes no claim
to priority for the matrix identity or for the general
tripartite-to-bipartite problem. A diagonal input is not imposed
in the question on p.~103. This example does not answer the
more restrictive diagonal-input question.
Section~\mbox{3~\cite{companion6}} settles its exact version. For the earlier
announcement on unrestricted sources see \cite{r18:astra}.
Theorem~\ref{r18:steffan:integral} below gives integer witnesses
in every auxiliary size at least two, including in residue
characteristic two.

The necessary size is unbounded across ordinary instances.
Indeed Definition~1.7 and Theorem~1.10 of \cite{ma13:DM}
give, for $d\ge2$, tuples outside the null cone whose least
invertible blow-up size is at least $\lfloor\sqrt{d+1}\rfloor$.
Using those tuples as third slices gives exactly the same
lower bound on the least rank of a returned EPR pair. This
is a direct transfer of the degree lower bound.

\subsection{A classification with arbitrary abelian degrees}

Use an abelian grading group $\Gamma$, the ordinary crossing
law and degree-preserving maps. Both coevaluations are neutral
with dual grading on duals. Write
\[
 V=\bigoplus_i V_i,\quad B=\bigoplus_j B_j,\quad
 T=\sum_a M_a\otimes c_a,\quad c_a\in C_{\gamma_a}.
\]
Here $V_i=(A_{-i})^*$, and $M_a$ maps $V_i$ to
$B_{i-\gamma_a}$ because $T$ is neutral. Let $\mathcal M_{ji}$
be the span of the $(j,i)$ blocks of the slices.
Use the subgroup $G\subseteq\Gamma$ generated by the degrees
of $V,B$. For every tuple of subspaces $U_i\subseteq V_i$
form the integral group polynomial
\begin{equation}\label{ma13:defect}
 F_U=\sum_j\dim\left(\sum_i\mathcal M_{ji}U_i\right)[j]
        -\sum_i(\dim U_i)[i].
\end{equation}
There are finitely many different polynomials, since the
dimension data are bounded integers in a fixed finite list.
Let $P_V=\sum_i(\dim V_i)[i]$ and similarly $P_B$.
A bar denotes passage to $G/G_{\rm tors}$, so the resulting
polynomials are Laurent polynomials in free coordinates.
Recall the face test of Theorem~\ref{co12:round}, including the
zero polynomial and using faces after cancellation.

\begin{thm}[Graded feasibility for a returned EPR pair]\label{ma13:graded}
Some nonzero finite graded $H$ permits
$J_A\bp E_H\ord T\bp E_H$ if and only if
\[
 \overline P_V=\overline P_B
 \quad\text{and}\quad
 \overline F_U\text{ passes the face test for every tuple }U.
\]
The criterion is unchanged for degeneration by graded maps.
More precisely, if $h=\sum_k h_k[k]$ is the multiplicity
polynomial of a successful $H$, then
\begin{equation}\label{ma13:conv}
 (P_B-P_V)h=0,\qquad F_U h\ge0\quad\text{coefficientwise for all }U .
\end{equation}
Conversely if a nonzero nonnegative integral $h$ satisfies
\eqref{ma13:conv}, every sufficiently large integer multiple
$ph$ is successful. One may take any
$p\ge\max(1,\max_t [t](P_Vh)-1)$, where $[t](P_Vh)$ denotes
the coefficient at $t$.
\end{thm}

\begin{proof}
For homogeneous $c_a$ the transpose $N_a$ in the proof of
Theorem~\ref{ma13:fixed} must send $H_k$ into
$H_{k+\gamma_a}$. Hence $L$ preserves total degree and its
block at $t$ is a map
\[
 L_t:\bigoplus_i V_i\otimes H_{t-i}\longrightarrow
                    \bigoplus_j B_j\otimes H_{t-j}.
\]
The original argument applies to the full matrix $L$. Its
inverse, when defined, preserves degrees. Equality of the
dimensions in each block is exactly the first equation in
\eqref{ma13:conv}. On the subspace
$\bigoplus_i U_i\otimes H_{t-i}$ the possible images lie in
$\bigoplus_j(\sum_i\mathcal M_{ji}U_i)\otimes H_{t-j}$.
This gives the coefficient inequality at $t$.

Conversely, at a \emph{fixed} $t$ the allowed linear space of
$L_t$ is the independent block space
\[
 \mathcal L_t=\bigoplus_{i,j}
     \mathcal M_{ji}\otimes\operatorname{Hom}(H_{t-i},H_{t-j}).
\]
Indeed different input degrees $i$ use distinct blocks of
each $N_a$ and, for fixed $i$ and $a$, the output degree is
fixed. The matrices in those blocks are arbitrary. Although
variables can be shared between different totals $t$, they
have exactly the stated range within one total.

For any subspace $W$ of the domain of $L_t$, let $U_i$ be
the span of all contractions of its projection to
$V_i\otimes H_{t-i}$ by covectors on $H_{t-i}$.
Then $W\subseteq\bigoplus_i U_i\otimes H_{t-i}$. Applying
one matrix block at a time, and using arbitrary rank-one maps
between the multiplicity spaces, gives
\[
 \mathcal L_t W=
 \bigoplus_j\left(\sum_i\mathcal M_{ji}U_i\right)\otimes H_{t-j}.
\]
The coefficient inequalities imply
$\dim\mathcal L_t W\ge\dim W$. Thus these square matrix spaces
have no shrunk subspace. Replace each $H_k$ by
$H_k\otimes\C^p$. At each $t$ this gives exactly the $p$th
matrix blow-up of $\mathcal L_t$. The cited degree bound gives
an invertible evaluation for each nonempty block at every
$p$ in the asserted range. Each block determinant is therefore
a nonzero polynomial in the common parameter space of the
graded third-site maps. There are only finitely many nonempty
blocks. Their product is nonzero, so a single complex choice
of the shared variables makes every block invertible. This
establishes sufficiency after the indicated amplification.

Finally, multiplication by the polynomials in
\eqref{ma13:conv} preserves each coset of $G$. Retain one
nonempty coset of $h$ and translate it into $G$. Projecting
away torsion yields a nonzero nonnegative multiplier in a
Laurent domain. The equality implies $\overline P_V=\overline
P_B$, and Handelman's positive multiple theorem in the form
used in Theorem~\ref{co12:round} gives every face test.
Conversely choose one nonnegative integral multiplier for
each distinct projected defect by \cite{co12:hand,co12:da},
using one for the zero defect. Their product works for all
defects since multiplying by a nonnegative polynomial preserves
nonnegativity. Lift the product along a free splitting of $G$,
then multiply by $\sum_{\tau\in G_{\rm tors}}[\tau]$.
All coefficients on each torsion fiber become identical.
This gives \eqref{ma13:conv} and the preceding amplification
finishes the proof.
\end{proof}

\subsection{Arbitrary losses on forgetting degrees}
The matrix obstruction and the effect of a degree shift can
be separated exactly. Start with an ordinary instance having
minimal returned EPR rank $p_0<\infty$. Place all of $A$ in
degree zero, all of $B$ in degree $b$, and all of $C$ in
degree $-b$. The target $J_A$ remains neutral at every site.
If $b$ has finite order $l$, the new minimum is
\begin{equation}\label{ma13:shift}
                         l p_0 .
\end{equation}
If $b$ has infinite order, no finite graded auxiliary pair
works. Indeed equality of the two sides at total degree $t$
requires $h_t=h_{t-b}$. The support is therefore a union of
finite translation orbits with constant multiplicities.
Every occupied block is the ordinary problem with that
multiplicity and requires at least $p_0$. Conversely use a
single orbit of length $l$ with $p_0$ copies at every grade.
The successful ordinary matrices can be used on every step of
the orbit, proving \eqref{ma13:shift}. In particular the example in Corollary~\ref{ma13:steffan}
now has minimum $2l$ on a cyclic group of order
$l$. All real additive potentials vanish on this group.

Even for free degrees, equality of the graded dimensions on
the two large sites does not control the cost. The following
family gives a sharper comparison. By forgetting degrees we
mean retaining the underlying tensor and its maps of ordinary
vector spaces. The measurement that is lost is the compatibility
of those maps with the degrees.

\begin{thm}[Unbounded EPR cost at fixed local dimensions]\label{ma13:fixedsize}
One ordinary conversion with source dimensions $(3,3,8)$ and
target dimensions $(3,3,1)$ has, for each integer $N\ge2$, a
$\Z$-graded realization with $P_V=P_B$, minimum returned EPR rank
exactly $N$ and no unassisted graded degeneration. The ordinary
conversion needs no assistance. Every finite positive substitution
on the degree variable satisfies the numerical inequalities
$F_U(x)\ge0$. There are also examples in two free degrees where
all those inequalities hold but no finite graded EPR pair suffices.
\end{thm}
\begin{proof}
For two nonzero lists of degrees represented by nonnegative
integral polynomials $P,Q$, take domain columns labelled by
the disjoint lists $P$ and $Q$. Call the first columns
restricted and the second unrestricted. Take rows labelled
by $Q$ and $P$, respectively. Allow every unrestricted column
to use any row, and a restricted column only a row of $Q$.
Give each allowed matrix unit its own third-site basis vector
of degree equal to the column degree minus the row degree.
This defines $T$, with $P_V=P_B=P+Q$.

For an auxiliary list $h$ a necessary and sufficient condition
at the given multiplicities, without amplification, is
\[
                       (Q-P)h\ge0
                  \quad\text{coefficientwise}.
\]
Necessity follows by testing the restricted columns. Conversely
at each total degree match these columns injectively into the
allowed rows and biject the remaining columns with the remaining
rows. Each permitted block has all entries available independently
at a fixed total degree, since the third-site labels distinguish
the matrix units. The resulting permutation matrix proves the
block determinant nonzero. The simultaneous determinant argument
above completes the proof of the criterion.

Use $P=x$ and $Q=1+x^N$. There are two allowed units in the
restricted column and six in the other two. The same ordinary
eight matrix units occur at every $N$, and without grading
the full matching exists. After translating any finite nonzero
auxiliary list so the least degree is zero, write its
coefficients as $h_i$. For $1\le i<N$ the inequality reads
$h_i\ge h_{i-1}$. Hence $\sum_i h_i\ge N$.
Equality is attained by $h=1+x+\cdots+x^{N-1}$ since
\[
 (1-x+x^N)h=1+x^{N+1}+\cdots+x^{2N-1}.
\]
Consequently a one-dimensional auxiliary pair cannot suffice
even for graded degeneration. In fact the minimizing list is
unique up to translation. For every $x>0$ one has
$1-x+x^N>0$, by separating $x\le1$ and $x>1$.

For the last assertion take $P=2x$, $Q=1+x^2+y$ as in
Section~\ref{co12:sec}. Then $(1-x)^2+y>0$ on the positive
orthant, but the bottom face vanishes at $x=1$. Equivalently
the coefficient of the least $y$-power in any proposed product
is $(1-x)^2$ times a nonzero nonnegative Laurent polynomial
in $x$. It is nonzero and vanishes at one, inconsistent with
nonnegative coefficients. To check all tuple inequalities in
both examples, if one unrestricted coordinate occurs in a
subspace $U_i$, every row belongs to the span of the
corresponding images, using individual matrix units. Otherwise
a nonzero tuple reaches all $Q$ rows and occupies at most
the $P$ columns. The zero tuple has zero defect. These cases
give the claimed tests.
\end{proof}

In this last family every ordinary invariant of the pair of
tensors is constant while the exact graded cost is unbounded.
This is an information loss statement for the forgetful functor.
It does not exclude a proof by an ordinary matrix method supplied
with the missing grading data.

\subsection{Sharp small formats with torsion-free degrees}

The dimensions in Theorem~\ref{ma13:fixedsize} can be lowered
further. We determine the full answer when the two large sites
have dimension at most three and the grading group is torsion-free.
The number of physical degrees may still be arbitrary. In the
statement, a block $j\leftarrow i$ is present if
$\mathcal M_{ji}\ne0$. A diagonal block is invertible if its
linear space contains an invertible map.

\begin{thm}[Three-dimensional sites]\label{ma13:small}
Assume the setting of Theorem~\ref{ma13:graded}, with
$\Gamma$ torsion-free and $d\le3$.
\begin{enumerate}
\item If $P_B\ne P_V$, no finite returned pair suffices.
For the other assertions suppose $P_B=P_V$.
\item If just one grade occurs on $V$, the answer is the
ordinary minimum, at most $\max(1,d-1)$ whenever finite.
If exactly two grades occur, feasibility is equivalent to
invertibility of both diagonal blocks and the minimum is one.
\item With three distinct grades, if every diagonal block is
present the minimum is one. Otherwise a finite minimum exists
exactly when the grades are collinear, only the middle diagonal
block is absent, and every block between the middle and each
extreme is present in both directions. Write the grades in
order as $i_0,i_0+a u,i_0+(a+b)u$, with $a,b$ relatively
prime positive integers and $u\in G$ nonzero. Then the minimum
is exactly $a+b$.
\end{enumerate}
These answers apply equally to degeneration. In particular
a finite minimum greater than two forces $d=3$ and
$\dim C\ge5$. One fixed ordinary tensor of format $(3,3,5)$
realizes every minimum $N\ge2$ by varying its integer grades.
\end{thm}
\begin{proof}
The equality of grade counts follows from
Theorem~\ref{ma13:graded}. When $V$ is concentrated in one
grade only slices of degree zero can contribute. Each occupied
catalyst grade gives a separate ordinary matrix blow-up, so
Theorem~\ref{ma13:fixed} applies. In all cases where invertible
diagonal blocks exist, the product of their determinants is
a nonzero polynomial in the common coefficients of the
degree-zero slices. A single choice makes them all invertible
and gives an unassisted graded restriction.

Suppose a catalyst exists. Each vertex $i$ of the convex hull
of the first-site dual degrees must have an invertible blow-up
of its diagonal block. To see this, take a real functional
uniquely minimized there, and perturb it so that on the
finite auxiliary support it also has a unique minimum, say
at $k$. The only summands at total degree $i+k$ come from
the chosen grade and $H_k$, on both sides. One may work in
the real space of the finitely generated subgroup containing
all the degrees, which is free. With two or more points of
support in the degree list and $d\le3$, each such vertex
block has size at most two. Theorem~\ref{ma13:fixed} therefore
gives invertibility without enlargement. This proves the
two-grade case. If three distinct grades occur and a diagonal
is missing, the three grades must be collinear with only the
middle diagonal absent. Their positive gaps are rationally
proportional by their integral coordinates. Dividing their
integer lengths in the rank-one difference lattice by their
greatest common divisor gives the claimed $a,b,u$.

Let $S$ be the auxiliary support. For every $k\in S$, at the
total degree obtained by adding the middle grade to $k$ a
middle column needs some extreme row. Thus $k+a u\in S$
or $k-bu\in S$, with the corresponding block present.
The middle row gives the same alternatives with the arrows
reversed. Following one allowed successor successively on a
finite nonempty set produces a simple directed cycle. A cycle
has a positive number of steps of both kinds because $u$ has
infinite order. Its counts $l_+,l_-$ satisfy $a l_+=b l_-$,
so its length is at least $a+b$. Applying the argument to
columns and rows proves necessity of all four blocks and
the lower bound on the catalyst size.

Conversely put one copy at each degree $j u$,
$0\le j<a+b$. For each occupied $k$ exactly one of $k+a u$
and $k-bu$ is occupied. No two extremes occur in the same
total degree because their separation is $(a+b)u$. Thus
each nonempty total has either a single extreme and its
diagonal, or a middle and an extreme, with both off-diagonal
entries available. In the latter case the determinant is
minus the product of the off-diagonal entries, since the
middle diagonal is absent. Every block determinant is a
nonzero polynomial, hence they can be made nonzero
simultaneously. This proves the upper bound.

If $a+b>2$, the third site requires all five distinct
degrees $0,\pm au,\pm bu$ for the required blocks. For
attainment with $N\ge2$ use ordered row and column degrees
$0,1,N$. On indices $1,2,3$ take five slices
\[
 E_{11}+E_{33},\qquad E_{12},\qquad E_{21},\qquad
 E_{23},\qquad E_{32}.
\]
The grade of each slice label is the column degree minus
the row degree. These choices are allowed also when $N=2$
and some third-site grades coincide. The ordinary space
contains an invertible matrix, obtained by adding the first
three slices. The criterion gives exact graded cost $N$.
\end{proof}

\subsection{Full local supports and an equivariant test}
The third site of the output in Corollary~\ref{ma13:steffan}
has dimension one. Two changes of scope are useful. We can
require a genuinely tripartite output. We can also keep a symmetry
group at every site and ask which returned representations work.

\begin{cor}\label{ma13:three}
For every $t\ge2$ the two conclusions of
Corollary~\ref{ma13:steffan} hold with the source and target
respectively replaced by $T\bp D_3(t)$ and $J_A\bp D_3(t)$.
Both now have local ranks greater than one at all sites.
\end{cor}
\begin{proof}
A contraction at the third site of the new source gives a
block diagonal matrix with $t$ alternating blocks of size $d$.
Its rank is at most $(d-1)t$. The condition that every such
contraction have rank at most $(d-1)t$ is closed, by the
minors for each fixed covector. It is preserved by local maps,
since the third map changes the contracting covector and the
other maps cannot raise matrix rank. The target has a contraction
of rank $dt$, by taking every diagonal coefficient equal to one.
The returned pair of rank two works by tensoring the previous
maps with identities. The ranks follow by multiplication of the
local ranks, since $t\ge2$.
\end{proof}

Now let $G$ be a complex linear algebraic group. Use invariant
$T$, the ordinary symmetry and local intertwiners. The target is
still $J_A$ and the auxiliary is $E_H$. Fix a list of nonzero
finite-dimensional rational representations $H_1,\ldots,H_l$.
The list can contain reducible representations. Write
\[
 V_i'=V\otimes H_i,\qquad B_j'=B\otimes H_j,\qquad
 H(h)=\bigoplus_i H_i\otimes\C^{h_i}.
\]
The multiplicity spaces have trivial action. Define
$\mathcal L_{ji}\subseteq\operatorname{Hom}_G(V_i',B_j')$
as the image of $\operatorname{Hom}_G(H_i,C^*\otimes H_j)$
under composition with the map
$V\otimes C^*\otimes H_j\to B\otimes H_j$ induced by $T$.
Here one first tensors the chosen map with $1_V$.

\begin{thm}[Prescribed auxiliary representations]\label{ma13:group}
Fix a nonzero nonnegative integral vector $h$, omit all zero
indices, and put $D=d\dim H(h)$. A returned $E_{H(ph)}$ works
for some positive integer $p$ if and only if for every tuple
of ordinary subspaces $U_i\subseteq V_i'$,
\begin{equation}\label{ma13:linear}
 \sum_j h_j\dim\left(\sum_i\mathcal L_{ji}U_i\right)
        \ \ge\ \sum_i h_i\dim U_i .
\end{equation}
When this holds every $p\ge\max(1,D-1)$ works. The test is the
same for equivariant degeneration. On each fixed support the
possible multiplicities up to common enlargement are the positive
integer points of a rational polyhedral cone.
\end{thm}
\begin{proof}
Transposing a third-site map as in Theorem~\ref{ma13:fixed}
amounts to choosing an intertwiner
$H(h)\to C^*\otimes H(h)$. The resulting matrix runs through
\[
 \mathcal L(h)=\bigoplus_{i,j}\mathcal L_{ji}
       \otimes\operatorname{Hom}(\C^{h_i},\C^{h_j}).
\]
Indeed the blocks between two multiplicity labels are independent.
Invertibility suffices because the inverse of a bijective
intertwiner also intertwines. If every matrix is singular, the
determinantal obstruction survives the other two maps and
passage to the closure. Replacing $h$ by $ph$ is a matrix
blow-up of size $p$ of precisely this space.

On $\bigoplus_i U_i\otimes\C^{h_i}$ the dimension of the span of
all possible images is the left hand side of
\eqref{ma13:linear}, by independent rank-one multiplicity maps.
Conversely take any subspace $W$ and let $U_i$ be the span
of its projected coefficients on $V_i'$. The span of its images
is the very same direct sum of image spaces, since each such
coefficient can be selected separately and sent to any one
output multiplicity label. Moreover
$\dim W\le\sum_i h_i\dim U_i$. Thus \eqref{ma13:linear} is
equivalent to absence of a shrunk subspace. The matrix bound
in Theorem~\ref{ma13:fixed} supplies the assertion about $p$.
All dimensions entering the inequalities are bounded integers
independent of $h$ on this support. There are only finitely
many distinct inequalities, proving the cone assertion.
\end{proof}

For a finite group one can take the complete list of irreducibles
and consider all nonempty supports, by complete reducibility.
For a fixed list the possible dimension tuples in
\eqref{ma13:linear} can also be defined by finite rank conditions.
Choose full-column-rank basis matrices for the $U_i$ and take
the ranks of the concatenations of their images under bases
of the $\mathcal L_{ji}$. Each exact rank is specified by
vanishing minors and a finite disjunction of nonvanishing
minors. This gives an algebraic feasibility test for each tuple.
For a general algebraic group the theorem makes no assertion
that a bounded list suffices. In particular the infinite range
of torus weights is a real issue even in three dimensions,
as Theorem~\ref{ma13:small} shows.

\subsection{A general target when one end of the pair is saturated}
The output in the matrix calculation had a special factorization.
We now remove that hypothesis for exact restriction. The new
assumption concerns the local rank at only one end of the returned
pair. It lets us replace a bilinear system involving two unknown
local maps by linear equations and a single invertibility test.

Let $T,S$ be nonzero tensors of the same order over $\C$, with two
distinguished sites carrying $B,C$ and $B',C'$ respectively.
Use minimal local supports. The returned pair is on these sites
with factors $H,H^*$, and all other auxiliary factors are units.
Suppose $\dim B=\dim B'=d$. Choose the local maps $a$ on all
other sites and apply them to $T$. In a basis of the product of
the remaining output sites, write the resulting tuple and the
target tuple as
\[
    T_\nu(a):C^*\longrightarrow B,\qquad
    S_\nu:(C')^*\longrightarrow B'.
\]
Define the following matrix space by projection of a linear system,
\[
 \mathcal P(a)=
 \left\{F:B'\to B\,\middle|\,
 \exists\,Q:(C')^*\to C^*,\
 F S_\nu=T_\nu(a) Q\ \text{for every }\nu\right\}.
\]
The same $Q$ must work for every arrow $\nu$.

\begin{thm}[One saturated end and two saturated ends]\label{ma13:ends}
A returned pair of rank $p$ permits the exact conversion from
$T$ to $S$ if and only if some $a$ has
$\mathcal P(a)\otimes\operatorname{Mat}_p(\C)$ containing an
invertible matrix. In particular the following hold.
\begin{enumerate}
\item Some finite rank works exactly when for some $a$ every
$U\subseteq B'$ satisfies $\dim\mathcal P(a) U\ge\dim U$.
In this case every $p\ge\max(1,d-1)$ works. The same maps $a$
can be used for all those $p$.
\item If also $\dim C=\dim C'$, the returned pair can always
be cancelled, retaining the same $a$. This cancellation holds
over any field.
\end{enumerate}
\end{thm}
\begin{proof}
The equation for the remaining local maps, writing the last one
in transposed form, is
\[
   P(T_\nu(a)\otimes I_p)Q_p=S_\nu\otimes I_p
   \qquad\text{for all }\nu .
\]
The image of $P$ contains the images of the right hand sides.
They span $B'\otimes H$ by the local support convention.
Thus $P$ is invertible. Put $F_p=P^{-1}$. On taking blocks in
the auxiliary indices, the equations become
$(F_p)_{ij} S_\nu=T_\nu(a)(Q_p)_{ij}$ for every $i,j,\nu$.
Every block in $\mathcal P(a)$ has a lift to such a pair,
and different blocks can be lifted independently. This proves
both directions of the first assertion. The noncommutative
rank criterion used in Theorem~\ref{ma13:fixed} proves part one.

Under the second equality $Q_p$ is also invertible. Indeed it
is injective since the $S_\nu$ have zero common kernel. Regard
the two tuples as representations of the quiver with two vertices
and one parallel arrow for each $\nu$. We have an isomorphism
between $p$ copies of each representation. The Krull--Schmidt
theorem, for example \cite[Theorem~3.18]{ma13:KS}, gives
isomorphic single copies by comparing each indecomposable
multiplicity and dividing by $p$.

For completeness the cancellation argument can be proved directly.
Every representation splits into indecomposables by induction on
total dimension. On an indecomposable, a noninvertible endomorphism
is nilpotent, since the stabilized kernel and image of its powers
are complementary subrepresentations. The sum of two nonunits
cannot be a unit. Otherwise multiply by the inverse of that sum
on the left to write $1=x+y$ with both nonunits, whereas $1-x$
is a unit by the finite geometric series. Induct on the number of
summands. In two decompositions of the same object, projecting
from a fixed indecomposable summand of the first through all
summands of the second and back gives a sum equal to its identity.
Some composite is a unit, so the corresponding projection embeds
this summand as a direct summand of an indecomposable and hence
is an isomorphism onto it. The chosen first summand can replace
that second summand while keeping the others, since its projection
there is invertible. Quotient by the common summand and repeat.
This proves the asserted uniqueness over any field. The two
invertible maps of the resulting single-copy isomorphism solve
the original equations with $p=1$.
\end{proof}

In particular a strict local rank loss at one or both ends is
necessary for any advantage in ordinary spaces. When $d\le2$,
even one saturated end suffices for cancellation, by part one.
Corollary~\ref{ma13:steffan} is sharp at $d=3$. This argument
concerns exact conversions. For varying maps in a degeneration
the inverse matrix can develop poles.

\begin{cor}[One saturated end with symmetry]\label{ma13:endsgroup}
Let the tensors be invariant under a complex linear algebraic
group, with all maps required to intertwine, and take the list
and multiplicities of Theorem~\ref{ma13:group}. For fixed
equivariant maps $a$, define $\mathcal P_{ji}(a)$ to consist of
the intertwiners $F:B'\otimes H_i\to B\otimes H_j$ admitting an
intertwiner $Q:(C')^*\otimes H_i\to C^*\otimes H_j$ such that
\[
 F(S_\nu\otimes 1_{H_i})=(T_\nu(a)\otimes 1_{H_j})Q
                    \qquad\text{for all }\nu .
\]
The criterion \eqref{ma13:linear} holds for this general target
with $V_i'=B'\otimes H_i$, $\mathcal L_{ji}=\mathcal P_{ji}(a)$,
and $D=d\dim H(h)$. It decides exact return up to common
amplification for this $a$. The same bound for $p$ applies.
\end{cor}
\begin{proof}
The inverse of the saturated map is equivariant. Decomposing
both it and the transposed last map into multiplicity blocks
gives exactly the displayed equations. The individual arrows
need not be intertwiners since the basis of the remaining
output tensor product can be arbitrary. Requiring all the
equations together is basis independent. The allowed inverse
space is exactly
$\bigoplus_{i,j}\mathcal P_{ji}(a)\otimes
\operatorname{Hom}(\C^{h_i},\C^{h_j})$ by independent lifting.
The subspace and amplification argument of
Theorem~\ref{ma13:group} therefore applies verbatim to this
matrix space.
\end{proof}

\subsection{What a diagonal source can do for pencils}
The pair in Appendix~4.D of \cite{ma13:VS} is more restrictive
than an arbitrary tripartite catalyst. The distinction matters
even for matrix pencils. We give the full comparison for the
orientation in which the two-dimensional site does not receive
the returned pair.

\begin{prop}\label{ma13:pencil}
Let $S$ be a nonzero complex tripartite tensor of first local
rank at most two. For any $p\ge1$, with $E_p$ on sites two and
three, the following equivalences hold.
\begin{align*}
 D_3(r)\bp E_p\ \text{restricts to } S\bp E_p
     &\quad\Longleftrightarrow\quad r\ge\operatorname R(S),\\
 D_3(r)\bp E_p\ \text{degenerates to } S\bp E_p
     &\quad\Longleftrightarrow\quad r\ge\underline{\operatorname R}(S).
\end{align*}
\end{prop}
\begin{proof}
In first local rank one the assertions follow by cancelling $p$
in a matrix rank inequality. Otherwise write $S$ as a pencil
on minimal supports of dimensions $b,c$ at the other sites.
The pencil of $S\bp E_p$ is a block sum of $p$ identical
pencils in the same two variables. In the rank formula of
Grigoriev, Ja'Ja' and Teichert
\cite[Proposition~5.1 and Theorem~5.3]{ma13:BL}, see also
\cite{qs13:Ja}, each left or right singular block of index $e$
contributes $e+1$. The regular part contributes its size plus
the largest, over all eigenvalues, of the number of Jordan
blocks of size at least two there. Use one common change of
variables making the regular leading coefficient invertible.
All singular multiplicities, the regular size and every count
before taking the maximum are multiplied by $p$. Hence
\[
         \operatorname R(S\bp E_p)=p\operatorname R(S).
\]
The source has rank $rp$ by expansion and the second local
rank. This proves necessity for exact restriction. For
degeneration the border rank of $S$ is $\max(b,c)$ by the
dimension argument of Corollary~\ref{qs13:format} and the local
rank bound. The two aided local ranks of the target are $pb,pc$.
They cannot exceed $pr$, proving the second necessity. Both
converses follow by adjoining the identity on the pair to the
unassisted maps or their limiting family.
\end{proof}

Thus for this orientation the advantage quantified later in
Theorem~\ref{qs13:main} can require a more general resource.
For instance the pencil of local ranks $2,b,b+1$ in
Section~\ref{qs13:sec} has rank $b+2$, so at length one even
an arbitrary catalyst requires that many diagonal terms.
For a strict difference one may instead take the regular pencil
$I_4+t(J_2(0)\oplus J_2(0))$, with $J_2(0)$ the nilpotent
Jordan block. Its rank is six by the same formula. Its largest
local rank and border rank are four. A diagonal of size five
therefore suffices with a general catalyst by
Theorem~\ref{qs13:main}, whereas no returned pair on sites
two and three, of any finite rank, suffices for exact restriction.

\section{Cancellation at a single saturated site}\label{sat13:sec}

What happens when the number of terms of the input diagonal
equals just one of the local ranks? The centroid argument in
Theorem~\ref{ex12:sat} used equality at all sites. At a single
site the corresponding matrix is still invertible, but it acts
on the space of slices of the catalyst. Its entries need not
commute. We will use a simple module over their algebra and
a product map of minimal ranks. This argument also explains
the role of the coefficient field.

For a tensor $X$ at $k\ge2$ sites write $\rk_i X$ for its
one-site flattening rank, $\operatorname{R}_K(X)$ for ordinary
tensor rank, and $D_k(r)$ for the diagonal with $r$ terms.
Throughout this section all tensor products regroup corresponding
sites in ordinary vector spaces. Let $\overline K$ be an algebraic
closure. A catalyst is any finite nonzero tensor over the indicated
field. The local maps are linear, and return the same tensor as an
independent factor.

\begin{thm}[A saturated site suffices]\label{sat13:main}
Over any field $K$, if $\rk_i X=r>0$ at one site, then
\[
 \exists\, Y\ne0:\quad X\bp Y\ord D_k(r)\bp Y
 \quad\Longleftrightarrow\quad
 \operatorname{R}_{\overline K}(X)=r .
\]
In particular over an algebraically closed field the same task
without the catalyst is possible whenever the displayed one is.
The same criterion governs every power at size $r^n$.
\end{thm}

\subsection{Scalar extension with exact return}
The following observation concerns existence with no bound imposed
on the size of the catalyst. It is important at small finite fields.
\begin{lem}\label{sat13:field}
For any extension $K'/K$, a catalytic restriction between two
given tensors over $K$ exists over $K'$ if and only if one exists
over $K$.
\end{lem}
\begin{proof}
Extension of scalars gives one implication. In the other direction
fix the auxiliary dimensions in a solution and one nonzero
auxiliary coordinate. The entries of the maps and of the catalyst
satisfy finitely many polynomial equations over $K$, including
the equation making that coordinate invertible by adjoining its
inverse. The ideal is proper since there is a solution. A maximal
ideal in the quotient has residue field finite over $K$ by
Zariski's lemma. Thus we can take the maps and the auxiliary
tensor $Y$ over one finite extension $E/K$.

View a tensor of format $(d_i)$ as the multilinear form in $k$
lists of covector coordinates. Fix a nonzero $K$-linear functional
$\lambda:E\to K$. Replace $Y$ by the multilinear form
$\lambda(Y(z_1,\ldots,z_k))$ on the $K$-spaces underlying the
lists $z_i\in E^{d_i}$. This form is nonzero, since scaling one
argument lets any nonzero value range over $E$. When an external
tensor $T$ has coefficients in $K$, applying this replacement to
$T\bp Y$ gives exactly $T$ times the replacement of $Y$ with
sites regrouped. Indeed each local list now consists of one
$E^{d_i}$ for each external coordinate and the coefficients of
$T$ pass through $\lambda$. Use the $E$-linear substitutions of
the original restriction as $K$-linear substitutions on these
lists and apply $\lambda$ to the multilinear identity. This
gives the required restriction with the replacement returned
unchanged. The proof uses no separability of $E/K$.
\end{proof}

\subsection{The algebra of product maps preserving a slice space}
For a subspace $L\subseteq\bigotimes_{j=1}^s H_j$ let $\mathcal M$
consist of tuples of endomorphisms of the $H_j$ whose product map
preserves $L$. We identify tuples with their product maps when
acting on vectors. Their restrictions span a unital algebra
$\mathcal A\subseteq\operatorname{End}(L)$ by closure under
composition. The support of a subspace at site $j$ is the span of
all contractions of its vectors by covectors at the other sites.
It is the least space at that site needed to contain the subspace.

\begin{lem}[Product coefficients after compression]\label{sat13:corner}
Suppose the field is algebraically closed and $L\ne0$.
There is a nonzero simple $\mathcal A$-submodule $S$ of $L$ and
a tuple $E\in\mathcal M$ with $E(S)\ne0$ having this property.
Let $M(x)=\bigotimes_{j=1}^s M_j(x_j)$ lie in $\mathcal M$ for
all $x_j\in V_j^*$, with each $M_j$ linear in its own argument.
For every $g\in\mathcal M$ the map
\[
 x\longmapsto E M(x) g E|_S
\]
is either identically zero or a fixed nonzero linear map times
a product of scalar linear forms in the separate $x_j$. Moreover
$E g_0 E|_S\ne0$ for some $g_0\in\mathcal M$.
\end{lem}
\begin{proof}
Take a nonzero invariant subspace of minimal dimension for $S$.
Among tuples $E$ nonzero on $S$ choose one minimizing the product
of the ranks of its ambient factors $E_j$. The identity is a
candidate. Since $\mathcal A E(S)=S$ by simplicity, $E\mathcal A
E(S)\ne0$, which gives $g_0$ by spanning.

Set $T_j(x_j)=E_jM_j(x_j)g_j$ and $T(x)=\bigotimes_jT_j(x_j)$.
Whenever $T(x)E|_S\ne0$, the tuple $T(x)E$ lies in $\mathcal M$
and each factor has rank at most $\rk E_j$. Minimality forces
equality in every factor. Thus $T_j(x_j)$ is invertible on
$\operatorname{im} E_j$. Also $T(x)$ maps $E(S)$ into itself
since $M(x)g$ preserves $S$. By injectivity there it maps $E(S)$
onto itself. If $W_j$ is the support of $E(S)$ at site $j$,
then $T_j(x_j)$ maps $W_j$ onto $W_j$. Indeed the support of
the image is contained in $T_j(x_j)W_j$, and the dimensions
agree.

Fix one tuple $x^0$ for which the map is nonzero, if it exists.
Vary only $x_j$. In the nonzero case we have just proved
invertibility on $W_j$. In the zero case the other factors are
invertible on their respective images of $E_l$, so $T_j(x_j)$
alone annihilates the $j$th support of $E(S)$, by contracting
the other legs. Consequently the linear space of restrictions
to $W_j$ consists of zero and invertible endomorphisms. Over an
algebraically closed field such a space has dimension at most
one. For two invertibles $A,B$, an eigenvalue of $A^{-1}B$
gives a singular $B-\lambda A$, necessarily zero. Hence on
$W_j$ we have $T_j(x_j)=l_j(x_j)T_j(x_j^0)$ for a linear form
$l_j$. Multiplying the identities on $\bigotimes_j W_j$ proves
the assertion. No idempotence of $E$ is required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sat13:main}]
By Lemma~\ref{sat13:field} work over the algebraic closure.
Place the saturated site first. Let $U\subseteq\bigotimes_{j=1}^s V_j$
and $L\subseteq\bigotimes_{j=1}^s H_j$, $s=k-1$, be the spaces
of slices of $X,Y$ at that site. Thus $\dim U=r$ and $L\ne0$.
The slice space of a regrouped product is the tensor product
of the slice spaces by independent contraction. The maps on the
last $s$ sites take the source slice space onto a space containing
$U\otimes L$, since the first-site map merely makes linear
combinations of slices. The source slice space is a direct sum
of $r$ copies of $L$, with a common diagonal label on all remaining
sites. Both spaces have dimension $r\dim L$. We obtain an
isomorphism
\[
 M:L^{\oplus r}\ \xrightarrow{\ \sim\ }\ U\otimes L.
\]

Fix a basis $u_b$ of $U$. On the $a$th copy of $L$ the last-site
maps are a product of maps $H_j\to V_j\otimes H_j$ obtained by
inserting the fixed label $a$. Contract all $V_j$ by a product
covector $x=\bigotimes x_j$. The resulting tuple $M_a(x)$ is
in $\mathcal M$, with the separate linear dependence of
Lemma~\ref{sat13:corner}. On $L$ we have
\[
 M_a(x)=\sum_b x(u_b)M_{ba}.
\]
The matrices $M_{ba}$ lie in $\mathcal A$ because restrictions
of product covectors span $U^*$. The block matrix $M$ belongs
to $\operatorname{Mat}_r(\mathcal A)$ and so does its inverse
$B$ by Cayley--Hamilton on $L^{\oplus r}$.

Take $S,E,g_0$ as in Lemma~\ref{sat13:corner}. For any column
index $c$ the inverse identity gives
\[
 x(u_c)\,E g_0 E|_S
       =\sum_a E M_a(x) B_{ac} g_0 E|_S .
\]
Expand $B_{ac}g_0$ on $L$ as a linear combination of restrictions
of tuples $g\in\mathcal M$. For each resulting term every scalar
matrix coefficient on $S$ is a multilinear form belonging to $U$
by the expansion of $M_a(x)$. By the lemma that coefficient is
also zero or decomposable in the $V_j$. Apply a scalar matrix
coefficient nonzero on $E g_0 E|_S$. This expresses $u_c$ in
the span of decomposable vectors \emph{inside} $U$. It follows
that $U$ has a basis of $r$ such vectors. Expanding $X$ in this
basis at the saturated cut proves rank at most $r$ and the
flattening gives equality. Conversely, a rank expression of
length $r$ gives a restriction from $D_k(r)$, as required.

At length $n$, equality of rank with $r^n$ means that the slice
space $U^{\otimes n}$ is spanned by vectors decomposable across
the $s$ regrouped sites. On the last $n-1$ copies contract by
a product covector nonzero on some tensor of $U^{\otimes(n-1)}$.
This sends the entire space onto $U$, and each spanning vector
to zero or a product vector on the remaining copy. Thus the
original rank equals $r$. The reverse implication follows by
tensoring and the first part applies to each length.
\end{proof}

\subsection{Counting the field obstruction in a four-party format}
The algebraic closure in Theorem~\ref{sat13:main} is necessary.
We quantify the effect in format $3\times2\times2\times2$ over
$\mathbf F_q$. We count three-dimensional slice spaces, so a
change of basis at the first site is immaterial. The three
other sites remain labelled and have fixed bases. We require
their supports to have dimension two. The question is when a
three-term diagonal suffices for the tensor having that slice
space, with or without an auxiliary state.

\begin{prop}\label{sat13:census}
Put $s=q+1$, $a=sq(q-1)$, $b=sq$, $c=q^2-q$. The numbers
admitting a three-term input without assistance, only after
splitting a conjugate pair, and only after splitting a conjugate
triple, respectively, are
\[
 \begin{aligned}
 N_1&=(a^3+9a^2b+18ab^2+6b^3)/6+3s^3q^2,\\
 N_2&=s^3(c^3+3qc^2)/2,\qquad
 N_3=(q^3-q)^3/3 .
 \end{aligned}
\]
Exactly $N_1+N_2+N_3$ admit a returned catalyst at size three.
In the second and third cases a catalyst of respective site
dimension two and three suffices.
\end{prop}
\begin{proof}
Over the algebraic closure the product rays form the Segre
variety of triples of projective lines. By the theorem we need
a projective plane spanned by three of these points. A line
through two distinct such points contains a third precisely when
the endpoints differ in just one coordinate. Indeed in the
opposite case flattening at a differing site gives rank two for
every combination with both coefficients nonzero.

If the plane contains such a product line and another product
point, the latter must differ from both fixed coordinates of
the line, by the full supports. Thus the plane contains exactly
that line and the isolated point on the Segre variety. Every
other point lies strictly between the isolated point and a point
on the line, where the preceding rank test applies. Both the
line and the isolated point are Frobenius invariant. This gives
$3s^2$ choices of line and $s q^2$ choices of point. All these
planes admit a rational product basis.

Otherwise there are exactly three product points. Indeed a fourth
would give a relation $\sum_{i=1}^4 \alpha_i v_i\otimes w_i\otimes
z_i=0$ with all coefficients nonzero because no three are
collinear. The $v_i$ span a plane in the vector-space sense.
Thus the $w_i\otimes z_i$ span a space of dimension at most two
by the two independent relations obtained by contraction. It
cannot have dimension one since both remaining supports are full.
The projective line through these two-factor products cannot
consist of products, again by the full supports. It contains
exactly two product rays. Grouping the relation according to
these rays shows that each occurs at least twice, hence exactly
twice, with the associated first coordinates proportional within
each pair. This repeats two of the original product points, a
contradiction.

Count the possible Frobenius permutations of the three points.
For three ordered rational points, each coordinate has either
three distinct entries ($a$ choices) or a specified equal pair
($b$ choices). A pair cannot repeat in two coordinates, since that
would give a product line or coincident points. Choosing the
coordinates with a repeated pair and assigning distinct pairs
to them gives the four terms in the first numerator. Divide by
six. With one rational point and a conjugate pair, choose the
rational point in $s^3$ ways. In each coordinate the first
conjugate has either $c$ nonrational choices or $q$ rational
choices different from the fixed point. At most one coordinate
can be rational. Divide by two. With a three-cycle every
coordinate must have degree three, giving $q^3-q$ choices and
division by three. Conversely each counted triple spans a plane
with the required supports and without a product line, since a
plane with a line and three spanning product points has two on
that line. Each invariant plane descends, for instance by
uniqueness of its reduced row echelon matrix. The last two types
have fewer than three rational product rays, but become spanned
after the indicated extensions. Apply the explicit field descent
in Lemma~\ref{sat13:field} with a one-dimensional initial catalyst.
\end{proof}

For comparison Bremner and Hu \cite[Tables~9 and~10]{sat13:BH}
enumerate ordinary binary tensors and group orbits. We count
slice spaces with full supports and test the change of base
field at the saturated threshold. At $q=2$ the three counts
are $1548,432,72$. Thus $504$ additional spaces admit exact
catalysis at size three. This accounts for $504\cdot168=84672$
ordered tensors, since the number of ordered bases of each
space is $(8-1)(8-2)(8-4)$. See Section~\ref{check13:sec} for
the finite computation.

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Activation, size and participation}}
{\centering\small\scshape Activation, size and participation\par}\nopagebreak
\section{A GHZ-source case of the question of Chen and collaborators}\label{qs13:sec}

The conclusions of Chen, Chitambar, Duan, Ji and Winter
\cite[p.~4 of the preprint, following Theorem~12]{ex12:cat}
ask for criteria for multi-copy and catalytic stochastic conversion.
They single out generalized GHZ sources and ask also when a target
admits an activation from a source for which the single-copy task
fails. These questions are unnumbered. Their Theorems~11 and~12
give specific positive examples. Here we answer the GHZ-source
question on an entire class of targets, including every
three-party tensor with one qubit. We keep the distinction between
a rate and attainment at a finite power.

\subsection{Finite thresholds}
Use nonzero complex pure tensors of the same order $h\ge2$.
Normalize only when interpreting them as states. Write $D_h(s)$
for a generalized GHZ state of size $s$, the sum of the $s$ equal-index
words. Invertible local changes and nonzero coefficients on those
words do not change the conversion problem. A successful product
of local linear maps can be implemented with positive probability
by rescaling its factors to contractions. Conversely a successful
stochastic local protocol to a pure output has at least one
nonzero product branch with that output, after refining its local
Kraus operators, since a sum of positive operators of rank one
in total has all its terms supported on that same line.

For $D_h(s)$ to produce $X$, the three exact tests are
\begin{align*}
 \mathrm{SLOCC}\quad &X\ord D_h(s),\\
 \mathrm{SMLOCC}\quad &\pow Xl\ord D_h(s^l)
                                      \quad\text{for some }l\ge1,\\
 \mathrm{SELOCC}\quad &X\bp Y\ord D_h(s)\bp Y
                              \quad\text{for some finite }Y\ne0 .
\end{align*}
The catalyst is returned as a separate pure factor on success.
The copy count is the same on both sides of the middle test.
Failure probability and implementation cost of the catalyst are
not charged. Put
\[
 d=\max_i\rk_i X,\qquad R=\operatorname{R}(X),\qquad
 a=\lim_{l\to\infty}\operatorname{R}(\pow Xl)^{1/l}.
\]
Here $\rk_i$ is the rank of flattening at a single site. Ordinary
rank is the SLOCC threshold by \cite[Observation~1]{ex12:cat}.
Let $s_{\rm M}$ and $s_{\rm E}$ be the least integer source sizes
passing the second and third tests.

\begin{thm}[Two exact thresholds]\label{qs13:main}
If $a=d$, then for every $n\ge1$,
\[
 \boxed{\quad s_{\rm E}(\pow Xn)=s_{\rm M}(\pow Xn)=
 d^n+\mathbf{1}_{\{R>d\}} .\quad}
\]
In particular, some GHZ source admits both activations for $X$
but fails the single-copy test exactly when $R\ge d+2$.
All such source sizes are then $d+1,\ldots,R-1$.
More generally, the following bounds hold without $a=d$:
\begin{equation}\label{qs13:bracket}
 \lceil a\rceil\ \le\ s_{\rm E}(X)\ \le\ s_{\rm M}(X)\
                 \le\ \min\{R,\lfloor a\rfloor+1\}.
\end{equation}
Thus both thresholds equal $\lceil a\rceil$ for nonintegral $a$.
Given $a$ and $R$, the only undecided case of this numerical
test is an integer $a$ with $d<a<R$.
\end{thm}
\begin{proof}
If a catalyst $Y$ works, reuse it $l$ times and contract it by a
product functional nonzero on it. Thus
$\operatorname{R}(\pow Xl)\le s^l\operatorname{R}(Y)$.
Taking roots proves $a\le s$. The multi-copy test implies the
catalytic test by \cite[Theorem~10]{ex12:cat}. Explicitly, with
$D=D_h(s)$ take the direct sum
\[
 Y=\bigoplus_{j=0}^{l-1}\pow D{l-1-j}\bp\pow Xj .
\]
In $D\bp Y$ and $X\bp Y$ match the mixed terms by reordering
factors. The two remaining summands are compared by the given
$l$-copy conversion. Every integer $s>a$ works at all sufficiently
large powers by the definition of $a$. Taking $s=R$ works at
length one. These facts prove \eqref{qs13:bracket}.

We record the equality test for powers explicitly. Fix a site of
rank $d$ and let $U$ be the image of contraction there, a
$d$-dimensional subspace of the tensor product of all other sites.
Then $R=d$ if and only if $U$ is spanned by product tensors.
Indeed a minimal expression of length $d$ supplies such a spanning
set. Conversely expand $X$ in a product basis of $U$, meaning a
basis consisting of product tensors. The coefficients on the
distinguished site give a rank decomposition. If
$\operatorname{R}(\pow Xn)=d^n$, the analogous image
$U^{\otimes n}$, regrouped by sites, is spanned by products.
Choose a product covector $\lambda$ on the remaining sites nonzero
on $U$. Evaluating the last $n-1$ copies by
$\lambda^{\otimes(n-1)}$ sends that image onto $U$, because a
vector of $U$ with value one may be used in every discarded copy.
Every regrouped product goes to a product or zero. Thus $R=d$.
The reverse implication follows by tensoring and the flattening
lower bound.

For $\pow Xn$ the site in question has rank $d^n$ and the
asymptotic rank is $a^n$ by passing to a subsequence. When $a=d$,
Theorem~\ref{sat13:main} excludes SELOCC at $s=d^n$ unless ordinary
rank is $d^n$. The preceding paragraph decides that condition.
The two bounds in \eqref{qs13:bracket} now coincide or differ
by precisely the excluded endpoint, proving the formula.
The interval of activating source sizes follows by intersecting
the two positive tests with $s<R$.
\end{proof}

This result uses saturation and the geometry of product vectors.
It does not require the adelic comparison. The value of the ordinary
asymptotic rank alone misses the obstruction. For example $D_h(2)$
and $W_h$, $h\ge3$, both have asymptotic rank two, whereas the
exact thresholds are two and three respectively. This comparison
alone says nothing about what could be proved by other methods
if the whole tensors were supplied.

\subsection{All matrix pencils and a range of higher formats}
There is an explicit range where no prior computation of the
asymptotic rank is necessary. The border-rank input is classical
in the study of secants of Segre varieties, see Catalisano,
Geramita and Gimigliano \cite[Theorem~3.1 and erratum]{qs13:CGG}
and Abo, Ottaviani and Peterson
\cite[Proposition~4.3 and Theorem~4.4]{qs13:AOP}.
We include a differential argument to cover the threshold
conventions directly.

\begin{cor}[A dimension criterion]\label{qs13:format}
Pass to the minimal local supports and order their dimensions
as $d_1\le\cdots\le d_h=d$. If
\begin{equation}\label{qs13:range}
 d\ \ge\ \prod_{i<h}d_i-\sum_{i<h}(d_i-1),
\end{equation}
the formulas of Theorem~\ref{qs13:main} with $a=d$ apply.
In particular they classify every GHZ-source conversion of these
two kinds to a complex $2\times m\times n$ tensor, for all $m,n$.
\end{cor}
\begin{proof}
Write $U=\bigotimes_{i<h}\C^{d_i}$, $b=\dim U$ and
$t=1+\sum_{i<h}(d_i-1)$. Consider the polynomial map
\[
 ((x_{ij})_{i<h,\,j\le d},(y_j)_{j\le d})\longmapsto
       \sum_{j=1}^d u_j\otimes y_j,\qquad
 u_j=\bigotimes_{i<h}x_{ij},\qquad y_j\in\C^d.
\]
At $y_j=e_j$ its derivative contains, for each $j$, the
subspace
\[
 \big(\operatorname{span}(u_1,\ldots,u_d)+T_j\big)\otimes e_j,
\]
where $T_j$ is the span of the variations of a single factor in
$u_j$. For nonzero factors $\dim T_j=t$, as seen in bases
starting with $x_{ij}$ at each site. Fix $j$. To make the displayed
sum all of $U$ before adjoining $e_j$, take $u_j$ to be the first
basis word. The $b-t$ other basis words outside $T_j$ can be
assigned to distinct remaining indices by $d-1\ge b-t$. This
proves the spanning condition for this $j$ on a nonempty
Zariski open set by a nonvanishing maximal minor. Intersect the
$d$ open sets in the irreducible affine parameter space of the
$x_{ij}$. At a point of the intersection the derivative is
surjective. The image therefore contains a Euclidean open set
by the submersion theorem, and is Zariski dense.

Consequently the entire format lies in the closure of the locus
of tensors of rank at most $d$. The polynomial span argument in
Theorem~\ref{alg12:alg} gives $a\le d$ without any equality of
the other local ranks. The largest local rank gives $a\ge d$.
For a pencil with all local dimensions at least two the ordered
dimensions are $2,b',d$, and the right hand side of
\eqref{qs13:range} equals $b'$. A dimension one reduces the
pencil to a matrix, with equal ranks at its remaining sites.
\end{proof}

For matrix pencils the ordinary rank needed in the test is given
by Ja'Ja' \cite{qs13:Ja}, see also Chitambar, Miller and Shi
\cite[Lemma~4]{pc11:CMS}. Here is a direct family in which only
one site has the maximum rank. Take $b\ge3$, let $e,f$ be a
basis of $\C^2$, and take a $(b+1)$-dimensional final site.
Use as the $b+1$ slices in $\C^2\otimes\C^b$ the vectors
\[
 e\otimes u_1,\quad e\otimes u_2+f\otimes u_1,\quad
 e\otimes u_j\ (3\le j\le b),\quad f\otimes u_b
\]
for a basis $u_1,\ldots,u_b$. These independent vectors give
local ranks $2,b,b+1$. A product in their span must have zero
coefficient on the second vector, since the first two columns
of its matrix have determinant minus the square of that
coefficient. The product-spanning criterion therefore forces
ordinary rank greater than $b+1$. Splitting the second vector
into two proves rank $b+2$. Both thresholds at power $n$ are
$(b+1)^n+1$. This family falls outside the equal-local-rank
hypothesis of Theorem~\ref{ex12:sat}.

\subsection{The sharp source and the number of copies for single excitations}
Theorem~12 in \cite{ex12:cat} supplies a two-copy protocol from
size $h-1$ for $h\ge5$, and the paragraph following its proof
observes the smaller sufficient size $\lceil\sqrt{3h-2}\rceil$.
By their exact rank for two copies this latter size is optimal
at that fixed length. Our comparison instead allows the common
length to vary. The asymptotic rate from GHZ to $W$ is already
known from Yu, Guo and Duan \cite{alg12:YGD} and Vrana and
Christandl \cite{VCTree}. We use the finite estimates to quantify
how far one must go to reach the smallest admissible source.

\begin{cor}[Activation at the optimal source size]\label{qs13:w}
For $h\ge3$ and $n\ge1$, the least source size passing either
SMLOCC or SELOCC for $\pow{W_h}n$ is $2^n+1$.
At $n=1$ a single-copy failure with both activations occurs
exactly at source sizes $3\le s<h$. In particular size three
already gives both activations for every $h\ge4$.

Let $L_{h,n}$ be the least common power for SMLOCC at this
optimal size. Put $\alpha_n=\log(1+2^{-n})$. Then
\begin{equation}\label{qs13:copies}
 \frac{\log(h/2)}{\alpha_n}
 \ \le\ L_{h,n}\ \le\
 \min\{l\ge1:e^{\alpha_n l}\ge (h-1)nl+1\}.
\end{equation}
For each fixed $n$ as $h\to\infty$,
\[
 L_{h,n}=\frac{\log h+O_n(\log\log h)}{\alpha_n}.
\]
\end{cor}
\begin{proof}
Corollary~\ref{ex12:w} and its proof give $a(W_h)=2$,
$\operatorname{R}(W_h)=h$ and the bounds
\[
 (h-1)2^k-h+2\le\operatorname{R}(\pow{W_h}k)
          \le ((h-1)k+1)2^k .
\]
The threshold assertions follow from Theorem~\ref{qs13:main}.
The relevant test at length $l$ is
$\operatorname{R}(\pow{W_h}{nl})\le(2^n+1)^l$.
Dividing the lower estimate by $2^{nl}$ gives at least
$h-1-(h-2)/2=h/2$. The upper estimate supplies the sufficient
inequality in \eqref{qs13:copies}. For fixed $n$ take
$l=\lceil(\log h+2\log\log h)/\alpha_n\rceil$ for all large $h$.
The exponential is at least $h(\log h)^2$, while the required
right hand side is $O_n(h\log h)$. This proves the asymptotic.
\end{proof}

The interval $3\le s<h$ answers the activation question for
GHZ sources and these targets. The multi-copy and catalytic
tests for arbitrary sources, and the equality case left in
\eqref{qs13:bracket}, are separate questions. Nothing here gives
a bound on success probability uniform in $h$ or an optimal
catalyst dimension.

\subsection{How many parties have to share the catalyst?}\label{pa13:sec}
An unrestricted auxiliary vector and an EPR pair are opposite
ends of a natural family of constraints. Call a site active if
the local rank of the auxiliary vector there exceeds one. A
site of rank one contributes a fixed nonzero factor, which can
be removed on input and output by insertion and contraction.
No factorization is assumed among the active sites. Work over
$\C$ with exact return and positive success probability.

For $h\ge3$ let $c_m(X)$ be the least $r$ such that $D_h(r)$
produces $X$ when the auxiliary has at most $m$ active sites.
Thus $c_0=c_1$ is ordinary rank, $c_2$ allows a pair on any
edge, and $c_h$ is unrestricted. The following gives an exact
answer at every intermediate budget for a single excitation.
It also gives a lower bound for tensor powers and a different
one for direct sums. The distinction is essential because a
direct sum has a common label on all sites.
\begin{thm}[Number of participating parties]\label{pa13:main}
For $0\le m\le h$ one has
\[
 c_m(W_h)=
 \begin{cases}
 h,&m\le2,\\
 h-m+3,&3\le m\le h .
 \end{cases}
\]
For $n\ge1$, $3\le m\le h$, and $D=2^n$ one has
\begin{equation}\label{pa13:power}
          c_m(\pow{W_h}n)\ \ge\ (h-m)(D-1)+D+1 .
\end{equation}
For $m=2$ the lower bound is $(h-2)(D-1)+D$.
In particular for $h\ge4$ the unrestricted optimum $2^n+1$
requires participation of every party at every length.
\end{thm}
\begin{proof}
For a lower bound, choose $h-m$ sites on which the auxiliary
has rank one, allowing further inactive sites among the remaining
$m$. Here $m\ge2$. At any chosen inactive site the image of the
source with the returned vector $Y$ can be written
$\sum_{j=1}^r v_j\otimes Z_j$. For each label $j$, the vector
$Z_j$ is obtained from $Y$ by the local maps at the other sites
with that label inserted. In particular, contracting so as to
kill $l$ of the $v_j$ leaves a restriction from a diagonal with
at most $r-l$ labels and the same $Y$ on the remaining sites.
One absorbs each scalar into one of those local maps.

At length $n$ the $v_j$ span the full $D$-dimensional output
space at the chosen site. Select $D-1$ whose projections modulo
the all-zero basis vector form a basis of the quotient. There
is a covector annihilating all of them and taking value one
on that basis vector. The contracted target on the other sites
is locally equivalent to $\pow{W_{h-1}}n\bp Y$. Indeed the
empty slice is $\pow{W_{h-1}}n$, and the other slices apply,
on a single remaining site, products of the operators taking
$e_1$ to $e_0$ and $e_0$ to zero at the positions of a nonempty
subset. The resulting sum with constant term one is invertible,
since the operators commute and square to zero. Apply its inverse
on that local output, leaving $Y$ unchanged. This is the
substitution argument of \cite[Theorem~8]{ex12:cat} with inactive
sites specified, compare also \cite[Proposition~4.D.4]{ma13:VS}.

Repeating gives an input of size at most $r-(h-m)(D-1)$ for
$\pow{W_m}n$ with the remaining catalyst. For $m\ge3$ use
Corollary~\ref{qs13:w}. For $m=2$ the output is a matrix of
rank $D$ and the auxiliary matrix rank cancels. These prove
the bounds, including $h$ for $m\le2$ at $n=1$ by monotonicity.
The ordinary $h$ terms give this last upper bound.

Now suppose $n=1$ and $m\ge3$. Choose any $m$ sites.
On these sites use the three-label conversion to $W_m$ with
some returned vector $Y$ from Corollary~\ref{qs13:w}. On all
other sites send each of those three labels to $e_0$. For
each of the $h-m$ remaining positions use one additional label.
On that label produce the product word with a single excitation
at this position and pass $Y$ through unchanged. All prescriptions
extend linearly since labels occupy independent input summands.
The terms sum to $W_h\bp Y$. This gives the matching upper bound.
For $h\ge4$, taking $m=h-1$ in \eqref{pa13:power} adds
$D-1>0$ to the unrestricted minimum, proving the last assertion.
\end{proof}

For example a source with four terms can produce $W_{10}$
with exact return if and only if at least nine active sites
are allowed. At length two the unrestricted optimum is five,
whereas permitting just nine active sites requires at least
eight terms. No lower bound here depends on a dimension limit
for the allowed auxiliary systems.

\begin{cor}[Direct sums and an unbounded absolute gap]\label{pa13:sum}
Put $X_{h,t}=D_h(t)\bp W_h$ for $t\ge1$. Then
\[
 c_2(X_{h,t})=\operatorname R(X_{h,t})=ht,\qquad
 c_h(X_{h,t})=2t+1.
\]
For $3\le m\le h$ one has
\[
       (h-m+2)t+1\ \le\ c_m(X_{h,t})\ \le\ (h-m+3)t .
\]
In particular for $h=3$ the gap between unrestricted return
and any bipartite return is $t-1$. The ratio is unbounded
when the number of parties is allowed to grow.
\end{cor}
\begin{proof}
First take $h=3$. Collapse the label $j=1,\ldots,t$ at the
site outside the pair by $e_{j,b}\mapsto e_b$, $b=0,1$.
The other two sites keep the labels. The resulting pencil is
a block sum of $t$ copies of the two slices of $W_3$.
The first slice is the binary swap matrix and the second
is $E_{11}$ in one-based indices. Multiplying by the inverse
of the first yields an identity and a nilpotent block of size
two in each copy. Its rank is $3t$ by the formula used in
Proposition~\ref{ma13:pencil}. That proposition shows that a
returned pair cannot lower this threshold. The expansion of
$X_{3,t}$ gives the opposite inequality.

At every $h$ the largest local rank is $2t$ and the asymptotic
rank is $2t$. Indeed in the interpolation proof of
Corollary~\ref{ex12:w} tensor each evaluation with $D_h(t^n)$
at length $n$. This bounds the rank by
$((h-1)n+1)(2t)^n$, and the local rank gives the lower bound.
Ordinary rank is at least $3t$ by projecting to three sites.
At each discarded site use the functional taking every vacuum
label to one and every excited label to zero, then use the
pencil just described. Theorem~\ref{qs13:main} now gives the
unrestricted threshold $2t+1$.

We can discard an inactive site at the expense of $t$ source
labels. In the notation of the preceding proof choose $t$
vectors $v_j$ whose projections modulo the span of the $t$
vacuum labels form a basis. A functional equal to one on each
vacuum label can be chosen to annihilate all these vectors,
by prescribing it on the resulting basis. For each common
label $i$ the contracted output is $W_{h-1}$ plus a scalar
$\lambda_i$ times the vacuum word. At one remaining site
apply $e_{i,1}\mapsto e_{i,1}-\lambda_i e_{i,0}$ while fixing
$e_{i,0}$. This gives precisely $X_{h-1,t}$, with the auxiliary
returned. For a pair, repeat until three sites remain and use
the lower bound $3t$. For $m\ge3$, repeat until $m$ sites
remain and use the unrestricted bound $2t+1$ there. The upper
bound for $c_m$ uses $t$ disjoint copies of the source labels
from Theorem~\ref{pa13:main}, with the same successful catalyst
and a distinct common output label for each copy. This returns
one and the same vector because the output factors as
$X_{h,t}\bp Y$. The $ht$ ordinary summands prove the remaining
upper bound.
\end{proof}

The single-copy formula measures the number of local supports
on which an auxiliary must be nontrivial. At the optimal size
it does not assert genuine multipartite entanglement across
every cut. Corollary~\mbox{7.5~\cite{companion6}} determines the intermediate
budgets also for $t>1$.

\subsection{The role of a group action in the GHZ question}\label{eq13:sec}

A change of preorder turns the preceding answer into a different
one. We give a complete reduction to the ordinary tests for a
neutral diagonal source in rational representations of a complex
linear algebraic group $G$. Here rational means algebraic, and all
linear maps are over $\C$. We use invariant tensors and products
of local intertwiners, allowing invariant catalysts. No channel
with a discarded environment is included in this definition.
The use of a regular representation to supply a reference for a
finite group is classical, see \cite{eq13:BRS,sp11:MS}. For
asymptotic and catalytic comparisons of representations see
Fritz \cite{FritzSU}. The tests below apply to particular invariant
vectors with a separate local map at each site.

For a nonzero invariant state $X$ let $V_i(X)$ be its minimal
local support at site $i$. This is a subrepresentation, since
contraction at all the other sites intertwines the dual actions.
Use these supports as the local objects. The source $D_k(s)$ is
on trivial representations. The two unassisted input and output
states may have different site representations. Denote the
identity component by $G^\circ$.

\begin{thm}[Equivariant activation from the tensor unit]\label{eq13:main}
For every $s\ge1$ the following hold.
\begin{enumerate}
\item A conversion from $D_k(s)$ to $X$ with an exactly returned
finite invariant catalyst exists if and only if the ordinary
catalytic test holds and $G^\circ$ acts trivially on every
$V_i(X)$.
\item A conversion after taking some common positive power,
without a catalyst, exists if and only if the ordinary common-power
test holds and every $V_i(X)$ carries a scalar character of
finite order.
\item If $G$ is finite and one site has dimension $s$ and
faithful action, then every successful catalyst has local
support dimension at that site divisible by $|G|$.
If also $\operatorname{R}_{\C}(X)=s$, a catalyst with local
support dimension $|G|$ at every site suffices.
\end{enumerate}
In particular, in the class $a=d$ of Theorem~\ref{qs13:main}
the first two thresholds for $X$ are its explicit ordinary
thresholds if their respective group tests pass, and infinite
otherwise.
\end{thm}
\begin{proof}
For a representation $V$ write $C(V)\subseteq\C[G]$ for the
span of its matrix coefficient functions. A subrepresentation
and a quotient both give subspaces of this coefficient space,
by extending functionals or lifting vectors, respectively.
Products of functions give
$C(V\otimes W)=\operatorname{span}(C(V)C(W))$, as follows by
using product bases. Under restriction the output support at
each site is a subrepresentation of the image of the input
support. This follows by contracting on the other sites.
Moreover supports of a product tensor are products of the
supports. Thus a catalytic restriction, writing $H=V_i(Y)$
for the support of the catalyst there, gives
\[
 C(V_i(X))\, C(H)\ \subseteq\ C(H).
\]
The right side is finite-dimensional. For each $f\in C(V_i(X))$
the endomorphism of multiplication by $f$ has a monic
annihilating polynomial $p$. Hence $p(f)h=0$ for every
$h\in C(H)$. At every group element some such $h$ is nonzero,
since the representing matrix is invertible. Therefore $f$ has
finite image. It is constant on every connected component.
All matrix coefficients are constant on $G^\circ$, giving the
first necessity.

Conversely assume the ordinary restriction with a catalyst $Y$.
Give its sites trivial actions. The action on all target supports
factors through the finite component group $F=G/G^\circ$.
Append the invariant state
\[
 C_F=\sum_{g\in F}e_g^{\otimes k}
\]
in copies of the left regular representation. For each ordinary
local map $M_i$ on the input with $Y$, use on label $g$ the
map $(\rho_i(g)\otimes 1)M_i$ and leave the label unchanged.
These maps intertwine the left action since
$\rho_i(h)\rho_i(g)=\rho_i(hg)$. The product of the maps on
each label gives $X\bp Y$ by invariance of $X$. Summing the
labels returns both factors $Y$ and $C_F$. The same argument
for two states acted on through $F$ uses
$\rho_i^{\rm out}(g)M_i\rho_i^{\rm in}(g)^{-1}$, with identities
on the auxiliary spaces. Thus for any finite group a returned
reference removes the equivariance constraint on catalytic
existence, though it can have a large size.

For a common power $l$ without a catalyst, the output support
$V_i(X)^{\otimes l}$ must be trivial. If an invertible matrix
$A$ has $A^{\otimes l}=1$, the identities $(Av)^{\otimes l}
=v^{\otimes l}$ preserve the line of every nonzero $v$, so $A$
is scalar and its scalar is an $l$th root of unity. This gives
the finite-order characters. Conversely take a multiple of a
successful ordinary length divisible by all their orders.
Tensoring the ordinary maps gives the task on trivial supports,
hence intertwining maps.

Finally in the faithful saturated case, the site map has image
containing $V_i(X)\otimes H$ of dimension $s\dim H$, which is
the entire available dimension. It induces an isomorphism
$H^{\oplus s}\simeq V_i(X)\otimes H$. Thus
$(s-\chi_{V_i(X)}(g))\chi_H(g)=0$ for all $g$. A finite-order
complex matrix of size $s$ has trace $s$ only if it is the
identity, by diagonalization and equality in the triangle
inequality. Faithfulness forces $\chi_H(g)=0$ off the identity.
Averaging the representing matrices of $H$ projects onto the
fixed vectors. Its trace is $\dim H/|G|$, proving divisibility.
When ordinary rank is $s$, use the regular construction with
the unit for the ordinary catalyst.
\end{proof}

For a permutation group the auxiliary dimension can reflect the full size of an orbit of labels.

\begin{cor}[A factorial separation with identical arrays]\label{eq13:factorial}
Let $G$ be the symmetric group on $s\ge2$ letters. Take the
same $s$-term diagonal twice, with trivial local actions in the
source and the natural permutation representation at every
target site. Exact catalytic conversion is possible and its
least catalyst support dimension at \emph{each} site is $s!$.
No common power works without a catalyst. With trivial actions
on both states, a one-dimensional auxiliary suffices.
\end{cor}
\begin{proof}
The array is invariant and the permutation action is faithful
at each site. Its rank is $s$ by flattening, and a transposition
is nonscalar. Apply all three assertions of
Theorem~\ref{eq13:main}.
\end{proof}

Replacing the group by $\mathrm{GL}_s$ and the target by the
two-site coevaluation on its standard representation and dual
makes even catalytic conversion impossible for any size of
neutral source. The group is connected and the active action is
nontrivial. Both the finite and connected examples have precisely
the same underlying numerical arrays as the corresponding trivial
examples, including over $\Q$ with their standard local lattices
and Hermitian bases. A function of those arrays and their
ordinary adelic data alone cannot recover the answer. Giving
matrix coefficients of the group action as further input
removes the indistinguishability.

\section{The dimension needed for an exact return}\label{ca13:section}
Theorems~\ref{ex12:sat} and~\ref{alg12:alg} determine the
number of diagonal labels that must be consumed. The local
dimension of the tensor to be returned is a different resource.
We show that for a large class of targets, including single
excitations and the large Coppersmith--Winograd tensor, a
catalyst of subexponential local dimension cannot attain the
optimum at growing length. The proof uses only ordinary tensor
restriction. It is a limitation on eliminating the auxiliary
system, independent of the graded and adelic comparisons.

\subsection{A loss estimate at all reuse lengths}
For a nonzero tensor $Y$ on $h\ge3$ sites put
$k_i=\rk_i Y$ and $K(Y)=\max_i k_i$, working on minimal local
supports. Write $\sigma$ for slice rank, the minimum number of
terms that each split off a vector at some one site, which
may vary from term to term. We use Gowers's direct sum theorem
\cite[Theorem~2]{ca13:Gowers}. The instability estimate below
uses the slice method of Blasiak, Church, Cohn, Grochow,
Naslund, Sawin and Umans \cite[\S4]{ca13:B}.

\begin{thm}[Dimension versus slice rank]\label{ca13:loss}
Suppose $X$ has one-site ranks $D_i$ and
$X\bp Y\ord D_h(r)\bp Y$. For every integer $t\ge1$ one has
\begin{equation}\label{ca13:bound}
 r^t\sigma(Y)\le K(Y)\sigma(\pow Xt)
                 +\sum_{i=1}^h k_i(r^t-D_i^t).
\end{equation}
In particular, if $D_i=D$ for all $i$, then
\[
 \frac{K(Y)}{\sigma(Y)}
 \ge \frac{1}{\sigma(\pow Xt)/r^t+h(1-(D/r)^t)} .
\]
\end{thm}
\begin{proof}
Repeat the restriction $t$ times on fresh inputs using the
same returned tensor. The result is
$\pow Xt\bp Y\ord D_h(r^t)\bp Y$. At each site restrict the
domain to the local input support and project the image to the
local target support. The resulting map is surjective because
its image contains every local contraction of the output.
Its kernel therefore has dimension $k_i(r^t-D_i^t)$.
Choose linear sections of these surjections. The input minus
the output lifted by their product belongs to the kernel of
the tensor product of the maps. Splitting each domain into
its kernel and the chosen complementary image shows that this
kernel is the sum of spaces having at least one kernel factor.
Assign every term to the first such site. At site $i$ expanding
in a basis of its kernel gives at most $k_i(r^t-D_i^t)$ slices.
The lifted output has slice rank at most
$K(Y)\sigma(\pow Xt)$, since a slice isolating site $i$ gives
at most $k_i$ slices on multiplying by $Y$, by expansion in a
local basis of $Y$. Finally the input has slice rank exactly
$r^t\sigma(Y)$ by direct sum additivity. Subadditivity on sums
in the same spaces gives \eqref{ca13:bound}.
\end{proof}

Even at minimum cost the dimension needed to realize that cost can grow exponentially.

\begin{cor}[Exponential dimension at the minimum]\label{ca13:exponential}
Let all one-site ranks of $P$ be $d\ge2$ and suppose that
$\sigma(\pow Pm)\le h c^m$ for every $m\ge1$, with $0<c<d$.
Choose a fixed positive integer $t$ such that $d(c/d)^t\le1$.
If at length $n$ a returned tensor $Y_n$ allows preparation of
$\pow Pn$ from $d^n+s$ labels, $s\in\Z_{\ge0}$, then
\[
                  K(Y_n)\ \ge\
           \frac{d^n\,\sigma(Y_n)}{h(1+t s)} .
\]
For $s=1$ this is a lower bound of order $d^n$ on the maximum
local dimension. For any fixed $\eta>0$, the bound
$K(Y_n)\le d^{(1-\eta)n}$ requires
$s\ge(d^{\eta n}/h-1)/t$.
\end{cor}
\begin{proof}
In the preceding inequality use $D=d^n$.
The slice term in the denominator is at most $h(c/d)^{nt}
\le h/d^n$, and $1-(1+s/D)^{-t}\le ts/D$ by convexity.
The last claim uses $\sigma(Y_n)\ge1$.
\end{proof}

An equivalent quantitative distinction concerns the shape of
the auxiliary tensor. Even if its dimension is unrestricted,
a family with $\sigma(Y_n)/K(Y_n)$ bounded below by a positive
constant cannot attain the minimum $d^n+1$ for arbitrarily
large $n$. In particular increasing the size of a diagonal
catalyst cannot circumvent this obstruction.

\subsection{Explicit constants and the radical filtration}
Here is an elementary way of choosing $c$. In bases of the
minimal local supports assign real weights $w_i(a)$ to the
letters at each site. Suppose every nonzero coefficient has
weight sum at most $b$, and the sum of the uniform mean
weights $\bar w_i$ is strictly larger than $b$. Choose
$b_i<\bar w_i$ with $\sum b_i=b$. For each $i$ choose
$0<z_i<1$ sufficiently close to one that
\[
 c_i=\sum_a z_i^{\,w_i(a)-b_i}<d.
\]
This is possible since the derivative at one is
$d(\bar w_i-b_i)>0$. Every supported word of $m$ copies has
at least one site with total weight at most $mb_i$. At that
site the number of such local words is at most $c_i^m$, by
summing the displayed powers multiplicatively. Assign each
term to the first qualifying site and group by its local word.
This is a slice decomposition with at most $h c^m$ terms for
$c=\max_i c_i$.

\begin{cor}\label{ca13:families}
The dimension bound of Corollary~\ref{ca13:exponential} at the
minimal cost $d^n+1$ holds for the following families over $\C$.
\begin{enumerate}
\item For $W_h$, $h\ge3$, use $d=2$ and
$c=h/(h-1)^{(h-1)/h}$.
\item For $\mathrm{CW}_q$, $q\ge1$, use $d=q+2$ and
$c=z^{-2/3}(1+qz+z^2)$ with $z=4/(q+\sqrt{q^2+32})$.
\item For the multiplication tensor of any smoothable algebra
of dimension $d$ not isomorphic to $\C^d$, use the weights
of its radical filtration as below.
\end{enumerate}
\end{cor}
\begin{proof}
The costs follow from Corollary~\ref{ex12:w} and
Theorem~\ref{alg12:alg}. On $W_h$ the weights are $0,1$
at every site, with $b_i=1/h$ and $z_i=1/(h-1)$. On
$\mathrm{CW}_q$ they are $0$, $q$ copies of $1$, and $2$,
with $b_i=2/3$. The displayed $z$ is the positive root of
$4z^2+qz-2=0$. In both cases the chosen point is the unique
minimum of the indicated sum over $z>0$, by differentiation,
and is strictly below one as a value of $z$, so $c<d$.

A smoothable algebra $A$ is commutative since commutativity
is closed under limits. Its Jacobson radical $J$ is nilpotent
and nonzero in the case under consideration. For completeness,
a composition series of the regular module has one-dimensional
simple factors, since any residue field is a finite extension
of $\C$. The radical kills each factor, so $J^d=0$. If $J=0$,
evaluation in the residue fields is injective and surjective
by the Chinese remainder theorem. There are only finitely many
maximal ideals, since these surjections for any finite subset
bound their number by $d$. This would give $A\simeq\C^d$.
Choose a basis adapted to the powers of $J$ and give each
basis element its maximal order $a$ in these powers. The
uniform mean $\mu$ is positive. Give the two dual input sites
weight $a$ and the output weight $-a$. On every supported
coefficient the sum is at most zero because $J^i J^j\subseteq
J^{i+j}$. The mean sum is $\mu$. Use $b_i=\bar w_i-\mu/3$
in the preceding test. All local ranks are $d$ by the unit.
\end{proof}

\subsection{An effective upper bound and the size gap}
The lower bound does not determine the optimal dimension.
We give explicit parameters for the direct sum construction
of Chen and collaborators \cite[Theorem~10]{ex12:cat},
including smaller interpolations for the concrete families.

\begin{prop}\label{ca13:upper}
For each family above let $r=d^n+1$. Choose any $m\ge1$ with
$(1+1/d^n)^m\ge F(nm)$, using
\[
 F(l)=
 \begin{cases}
 1+l\lfloor(h-1)/2\rfloor & (W_h),\\
 1+2l & (\mathrm{CW}_q),\\
 \binom{l+d^3-1}{d^3-1} & (\text{general smoothable multiplication}).
 \end{cases}
\]
There is an exactly returned catalyst of maximum local dimension
at most $r^m-d^{nm}$ at this cost. For a fixed base tensor,
$m=O(n d^n)$ suffices, so the logarithm of the exhibited local
dimension is $O(n^2 d^n)$.
\end{prop}
\begin{proof}
For $W_h$ use
\[
 \frac{(e_0+\tau e_1)^{\otimes h}
              -(e_0-\tau e_1)^{\otimes h}}{2\tau}.
\]
As a polynomial in $\tau^2$ this has the required constant
coefficient, degree $\lfloor(h-1)/2\rfloor$, and rank at most
two at nonzero parameter. For $\mathrm{CW}_q$ use the degree-two
multiplication table in Section~\ref{ex12:section} and apply
the fixed local changes that identify its special fiber with
the tensor. Polynomial interpolation at nonzero points now
gives $\operatorname{R}(\pow Pl)\le F(l)d^l$ in each case.
For general multiplication use the symmetric-power argument
of Theorem~\ref{alg12:alg}. Hence $\operatorname{R}(\pow P{nm})
\le r^m$. Take the direct sum of
$D_h(r^{m-1-j})\bp\pow P{nj}$ over $0\le j<m$. The common
summands on the two sides of the one-step conversion match
exactly, and the remaining restriction is the rank inequality
just proved. The dimension sum is
$(r^m-d^{nm})/(r-d^n)=r^m-d^{nm}$.
Finally $\log(1+d^{-n})\ge1/(2d^n)$ and $F$ has fixed polynomial
growth. For $m=\lceil C n d^n\rceil$ the logarithm of
$F(nm)$ is at most $(\deg F)n\log d+O(\log n)$ at fixed $C$.
Taking $C>2(\deg F)\log d$ works for all sufficiently large $n$.
\end{proof}

Thus the smallest possible maximum local dimension is at least
exponential in $n$ in these examples, while this explicit
construction can still require doubly exponential dimension.
The optimal growth between the two bounds remains undetermined.

\section{Local conversion of arbitrary four-spin singlet rays}\label{si13:section}

We close the gap between $1/3$ and $1/2$ in
Corollary~\ref{sp12:local}. The upper bound survives even joint
postselected covariant operations. To attain the same rate locally
we have to implement coherent sums of product intertwiners. We
first show that a product map has open image on two output copies.
A linear number of summands will then suffice for any prescribed
tensor power, and the input itself supplies the shared labels
needed for that sum.

Use $V,G,D,W_m,X$ from Section~\ref{sp12:section}. A successful
local filter here is a single product of four contractions
intertwining the respective $\mathrm{SU}(2)$ actions. We work with
unnormalized nonzero vectors. Any product of linear intertwiners
with nonzero output can be rescaled at each site to give such a
filter with positive success probability. Only tensor powers of
the given input are supplied.

\begin{thm}[Exact rate with product filters]\label{si13:rate}
Let $X,Y$ be four-spin singlet rays. The supremum of output
copies of $Y$ per input copy of $X$ under successful local filters is
\[
 \begin{cases}
 1 & X=Y,\\
 0 & X\ne Y,\ X\text{ a pairing},\\
 1/2 & X\ne Y,\ X\text{ not a pairing}.
 \end{cases}
\]
Zero means no positive conversion. These rates remain the same if
one permits exactly returned finite catalysts or joint postselected
covariant operations.

In fact, for any non-pairing $X$, any nonzero $Z\in W_2^D$ and
any $r\ge1$, there is a product of local intertwiners giving
\begin{equation}\label{si13:many}
 X^{\otimes(4r+24\lceil\log_2(r+1)\rceil)}
 \longrightarrow Z^{\otimes r}
\end{equation}
up to a nonzero scalar. One can use $4r$ inputs whenever $Z$
lies in an open neighborhood specified in the proof.
\end{thm}

\subsection{A full-rank product map}
Write $X=U+xB$, with $x\ne0,-1$. On four input vectors
$v_1,\ldots,v_4$ put $\epsilon_{ij}=\det(v_i,v_j)$,
$S_{ij}=v_i\otimes v_j+v_j\otimes v_i$ and
$\Omega=e_0\otimes e_1-e_1\otimes e_0$. Use the following
five local intertwiners in the stated order,
\[
 L=(\epsilon_{12} S_{34},\epsilon_{13} S_{24},
     \epsilon_{14} S_{23},\epsilon_{12}\epsilon_{34}\Omega,
     \epsilon_{13}\epsilon_{24}\Omega).
\]
A row $m_i\in\C^5$ gives the linear combination $m_i L^t$.
With input copies grouped by site the polynomial map is
\[
 F_x(M)=\left(\bigotimes_{i=1}^4 m_i L^t\right)X^{\otimes4}
       \ \in W_2^D,\qquad M=(m_i)_{i=1}^4\in\C^{4\times5}.
\]

\begin{lem}\label{si13:open}
For every non-pairing $X$ the image contains a nonempty ordinary
open subset of $W_2^D$.
\end{lem}
\begin{proof}
The target has dimension fourteen by Lemma~\ref{sp12:four}.
Use the linear tests on a pair
\[
 a=\langle00|,\quad b=\langle11|,\quad
 c=(\langle01|-\langle10|)/2,\quad
 d=(\langle01|+\langle10|)/2.
\]
Order the fourteen four-site tests as follows. Start with $cccc$.
Use $a,b$ at $i<j$ and $c$ elsewhere for the six pairs in
lexicographic order. Then insert $c$ into $abd$ at positions
one through four in order. Finally use $a$ at $1,j$ and $b$
elsewhere for $j=2,3,4$. Calculate the Jacobian of these tests on
$F_x$, using row order for the twenty entries of $M$ and counting
from one. Write $\Delta(M,I;x)$ for the determinant in the ordered
columns $I$. Take
\[
 M_0=\begin{pmatrix}
 0&1&0&0&1\\0&1&0&1&0\\1&0&0&1&0\\1&0&0&-1&0
 \end{pmatrix},\qquad
 M_1=\begin{pmatrix}
 0&1&0&-1&0\\0&1&0&0&1\\1&0&0&0&1\\0&0&1&-1&0
 \end{pmatrix},
\]
\[
 \begin{aligned}
 I_0&=(1,2,3,4,6,8,10,11,12,13,16,18,19,20),\\
 I_1&=(1,2,3,5,6,8,9,10,13,14,16,17,19,20).
 \end{aligned}
\]
The two arithmetic identities needed are
\begin{align}
 \Delta(M_0,I_0;x)
 &=2^{57} x^{15}(1+x)^{14}(x+2)^3(x^2+x+1)^3
      \notag\\[-2pt]
 &\qquad{}\cdot(7x^2-2x-2)(x^2+2x+2),\label{si13:det}\\
 \Delta(M_1,I_1;2)&\equiv5\pmod 7 .\label{si13:mod}
\end{align}

We give the finite verification in detail so the determinant
certificate can be checked without symbolic factorization.
For a binary string $z$ of length four let $B(z)$ have rows
indexed by the tests $a,b,c,d$. In the first three columns,
corresponding to $(i,j,k,l)=(1,2,3,4),(1,3,2,4),(1,4,2,3)$,
put the column
\[
 (z_j-z_i)\big(2[ z_k=z_l=0 ],2[ z_k=z_l=1 ],
                 0,[z_k\ne z_l]\big)^t .
\]
Here brackets are indicators. Columns four and five have only
the $c$ entry, respectively $(z_2-z_1)(z_4-z_3)$ and
$(z_3-z_1)(z_4-z_2)$. These entries follow by applying each
test to $L$ on basis vectors.

Use the six words $0011,1100,0101,1010,0110,1001$ with
respective weights $x,x,1,1,-1-x,-1-x$, denoted $w$. For a test
$T$ and column $5(i-1)+j$, the Jacobian entry equals
\[
 \sum_{(u^1,\ldots,u^4)}
 \left(\prod_{l=1}^4 w(u^l)\right) B(z_i)_{T_i,j}
 \prod_{p\ne i}\left(\sum_{h=1}^5 M_{p,h}B(z_p)_{T_p,h}\right),
 \qquad z_p=(u_p^1,\ldots,u_p^4).
\]
The sum has $6^4$ terms. Differentiation of a multilinear
expression simply selects the $j$th column at site $i$.
For precision, the following pseudocode gives the entire
remaining integer check. Denote the right side of
\eqref{si13:det} by $P(x)$.
\begin{quote}\small
For $x=0,\ldots,56$ use $(M_0,I_0)$ and check $D=P(x)$.
Also use $(M_1,I_1)$ at $x=2$ and check $D\bmod7=5$.
Compute $D$ in each check as follows.
\begin{enumerate}
\item Form the $14$ by $14$ matrix $A$ by the preceding sum at
the chosen columns. Set $s=1$ and $b_0=1$.
\item For $k=1,\ldots,13$ take the first $i\ge k$ with
$A_{ik}\ne0$. If none exists return $D=0$. If $i\ne k$,
exchange rows $i,k$ and negate $s$.
\item Within this iteration put $b_k=A_{kk}$. For all $i,j>k$
replace $A_{ij}$ by
$(b_k A_{ij}-A_{ik}A_{kj})/b_{k-1}$.
\item After the loop return $D=s A_{14,14}$.
\end{enumerate}
\end{quote}
This is fraction-free elimination. At step $k$ the current
active matrix is $b_{k-1}$ times the ordinary Schur complement
of the first $k-1$ pivots, initially the full matrix. One
elimination step gives the same assertion with $b_k$ by the
displayed update. Thus the unscaled pivots telescope to the
final entry, with the sign correcting for exchanges. The
companion \texttt{spin13\_verify.py} checks all divisions, gives
zero discrepancies in the first $57$ checks and gives
$-645302111149000505565109780784087040$ for the last determinant.
Every Jacobian entry has degree at most four, so the determinant
has degree at most $56$. The $57$ checks prove the polynomial
identity in characteristic zero.

Permuting all site labels induces the permutations of the three
complementary coefficients $(x,1,-1-x)$, and their common
rescaling just multiplies the output map by a nonzero constant.
In particular the parameter orbit is generated by $x\mapsto 1/x$
and $x\mapsto-1-x$. Existence of a point of full differential
rank transfers under such a permutation by reindexing both
inputs and outputs. No physical exchange of parties is needed.
If the orbit has size six and $x^2+x+1\ne0$, it cannot be
contained in the at most five roots of
$(x+2)(7x^2-2x-2)(x^2+2x+2)$. A smaller orbit requires a fixed
point of a nonidentity permutation. A transposition fixes one
of $1,-2,-1/2$ on the admissible domain, and a three-cycle
requires $x^2+x+1=0$. The first three values are the orbit of
$1$, where \eqref{si13:det} is nonzero. The remaining two are
the roots of an irreducible monic quadratic over $\Q$. A zero
of the second determinant at either root would imply divisibility
in $\Z[x]$ by that quadratic, contradicting \eqref{si13:mod}
since $2^2+2+1=7$. This proves surjectivity of the differential
somewhere for every admissible $x$. Freeze the six unused
variables there and apply the complex inverse function theorem.
\end{proof}

\subsection{Supplying the coherent sum from the input}
We use the passage from interpolation to exact restriction
associated with Bini and collaborators \cite{BLRTree},
Strassen \cite{Str91}, Vrana and Christandl
\cite[Theorem~5]{VCTree} and Christandl, Jensen and Zuiddam
\cite[Theorem~8]{CJZTree}. Ordinary local interpolation permits
a shared label. Here that label must be obtained in the trivial
representations by local equivariant operations.

\begin{lem}\label{si13:labels}
For $s\ge2$ a non-pairing $X$ supplies the shared vector
$\sum_{j=1}^s e_j^{\otimes4}$ on four trivial representations
using $24\lceil\log_2s\rceil$ copies and a product of local
intertwiners.
\end{lem}
\begin{proof}
Corollary~\ref{sp12:local} produces $[12][34]$ from three copies
of $X$. Four repetitions give four singlets on each edge.
For an edge, project both ends to the invariant subspace of
$V^{\otimes4}$, of dimension two. The resulting bipartite
tensor has rank two. Indeed the four singlets give an
equivariant isomorphism $(V^{\otimes4})^*\to V^{\otimes4}$
which is an isomorphism on the invariant parts, as is its
inverse. A change of bases on the trivial summands thus gives
the binary shared label on each edge.

With twelve more inputs use $[13][24]$ instead. Remove the
unneeded edge $24$ by applying the first coordinate functional
at each endpoint. The three remaining labels lie on a tree.
At each site keep the common bit of its incident labels if all
agree, and send every disagreeing word to zero. Connectivity
leaves precisely the two constant assignments. Repeat on
$\lceil\log_2s\rceil$ blocks and retain the same $s$ binary
words everywhere. The operations are local intertwiners.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{si13:rate}]
Take a nonzero $Z_0$ in the open set of Lemma~\ref{si13:open}.
For all sufficiently small complex $t$, $Z_0+t Z$ is in that
set. At $r+1$ distinct such parameters $t_j$ choose products of
four intertwiners with those outputs. Tensor each product with
itself $r$ times. The coefficient of $t^r$ in $(Z_0+t Z)^{\otimes r}$
is $Z^{\otimes r}$, so interpolation gives
\[
 Z^{\otimes r}
  =\sum_{j=1}^{r+1}
       \left(\prod_{l\ne j}(t_j-t_l)^{-1}\right)
       (Z_0+t_j Z)^{\otimes r}.
\]
Use Lemma~\ref{si13:labels} with $s=r+1$. At every site apply
the chosen local power on the summand with label $j$, multiplying
also by the indicated coefficient at site one. The linear map
from this direct sum into the output forgets the label coherently.
It intertwines the local action since the label space is trivial.
The tensor product of the four maps yields exactly the displayed
sum. Composing and rescaling proves \eqref{si13:many}. For $Z$
in the open set just repeat the four-input filter.

Take $Z=Y^{\otimes2}$. The ratios
$2r/(4r+24\lceil\log_2(r+1)\rceil)$ tend to $1/2$.
If desired an odd output length is obtained by adding the
three-input protocol of Corollary~\ref{sp12:local}. For equal
rays use the identity. All converse bounds, also for catalysts
and joint postselection, follow from Theorem~\ref{sp12:rates}.
\end{proof}

\subsection{A sharp rate on a larger output space}
For $Z\in W_2^D$ let $p_Z(h_1,\ldots,h_4)$ be evaluation on
two copies of the same covector $h_i$ at each site. This reads
the all-symmetric projection. Fix
\[
 h_1=(1,0),\quad h_2=(0,1),\quad h_3=(1,1),\quad h_4=(1,1+x)
\]
as in Lemma~\ref{sp12:four}.

\begin{cor}\label{si13:generic}
If $p_Z(h_1,\ldots,h_4)\ne0$, then the rate of producing copies
of $Z$ per copy of $X$ is exactly $1/4$ for local product
filters, also with joint postselection and finite catalysts.
This condition holds off a proper linear hyperplane in $W_2^D$.
\end{cor}
\begin{proof}
Complete the normalized covectors to unitary determinant-one frames.
They give pole order at most two on $X$ and exactly eight on
$Z$. The discarded-system argument of Theorem~\ref{sp12:rates}
uses only diagonal invariance, so $8r\le2n$ for a conversion of
$n$ inputs to $r$ outputs even with a returned catalyst.
Equation~\eqref{si13:many} gives the lower rate. The functional
is nonzero on the square of $B$ because both brackets in $B$
have nonzero evaluation.
\end{proof}

The finite thresholds of Theorem~\ref{sp12:rates} concern joint
operations. The result here equates the asymptotic exact rates
for product and joint filters in the stated families. It gives
no uniform bound on success probability or equality of the
minimum finite input lengths for the two classes of operations.
The open-image calculation and the production of invariant
labels supply the local part of the argument. The upper bound
uses independent frames and a discarded-system inequality. None
of the three steps needs simultaneous adelic comparison.

\subsection{Rational filters and the removal of the CM factor}
We now use the local conversion theorem in the motivic category.
The joint operation of Theorem~\ref{sp12:universality} alone
would not give local morphisms of motives. We also need all
coefficients rational. To achieve this we enlarge the polynomial
number of shared labels, leaving the exponential rate unchanged.

Keep $V=h^1(E)$, $L=\det V$, $R=V^{\otimes2}\otimes L^{-1}$ of
Section~\ref{s:mot11} for a non-CM elliptic curve. In formulas
involving spins we use the underlying two-dimensional representation
of $V$. For rational $x\ne0,-1$ let $Z(x)$ be the state on four
copies of $R$ formed from $X_x=U+xB$ by taking its square and
including the inverse determinants as in Section~\ref{s:mot11}.
Thus $Z(x)$ uses the convention $C_{1+x}$ in that section.
It admits a local contraction to the unit. Indeed pair the two
spins at each site alternately, obtaining
$2(x^2+1+(1+x)^2)\ne0$, and divide by this number at one site.

\begin{lem}\label{si13:q}
For any such rational $x,y$ and any $r\ge1$ there is an exact
rational local restriction from $2r+e(r)$ copies of $Z(x)$ to
$r$ copies of $Z(y)$, where
\[
 e(r)=12\left\lceil\log_2\binom{r+13}{13}\right\rceil .
\]
If $x\ne y$ the rate is $1/2$. For distinct positive integers
$x,y\ge2$ any grouping into two or three sites gives local
isomorphism.
\end{lem}
\begin{proof}
The product map $F_x$ has rational coefficients. The powers
$F_x(M)^{\otimes r}$ for rational $M$ span the $r$th symmetric
power of the fourteen-dimensional invariant space over $\Q$.
Indeed a rational linear functional annihilating them gives a
polynomial in the entries of $M$ vanishing on all rational tuples.
By successive univariate interpolation this polynomial is
identically zero. Over $\C$, Lemma~\ref{si13:open} gives an open
subset of the invariant space on which the corresponding homogeneous
polynomial of degree $r$ vanishes. It therefore vanishes everywhere.
Comparing monomial coefficients gives the zero functional, since
the field has characteristic zero. The invariant space has its
rational form by the pairing basis construction in
Section~\ref{sp12:section}. Select a rational basis from these
powers and express $Z(y)^{\otimes r}$ on it. This uses at most
$\binom{r+13}{13}$ terms.

The labels in Lemma~\ref{si13:labels} can be supplied over $\Q$.
In Corollary~\ref{sp12:local} the finitely many nonvanishing
conditions have rational coefficients, so their nonempty common
open set contains a rational tuple by the same polynomial argument.
The final surjective linear system for a rational output has a
rational solution. For the invariant projection on four spins one
can use the two rational independent pairing vectors and the
inverse of their rational Gram matrix. All basis changes on the
resulting two-dimensional label spaces may thus be taken over
$\Q$. The previous coherent-sum construction now applies with the
indicated number of labels. Dividing the spin input count by two
gives $2r+e(r)$.

After grouping pairs at each site these maps respect $\mathrm{SL}_2$.
The determinant twists restore scalar weight zero at source
and target, so the maps respect the full group of
Section~\ref{s:mot11}. They give rational motivic morphisms by
Proposition~\mbox{5.1~\cite{companion4}}. For the upper bound use the frames
of Corollary~\ref{si13:generic}, which give orders four and eight
on $Z(x),Z(y)$ when $x\ne y$. For the first order, varying the
last covector $(1,s)$ gives a nonconstant affine evaluation
with simple zero at $s=1+x$, so replacing that row by an independent
row gives a nonzero coefficient one weight level down.
The resulting order is two on the single spin tensor.

For the grouping assertion, the flattening of a single $X_x$
at a pair has determinant $-u^2(v^2-w^2)$ for some permutation
$(u,v,w)$ of $(x,1,-1-x)$, by the matrix in
Lemma~\ref{sp12:three}. These determinants are nonzero for
$x\ge2$. Squaring gives invertible flattenings of the twisted
states. Composing the target flattening with the inverse of the
source one gives a rational equivariant isomorphism on the chosen
pair with the other two sites untouched. This works for each
choice of pair and hence for further groupings.
\end{proof}

\subsection{Identical ordinary arrays with prescribed conversion metrics}
We can make the ordinary arrays themselves coincide after
permuting bases. Use two Tate labels and a single non-CM curve
per independent factor. No CM endomorphism is required. The
example will be invisible to any invariant factoring through
ordinary tensor isomorphism.

Let $X=Z(2)$ and $Y=Z(3)$. Write $Q_0$ for the state of the four
tensor units and $Q_1$ for the canonical trivialization on
$(L,L,L,L^{-3})$. Set
\[
 P=(Q_0\bp X)\oplus(Q_1\bp Y),\qquad
 P'=(Q_0\bp Y)\oplus(Q_1\bp X).
\]
The direct sum is at all four sites. After choosing dual bases
of the Tate lines, forgetting the group action identifies these
arrays by simultaneous local exchanges of the two summands.
Moreover every proper grouping into at least two sites already
permits an equivariant isomorphism, by acting on the two label
summands separately as in Lemma~\ref{si13:q}. On grouped objects
extend these maps by the identity on the unused mixed summands.

\begin{thm}[Rational rates with an identical ordinary tensor]\label{si13:metric}
Let $E_1,\ldots,E_h$ be pairwise nonisogenous non-CM elliptic
curves as in Section~\ref{m12:section}. Form the respective
$P_j,P'_j$. For a profile of nonnegative integer pairs
$A=(u_j,v_j)$ with $u_j+v_j=N_j>0$, write
\[
 S_A=\mathop{\boxtimes}_{j=1}^h
       (P_j^{\boxtimes u_j}\bp (P'_j)^{\boxtimes v_j}).
\]
For two profiles $A,A'$ with the same $N_j$, the exact
unassisted output-to-input rate satisfies
\begin{equation}\label{si13:formula}
 \rho(S_A,S_{A'})^{-1}=
 \max_{1\le j\le h}
 \left\{\frac{N_j+u'_j}{N_j+u_j},\
        \frac{N_j+v'_j}{N_j+v_j}\right\}.
\end{equation}
Consequently every finite rational metric $\delta$ of diameter
at most one occurs as $\rho^{-1}-1$. All states of this
realization have the same site objects and are isomorphic
after any proper grouping into at least two sites. Their ordinary
arrays agree up to local permutations even on four separate
sites. The unassisted rates also hold on rational Chow summands
of sums of Tate twists of products of Kummer surfaces, with
examples defined over $\Q$.
\end{thm}
\begin{proof}
In one factor choose the frames giving orders four on $X$ and
eight on $Y$. At the first site add a central scalar weight with
value $-4$ on $L$, for instance using weight $-2$ on the
underlying elliptic plane. This is a weight on the common
scalar factor, trivial on all the $R_j$. The two summands of
$P$ have largest weights $4$ and $8-4$, giving maximum four.
For $P'$ the maximum is eight. Reverse the choice of vanishing
frame to interchange four and eight. On the other non-CM factors
use no semisimple weight. The same scalar weight then gives
maximum zero on both choices, since the label $Q_0$ always
occurs. Thus the common scalar creates no interference.
Additivity of the largest occupied weight and monotonicity
under local intertwiners give the two upper rate bounds for
every $j$. The bounds persist with auxiliary unit diagonals and
nonzero returned catalysts in the given numerical category.

We prove first that $2r+e(r)$ copies of $P$ give $r$ copies of
$P'$ for $r\ge1$, and conversely. For each output binary label
word retain the unique input word starting with that word and
ending in $r+e(r)$ zeros. The spectator Tate lines of these
words agree at every site. If $s$ of the output bits are zero,
the input has $s+r+e(r)$ copies of $X$ and $r-s$ of $Y$.
The required output consists of $s$ copies of $Y$ and $r-s$
of $X$. Keep $r-s$ copies of $X$ and use the remaining
$2s+e(r)$ copies to obtain $s$ copies of $Y$ by
Lemma~\ref{si13:q}. Here $e(s)\le e(r)$ for $s\ge1$.
Contract excess copies individually, including the unused $Y$'s.
When $s=0$ there is no conversion task after keeping the required
copies. Permute into output order. Direct sums of these maps
on the selected words, and zero on the others, give a single
local morphism at each site, with the scalar of each output
term normalized separately. Reversing $X,Y$ gives the reverse
protocol. Either $P$ or $P'$ can also be discarded by selecting
label zero and contracting.

Take any positive rational $m/n$ strictly smaller than the
reciprocal of the right side of \eqref{si13:formula}. Replace
$n,m$ by sufficiently large common multiples. In factor $j$ put
$U=nu_j$, $V_0=nv_j$, $U'=mu'_j$, $V'_0=mv'_j$.
Both differences
\[
 2(U-U')+V_0-V'_0,\qquad U-U'+2(V_0-V'_0)
\]
are positive and grow linearly with the multiplier. Both types
cannot be deficient. If $U<U'$, retain the $U$ copies and
convert $2(U'-U)+e(U'-U)$ surplus copies of $P'_j$ to the
missing $P_j$'s. The first difference supplies the logarithmic
overhead. The second gives the reverse construction if
$V_0<V'_0$. Otherwise retain the needed copies directly.
Contract leftovers. The finitely many constructions work at a
common multiplier and tensor together. This proves the formula
as a supremum. Finite attainment of its endpoint is not needed.

For a nonempty finite metric space index the factors by its
points $j$. Choose $N$ clearing all denominators, and take
$u_j(b)=N\delta(j,b)$ and $v_j(b)=N-u_j(b)$. Each ratio
in \eqref{si13:formula} is at most $1+\delta(b,c)$ by the
triangle inequality and the lower bound $N$ on its denominator.
The first ratio for $j=b$ gives equality. The diameter bound one
is sharp for this family by the same formula. The ordinary
isomorphisms and grouped isomorphisms follow by applying those
for $P,P'$ to each factor.

Finally choose the rational curves with $j$-invariants $1/p_j$
from Corollary~\ref{m12:kummer}. Their geometric endomorphisms
are rational, and there are no geometric homomorphisms between
distinct factors. The numerical comparison and monoidal Chow
lifting used there therefore work over $\Q$, without adjoining
a CM field. Each $R_j$ is a summand of the corresponding twisted
Kummer motive by the explicit splitting in that corollary.
Direct sums, tensor powers and the extra Tate twists preserve
the asserted form. The lower constructions lift by the monoidal
section, and every Chow conversion realizes to a Hodge conversion,
giving the upper bounds even with all Chow correspondences.
\end{proof}

For one curve the two states $P,P'$ already give rate $1/2$
in each direction versus rate one after forgetting. The latter
upper bound follows from the nontrivial first flattening rank,
which is equal on both states and multiplicative under powers.
The earlier diameter $2/3$ in Corollary~\ref{m12:metric} remains
sharp for its original family. The new construction doubles the
choice of labels and uses a limit of rational product filters.
Any procedure depending only on the ordinary isomorphism class
of each tensor must give the same data on $(P,P)$ and $(P,P')$.
This is a limitation of the observation imposed on the procedure.
It does not exclude a direct proof using the group action without
the full categorical spectral formalism.

\subsection{A separation surviving the entire scalar grading}
A stronger observation retains the scalar weights of the local
objects. The preceding Tate-label example changes these weights
when it swaps labels. We construct another family in which the
scalar action is trivial everywhere. Here equality of ordinary
arrays can be taken in weight-preserving bases.

\begin{thm}[Pure weight zero]\label{si13:pure}
Every finite rational metric of diameter at most $1/2$ occurs
as $\rho^{-1}-1$ in the four-site model of
Theorem~\ref{si13:metric}, with all site objects of pure scalar
weight zero. Within each family the ordinary tensors agree up
to local basis permutations. Every proper grouping into at least
two sites gives local motivic isomorphisms. The rate can already
be $2/3$ in both directions on separate sites when it is one
after forgetting all but the weight grading.
\end{thm}
\begin{proof}
Use two independent non-CM curves for one building block.
The first gives $X=Z(2)$ and $Y=Z(3)$ as before. The second
gives the three-dimensional adjoint representation
$S=\operatorname{Sym}^2 h^1(E_*)\otimes(\det h^1(E_*))^{-1}$.
It carries a rational nondegenerate invariant symmetric form
by the determinant pairing on the underlying plane. At sites
one and two use $S,S^\vee$ and at three and four also use
$S,S^\vee$. Let $H_1$ be the product of the two coevaluations
on these pairs. Let $H_0$ be exactly the same array on trivial
three-dimensional spaces and their duals. Choose dual bases,
so each array has coefficient one on equal indices within each
pair and zero otherwise. Set
\[
 A=(H_0\bp Y)\oplus(H_1\bp X),\qquad
 B_0=(H_0\bp X)\oplus(H_1\bp Y).
\]
Every site object has scalar weight zero. Swapping the branches
identifies the ordinary arrays, and grouping any two sites
allows equivariant isomorphisms on the spin part while leaving
the label part fixed by Lemma~\ref{si13:q}.

Give the first curve the frames of orders four on $X$ and eight
on $Y$. In the second curve use the cocharacter of weights
$2,-2$ on its plane at site one and zero at every other site.
It contributes maximum four on $H_1$ and zero on $H_0$.
Thus $A,B_0$ have orders eight and twelve. Interchanging the
first curve's frames gives twelve and eight. In each direction
the rate is at most $2/3$.

For the lower bound let $m$ be a desired output count. Choose
an even $l$ with $m/2+e(m)\le l<m/2+e(m)+2$, where $e$ is
from Lemma~\ref{si13:q}, and put $n=m+l$. For each output word
of $B_0$ with $k$ ones choose its first $m$ labels identically
in the input of $A$. Append $l$ ones if $k<m/4$ and $l$ zeros
otherwise. Denote the number of input ones by $q$. This selection
is injective. Every appended $H_0$ can be contracted to one by
coordinate functionals. Two $H_1$'s can also be contracted to
one by pairing the two copies at each site with the invariant
form and its dual. The resulting scalar before normalization
is $3^2$ by the two traces. Thus the appended labels can all
be removed, and the first $m$ label factors are preserved.

The input spin counts are $q,n-q$ for $X,Y$, and the requested
counts are $m-k,k$. If $X$ is deficient, the available $Y$'s
after keeping the requested $k$ and reserving two per missing
$X$ number
\[
 n-q-k-2(m-k-q)=l-m+k+q .
\]
For $k<m/4$ this is $2l-m+2k\ge e(m)$, and otherwise it is
$l-m+2k\ge e(m)$. If $Y$ is deficient instead, $k<m/4$ is
impossible because then $n-q=m-k>k$. For $k\ge m/4$ the spare
$X$ count after the corresponding reservation is
\[
 q-(m-k)-2(k-n+q)=m+2l-2k\ge e(m).
\]
Consequently Lemma~\ref{si13:q} supplies every shortage, and
unused spin pairs can be contracted individually. Use the direct
sum on all selected words, zero on the others. The reverse
operation exchanges $X,Y$. This proves rate $2/3$ as a supremum.

Finally take independent pairs of curves and use the profiles
of Theorem~\ref{si13:metric}, replacing $P_j,P'_j$ by these
two building blocks. The same maximum formula holds with
$N_j+u_j,N_j+v_j$ replaced by $2N_j+u_j,2N_j+v_j$ and likewise
on the target. Indeed the two frame tests act trivially on
other factors, and the two strict inequalities now read
$3(U-U')+2(V_0-V'_0)>0$ and
$2(U-U')+3(V_0-V'_0)>0$. With a common large multiplier they
supply the logarithmic overhead for converting a surplus at
input cost $3/2$ per missing copy by the construction just given.
A single surplus block can be removed by choosing its $H_0$
branch and contracting. Setting $u_j(b)=2N\delta(j,b)$ and
$v_j(b)=N-u_j(b)$ proves the metric assertion by the same
triangle inequalities. The extra $S$ is a direct summand of
the second curve's $R$, so the Kummer realization and rational
lifting argument still apply.
\end{proof}

In particular the tasks $A\to A$ and $A\to B_0$ give the same
isomorphism classes after retaining ordinary tensors and the scalar
grading. Their rates on the four separate sites differ. This test
does not discard the ordinary coefficient arrays at any scale.
It discards the noncentral group actions. A grading obtained by
choosing noncentral frames would retain additional information.

\section{Integral witnesses for all returned pair sizes}\label{r18:steffan}
The two existence questions of \cite[Appendix~4.D, p.~103]{ma13:VS}
can be separated from questions of field size and of which
auxiliary ranks work. A single family of integer tensors permits
an answer after every change of scalars. The classical alternating
space evaluation \cite{ma13:DMrank} supplies the basic mechanism.
For the prior announcement of an exact catalytic example with a
returned pair see \cite{r18:astra}. We make no priority claim for
existence in the exact problem.

\begin{thm}[All pair ranks with three source slices]\label{r18:steffan:integral}
For every odd $d\ge3$ there is an integral tensor $T_d$ of local
ranks $(d,d,3)$ over every field. For every nonzero commutative
ring with identity, the exact conversion from $T_d$ to a pair
of rank $d$ at sites one and two, returning a pair of rank $p$
at sites two and three, is possible precisely for $p\ge2$.
The same set of sizes works for geometric degeneration over any
field. Tensoring both main tensors with the same diagonal of
size $t\ge1$ preserves both statements.
\end{thm}
\begin{proof}
Use the three elementary alternating matrices in positions
$12,13,23$ on the first three coordinates. Extend the first
slice by a direct sum of standard alternating two by two blocks
on the remaining coordinates and the other two slices by zero.
Their independence and the trivial common left and right kernels
give the asserted local ranks. Every scalar combination is
singular, since the leading alternating three by three block
has determinant identically zero over $\Z$. On tensoring with
the diagonal, every third-site contraction has rank at most
$(d-1)t$ over a field, whereas some target contraction has rank
$dt$. The minors give a closed obstruction over the algebraic
closure as in Corollary~\ref{ma13:three}. An exact conversion
over a nonzero ring would persist modulo any maximal ideal.

Let $e_{ij}$ now denote matrix units in the auxiliary space.
In the first three coordinates use the block matrix $L$ in
the proof of Corollary~\ref{ma13:steffan} with $I=I_p$ and
the following choices for $(X,Z)$:
\[
\begin{array}{c|cc|c}
p&X&Z&XZ-ZX\\ \hline
2&e_{12}&e_{21}&e_{11}-e_{22}\\
3&e_{12}+e_{23}&e_{31}+e_{12}&e_{21}-e_{32}-e_{13}.
\end{array}
\]
Both commutators are signed permutations. Eliminating the first
two block unknowns in an arbitrary inhomogeneous system with
matrix $L$ now solves the system uniquely over $\Z$.
Every $p\ge2$ is a sum of twos and threes, so block sums give
integral inverses in every required size. The extra alternating
blocks tensored with $I_p$ are already unimodular. Applying
the third-site evaluation and then the inverse on the second
site gives the identity with the pair restored. These integral
maps survive all changes of scalars. Leave the extra diagonal
untouched.
\end{proof}

This statement concerns a prescribed auxiliary edge. The scalar
obstruction applies before allowing an arbitrary auxiliary, and
the result does not classify general three-site catalysts. The
two $p=2$ choices in the complex example and in the table also
explain why reduction of a particular complex witness modulo
two can fail even when a different integral witness succeeds.

\subsection{How often a normalized evaluation succeeds}
A finite-field count tests the role of noncommutation in the
smallest example. We include the elementary count for reproducibility
and claim no priority for the enumeration of matrix pairs.

\begin{prop}[Rank histogram in a fixed chart]\label{r18:hist}
In the matrix $L$ of Corollary~\ref{ma13:steffan}, keep $I_2$
fixed and vary $(X,Z)$ over all ordered pairs of two by two
matrices over $\mathbf F_q$. The numbers of outcomes of ranks
four and six are
\[
 N_4=q^5+(q^4-q)q^2,\qquad N_6=q^5(q-1)(q^2-1).
\]
The remaining $q^8-N_4-N_6$ outcomes have rank five.
\end{prop}
\begin{proof}
Elimination gives rank $4+\operatorname{rank}(XZ-ZX)$.
A scalar $X$ commutes with every matrix. Every nonscalar $X$
has a cyclic vector, so a commuting matrix is determined by the
image of this vector, and the span of $I,X$ gives all $q^2$
choices. This proves the first count. For the invertible
commutators the following table gives the three possibilities.
\[
\begin{array}{lcc}
 X & \#X & \#Z\ \text{per }X\\ \hline
 \text{distinct split roots}&\binom q2 q(q+1)&q^2(q-1)^2\\
 \text{one Jordan block}&q(q^2-1)&q^3(q-1)\\
 \text{irreducible quadratic}&(q^2-q)q(q-1)/2&q^4-q^2
\end{array}
\]
Indeed after choosing the polynomial, each type is a single
conjugacy class with invertible centralizer of order $(q-1)^2$,
$q(q-1)$ or $q^2-1$, respectively. There are $(q^2-q)/2$
irreducible quadratics by pairing conjugate nonrational roots.
In an eigenbasis with distinct roots both off-diagonal entries
of $Z$ must be nonzero. For nonsplit roots these entries are
conjugate, so failure is precisely commutation. In a Jordan basis
with superdiagonal one only the lower left entry must be nonzero.
Adding the three products gives $N_6$.
\end{proof}

The program \texttt{block\_rank.py} in the computational supplement
uses modular elimination on the entire six by six matrix and
separately evaluates the commutator. For $q=2,3,5,7,11$ the
$220\,521\,124$ comparisons agreed entry by entry in rank, and
the histograms agreed with Proposition~\ref{r18:hist}. The
\texttt{--cpu} mode checks the formula and directly enumerates
commutator ranks for $q\le5$. These tests concern only the
normalized chart with its first block fixed.

\section{Participation costs for multiplication in local algebras}
\label{active30}
A single excitation comes from the dual numbers. A way to vary
the local dimension independently of the number of parties is
to replace the dual numbers by an arbitrary commutative
Frobenius algebra. The ordinary multilinear lower bound goes
back to the algebra-complexity results of Bl\"aser, Mayer and
Shringi \cite{BMS30}. For persistent tensors and higher local
dimensions see Gharahi and Lysikov \cite{GL30}. We ask how
much of the bound survives when the catalyst itself can be
chosen freely on a prescribed number of sites.

Let $A$ be a commutative unital Frobenius algebra over $\mathbb C$,
with dimension $d$ and $q$ local factors. Fix a functional
$\lambda$ such that $(x,y)\mapsto\lambda(xy)$ is perfect and set
\[
                 T_{A,h}(x_1,\ldots,x_h)=\lambda(x_1\cdots x_h)
                 \quad(h\ge2).
\]
We use the cost $c_m$ of Theorem~\ref{pa13:main}, so only
$m$ parties may have nontrivial local support in the returned
state. The local maps on all parties may depend on the source
label.

\begin{thm}[An inactive site costs the radical dimension]
\label{radical30}
For $2\le m\le h$ one has
\[
 c_m(T_{A,h})\ \ge\ (h-m)(d-q)+c_m(T_{A,m}).
\]
For $m=2$ the last term is $d$. For $m\ge3$ it is at least
$d+\mathbf1_{d>q}$, with equality for that last term when
$A$ is smoothable. These statements apply to $n$ copies with
$(d,q)$ replaced by $(d^n,q^n)$. If $A$ is a product of
truncated polynomial algebras $\mathbb C[z]/(z^{l_i})$, then
\[
 \begin{aligned}
 c_2(T_{A,h})&=\operatorname R(T_{A,h})
               =(h-1)d-(h-2)q,\\
 c_h(T_{A,h})&=d+\mathbf1_{d>q}\qquad(h\ge3).
 \end{aligned}
\]
\end{thm}
\begin{proof}
All local ranks are $d$, by setting every input except two
to one. At an inactive site a successful map from $r$ diagonal
labels gives output covectors $v_1,\ldots,v_r$ spanning $A^*$,
after suppressing its returned one-dimensional support. Choose
$d-q$ of them whose restrictions form a basis of the dual of
the radical $N$. There is $z\in N$ such that those covectors
annihilate $1+z$. The element $1+z$ is invertible by nilpotence
of $N$. Contracting at that input removes the chosen labels.
On one surviving site precompose with multiplication by
$(1+z)^{-1}$ to recover $T_{A,h-1}$ with the same catalyst.
All scalars from the contraction can be absorbed at that site.
Iteration gives the first inequality. At two sites matrix
ranks cancel.

For $m\ge3$, rank $d$ would imply equivalence to a diagonal
by the local ranks. After contraction at $m-3$ units the
three-way tensor would also have rank $d$. Its slice at the
unit is invertible, so in a diagonal decomposition the other
matrix slices times its inverse would all be simultaneously
diagonalizable. These operators represent multiplication by
elements of $A$, up to a common basis change or transpose.
A nonzero element of the radical gives a nonzero nilpotent
operator. Thus if $d>q$ even exact return cannot attain $d$,
by the saturated-site criterion in the proof of
Theorem~\ref{qs13:main}. If $A$ is smoothable, iterated
multiplication followed by $\lambda$ is a polynomial operation
on the structure constants with fixed $\lambda$. It gives
border rank at most $d$ by specialization from reduced algebras.
Theorem~\ref{alg12:alg} gives the unrestricted cost. For the
tensor power the quotient by the sum of the ideals containing
a radical factor is $\mathbb C^{q^n}$, and the sum is nilpotent.
Thus $A^{\otimes n}$ has $q^n$ local factors. Taking tensor
powers of the same smoothing gives smoothability when required.

For a factor of length $l$, represent inputs by polynomials
of degree at most $l-1$. Evaluate the product of the first
$h-1$ polynomials at $(h-1)(l-1)+1$ distinct points, interpolate
it linearly, reduce modulo $z^l$, and pair with the last
input. Each evaluation gives one simple term. Summing over
the local factors attains the lower bound for two active
sites. Replacing $z^l$ by a product of $l$ distinct linear
factors tending to $z$ gives the smoothing in the monomial
basis. This proves the last two equalities.
\end{proof}

For a nonreduced smoothable algebra and $h\ge4$, attaining
$d^n+1$ requires every party to participate at every positive
length. More quantitatively, if $m\ge3$, an excess budget $b$
above this optimum permits at most
$\lfloor b/(d^n-q^n)\rfloor$ inactive parties. The calculation
does not give an exact intermediate threshold in general.
It charges neither the norm of the filters nor their success
probability.

\section{Limitations and open problems}\label{s:open}

Every separation here specifies the information discarded. A failure of cancellation for one return rule does not establish failure for another. In particular an exponential conversion rate leaves the size of an exact finite catalyst undetermined.

\subsection{Scope and priority of the conversion results}\label{audit12:scope}
The preceding sections treat several preorders. A proof that
uses the group action can remain valid without a classification
of all spectral characters. Conversely, the existence of a cost
formula on diagonals does not imply such a formula for arbitrary
tensors. We record the distinctions and the questions left by each
application.

\smallskip\noindent\textit{Realizations.}
The independent factors in \cite{ImaiCat}, the comparison in
\cite{KahnFull,KahnCL} and the classical distance embedding
\cite{m12:Mat} supply the geometric and metric inputs. The specific
claim of Section~\ref{m12:section} is the realization of the rates
by restrictions, including the common sign, finite attainment
and behavior under grouping. The combinatorial hardness already
occurs in the hypergraph problem of \cite{m12:BT}.
The reduction concerns a compact description of the constructed
states. It does not measure complexity in the size of an expanded
Chow correspondence. It would be useful to determine the possible
diameters for equal local objects beyond the common-count family
and the effect of allowing all ambient correspondences on the
Kummer representatives.

\smallskip\noindent\textit{Quantum operations.}
The general conversion criteria of \cite{sp11:MS,sp11:YMST} and the
direct-sum catalyst of \cite{sp12:DFLY} precede this calculation.
The claims to distinguish are the exact integer thresholds, the
spanning of the entire singlet subspace and the local single-output
protocol. The approximate formula is a specialization of
\cite{sp11:YMST}. Theorem~\ref{si13:rate} now gives the joint exact rate
using product filters on every non-pairing source.
Determining the least length for each finite output remains open.
At the optimal copy count, how small can the best success
probability become as the target varies?

\smallskip\noindent\textit{Arithmetic and reconstruction.}
The line class group \cite{la12:Schoof} and slope theory supply
the invariants in Section~\ref{la12:section}. The construction
places a prescribed cost on objects admitting local isometries and
uses a lowest occupied slope to control arbitrary auxiliaries.
Theorem~\ref{hi12:normal} extends the face test from curves to
normal proper varieties by retaining the lattices in codimension one.
The algebraic input is Handelman's positivity criterion and the
geometric inputs are slope and socle filtrations. Dropping both assumptions on column norms and degrees from
Theorem~\ref{la12:main} requires a way to handle simultaneous
contributions from several columns. The discrete tomography and
trade literature \cite{tom12:HT,tom12:K} motivates the projection
tests. The cost with all proper projections fixed is now determined
to within $1/h$ by Corollary~\ref{tom12:all}. Deciding between the
two neighboring integers in the remaining residue classes would
give a finite-rank refinement.

\smallskip\noindent\textit{Quantitative catalysis.}
The scaling in Section~\ref{prob12:section} uses a local limit
estimate and a classical rearrangement principle
\cite{prob12:LL,prob12:BLL,prob12:RS}. Its specific content is the
optimization over auxiliary degree supports, including the
constant and a lattice error term. A different question is to
determine a sharp constant for total catalyst dimension. Even if
the support is optimal, integer multiplicities on it may be large.
For arbitrary mixed tensors the uniformity and single feasible
catalyst in Theorem~\ref{co12:portfolio} use the graded spectrum.
The endpoint calculation in Theorem~\ref{co12:round} instead
reduces to Handelman's positive multiple theorem
\cite{co12:hand,co12:da}. Extending the endpoint rule to higher
arity outside diagonals is open here.

\smallskip\noindent\textit{Exchange signs and ordinary rank.}
The triangle and the $W$ family have a substantial prior history
\cite{ex12:CDS,ex12:cat}. The claims here concern implementation
on separate physical sites and exclusion of the saturated catalytic
endpoint using the centroid. The latter argument itself works
on ordinary tensors. It leaves a concrete cancellation problem
when the one-site ranks are unequal and the asymptotic rank is an
integer. The smoothability statement for the large Coppersmith--Winograd
tensor is already in \cite[Example~3.7]{alg12:BL}.
Theorem~\ref{alg12:alg} determines a finite catalytic minimum
also for that example. The exchange construction embeds matrix multiplication
costs. It gives no improvement to the matrix multiplication exponent.

These comparisons specify what the proofs add relative to the
cited constructions. They do not establish historical priority
against all manuscripts or a solution of the general cycle or
height problems.

\subsection{What does the categorical structure buy?}\label{audit13:scope}
There are three distinct claims one can make about a method.
One can answer a stated question, extend a theorem to a larger
class, or prove that specified observations cannot determine the
answer. A proof of the third kind requires two instances with
the same observations. It does not require an assertion about
every future mathematical proof.

\smallskip\noindent\textit{Questions answered in ordinary spaces.}
Corollary~\ref{ma13:steffan} answers the two unnumbered existence
questions in \cite[Appendix~4.D]{ma13:VS}. The matrix witness
is classical \cite{ma13:DMrank}. Theorem~\ref{sat13:main}
and the GHZ formulas of Theorem~\ref{qs13:main} use slice spaces,
ordinary algebra and asymptotic rank. They answer a subproblem
of \cite{ex12:cat}, including every complex matrix pencil.
For a general target of integral asymptotic rank strictly between
its largest local rank and its rank, the threshold question is
not settled here. Theorem~\ref{pa13:main} specifies which participation budgets
suffice for a single excitation. Its proof uses ordinary
substitution and exact return. Neither a new bound for the matrix multiplication
exponent nor an unconditional Campana estimate follows.

\smallskip\noindent\textit{Extension of an interval theorem.}
The connectedness input is due to Vrana and Zuiddam \cite{VZ}.
OpenAI's coefficient maximum \cite[Proposition~2.5]{Sim}
already handles exponent tilts in the free, ordinary setting.
Theorem~\mbox{8.1~\cite{companion1}} controls every occupied coefficient
simultaneously in the marked setting. Theorem~\mbox{8.2~\cite{companion1}}
also controls actual restrictions between two moving blocks.
This includes points where the maximizing degree need not be
unique. The result about a prescribed degree is not an improvement
of the error term for the maximum itself. The finite-place
application uses Hypothesis~\mbox{5.1~\cite{companion3}}. The ordinary interval
and conversion results require no simultaneous adelic comparison.

\smallskip\noindent\textit{Separation of observations.}
Suppose a proposed decision rule factors as $F\circ P$, where
$P$ is a specified operation that forgets information. If $P$
agrees on two instances with different answers, such a rule cannot
be exact on both. Here are three different choices of $P$.
\begin{enumerate}
\item Keep the whole ordinary tensor pair, but discard the
degrees. Theorem~\ref{ma13:small} has a constant pair and
unbounded minimum. No finite upper bound depending only on that
pair works even if one is promised feasibility.
\item Keep the degrees and the character values for the ordinary
crossing. Theorem~\mbox{9.4~\cite{companion1}} gives identical values on
$X,Y$. Compare $X\to X$ with $X\to Y$ at equal powers. The
Koszul costs are $1$ and $2^{sn}$. Thus even the entire indicated
list of graded values cannot recover the exponential cost.
\item Keep the ordinary arrays and discard the action of the
group. Corollary~\ref{eq13:factorial} changes the minimal local
auxiliary dimension from one to $s!$ and changes feasibility at
every common power. Theorems~\ref{si13:pure} and
\mbox{14.1~\cite{companion4}} treat different losses of information from
symmetry and from the number of sites.
\end{enumerate}
The first and third conclusions apply in particular to any use
of ordinary arithmetic tensor geometry on identical forgotten
arrays, with the same field, norms and placements. They allow the
possibility of using that theory on additional tensors encoding
the missing labels, signs or action. The second conclusion is
specifically about the ordinary-crossing characters. An algorithm
given the actual signed tensor powers has additional information.
The proofs therefore give no logical independence result for an
entire mathematical formalism.

\smallskip\noindent\textit{Attribution and open scope.}
The calculations distinguish the questions asked in the cited
texts from their stronger variants. We do not attribute the
matrix blow-up bound, the interval for a fixed ordinary tensor,
the regular representation construction, or the negative answer
recorded by Kahn to this work. We have not established historical
priority for every consequence of these inputs. Further questions
include general diagonal sources with unrestricted return, optimal catalyst dimensions in
Section~\ref{ca13:section}, and general membership for the Chow
projector in Kahn's Question~6.3 \cite{KahnCL}. More explicitly, for which targets of integral asymptotic rank
strictly between the maximum local rank and tensor rank can the
diagonal threshold itself be attained with exact return? At a
feasible threshold, how small can the largest local dimension of
a catalyst be? In the setting of Theorem~\ref{co12:round}, which
additional hypotheses preserve the endpoint criterion for
higher-arity tensors beyond the diagonal case?

For a projective
target the graph construction in \cite[Theorem~14.5 and Corollary~14.6]{graphs31}
specifies the inclusion and describes the dependence on the retraction.

\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
The directories \path{applications}, \path{conversions} and \path{questions} below are relative to \path{origin}. The binary rank tests are separate, under \path{calculos}.

For the normalized alternating evaluation, \texttt{calculos/block\_rank.py} reproduces Proposition~\ref{r18:hist}. The recorded CUDA and CPU results are in \texttt{gpu.json} and \texttt{cpu.json} in the same directory. The scripts \texttt{matrix13check.py} and \texttt{matrix13lowcheck.py} in \texttt{questions} test the earlier matrix constructions.

\subsection{Exact tests and a finite census of orthogonal lattices}
The programs in \texttt{applications/} implement the additional
checks. The alternating filter in Lemma~\ref{sp11:map} is tested
in \texttt{spin\_certificate.py} in $\Z[a]/(a^2-a+1)$, on all
$6^4$ supported input tuples and $256$ output coordinates. A second
test evaluates the polynomial identity at five integers before
reducing. For the injections in Section~\mbox{13~\cite{companion3}} run
\texttt{replicate.py}, \texttt{pivot\_certificate.py} and
\texttt{cut\_stress.py}. The first two export the input matrices
and local witnesses. The last uses the same generator in additional
dimensions. The cut data are independent of the lattice census.

For each $d=3,4,5$ we enumerate all subsets of
$\{0,\ldots,d-1\}^2$ containing $(0,0)$. The key is the integer
whose base-$(d+1)$ digits are the first, second and sum histograms
in that order. Every digit is at most $d$, so there are no carries.
Appending $d$ binary digits for $2^{d-1}P_A(1/2,0)$ still fits into
a signed 64-bit integer since $2^d(d+1)^{4d-1}<2^{63}$. Sort by this
integer. Within a common histogram class the last score divided by
the first gives the largest ratio for the test $(1/2,0)$, understood
as a boundary limit. The positive denominators are below $2^d$.
Distinct fractions differ by more than $2^{-2d}$, so integer floors
after scaling by $2^{2d}$ preserve the strict comparisons. A second
check uses cross multiplication.
\[
\begin{array}{r|r r r r}
 d&\text{lists}&\text{classes}&\text{classes with distinct scores}
 &\text{maximal ratio}\\\hline
 3&256&252&4&6/5\\
 4&32\,768&29\,628&1\,832&4/3\\
 5&16\,777\,216&11\,738\,840&1\,698\,624&28/19
\end{array}
\]
Running \texttt{enumerate.py} with CuPy 14.2.0, CUDA runtime
12.9, Python 3.14.4 and a GeForce RTX 3050 Laptop GPU (6 GB)
agreed with the NumPy 2.3.5 run on CPU under Python 3.12.16.
Both runs implement the same algorithm. The rational check
\texttt{lattice\_check.py} verifies the displayed witnesses and
150 instances of the family in Theorem~\ref{gr11:sharp}.
The census optimizes one boundary test, not all potentials.
Neither the sharp supremum nor any assertion about infinitely
many lengths rests on extrapolating the enumeration.

\subsection{Signed arrays, spin contractions and parity cuts}\label{gpu12:sec}
The enumeration in \texttt{census.py} concerns signed arrays with
entries in $\{-1,0,1\}$. It supplies a finite check of
Theorem~\ref{tom12:min}. A box of side cardinalities $d_i$ has
$D=\prod_i(d_i-1)$ free entries before imposing the sum histogram.
In each successive coordinate append the negative sum on each
line as its final entry. This extends every interior array uniquely
to one with zero coordinate line sums, because the extension is
linear and preserves all previously imposed equations. Test that
all entries are still ternary and that every total-degree sum
vanishes. Histogram the positive mass, including the zero array
in the logs and excluding it from the last column below.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Box & Interiors & Least mass & Minimizers & Nonzero arrays\\
\midrule
$5\times5$ & $43\,046\,721$&3&40&1\,146\\
$4\times6$ & $14\,348\,907$&3&28&522\\
$5\times3\times3$ & $43\,046\,721$&6&56&818\\
$3\times3\times4$ & $531\,441$&6&36&126\\
$3^4$ & $43\,046\,721$&12&108&534\\
\bottomrule
\end{tabular}
\end{center}
The $144\,020\,511$ interior assignments were run with NumPy on
a CPU and CuPy 14.2.0 on a GeForce RTX 3050 Laptop GPU with 6 GB
and CUDA runtime 12.9. Both runs use the same algorithm and give
identical full histograms. There are at most $16$ free entries,
and each contributes to at most $2^4$ extended cells with
coefficients of modulus one. Thus even the unsimplified histogram
constraints have absolute value at most $256$. The ternary indices
fit in signed 32-bit integers. Totals use 64-bit counters.
The separate formula \eqref{tom12:count} gives exactly the fourth
column. The file \texttt{certificates.py} checks this and the
construction in Theorem~\ref{tom12:sharp} at $D=1000$ in its
notation, $2\le k\le18$, $1\le n\le120$, for $2040$ pairs.

The script \texttt{spin12\_verify.py} tests the contractions in
Section~\ref{sp12:section} at seven integer arguments, with the
degree bounds in the script. For Theorem~\ref{ex12:triangle},
\texttt{ex12check.py} uses exact integer elimination for all
$4094$ nonempty proper subsets of the twelve sites. The rank
ratios $1,2,4$ occur $4004,84,6$ times, respectively, counting
both sides of each cut. The companion \texttt{algebra.py}
checks the multiplication table of the point degeneration
in Section~\ref{ex12:section} for $1\le q\le32$ and five nonzero
integer parameters. It also checks monic reductions at orders
$1$ through $32$ for the truncated product example.
No entry of the table or computational
check is used to infer an assertion for arbitrary size.

\subsection{Independent counts and finite computations}\label{check13:sec}
The directory \texttt{questions/} contains the following scripts
and their recorded outputs. They illustrate finite assertions.
The unbounded statements use the proofs in the text.

\smallskip\noindent\textit{Subspaces over the binary field.}
The script \texttt{planes.py} enumerates the $97155$ reduced
row echelon representatives of three-dimensional subspaces of
$(\mathbf F_2^2)^{\otimes3}$. It computes the span of product
vectors after extension to fields of sizes $2,4,8,16$. The same
algorithm ran on the CPU with NumPy and on a GeForce RTX 3050
Laptop GPU with 6 GB using CuPy 14.2.0 and CUDA runtime 12.9.
The two tables agree. The following counts use only the $97020$
spaces with full local supports.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Extension degree & 1 & 2 & 3 & 4\\
\midrule
Spaces spanned by products & 1548 & 1980 & 1620 & 1980\\
\bottomrule
\end{tabular}
\end{center}
The $432$ and $72$ additional spaces are disjoint by the joint
counts. Proposition~\ref{sat13:census} gives an independent
geometric count and explains why these suffice. The code counts
subspaces rather than orbits or possible catalyst tensors.

\smallskip\noindent\textit{Matrices and signs.}
The scripts \texttt{matrix13check.py} and
\texttt{matrix13lowcheck.py} check the determinant $4$ for the
rank-two pair, the constructions through $N=256$ in the first
integer family, and all $2519$ coprime ordered positive gap pairs
at most $64$ in the small format. The script \texttt{sx13check.py}
checks $64$ and $16384$ terms for $s=2,4$, including the order
in the sign calculation.

\smallskip\noindent\textit{Spin and group computations.}
The determinant evaluations in Section~\ref{si13:section} are
reproduced by \texttt{spin13\_verify.py}, including the $57$
integer evaluations for the polynomial of degree at most $56$.
The label counts are tested in \texttt{spin13\_profile.py}
on $2003000$ profiles for each of the two families.
The permutation counts in \texttt{kh13check.py} cover degrees
two through $32$. Neither the permutation tests nor the spin
profile tests verify conjectures on algebraic cycles.

\section*{Provenance and review}
ChatGPT and Codex assisted
in the mathematical development, literature review, computations,
writing and preparation of the diagrams. Letters and numbers refer to results within this article unless an external citation is given. The numerical tests do not certify the
general proofs. This draft awaits independent mathematical review.

\end{document}